\documentclass[12pt]{article}
\PassOptionsToPackage{hypertexnames=false,hidelinks}{hyperref}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,mathrsfs}
\usepackage[margin=2.5cm]{geometry}
\usepackage{hyperref}
\theoremstyle{plain}
\newtheorem*{namedthm*}{\cftthmname}
\newcommand{\cftthmname}{}
\makeatletter
\def\cft@short#1 =#2\@nil{#1}
\newcommand{\cft@setlabel}[1]{\phantomsection\protected@edef\@currentlabel{\expandafter\cft@short#1 =\@nil}}
\newenvironment{result}[2][]{\renewcommand{\cftthmname}{#2}\cft@setlabel{#2}\begin{namedthm*}[#1]}{\end{namedthm*}}
\theoremstyle{definition}
\newtheorem*{namedrem*}{\cftremname}
\newcommand{\cftremname}{}
\newenvironment{remarkx}[2][]{\renewcommand{\cftremname}{#2}\cft@setlabel{#2}\begin{namedrem*}[#1]}{\end{namedrem*}}
\makeatother
\makeatletter
\newcommand{\partref}[2]{\@ifundefined{r@#1}{#2}{\ref{#1}}}
\newcommand{\plainpartref}[2]{\@ifundefined{r@#1}{#2}{\ref*{#1}}}
\makeatother
\makeatletter
\newcommand{\cftExternalLabels}[2][]{%
  \begingroup
  \let\bibcite\@gobbletwo
  \let\cft@localnewlabel\newlabel
  \def\newlabel##1##2{%
    \global\@namedef{cft@external@##1}{}%
    \cft@localnewlabel{##1}{##2}}%
  \externaldocument[#1]{#2}%
  \endgroup
}
\makeatother
\makeatletter
\newcommand{\textlabel}[2]{\phantomsection\protected@edef\@currentlabel{#2}\label{#1}}
\makeatother
\newcommand{\tagitem}[2]{\item[\textlabel{#1}{#2}\textup{#2}]}
\newcommand{\noteref}[2]{#2}
\newcommand{\Ai}{\operatorname{Ai}}
\newcommand{\Aopt}{A_{\mathrm{opt}}}

\newcommand{\Wwin}{\mathfrak{W}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Bi}{\operatorname{Bi}}

\newcommand{\cftAirySubheading}[2][]{%
  \ifdefined\cftPaperLayout\subsubsection{#2}\if\relax\detokenize{#1}\relax\else\label{#1}\fi\else\subsection*{#2}\fi}

\input{modular_bootstrap_style}

\usepackage{tikz}

\newcommand{\importSisterArticle}{%
  \IfFileExists{sign_uncertainty_core.aux}{}{%
    }%
  \IfFileExists{sign_uncertainty_supplement.aux}{}{%
    }}

  \importSisterArticle

\makeatletter
\newcommand{\Hw}{\hyperref[n1:Hw]{$(H_w)$}}            %
\newcommand{\Att}{\hyperref[rig:Att]{\textsf{Att}}}     %
\newcommand{\GapHyp}{\hyperref[sr:Gap]{\textsf{(Gap)}}} %
\newcommand{\cftlabelitem}[2]{\item[\phantomsection\protected@edef\@currentlabel{#2}\label{#1}\textup{#2}]}
\makeatother

\title{Spin does not close the gap: the Airy edge of the large-$c$ modular bootstrap}
\author{\href{https://orcid.org/0000-0001-5927-6667}{Antony Lewis}\\[2pt]{\small\normalfont \Sussex}}
\hypersetup{pdfauthor={Antony Lewis},pdftitle={Spin does not close the gap: the Airy edge of the large-c modular bootstrap}}
\date{}
\makeatletter
\expandafter\gdef\csname r@P1-ap:E1\endcsname{{Lemma\nobreakspace  {}A.1}{40}{}{}{}}
\expandafter\gdef\csname r@P1-ap:E2\endcsname{{Lemma\nobreakspace  {}A.2}{40}{}{}{}}
\expandafter\gdef\csname r@P1-ap:E3\endcsname{{Lemma\nobreakspace  {}A.3}{41}{}{}{}}
\expandafter\gdef\csname r@P1-ap:corD1\endcsname{{Corollary\nobreakspace  {}A.6}{42}{}{}{}}
\expandafter\gdef\csname r@P1-ap:lemFR\endcsname{{Lemma\nobreakspace  {}A.10}{43}{}{}{}}
\expandafter\gdef\csname r@P1-ap:lemH\endcsname{{Lemma\nobreakspace  {}A.8}{42}{}{}{}}
\expandafter\gdef\csname r@P1-ap:lemHp\endcsname{{Lemma\nobreakspace  {}A.9}{42}{}{}{}}
\expandafter\gdef\csname r@P1-ap:thmD\endcsname{{Theorem\nobreakspace  {}A.5}{41}{}{}{}}
\expandafter\gdef\csname r@P1-ap:thmQ\endcsname{{Theorem\nobreakspace  {}A.11}{43}{}{}{}}
\expandafter\gdef\csname r@P1-ft:C5d\endcsname{{{C5(d)}}{13}{}{}{}}
\expandafter\gdef\csname r@P1-ft:WP\endcsname{{Lemma\nobreakspace  {}K.1}{117}{}{}{}}
\expandafter\gdef\csname r@P1-ft:WR\endcsname{{Lemma\nobreakspace  {}K.2}{118}{}{}{}}
\expandafter\gdef\csname r@P1-ft:riesz\endcsname{{Lemma\nobreakspace  {}4.4}{16}{}{}{}}
\expandafter\gdef\csname r@P1-gt:1.0\endcsname{{Lemma\nobreakspace  {}A.24}{50}{}{}{}}
\expandafter\gdef\csname r@P1-gt:1.0p\endcsname{{Lemma\nobreakspace  {}A.25}{51}{}{}{}}
\expandafter\gdef\csname r@P1-gt:1.0pp\endcsname{{Lemma\nobreakspace  {}A.26}{52}{}{}{}}
\expandafter\gdef\csname r@P1-gt:1.1\endcsname{{Theorem\nobreakspace  {}A.28}{54}{}{}{}}
\expandafter\gdef\csname r@P1-gt:1.2\endcsname{{Theorem\nobreakspace  {}A.30}{54}{}{}{}}
\expandafter\gdef\csname r@P1-lam:Q2\endcsname{{Lemma\nobreakspace  {}A.16}{46}{}{}{}}
\expandafter\gdef\csname r@P1-lam:thmB\endcsname{{Theorem\nobreakspace  {}A.21}{49}{}{}{}}
\expandafter\gdef\csname r@P1-lem:clark-node-motion\endcsname{{Corollary\nobreakspace  {}A.31}{54}{}{}{}}
\expandafter\gdef\csname r@P1-lem:hb-uniqueness\endcsname{{Lemma\nobreakspace  {}A.27}{53}{}{}{}}
\expandafter\gdef\csname r@P1-teb:arccov\endcsname{{E.16}{91}{}{}{}}
\expandafter\gdef\csname r@P1-teb:bootstrap\endcsname{{Theorem\nobreakspace  {}E.4}{89}{}{}{}}
\expandafter\gdef\csname r@P1-teb:edge-osc\endcsname{{Lemma\nobreakspace  {}E.6}{94}{}{}{}}
\expandafter\gdef\csname r@P1-teb:kernel\endcsname{{Lemma\nobreakspace  {}E.5}{92}{}{}{}}
\expandafter\gdef\csname r@P1-teb:line\endcsname{{E.17}{91}{}{}{}}
\expandafter\gdef\csname r@P1-teb:mellin\endcsname{{Proposition\nobreakspace  {}E.7}{95}{}{}{}}
\expandafter\gdef\csname r@P1-teb:nodes\endcsname{{E.18}{92}{}{}{}}
\expandafter\gdef\csname r@P1-teb:quant_c1\endcsname{{Proposition\nobreakspace  {}E.2}{88}{}{}{}}
\expandafter\gdef\csname r@P1-teb:quant_c1_hb\endcsname{{Proposition\nobreakspace  {}E.1}{82}{}{}{}}
\expandafter\gdef\csname r@P1-teb:quant_c1_near\endcsname{{Remark\nobreakspace  {}E.3}{89}{}{}{}}
\expandafter\gdef\csname r@P1-teb:stirling\endcsname{{E.19}{92}{}{}{}}
\expandafter\gdef\csname r@P1-thm:airy-product\endcsname{{Theorem\nobreakspace  {}A.18}{47}{}{}{}}
\expandafter\gdef\csname r@P1-thm:ce-shell-gap\endcsname{{Corollary\nobreakspace  {}6.12}{35}{}{}{}}
\expandafter\gdef\csname r@bl:T\endcsname{{Proposition\nobreakspace  {}S1.1}{5}{}{}{}}
\expandafter\gdef\csname r@bl:T2\endcsname{{Lemma\nobreakspace  {}S1.3}{7}{}{}{}}
\expandafter\gdef\csname r@bl:norm\endcsname{{Lemma\nobreakspace  {}S1.6}{10}{}{}{}}
\expandafter\gdef\csname r@bl:s-i\endcsname{{S1.3}{8}{}{}{}}
\expandafter\gdef\csname r@ctl:dyadic\endcsname{{Proposition\nobreakspace  {}S9.9}{110}{}{}{}}
\expandafter\gdef\csname r@ctl:freeze\endcsname{{Lemma\nobreakspace  {}S9.12}{111}{}{}{}}
\expandafter\gdef\csname r@ctl:pass2\endcsname{{Lemma\nobreakspace  {}S9.11}{111}{}{}{}}
\expandafter\gdef\csname r@cts:boas\endcsname{{Lemma\nobreakspace  {}S9.14}{115}{}{}{}}
\expandafter\gdef\csname r@cts:cauchy-dual\endcsname{{Lemma\nobreakspace  {}S9.8}{105}{}{}{}}
\expandafter\gdef\csname r@cts:involution\endcsname{{Lemma\nobreakspace  {}S9.3}{99}{}{}{}}
\expandafter\gdef\csname r@cts:langer\endcsname{{Proposition\nobreakspace  {}S9.1}{97}{}{}{}}
\expandafter\gdef\csname r@cts:lower-main\endcsname{{Theorem\nobreakspace  {}S9.15}{116}{}{}{}}
\expandafter\gdef\csname r@cts:main\endcsname{{Theorem\nobreakspace  {}S9.5}{102}{}{}{}}
\expandafter\gdef\csname r@cts:phaselock\endcsname{{Proposition\nobreakspace  {}S9.2}{98}{}{}{}}
\expandafter\gdef\csname r@cts:rosc-uncond\endcsname{{Lemma\nobreakspace  {}S9.13}{112}{}{}{}}
\expandafter\gdef\csname r@cts:sec\endcsname{{S9}{96}{}{}{}}
\expandafter\gdef\csname r@cts:smooth-env\endcsname{{Lemma\nobreakspace  {}S9.16}{118}{}{}{}}
\expandafter\gdef\csname r@cts:transfer\endcsname{{Theorem\nobreakspace  {}S9.23}{140}{}{}{}}
\expandafter\gdef\csname r@ctu:O1\endcsname{{Corollary\nobreakspace  {}S8.2}{79}{}{}{}}
\expandafter\gdef\csname r@ctu:common-functional\endcsname{{Lemma\nobreakspace  {}S8.6}{84}{}{}{}}
\expandafter\gdef\csname r@ctu:jets\endcsname{{Lemma\nobreakspace  {}S8.4}{81}{}{}{}}
\expandafter\gdef\csname r@ctu:main\endcsname{{Theorem\nobreakspace  {}S8.1}{79}{}{}{}}
\expandafter\gdef\csname r@ctu:moduli\endcsname{{S8.9}{80}{}{}{}}
\expandafter\gdef\csname r@ctu:sec\endcsname{{S8}{78}{}{}{}}
\expandafter\gdef\csname r@ctu:table\endcsname{{Corollary\nobreakspace  {}S8.3}{79}{}{}{}}
\expandafter\gdef\csname r@ds:cay\endcsname{{Lemma\nobreakspace  {}S10.1}{141}{}{}{}}
\expandafter\gdef\csname r@ds:cont\endcsname{{Lemma\nobreakspace  {}S10.2}{142}{}{}{}}
\expandafter\gdef\csname r@ds:mom\endcsname{{Lemma\nobreakspace  {}S10.3}{142}{}{}{}}
\expandafter\gdef\csname r@dsl:compact-mass\endcsname{{Lemma\nobreakspace  {}S10.8}{148}{}{}{}}
\expandafter\gdef\csname r@dsl:hb-clusters\endcsname{{Theorem\nobreakspace  {}S10.9}{149}{}{}{}}
\expandafter\gdef\csname r@dsl:hb-mass\endcsname{{Proposition\nobreakspace  {}S10.11}{151}{}{}{}}
\expandafter\gdef\csname r@dsl:lag-add\endcsname{{S10.11}{144}{}{}{}}
\expandafter\gdef\csname r@dsl:near-opt-mass\endcsname{{Proposition\nobreakspace  {}S10.12}{153}{}{}{}}
\expandafter\gdef\csname r@dsl:one-level-clusters\endcsname{{Theorem\nobreakspace  {}S10.10}{151}{}{}{}}
\expandafter\gdef\csname r@dsl:poly-compact\endcsname{{Lemma\nobreakspace  {}S10.4}{143}{}{}{}}
\expandafter\gdef\csname r@dsl:positive-ray\endcsname{{Lemma\nobreakspace  {}S10.5}{144}{}{}{}}
\expandafter\gdef\csname r@dsl:reserve\endcsname{{Theorem\nobreakspace  {}S10.6}{145}{}{}{}}
\expandafter\gdef\csname r@dsl:strip-fixed\endcsname{{Lemma\nobreakspace  {}S10.7}{148}{}{}{}}
\expandafter\gdef\csname r@ft:PP\endcsname{{Proposition\nobreakspace  {}S4.5}{41}{}{}{}}
\expandafter\gdef\csname r@fw:s0\endcsname{{S2.1}{12}{}{}{}}
\expandafter\gdef\csname r@fw:s1\endcsname{{S2.3}{15}{}{}{}}
\expandafter\gdef\csname r@int:cont-spin\endcsname{{Theorem\nobreakspace  {}S16.5}{215}{}{}{}}
\expandafter\gdef\csname r@int:hb-integer\endcsname{{Theorem\nobreakspace  {}S12.14}{194}{}{}{}}
\expandafter\gdef\csname r@int:hb-reserve\endcsname{{Theorem\nobreakspace  {}S12.9}{190}{}{}{}}
\expandafter\gdef\csname r@int:int-spin\endcsname{{Theorem\nobreakspace  {}S21.5}{278}{}{}{}}
\expandafter\gdef\csname r@int:main\endcsname{{Theorem\nobreakspace  {}S12.12}{193}{}{}{}}
\expandafter\gdef\csname r@int:obstr\endcsname{{Theorem\nobreakspace  {}S12.16}{196}{}{}{}}
\expandafter\gdef\csname r@int:reserve\endcsname{{Theorem\nobreakspace  {}S12.8}{189}{}{}{}}
\expandafter\gdef\csname r@int:strict-weak\endcsname{{Corollary\nobreakspace  {}S12.11}{192}{}{}{}}
\expandafter\gdef\csname r@isl:F3\endcsname{{S17.3}{222}{}{}{}}
\expandafter\gdef\csname r@isl:eq-F21\endcsname{{S17.16}{222}{}{}{}}
\expandafter\gdef\csname r@isl:poincare\endcsname{{S17}{219}{}{}{}}
\expandafter\gdef\csname r@pmix:dominated\endcsname{{Corollary\nobreakspace  {}S11.17}{176}{}{}{}}
\expandafter\gdef\csname r@pmix:duality\endcsname{{Proposition\nobreakspace  {}S11.9}{166}{}{}{}}
\expandafter\gdef\csname r@pmix:floor-criterion\endcsname{{Proposition\nobreakspace  {}S11.16}{175}{}{}{}}
\expandafter\gdef\csname r@pmix:jets\endcsname{{Proposition\nobreakspace  {}S11.18}{177}{}{}{}}
\expandafter\gdef\csname r@pmix:main\endcsname{{Theorem\nobreakspace  {}S11.1}{155}{}{}{}}
\expandafter\gdef\csname r@pmix:nonscope\endcsname{{Remark\nobreakspace  {}S11.19}{178}{}{}{}}
\expandafter\gdef\csname r@pmix:o1\endcsname{{Corollary\nobreakspace  {}S11.8}{165}{}{}{}}
\expandafter\gdef\csname r@pmix:ramped\endcsname{{Proposition\nobreakspace  {}S11.6}{161}{}{}{}}
\expandafter\gdef\csname r@pmix:rebase\endcsname{{Lemma\nobreakspace  {}S11.2}{156}{}{}{}}
\expandafter\gdef\csname r@pmix:rigidity\endcsname{{Theorem\nobreakspace  {}S11.15}{172}{}{}{}}
\expandafter\gdef\csname r@pmix:sec\endcsname{{S11}{153}{}{}{}}
\expandafter\gdef\csname r@pmix:smooth\endcsname{{Lemma\nobreakspace  {}S11.7}{164}{}{}{}}
\expandafter\gdef\csname r@pmix:vac\endcsname{{Proposition\nobreakspace  {}S11.10}{167}{}{}{}}
\expandafter\gdef\csname r@pmix:weight\endcsname{{Lemma\nobreakspace  {}S11.3}{157}{}{}{}}
\expandafter\gdef\csname r@rem:thmBstab\endcsname{{Theorem\nobreakspace  {}S3.6}{35}{}{}{}}
\expandafter\gdef\csname r@rem:thmOloc\endcsname{{Theorem\nobreakspace  {}S3.9}{35}{}{}{}}
\expandafter\gdef\csname r@rm:sec\endcsname{{S7}{75}{}{}{}}
\expandafter\gdef\csname r@scal:eC1\endcsname{{S14.2}{204}{}{}{}}
\expandafter\gdef\csname r@scal:eC2\endcsname{{S14.3}{205}{}{}{}}
\expandafter\gdef\csname r@scal:eC3\endcsname{{S14.4}{205}{}{}{}}
\expandafter\gdef\csname r@sd:cardy-M2\endcsname{{S15.19}{211}{}{}{}}
\expandafter\gdef\csname r@sd:spinmoment-proof-sec\endcsname{{S15}{206}{}{}{}}
\expandafter\gdef\csname r@spinnotes:K4\endcsname{{Lemma\nobreakspace  {}S19.3}{240}{}{}{}}
\expandafter\gdef\csname r@spinnotes:K4a\endcsname{{Lemma\nobreakspace  {}S19.4}{246}{}{}{}}
\expandafter\gdef\csname r@spinnotes:Ksec\endcsname{{S19}{233}{}{}{}}
\expandafter\gdef\csname r@spinnotes:L8a\endcsname{{Corollary\nobreakspace  {}S20.12}{271}{}{}{}}
\expandafter\gdef\csname r@spinnotes:Lsec\endcsname{{S20}{249}{}{}{}}
\expandafter\gdef\csname r@spinnotes:S1\endcsname{{Theorem\nobreakspace  {}S13.1}{198}{}{}{}}
\expandafter\gdef\csname r@uc:sec\endcsname{{S2.7}{24}{}{}{}}
\expandafter\gdef\csname r@ut:T2\endcsname{{Theorem\nobreakspace  {}S2.19}{28}{}{}{}}
\expandafter\gdef\csname r@ut:Vac\endcsname{{Proposition\nobreakspace  {}S2.17}{26}{}{}{}}
\expandafter\gdef\csname r@ut:design\endcsname{{S2.1}{12}{}{}{}}
\expandafter\gdef\csname r@ut:ideal\endcsname{{Lemma\nobreakspace  {}S2.18}{27}{}{}{}}
\expandafter\gdef\csname r@vlo:J\endcsname{{Theorem\nobreakspace  {}S4.28}{57}{}{}{}}
\expandafter\gdef\csname r@vlo:XV\endcsname{{Proposition\nobreakspace  {}S4.13}{48}{}{}{}}
\expandafter\gdef\csname r@vlo:YV\endcsname{{Proposition\nobreakspace  {}S4.17}{49}{}{}{}}
\expandafter\gdef\csname r@vlo:Z\endcsname{{Lemma\nobreakspace  {}S4.23}{54}{}{}{}}
\expandafter\gdef\csname r@vlo:secJ1\endcsname{{S4.2}{37}{}{}{}}
\expandafter\gdef\csname r@wone:ftlfw\endcsname{{Theorem\nobreakspace  {}S4.25}{54}{}{}{}}
\expandafter\gdef\csname r@wone:genlower\endcsname{{Theorem\nobreakspace  {}S4.27}{56}{}{}{}}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
How large a gap above the vacuum can the torus partition function
of a two-dimensional conformal field theory allow? For Virasoro
characters with positive real spectral weights, the optimal thermal
dimension gap is $c'/\Lambda_V+A_{\rm opt}c'^{1/3}+O(1)$ at large
central charge $c$ per chirality, with $c'=c-1$,
$1/\Lambda_V\simeq0.10957$ and $A_{\rm opt}\simeq0.27666$. The second
coefficient is set by the first Airy zero, at a turning point of the
optimal exclusion functional.
Resolving spin preserves both terms even when all non-vacuum primaries
are restricted to $h,\bar h\ge c'/24$: relative to the thermal optimum,
the gap decreases by at most $O(\log c')$ for continuous spin (with
ineffective constants) and by $o(c'^{1/3})$ for integer spin (using
computer-assisted enclosures above an ineffective charge threshold).
Under the same enclosures, and above an ineffective threshold in $c$,
full modular crossing admits discrete spectra with integer degeneracies
and dimension gaps asymptotically $1.31$ times the nonrotating BTZ
threshold $c/12$.

The thermal optimum is attained and equals the infinite-order derivative
limit. Spectra within $o(c'^{1/3})$ of it have clusters at the Airy zeros
with Cardy-scale weights. With spin resolved, the Cardy-normalised law
of $j/\sqrt{c'}$ within a cluster tends to a centred Gaussian.
Prescribing the first primary in the Airy window gives a sharp bound
on the next distinct dimension. The thermal optimum has a five-term
expansion through order $c'^{-2/3}$, with lower and upper errors
$O(c'^{-1})$ and $O(c'^{-1}\log c')$. The expansion extends to fixed integer modular
weight and positive vacuum products, with three coefficients universal in
the effective central charge. In thermal crossing, imposing integer degeneracies alone lowers the
optimal gap by at most an exponentially small amount. These results
concern the dimension gap in the genus-one modular bootstrap; twist
gaps and whether full CFTs realise these spectra are separate questions.
\end{abstract}

\tableofcontents
\section{Introduction}\label{sec:introduction}

How close to the BTZ black-hole threshold must the lightest
non-vacuum primary of a two-dimensional conformal field theory lie?
Modular invariance relates the high- and low-temperature partition
functions: exchanging the two cycles of the torus maps inverse
temperature $2\pi\beta$ to $2\pi/\beta$. Positivity of the spectrum
then bounds the gap above the vacuum. We ask how much stronger
this constraint becomes when spin and integer degeneracies are
imposed.

We take the left and right central charges equal to $c$, write $c'=c-1$,
and first consider a compact, unitary theory with a unique vacuum and
no chiral currents beyond Virasoro. The term \emph{spinless bootstrap} refers to setting the
angular potential to zero: the modular constraint uses only the thermal
partition function, while the resulting bound constrains the lightest
non-vacuum primary of \emph{any} spin. After removing the Virasoro
descendants, the dimension in the exponential is $t=\Delta-c'/12$.
The vacuum determines a reference density with Cardy
growth~\cite{cardy}; the shift from $c/12$ is due to the Virasoro
descendant factors. In three-dimensional pure gravity, the classical
nonrotating Ba\~nados--Teitelboim--Zanelli (BTZ) black-hole threshold is
$\Delta=c/12$~\cite{btz}. The Virasoro-reduced counterpart is $t=0$.
With spin $j=h-\bar h$ resolved, the reduced BTZ condition is
$h,\bar h\ge c'/24$, or equivalently
$\Delta\ge |j|+c'/12$~\cite{benjamin-ooguri-shao-wang}.
We will impose this stronger support constraint on the non-vacuum
spectrum in Section~\ref{sec:spin}; it is not assumed for arbitrary CFTs.

To isolate the consequences of torus modular invariance and positivity,
we first study a genus-one relaxation: a positive measure on the
non-vacuum spectrum with real, not necessarily integer, weights
satisfying thermal crossing, leaving aside four-point OPE crossing,
locality and higher-genus modular invariance (discussed below). We then
resolve spin and examine degeneracy integrality separately. The optimal
spinless gap in this relaxation lies a finite fraction above the reduced
threshold $c'/12$. Ref.~\cite{hexagon-spinless} proved its leading
slope, and the remainder below follows from the results of this paper:
\begin{equation}\label{eq:intro-slope}
 \Delta_{\mathrm{best}}(c)=\frac{c'}{\Lambda_V}+O(c'^{1/3}),\qquad
 \frac1{\Lambda_V}=\frac1{12}+\frac{\operatorname{arcsinh}^2(1)}{3\pi^2}
 \simeq0.10957,
\end{equation}
that is, by the fixed factor $12/\Lambda_V=1+4\xi_*^2\simeq1.31$
($\xi_*=\operatorname{arcsinh}(1)/\pi$). Is this roughly $31\%$
excess an artefact of ignoring spin, allowing noninteger degeneracies,
or truncating the modular constraints? Our main result is that it---and even the first subleading $c'^{1/3}$
term---survives all three tests.

First, \emph{spin and integrality do not close the gap to the BTZ
threshold}. Resolving the two chiral temperatures introduces many
more constraints than thermal crossing, yet the optimal dimension
gap still has the same first two terms,
$c'/\Lambda_V+\Aopt c'^{1/3}$, even on the Liouville cone
$2\min(h,\bar h)\ge c'/12$. Setting the temperatures equal preserves
the dimension gap, so the thermal optimum is an upper bound. The
matching lower estimate lies within $O(\log c')$ of that optimum for
continuous spin (analytic, with ineffective constants;
\eqref{eq:main-continuous-spin}), and within $o(c'^{1/3})$ for integer
spin \eqref{eq:main-integer-spin}. The integer-spin lower bound,
including its leading slope, uses computer-assisted enclosures and
holds above an ineffective large-charge threshold. By support inclusion
the same gap asymptotics hold on the larger unitarity cone in the
generic-character relaxation. Finite-order spinning programmes cannot
improve the thermal bound by more than $o(c'^{1/3})$; at fixed
sufficiently large charge their optima converge, with no rate in the
derivative order, to the positive-measure optimum on the integer-spin
Liouville cone (\ref{isl:finite}).

Under the same enclosures, and above an ineffective charge threshold,
imposing both integer spin and positive integer degeneracies also
preserves the first two terms, even on the Liouville cone
(\suppref{int:int-spin}). For comparison, the cost of integer
degeneracies alone is exponentially small in the thermal problem and at
most $O(\log c')$ for continuous spin on that cone
(\suppref{int:main}, \suppref{int:cont-spin}). Full genus-one modular
crossing therefore admits discrete spectra with integer spins and
positive integer degeneracies whose dimension gap is asymptotically
$1.31$ times the classical nonrotating BTZ threshold $c/12$ (an
existence result for genus-one crossing spectra, not for full CFTs or
gravitational duals).

These results concern the \emph{dimension} gap rather than the twist
gap. The twist of a primary is $2\min(h,\bar h)$, and its infimum over
non-vacuum primaries behaves differently: for a unitary spectrum with
$c>1$, Virasoro symmetry alone, a unique normalisable vacuum, a finite
thermal partition function and a nonzero twist gap, modular
invariance forces an infinite family of large-spin primaries whose
twists accumulate at $c'/12$, as argued in
Refs.~\cite{collier-lin-yin,benjamin-ooguri-shao-wang} and proved
rigorously in Ref.~\cite{pal-qiao-rychkov}; Ref.~\cite{pal-qiao}
quantifies the width of this twist window and counts the primaries in
it, in the large-spin limit at fixed central charge. Under these hypotheses, no uniform
lower bound on $2\min(h,\bar h)$ strictly above $c'/12$ is compatible
with modular invariance (though twist accumulation at $c'/12$ does not
show that $c'/12$ itself is attained by a CFT). Yet even when all
non-vacuum primaries obey $2\min(h,\bar h)\ge c'/12$, the optimal upper
bound on the lightest primary's dimension in the genus-one relaxation
remains a fixed fraction above $c'/12$; this is the optimum of the
relaxation, not the sharp optimum over actual CFTs, which is not known.

Second, \emph{the extremal spectrum forms a discrete Airy tower
with Cardy-scale weights}. The thermal optimum is attained at
every $c\ge25$ and equals the infinite-order derivative limit
(\ref{ds:LP}). An analytic extremal test with vanishing vacuum pairing
forces every attaining measure to be discrete
(Section~\ref{sec:spectra}, \ref{ds:primal}).
For any sequence of positive thermal crossing measures with
gaps within $o(c'^{1/3})$ of the thermal optimum, the first
clusters have a universal limiting distribution after Cardy
normalisation: the nodes are the
zeros $a_j$ of $\operatorname{Ai}$ and their normalised weights
are $\operatorname{Ai}'(a_j)^{-2}$. For an attaining real thermal
spectrum at sufficiently large charge, each fixed initial cluster
consists of a single dimension, and its first atomic weight has an
explicit asymptotic equivalent (\ref{sr:single-level}); more generally,
the first cluster carries leading entropy
$\frac23\operatorname{arcsinh}(1)c'$.
For spinning spectra with gaps equally close to the thermal
optimum, the limiting Cardy-normalised law of $j/\sqrt{c'}$
within each cluster is Gaussian with zero mean
and variance $2\xi_*^3/(3\pi)$ (\ref{sd:spinmoment}).
In the thermal problem, prescribing the first dimension below the
optimum at a fixed Airy-scale offset gives a sharp bound $A_2^*(A_1)$
on the next distinct dimension, determined by a modified Airy quadrature
(the Clark quadrature~\cite{clark}). These results describe the fine
structure of the primary spectrum, beyond its gap and
coarse-grained Cardy density.

Third, \emph{the thermal gap admits a precision expansion}. We determine the spinless
gap through the next four orders, including the exact coefficient
$\Aopt\simeq0.27666$ of the first correction,
\begin{equation}\label{eq:intro-expansion}
 \Delta_{\mathrm{best}}(c)
 =\frac{c'}{\Lambda_V}+\Aopt c'^{1/3}
      +c_0^*+c_1^{\mathrm{Langer}}c'^{-1/3}
      +d_2^*c'^{-2/3}+O(c'^{-1}\log c'),
\end{equation}
with all constants in closed form and a two-sided error bound
(Section~\ref{sec:sharp-gap}). The $c'^{1/3}$ term proves the conjecture of
Ref.~\cite{hexagon-spinless} that the correction to the linear slope is
governed by the first zero of the Airy function. The expansion serves as a precision tool for coefficient-by-coefficient
comparison with finite-$c$ numerical bounds. Because the published
finite-order optima are upper bounds whose dependence on the derivative
order is not known, that comparison is heuristic: fits to them move
towards $d_2^*$ as more tail terms are allowed, but do not resolve it
(Section~\ref{sec:sharp-gap}).

Fourth, \emph{three of the five gap coefficients are universal
across fixed-weight chiral algebras}. For fixed integer reduced
modular weight and a fixed positive vacuum product, the slope,
Airy coefficient and curvature coefficient $c_1^{\mathrm{Langer}}$
are unchanged when expressed in the effective central charge. This includes
the $\mathcal N=1$ NS thermal trace (whose non-vacuum characters
are automatically generic when there are no currents beyond
super-Virasoro) and, subject to the generic-character assumptions
of Section~\ref{sec:chiral}, $\mathcal W_N$ and
$U(1)^k\times\mathrm{Vir}$ at fixed $N,k$.
The constant term and $d_2^*$ instead depend on the modular
weight and the vacuum null factors. The leading two terms,
attainment and spectral rigidity also survive positive mixtures
of shifted vacuum products, for which the five-term expansion
remains open.

The common mechanism is a turning point in the modular exclusion
functional, analogous to a soft edge in semiclassical problems.
Well above the edge, the oscillations of the functional have an
energy spacing of order one. At the edge they spread out on the
scale $c'^{1/3}$ and are described by an Airy function. The first
Airy zero fixes the correction to the gap; the other zeros organise
the first few primary levels. This is an emergent structure of the
modular optimisation problem, not an assumption about a bulk
Hamiltonian. The mathematical framework, an asymptotic theory of
Fourier sign uncertainty in the sense of
Refs.~\cite{BCK2010,CG2019}, is developed in the companion
paper~\cite{sign-uncertainty} (Paper~I); here we apply it to the CFT
vacuum, spin and chiral characters.

The division of labour with earlier work is as follows.
Ref.~\cite{hexagon-spinless} proved the leading slope
\eqref{eq:intro-slope}, conjectured the Airy coefficient $\Aopt$, and
constructed an explicit comb test whose Airy-order coefficient is
$\simeq0.483\simeq1.746\,\Aopt$ (Section~\ref{sec:mechanism}). Paper~I proves
the Airy, Clark and Hermite--Biehler quadratures on the relevant growth
classes, the two-edge Mellin bootstrap and the abstract fold-tip theorems,
and applies the resulting machinery to the $U(1)^c$ Cohn--Elkies
problem. New here are the Virasoro crossing-kernel instances of those
theorems and everything that depends on the Virasoro vacuum and its
modular structure: the Airy coefficient and the three further terms, strong
duality, attainment and the derivative limit, the rigidity of near-extremal
spectra and the two-level curve, the spin-resolving results, the transfer to
other chiral algebras, and the integrality bounds.

Earlier work on the thermal crossing problem began with Hellerman's first
universal linear upper bound $\Delta_1<
c/6+0.473695$ (for unitary CFTs without an extended chiral algebra, $c>1$), obtained using odd thermal derivatives up to third order at the
self-dual temperature~\cite{hellerman}. Qualls and Shapere extended Hellerman's method to the second and
higher primary dimensions~\cite{qualls-shapere}. Friedan and Keller cast the
problem as a systematic linear programme in derivative
truncations~\cite{friedan-keller}, and Collier, Lin and Yin pushed those
truncations to higher order for both scalar-gap and twist-gap
bounds~\cite{collier-lin-yin}. High-precision calculations by
Afkhami-Jeddi, Hartman and Tajdini reached derivative orders and central
charges where the asymptotic linear slope sharpens towards $c/9.1$ and the
first few extremal levels become visible~\cite{afkhami-hartman-tajdini}.
These gap bounds complement results on the coarse-grained spectrum:
Hartman, Keller and Stoica showed that a sparse light spectrum implies
universal Cardy thermodynamics at finite temperature~\cite{hartman-keller-stoica}
(their conjecture on the grand-canonical free energy was proved in
Ref.~\cite{dey-pal-qiao}),
Mukhametzhanov and Zhiboedov derived microcanonical modular-Tauberian
bounds over finite energy windows~\cite{mukhametzhanov-zhiboedov}, and
Mukhametzhanov and Pal connected optimal window bounds to
Beurling--Selberg extremisation~\cite{mukhametzhanov-pal}. Related uses
of modular covariance constrain heavy-operator matrix elements via torus
one-point functions~\cite{kraus-maloney}. Here we optimise over the
entire infinite-dimensional thermal crossing equation at large $c$ and
resolve both the optimal gap and the fine structure of near-extremal
positive spectra.

The Fourier form of modular crossing suggests a revealing comparison with
Euclidean sphere packing. For theories with $U(1)^c$ current-algebra
symmetry, Hartman, Maz\'a\v c and Rastelli established an exact equivalence
between the radial character bootstrap and the Cohn--Elkies linear
programme~\cite{CE2003} in $2c$ Euclidean dimensions~\cite{hartman-mazac-rastelli},
explored numerically at large $c$ by Afkhami-Jeddi, Cohn, Hartman, de~Laat
and Tajdini~\cite{ACHLT2020}. In this
dictionary $c=4$ and $c=12$ are dimensions $8$ and $24$, where the
Cohn--Elkies bound is attained exactly by the magic functions of
Viazovska and of Cohn, Kumar, Miller, Radchenko and
Viazovska~\cite{Viazovska2017,CKMRV2017}, with discrete extremal spectra (the norms
of the $E_8$ and Leech lattices) of integer multiplicity. No explicit formula for an exact extremal
functional is known for the Virasoro problem; instead we construct explicit
near-optimal functionals at every large $c$. The mechanism in the current-algebra problem differs globally from the
Virasoro problem. In $U(1)^c$, the Fourier transform acts in a
dimension $2c$ that grows with the central charge, the reduced vacuum
is a point mass at the origin, and the Mellin strip
$0\le\operatorname{Re}z\le c$ carries an exact Gamma-modulus reflection
on its vertical edges; this yields the asymptotic law
$c/\pi^2+0.35234\,c^{1/3}+O(1)$ proved in Paper~I. In the Virasoro
problem, by contrast, the radial Fourier transform acts at fixed
dimension two and the $S$-transformed vacuum supplies an exponentially
growing Bessel weight of rate $e^{4\pi\sqrt{at}}$ (with $a=c'/12$).
The two problems therefore have distinct macroscopic slopes
($1/\Lambda_V\simeq0.10957$ versus $1/\pi^2\simeq0.10132$) and distinct
global analytic structures, yet they meet locally at a soft turning
point where the equilibrium density of zeros vanishes as a square root.

The proofs fall into three classes: purely analytic thermal estimates, analytic
continuous-spin estimates with ineffective constants, and
computer-assisted integer-spin estimates. Every thermal result is
proved by analytic estimates alone. Every continuous-spin result on the
Liouville cone is also purely analytic, but its lower bound uses a
normal-family compactness argument, making its constants and charge
threshold ineffective. The integer-spin lattice law
\eqref{eq:main-integer-spin}---together with its consequences for the
unitarity cone and lower bounds on finite-order spinning programmes---is
computer-assisted: its lower bound, including the leading slope, rests
on a finite list of rigorous interval and exact-rational enclosures
specified in Appendix~\ref{isl:sec} and holds above an ineffective
threshold in $c$, while the matching upper bound is the analytic
spinless one. The full-lattice integer-degeneracy bound rests on the
same enclosures, with a self-contained modular repair.

The results above are listed in the order of their physical interest; the
sections follow the order of dependence, since the treatment of spin uses
strong duality and the rigidity of the extremal spectrum.
Sections~\ref{sec:setup} and~\ref{sec:mechanism} set up the gap problem
and explain how the two edges of a Mellin strip transmit the local Airy
constraint into a bound at finite $c$. Section~\ref{sec:spectra} treats the extremal spectra and the two-level curve,
Section~\ref{sec:spin} the effect of spin on both,
Section~\ref{sec:sharp-gap} the sharp expansion with its comparison with numerics,
and Section~\ref{sec:chiral} other chiral algebras;
Section~\ref{sec:discussion} returns to what the genus-one optimum
implies for BTZ state counting, quantises the degeneracies, and
collects open questions. Precise statements and proofs are in the appendices, with
the long uniform estimates and the lattice proof in the technical
supplement~\cite{modular-supplement}.

\section{Torus crossing and the gap}\label{sec:setup}

A proposed gap removes all non-vacuum primaries below a given
dimension. Can positive spectral weight at higher dimensions
replace their contribution to modular crossing? We begin with the
spinless thermal problem because its crossing equation sets the upper
bound for every spinning problem and exposes the vacuum reference
density and Fourier-odd structure used throughout the paper.

\subsection{Reduced characters}

On the thermal line $\tau=i\beta$, let $q=e^{-2\pi\beta}$ and
write $\eta$ for the Dedekind eta function. For $c>1$, the generic
chiral character of a primary of weight $h>0$ is
$q^{h-c'/24}/\eta(i\beta)$. The chiral vacuum has an extra factor
$1-q$ from the missing level-one descendant. With $a=c'/12$, multiplication
by the two eta factors gives
\begin{equation}\label{eq:thermal-z}
 \widehat Z(\beta)=\eta(i\beta)^2 Z(i\beta)
      =e^{2\pi a\beta}(1-e^{-2\pi\beta})^2
       +\int e^{-2\pi\beta t}\,d\nu(t),\qquad t=\Delta-a .
\end{equation}
For a discrete spectrum, $\nu=\sum_n d_n\delta_{\Delta_n-a}$, where the
sum runs over the distinct non-vacuum primary dimensions $\Delta_n$ and
$d_n$ is the total multiplicity at $\Delta_n$. A spin-resolving analysis needs the
two null factors separately. At zero angular potential their product is
the square in \eqref{eq:thermal-z}. If the vacuum is the only primary with a vanishing chiral weight,
all non-vacuum terms have generic characters.

The reduced partition function has modular weight one:
\begin{equation}\label{eq:reduced-crossing}
 \widehat Z(\beta)=\beta^{-1}\widehat Z(1/\beta).
\end{equation}
A proposed large gap puts $t>0$ for every non-vacuum primary. We can
therefore pose the optimisation over positive Radon measures $\nu$ on
$[T,\infty)$, $T>0$, with finite Laplace transform for every $\beta>0$,
keeping the vacuum term fixed. Enlarging the space of spectra in this
way yields a convex problem that retains all information in the thermal
$S$-invariance equation, while setting aside spin
and degeneracy integrality (for the spinless thermal relaxation,
quantisation of degeneracies alone is shown in
Section~\ref{sec:discussion} to cost only an exponentially small amount
in the gap).

Because every unitary CFT in our class defines an admissible spectrum,
any upper bound on this relaxed optimum bounds all such CFTs.
Conversely, even after integer spins and positive integer degeneracies
are restored, a spectrum satisfying genus-one modular invariance need
not belong to an actual CFT. The torus partition function constrains
only the operator spectrum, whereas a consistent local two-dimensional
CFT additionally requires an associative operator product expansion
obeying crossing symmetry of four-point functions, locality, and
modular invariance of higher-genus partition and correlation functions.
Modular-invariant partition functions with positive integer
degeneracies need not be realised by any CFT; our matching
existence results characterise what genus-one crossing alone permits.

From here on we take $a\ge2$ ($c\ge25$). The vacuum $S$ transform is
explicit. Define the density $\rho_C$ and its constituent kernel by
\begin{equation}\label{eq:cardy-density}
 \begin{aligned}
 K_\alpha(t)&=I_0(4\pi\sqrt{\alpha t}),\\
 \rho_C(t)&=2\pi V(t)
       =2\pi\bigl(K_a(t)-2K_{a-1}(t)+K_{a-2}(t)\bigr).
 \end{aligned}
\end{equation}
Here $I_0$ is the modified Bessel function. The nonnegative
power-series coefficients of $K_\alpha(t)$ in $\alpha$ imply
that its second difference in $\alpha$ is positive for $t>0$ (the quadratic
term is strictly positive). The
Laplace transform of $2\pi K_\alpha$ is $\beta^{-1}e^{2\pi\alpha/\beta}$,
by termwise integration of that series. Thus \eqref{eq:reduced-crossing}
can be written as the equality of thermal pairings
\begin{equation}\label{eq:thermal-measure}
 \int_0^\infty \Xi_\beta(t)\bigl(d\nu(t)-\rho_C(t)\,dt\bigr)=0,
 \qquad
 \Xi_\beta(t)=e^{-2\pi\beta t}-\beta^{-1}e^{-2\pi t/\beta}.
\end{equation}
This identity uses the entire vacuum character. The large-$t$
asymptotic exponential $e^{4\pi\sqrt{at}}$ describes its primary
Cardy growth, but the null-state subtractions influence the finer
asymptotics.

The equality \eqref{eq:thermal-measure} also has a useful
interpretation in terms of an invariant reference distribution.
The vacuum plus its $S$ transform solves the thermal equation.
If one tries to remove part of the reference continuum below
a proposed gap, its contribution to every odd thermal moment
has to be replaced by a positive measure at higher energy.
The functional problem asks whether there is a single
linear combination of those moments for which such a
replacement is impossible. Removing a degeneracy at fixed
energy and shifting an entire band of positive measure have
different effects on this problem because the latter changes
moments of arbitrarily high order.

It is important here to retain the factor $\beta^{-1}$
in \eqref{eq:reduced-crossing}. In the thermal Laplace representation, this weight-one prefactor
is precisely the Gaussian Fourier-transform prefactor in two dimensions;
it therefore fixes the order of the radial Fourier kernel. It also
determines the relative strengths of the low- and
high-temperature tails of the vacuum. At large $t$ and
fixed $a$, the Cardy factor grows as a power times
$e^{4\pi\sqrt{at}}$. On the scale $t/c'$ fixed, the three
vacuum kernels have the same exponential rate in $c'$,
and their differences leave a nonzero amplitude. Thus the leading Cardy exponential determines the turning point that
sets the slope and Airy scale, while the null-state subtractions in the
vacuum character can enter the subleading phase shift.

\subsection{Fourier-odd tests and the vacuum sign}

The natural transform in $t$ is the radial Fourier transform in two
dimensions. With $t=|x|^2/(4\pi)$ and the unitary Fourier transform with kernel
$(2\pi)^{-1}e^{-ix\cdot y}$ in $x$, its action on a test $g$ is
\begin{equation}\label{eq:hankel}
 (\mathcal H g)(t)
 =2\pi\int_0^\infty J_0(4\pi\sqrt{tt'})g(t')\,dt'.
\end{equation}
The Gaussian in \eqref{eq:thermal-measure} transforms to the
temperature-inverted Gaussian with the modular prefactor. Thus every
$\Xi_\beta$ is Fourier odd, as are
$L_k(4\pi t)e^{-2\pi t}$ for odd $k$. The Taylor expansion in
$(\beta-1)/(\beta+1)$ equates the odd Laguerre moments of $\nu$ and
$\rho_C\,dt$. Finite derivative calculations probe a finite part of
these moments. They can provide certified upper bounds through
feasible tests, and their dual spectra satisfy a finite moment problem.

The full Virasoro test class $\overline{\mathcal A}$ consists of real,
continuous functions $g$ on $[0,\infty)$ with $\int_0^\infty|g|\,dt<\infty$
(so the radial lift to $\mathbb R^2$ is integrable), $\mathcal H g=-g$
and finite Cardy norm. The latter controls the vacuum pairing:
\begin{equation}\label{eq:vacuum-sign}
 M[g]=\int_0^\infty |g(t)|V(t)\,dt,\qquad
 g_{\mathrm{vac}}=-2\pi\int_0^\infty g(t)V(t)\,dt .
\end{equation}
At general integer modular weight $w$, treated later, the corresponding
radial integrability condition is
$\int_0^\infty |g(t)|t^{w-1}\,dt<\infty$; see \ref{n1:L4}.
The integral definition of $g_{\mathrm{vac}}$ applies even when the
analytic continuation of $g$ to all three vacuum arguments has yet to
be established. For thermal differences it is exactly the vacuum
contribution obtained from \eqref{eq:thermal-z}.

For tests bounded by
$C(1+t)^{-q}e^{-4\pi\sqrt{at}}$ with $q>1$, the crossing sum rule is
\begin{equation}\label{eq:crossing-equality}
 g_{\mathrm{vac}}+\int g\,d\nu=0 .
\end{equation}
For general tests in $\overline{\mathcal A}$ that are eventually
nonnegative, the one-sided form suffices:
\begin{equation}\label{eq:crossing-inequality}
 \int |g|\,d\nu<\infty,\qquad
 g_{\mathrm{vac}}+\int g\,d\nu\le 0 .
\end{equation}
These two versions serve different purposes. The inequality certifies
gap exclusion. The equality can also determine relative spectral
weights by testing the measure against a family of functions. Both are
proved in \ref{fw:crossing}. The bridge from finite moments is the
positive Mehler kernel. Its regularisation multiplies Laguerre modes
by powers of a parameter $r<1$, allowing the infinite odd expansion to
be paired termwise. The negative part of an eventually nonnegative test
is compactly supported, and positivity of the kernel controls that part
in the limit $r\uparrow1$. Fatou's lemma then gives
\eqref{eq:crossing-inequality}. The stronger decay used in
\eqref{eq:crossing-equality} gives domination on both measures. The
counting bound required for this argument follows from minimising the
thermal upper estimate over $\beta$.

A test with $g_{\mathrm{vac}}>0$ and $g(t)\ge 0$ for $t\ge T$ rules
out a spectrum supported entirely on $[T,\infty)$. Define the functional threshold and its corresponding dimension by
\begin{equation}\label{eq:gap-infimum}
 \begin{aligned}
 T_V(c)&=\inf\{T>0:\exists\,g\in\overline{\mathcal A},
     \quad g_{\mathrm{vac}}>0,\quad g|_{[T,\infty)}\ge0\},\\
 \Delta_{\mathrm{best}}(c)&=a+T_V(c).
 \end{aligned}
\end{equation}
Every positive crossing measure has gap at most $\Delta_{\mathrm{best}}(c)$.
The converse, namely attainment by a positive crossing measure with that
gap, is proved in Section~\ref{sec:spectra}.
The strict vacuum sign permits an exclusion even when the measure sits
on zeros of the test. The proofs of lower bounds on $T_V$ often rule out
a slightly larger family by allowing $g_{\mathrm{vac}}=0$ and
requiring $g\ne0$. This formulation accommodates the zero-vacuum
profile that appears in the scaling limit. For either sign condition,
normalising to $M[g]=1$ forces at least half the weighted absolute
mass to lie in the negative part, hence below the proposed threshold.

\subsection{Three thresholds at finite central charge}

For comparison, let $T_{\rm weak}$ be the infimum when the vacuum
pairing may vanish and the test must be nonzero. Let $T_P$ be the
infimum with strictly positive vacuum pairing when only the first
$P$ odd Laguerre modes can be used. These optimisations satisfy
\begin{equation}\label{eq:main-threshold-hierarchy}
 T_{\rm weak}(c)\le T_V(c)\le \inf_{P\ge1}T_P(c).
\end{equation}
The first inequality follows by allowing a zero vacuum pairing.
The second holds because each finite combination belongs to the full
test class. In the large-$c$ analysis we use the weak problem for
lower estimates on the threshold and construct strict tests for the
upper estimates. The resulting comparison controls the full-class
infimum. We never infer a lower bound for $T_V$ from convergence in a
finite set of thermal moments: each $T_P$ is only an upper bound.

The second inequality in \eqref{eq:main-threshold-hierarchy} is in fact an
equality at every fixed $c\ge25$:
$T_V(c)=\inf_{P}T_P(c)$ (\ref{ds:LP}), so no gap remains between the derivative
programmes and the positive-measure problem of Section~\ref{sec:spectra}. There is
no rate in $P$, and the limits $P\to\infty$ and $c\to\infty$ are not exchanged.
The proof is a moment problem (\suppref{ds:mom}, \suppref{ds:cont}).
For positive solutions of the truncated odd Laguerre equations above a
fixed positive threshold, the tilted measures $d\mu=e^{-2\pi t}d\nu$
have uniformly bounded mass once the truncation includes a strictly
positive polynomial majorant (\suppref{dsl:positive-ray}). For moment
orders $k$ controlled by the truncation, $\int t^k\,d\mu\le(Ck)^k$ uniformly in the truncation
order. Along a subsequence as the order increases these bounds give a
limit with an exponential moment, so the untilted measure has a finite
Laplace transform and satisfies crossing near the self-dual temperature.
Positivity and analytic continuation then extend both properties to all
positive temperatures. This supplies the tail control needed to pass
from truncated positive solutions to exact crossing measures. With the
exact crossing problem and its test class in place, we turn next to the
large-$c$ mechanism that fixes the leading gap and produces the
$c'^{1/3}$ Airy scale.

\section{Why the Airy scale appears}\label{sec:mechanism}

Why does the optimal thermal gap remain a finite fraction above the BTZ
threshold and acquire a universal $c'^{1/3}$ correction rather than an
$O(1)$ shift? Two ingredients determine the gap beyond its leading
slope. The vacuum fixes where the oscillations of a near-optimal test
begin and how quickly their density rises; the Airy quadrature then
fixes which zero of the oscillation can serve as the first allowed
dimension. The same soft-edge mechanism sets the spacing of the first
primary clusters below and survives once spin is resolved.

\subsection{The macroscopic tip}

Resolve energy on the scale $t\sim c'$ using $b=\sqrt{3t/c'}$.
The critical point in this coordinate is $\xi_*$, and its reduced
dimension is $t_{\mathrm{tip}}$:
\begin{equation}\label{eq:geometry-notation}
 b=\sqrt{3t/c'},\qquad
 \xi_*=\frac{\operatorname{arcsinh}(1)}{\pi},\qquad
 \bar\xi=\frac{\xi_*^2}{3},\qquad t_{\mathrm{tip}}=\bar\xi c'.
\end{equation}
The real exponential part of the Cardy density is now $e^{c'L(b)}$
with $L(b)=(2\pi/3)b$ for $b>0$. Consequently a function with
finite Cardy norm pays an exponential cost for positive mass far
along the real axis. The Hankel relation constrains its continuation
to a strip in $b$. The candidate threshold determines where
nonnegativity can be used to control weighted real-axis mass inside
the strip. A logarithmic maximum principle compares the functional to
a harmonic potential with a slit along that positive region.
In electrostatic terms the zeros are the charges for the logarithm of
the modulus. The extremal potential has contact with $-L$ along the
slit and a deficit on the real axis before it.

The slope calculation in Ref.~\cite{hexagon-spinless} gives the shift
from the origin $t=0$ to the critical slit tip $b=\xi_*$, where
$\sinh(\pi\xi_*)=1$. This reproduces the leading gap
\begin{equation}\label{eq:slope}
 \frac{c'}{\Lambda_V}=\frac{c'}{12}+\bar\xi c',
 \qquad
 \Lambda_V=\frac{12\pi^2}{\pi^2+4\operatorname{arcsinh}^2(1)}.
\end{equation}
The origin of the unusual scale can be understood from the
potential for the logarithm of the test function. A trial edge $b_0$
defines a strip slit along the region $|b|\ge b_0$ of the real axis.
The harmonic comparison potential $U_{b_0}$ is zero on the outer
strip edges and equals $-L(|b|)$ on the slits. Normally the sum $U_{b_0}+L$, which controls the Cardy-weighted
functional, begins with a square root of the distance from the tip. The coefficient of that term
is proportional to $\log\sinh(\pi b_0)$
(\suppref{isl:eq-F21}). For $b_0<\xi_*$ it is negative: the interior suppression
rules out an exclusion functional with a fixed macroscopic
positivity threshold below $\xi_*$. For $b_0>\xi_*$ the sign
reverses.
Exactly at $b_0=\xi_*$ the square-root term disappears. Writing
$U=U_{\xi_*}$ and measuring the distance $z>0$ to the tip
from the interior, the first nonzero term has the $3/2$ power
(\suppref{bl:T2}):
\begin{equation}\label{eq:fold-deficit}
 (U+L)(\xi_*-z)=-K_{\mathrm{tip}}z^{3/2}+O(z^{5/2}),
 \qquad
 K_{\mathrm{tip}}=\frac89\sqrt{2\sqrt2\,\pi}.
\end{equation}
Across the branch cut $z=-r<0$ ($b=\xi_*+r$ on the band), the jump in
the normal derivative of $U$ gives the equilibrium zero density
$\rho_U(x)=(4/(3\pi))\operatorname{arccosh}(\sinh\pi x)\sim
3k_{\mathrm{tip}}(x-\xi_*)^{1/2}$ and integrated pair-counting function (counting double-zero sites)
$N(\xi_*+r)=\frac12\int_{\xi_*}^{\xi_*+r}\rho_U(x)\,dx\sim
k_{\mathrm{tip}}r^{3/2}$, where $k_{\mathrm{tip}}=K_{\mathrm{tip}}/(2\pi)$.
A displacement $r=O(c'^{-2/3})$ therefore contains $O(1)$ zeros; in
dimension units $t=c'b^2/3$, that turning-point window has width
$O(c'^{1/3})$.

Let $\kappa=(3K_{\mathrm{tip}}/4)^{2/3}$ and define an Airy
coordinate $u$ and a conversion factor $\ell_V$ by
\begin{equation}\label{eq:airy-units}
 u=-\kappa c'^{2/3}(b-\xi_*),\qquad
 \ell_V=\frac{2\xi_*}{3\kappa},\qquad
 t=\bar\xi c'-\ell_V c'^{1/3}u+
           \frac{c'^{-1/3}}{3\kappa^2}u^2 .
\end{equation}
We use $\kappa$ for the Airy scale in the main text to distinguish it
from the inverse temperature $\beta$. The appendices use $\beta$
for the Airy scale once the thermal variables have been eliminated.
The interval of eventual positivity becomes a left half-line in $u$.
The cubic in the square-root coordinate gives the envelope
$\exp[-(4/3)\operatorname{Re}u^{3/2}]$ off the slit, with the
principal power. This is the exponential of the squared Airy
function. Positive $u$ corresponds to energies below the tip and to
exponential Airy decay.

\begin{figure}[htbp]
 \centering
 \begin{tikzpicture}[x=1.35cm,y=1.4cm,>=stealth]
  \fill[blue!4] (-3,-0.9) rectangle (3,0.9);
  \draw[blue!65!black,thick] (-3,0.9)--(3,0.9);
  \draw[blue!65!black,thick] (-3,-0.9)--(3,-0.9);
  \draw[gray,->] (-3.12,0)--(3.26,0) node[below] {$\operatorname{Re} b$};
  \draw[gray,densely dotted] (0,-0.9)--(0,0.9);
  \draw[very thick] (-3,0)--(-1.25,0) (1.25,0)--(3,0);
  \fill (-1.25,0) circle[radius=1.5pt] (1.25,0) circle[radius=1.5pt];
  \node[below=3pt] at (1.25,0) {$\xi_*$};
  \node[below=3pt] at (-1.25,0) {$-\xi_*$};
  \node[above] at (0,0.9) {$\operatorname{Im} b=1/2$};
  \node[below] at (0,-0.9) {$\operatorname{Im} b=-1/2$};
  \node[above] at (2.3,0.04) {band};
  \node[above] at (0,0.04) {interior};
  \draw[->,blue!70!black] (1.2,0.69) to[out=0,in=112] (1.82,0.12);
  \draw[->,blue!70!black] (2.04,0.13) to[out=75,in=0] (1.32,0.79);
 \end{tikzpicture}
 \caption{The strip in the complex dimension coordinate $b$. Evenness
 relates the two tips. At the right tip the equilibrium potential meets
 the real-band weight with the $3/2$ power in \eqref{eq:fold-deficit}.
 The arrows indicate the mutual estimates between the band and the
 transform near the strip edge. The Airy coordinate increases towards
 the interior. Geometry is schematic.}
 \label{fig:slit-strip}
\end{figure}

A useful way to compare the energy scales is to count oscillations
in a fixed interval in $b$. At a regular point on the band, the
density is nonzero and $O(c')$ sites fit in an interval of fixed
width, so the spacing in $t$ is of order one. At the tip the
vanishing density makes the first spacings much larger. The
Airy scale follows from requiring $c'N(b)=O(1)$ in a shrinking
window. This gives the exponent without reference to a truncation
order in thermal derivatives. The quadrature argument below fixes
which phase of the oscillation is selected at the first site.

\subsection{The Airy quadrature and the first node}

Write $a_1>a_2>\cdots$ for the negative zeros of $\Ai$. The blow-up
of a normalised family with bounded Airy-scale thresholds has
subsequential limits $F$ that are real entire, integrable on $\mathbb R$,
and satisfy $|F(u)|\le C(1+|u|)^N\exp[-(4/3)\operatorname{Re}u^{3/2}]$
on $\mathbb C$ for some $C,N$, with the principal power. For a nonzero weakly feasible
test the limit obeys
\begin{equation}\label{eq:airy-feasibility}
 F|_{(-\infty,u_1]}\ge0,\qquad \int_{\mathbb R}F(u)\,du\le0,
 \qquad \int_{\mathbb R} F_-(u)\,du\ge\frac12.
\end{equation}
The last inequality matters. A normal-family limit can otherwise
vanish even when the original tests have unit norm. Here the negative
mass cannot escape to larger energies because of the sign constraint,
and the slit-strip deficit suppresses its escape to lower energies.
The analytic estimates giving this compactness are in
\suppref{bl:T}. The resulting bound $\liminf(t_1-\bar\xi c')c'^{-1/3}\ge\Aopt$ also
has a quantitative proof without compactness: the local stability of
\ref{teb:quant_c1} gives a logarithmic lower remainder, and the global
two-edge estimates remove the logarithm (\suppref{vlo:J}), as explained below.

The Airy quadrature is the exact identity
\begin{equation}\label{eq:main-airy-quadrature}
 \int_{\mathbb R}F(u)\,du
     =\sum_{j\ge1}\frac{F(a_j)}{\Ai'(a_j)^2}
\end{equation}
for this growth class. The weights are positive. For example the
diagonal Airy kernel is
\begin{equation}\label{eq:main-diagonal-kernel}
 K(u,u)=\int_0^\infty\Ai(u+v)^2\,dv
       =\Ai'(u)^2-u\Ai(u)^2.
\end{equation}
At an Airy zero the second term vanishes, explaining the
inverse-squared-derivative weight. The quadrature applies even to
sign-changing profiles, provided they have the Airy growth and
integrability stated above. Its proof uses the exact contour
remainder and the bound on the integral along large circles; the
remainder vanishes and the sampling sum converges absolutely
(\ref{ap:thmQ}, \ref{ap:thmD}). The identity plays here the role of
an exact sum rule for the limiting modular functional. It is a
turning-point analogue of exact sampling for band-limited functions:
the Airy growth bound plays the role of the band limit, and the Airy
zeros that of the sampling lattice.

If $u_1>a_1$, every quadrature sample is nonnegative. To have a
nonpositive integral they must all vanish. The equality case of
the Airy sign problem then rules out a nonzero $F$ for this larger
$u_1$. At $u_1=a_1$ the profile, up to a positive multiple, is
\begin{equation}\label{eq:main-airy-extremal}
 F_*(u)=\frac{\Ai(u)^2}{a_1-u}.
\end{equation}
It vanishes simply at $a_1$, vanishes doubly at the subsequent nodes,
and has zero integral. This lets the vacuum sign be saturated
simultaneously with all band signs. Converting its first zero gives
\begin{equation}\label{eq:main-airy-coefficient}
 \Aopt=\ell_V|a_1|
       =\frac{|a_1|\operatorname{arcsinh}(1)}
              {(3\sqrt2\,\pi^4)^{1/3}} .
\end{equation}
This argument fixes the limiting coefficient even for tests with no
polynomial-degree restriction.

\subsection{From a local limit to a finite-charge bound}

The Airy limit fixes the first correction but does not by itself
control the error at finite central charge. The local turning-point
analysis gives a possible logarithmic loss in the gap. In fact this
loss cannot be removed by improving only the local sign and growth
estimates: slightly shifted Airy profiles obey those local
constraints without being admissible global modular functionals
(\suppref{rem:thmOloc}).
The extra information comes from modular crossing itself, which ties
the two edges of the strip together through the Fourier-odd equation.

To see the origin of the reflection used in this estimate, let
$G(z)=\int_0^\infty g(t)t^{z-1}\,dt$. The Mellin integral of the
Bessel kernel in \eqref{eq:hankel} is proportional to $t^{-z}$
(initially in the absolutely convergent strip
$0<\operatorname{Re}z<1/4$).
Combining this identity with the Fourier-odd equation gives
\begin{equation}\label{eq:main-mellin-odd}
 -G(z)=(2\pi)^{1-2z}\frac{\Gamma(z)}{\Gamma(1-z)}G(1-z),
 \qquad
 \frac{(2\pi)^{1-z}G(1-z)}{\Gamma(1-z)}
 =-\frac{(2\pi)^zG(z)}{\Gamma(z)} .
\end{equation}
This is the Fourier-odd condition expressed as a reflection
$z\leftrightarrow1-z$ after removing the known gamma factors.
It couples the large-radius envelope of the Airy profile to the
positive spectral-band tail of the test. The two bounds reinforce
each other: the tail controls the envelope, and the envelope
controls the tail with only logarithmic dependence. Combining
the inequalities makes the envelope uniformly bounded, removing the
logarithmic loss and giving an $O(1)$ error in the gap.
The precise inequalities and their proof are in \ref{teb:bootstrap}
and \suppref{vlo:XV}, \suppref{vlo:YV}, \suppref{vlo:Z}.

The upper bound requires actual Fourier-odd tests with global band
positivity and strict vacuum margin. The limiting profile
\eqref{eq:main-airy-extremal} has zero vacuum margin and double zeros at
$a_2,a_3,\dots$, where any unbuffered finite-$c$ approximation risks
dipping negative. The finite-charge construction starts from an explicit
strip-holomorphic Blaschke comb built out of the strip inner factors
$T_\zeta(b)=\tanh(\frac\pi2(b-\zeta))\tanh(\frac\pi2(b+\zeta))$,
which satisfy $|T_\zeta|=1$ on $\operatorname{Im}b=\pm1/2$ for real
$\zeta$ and $|T_{\chi+i\varepsilon}T_{\chi-i\varepsilon}|=1$ there for
conjugate pairs:
\begin{equation}\label{eq:main-blaschke-comb}
 h_0(b)=\operatorname{sech}^2\!\left(\frac{\pi b}{2}\right)
        T_{\chi_1'}(b)\prod_{k\ge2}
        T_{\chi'_k+i\varepsilon_k}(b)\,T_{\chi'_k-i\varepsilon_k}(b),
 \qquad
 g=\frac12(f_0-\mathcal H f_0),\qquad f_0(t)=h_0(b(t)).
\end{equation}
The reference zeros $\chi_k$ follow the counting phase,
$c'N(\chi_k)=k-\frac14$. Near the tip the centres $\chi'_k$ are
adjusted to coincide with the Airy zeros in the exact turning-point
coordinate; far away they follow the reference phase.
The earlier construction of Ref.~\cite{hexagon-spinless} omitted the
first site and placed its simple zero at the second reference
quantile, $c'N=\frac74$, close to the second Airy zero, giving a
coefficient $\ell_V(21\pi/8)^{2/3}\simeq0.483$ rather than $\Aopt$.
Restoring the first site as a simple real zero recovers the
first Airy coefficient.
Splitting each site $k\ge2$ into a conjugate pair
$\chi'_k\pm i\varepsilon_k$ creates a positive floor in the comb along
the band to dominate the reflected wave $\mathcal H f_0$.
A small rightward shift of $\chi_1'$ then makes $g_{\mathrm{vac}}>0$.
The projected test is positive for $t\ge c'(\chi_1')^2/3+1$
in the ramped construction (\suppref{pmix:ramped}); it need not
be positive right at the comb zero. Combining the lower and upper
transfers yields
\begin{equation}\label{eq:main-bounded-remainder}
 \frac{c'}{\Lambda_V}+\Aopt c'^{1/3}-C_-
 \le \Delta_{\mathrm{best}}(c)
 \le \frac{c'}{\Lambda_V}+\Aopt c'^{1/3}+C_+
\end{equation}
for sufficiently large $c'$, as detailed in Appendix~\ref{app:spinless-gap}.

The key to the upper bound is that lifting every double zero
by the same fraction of its spacing would spoil the Airy
coefficient: it would cost order $c'^{1/3}$ in dimension.
Instead the conjugate pairs are displaced by a small, gradually
increasing fraction of the local spacing. Near the turning point the reflected Fourier wave is small
relative to the natural Cardy-weighted height of the comb,
so the required lift is smallest there. This makes the test positive after Fourier projection
while keeping the normalised vacuum cost at order $c'^{-1/3}$.
Since an Airy displacement of this size changes the dimension
by only order one, the first zero can be shifted just enough
to satisfy the strict vacuum sign. The full capped displacement
profile and its summed cost, including the large-energy tail,
are given in \suppref{pmix:ramped} and \suppref{pmix:smooth}.
Section~\ref{sec:sharp-gap} explains how the finer construction
goes beyond this accuracy. Before pushing the thermal expansion to
higher orders, we examine what near-optimal spectra look like in the
Airy window, since duality and spectral rigidity are also needed when
we resolve spin.

\section{Extremal spectra and two levels}\label{sec:spectra}

What does a spectrum look like if its first primary nearly saturates
the gap bound? Physically, this asks whether a large-gap modular
spectrum resembles a smooth Cardy continuum above the gap or
reorganises into discrete, heavily degenerate shells. In the thermal
relaxation the optimum is attained by discrete spectra, and the first
few levels have universal Airy-scale separations and black-hole-scale
total multiplicities. More generally, near the optimum the levels
concentrate in clusters around the Airy zeros after normalising by the
Cardy density. We also ask how far the rest of the spectrum can be
pushed up if the first primary is prescribed below the optimal gap.
Beyond its implications for primary state counting, the strong duality
proved here underpins our analysis of spin in the next section.

\subsection{Attainment by positive crossing measures}

The test and measure formulations give exactly the same gap:
\begin{equation}\label{eq:main-duality}
 T_V(c)=\max\{\min\operatorname{supp}\nu:
               \nu\text{ is a positive thermal crossing measure}\}
\end{equation}
for every $c\ge25$. The same result holds for the fixed-weight
positive vacuum products in Section~\ref{sec:chiral} at
$\tilde c>0$, $\tilde c\ge12S$, where $S$ is the sum of the
vacuum shifts (Appendix~\ref{ds:sec}), and for positive mixtures in
their corresponding fixed-charge domain. As established above, this
attained optimum also equals the finite-derivative limit
$T_V(c)=\inf_PT_P(c)$ (\ref{ds:LP}), so the gap is not an artefact of
stopping at finite derivative order. At the optimum there is a nonzero analytic
extremal functional $g_*\in\overline{\mathcal A}$ with $M[g_*]=1$,
$g_{*,\mathrm{vac}}=0$ and $g_*\ge0$ on $[T_V,\infty)$.
The vanishing vacuum value is essential: a positive value would
exclude the very spectrum that attains the bound
(\ref{ds:E}, \ref{ds:primal}).

To establish attainment, the proof first solves finite sets of
thermal crossing equations on the proposed spectral support.
If no positive solution exists within a uniform weighted mass
budget, separation gives an exclusion functional. The budget is
chosen to control the tails at every positive temperature,
allowing the finite solutions to converge to an exact crossing
measure even at the optimal gap. This is the content of the
fixed-charge duality theorem (\ref{ds:E}).

The zero set of $g_*$ determines the allowed dimensions of an
attaining spectrum. Since both $g_*$ and the measure are
nonnegative on the support, the sum rule
\eqref{eq:crossing-inequality} forces
\begin{equation}\label{eq:main-complementarity}
 \int g_*\,d\nu=0,\qquad \operatorname{supp}\nu\subseteq\{t\ge T_V:g_*(t)=0\}.
\end{equation}
Because $g_*$ is nonzero and real-analytic on $(-a,\infty)$, its zeros are isolated, so every attaining real thermal crossing measure is locally finite atomic with a positive atom at $T_V$ (and interior zeros of $g_*$ have even order). The same primal attainment and discreteness hold for compact prescribed sets (\ref{se:cdual}) and positive finite mixtures (\suppref{pmix:duality}). Explicit formulas for $g_*$ and $\nu$, uniqueness of either, and whether any attaining real measure has integer weights remain open. The limiting spectral rigidity results below still use families of non-extremal comb tests, because a single extremal fixes only the support and not the weights.

Thus discreteness here is a consequence of crossing at
optimality, not an input to the relaxation.

\subsection{What happens near the first edge}

The functional and the spectrum both have universal limits in the
Airy window. Using the decreasing coordinate $u$ of
\eqref{eq:airy-units} and $J(t)=|dt/du|$, the normalised functional is
\begin{equation}\label{eq:main-test-density}
 F_c(u(t))=\frac{g_c(t)V(t)J(t)}{M[g_c]} .
\end{equation}
For weakly feasible tests whose thresholds approach the optimum
within $o(c'^{1/3})$, this converges to $F_*/\|F_*\|_1$, locally
holomorphically and in $L^1$ on the real line (with zero extension
outside the physical domain for the latter). The Airy sign and
vacuum conditions fix the limiting shape and ensure that the norm
does not escape the window (\ref{rig:R}). The limiting first zero is simple
and the later zeros are double, precisely the pattern needed for
an extremal spectrum.

For spectra, the appropriate normalisation is the inverse of the
density factor used in \eqref{eq:main-test-density}. For a crossing
measure $\nu_c$, define
\begin{equation}\label{eq:main-spectral-normalisation}
 \mu_c=u_*\!\left(\frac{d\nu_c(t)}{\rho_C(t)J(t)}\right),
\end{equation}
where $u_*$ denotes push-forward by $t\mapsto u(t)$.
For a spectrum with weight $d_n$ at $t_n$, an atom of $\mu_c$
has weight $d_n/[\rho_C(t_n)J(t_n)]$. The factor of $J(t_n)$ is
important because the window grows in dimension units. If the
reduced spectral gap is at least
$t_{\mathrm{tip}}+(\Aopt-o(1))c'^{1/3}$, then
\begin{equation}\label{eq:main-airy-measure}
 \mu_c\ \xrightarrow{\mathrm{vague}}\ \mu_A:=
      \sum_{j\ge1}\frac{\delta_{a_j}}{\Ai'(a_j)^2}.
\end{equation}
The convergence is tested against continuous functions of compact
support in $u$. It fixes the total normalised weight in each
isolated Airy cluster, not necessarily the weight of an individual
primary dimension. In physical dimension units the first two
Cardy-normalised cluster barycentres are asymptotically separated by
$\ell_V(|a_2|-|a_1|)c'^{1/3}\simeq0.20705\,c'^{1/3}$.
The concentration at separated nodes is a finer statement
than agreement with a smooth Cardy density after coarse graining. Since $\rho_C$ grows like $e^{c'L(\xi_*)}$ with $c'L(\xi_*)=\tfrac23\operatorname{arcsinh}(1)\,c'\simeq0.5876\,c'$,
and the first cluster sits at $u=a_1<0$, an Airy distance $|a_1|$ above the tip in energy, its total degeneracy $D_1$
in a window that shrinks slowly with $c'$ obeys (\ref{sr:cor})
\begin{equation}\label{eq:main-first-cluster-entropy}
 \log D_1=\frac23\operatorname{arcsinh}(1)c'
       +\frac{2\pi|a_1|}{3\kappa}c'^{1/3}+o(c'^{1/3}).
\end{equation}
The leading
exponent is the Cardy entropy $4\pi\sqrt{a\,t_{\mathrm{tip}}}=\frac23\operatorname{arcsinh}(1)c'$
at the tip. A fixed Airy window of radius $r$ gives an error
$O(rc'^{1/3}+\log c')$ in the logarithm of the raw degeneracy. Within such a window,
satellite levels with vanishing normalised weight can dominate the raw mass.
For attaining \emph{real thermal} measures, every fixed number
$K$ of initial Airy clusters consists of exactly one dimension
per cluster at sufficiently large charge, at positions common
to all optimisers (\ref{sr:single-level}).
Writing $t_1^*=T_V$ and $t_2^*$ for the first two such dimensions
in reduced units, the first weight and the spacing obey
\[
 d_1\sim\frac{\rho_C(T_V)\ell_V c'^{1/3}}{\Ai'(a_1)^2},
 \qquad
 (t_2^*-t_1^*)c'^{-1/3}\to (|a_2|-|a_1|)\ell_V .
\]
The explicit expansion of $\rho_C(T_V)$ includes the constant
shift $c_0^*$ in its prefactor (\ref{sr:ed1-asym}).
Thus the weight is the reference density times an effective
Airy-scale interval, not the reference density at a point.
The same sharp mass equivalent holds in a fixed isolating window
if the gap deficit is at most $e^{-\gamma c'^{1/3}}$ with
sufficiently large fixed $\gamma$ (depending on the window;
\ref{sr:single-level}); this stronger mass equivalent is not claimed
under Airy-order near-optimality alone. Either way, the Airy tower
consists of levels with black-hole-scale state counts, not a few
primaries of small multiplicity.

Why are the weights fixed, rather than just the positions?
A single extremal functional vanishes at the spectral nodes and
cannot distinguish their weights. The proof uses a family of
near-extremal tests whose values at a chosen node can be varied.
The crossing sum rules then determine that node's weight from
above and below, giving the inverse Airy-kernel weights in
\eqref{eq:main-airy-measure}. The same rigidity mechanism applies
to fixed-weight positive vacuum products and positive mixtures
in the corresponding effective central charge
(\ref{rig:R}, \ref{sr:Sigma}, \suppref{pmix:rigidity}).

\subsection{Fixing the first level and bounding the second}

Allowing one lower primary dimension may permit the remaining
spectrum to start higher. How large can this second gap be?
Prescribe the first non-vacuum dimension
$\Delta_1=c'/\Lambda_V+A_1c'^{1/3}+r_{c'}$, with fixed
$A_1<\Aopt$ and $r_{c'}=o(c'^{1/3})$, without fixing its
multiplicity. The largest possible next distinct dimension is
$c'/\Lambda_V+A_2^*(A_1)c'^{1/3}+o(c'^{1/3})$, with
$\Aopt<A_2^*(A_1)<\ell_V|a_2|$. Allowing an isolated lighter
primary can therefore raise the threshold for the rest of the
spectrum, but only by an Airy-scale amount in this regime.
The exclusion functional must now be nonnegative
at this isolated dimension and at every dimension above the
proposed second threshold. In the Airy variable the
isolated point tends to $u_1=-A_1/\ell_V>a_1$. Choose
$\alpha\in(-\pi/2,\pi/2]$ so that
\begin{equation}\label{eq:main-clark-function}
 \psi_\alpha(u)=\Ai(u)\cos\alpha-\Ai'(u)\sin\alpha
\end{equation}
has largest real zero $z_1(\alpha)=u_1$ (with $\alpha=0$ at $u_1=a_1$
and $\alpha=\pi/2$ at $u_1=a'_1$, the largest zero of $\Ai'$). As the prescribed dimension increases towards the optimal gap,
all the nodes move towards the ordinary Airy zeros. These nodes
give a family of exact positive quadratures with weights
$1/K(z_j,z_j)$, where $K$ is the Airy kernel in
\eqref{eq:main-diagonal-kernel}. Thus fixing one level changes
the positions of the entire set of sampling nodes, but not the
integral represented by the quadrature.

The Christoffel--Darboux identity makes the role of the prescribed
level transparent. For $u\ne v$, the Airy equation gives
\begin{equation}\label{eq:main-cd}
 K(u,v)=\int_0^\infty\Ai(u+s)\Ai(v+s)\,ds
       =\frac{\Ai(u)\Ai'(v)-\Ai'(u)\Ai(v)}{u-v}.
\end{equation}
In particular $z_2$ is the largest zero of $K(u_1,v)$ below
$u_1$. This gives a direct way to compute the second-level bound
from the prescribed first dimension, without tracking the angle
$\alpha$. The exact quadrature for the limiting sign-changing
functionals is what turns this kernel zero into a constraint on
the spectrum.

If the proposed second gap in dimension is too small, the
allowed interval in $u$ includes $z_2$, as well as every later
node. Together with the prescribed site $z_1$, all samples of
the test are then nonnegative. A nonpositive integral can only
saturate the quadrature, and its equality case fixes the boundary. The threshold equality profile is
proportional to
\begin{equation}\label{eq:main-clark-extremal}
 \frac{\psi_\alpha(u)^2}{(u-z_1)(u-z_2)} .
\end{equation}
It has simple zeros at $z_1,z_2$ and is nonnegative for $u\le z_2$.
Converting that zero into dimension gives the second-level boundary
\begin{equation}\label{eq:main-clark-curve}
 A_2^*(A_1)=-\ell_V z_2\bigl(\alpha(-A_1/\ell_V)\bigr).
\end{equation}
For any fixed $A_2>A_2^*(A_1)$ and sufficiently large $c$, crossing
rules out a spectrum supported at $\Delta_1$ and above
$c'/\Lambda_V+A_2c'^{1/3}$. For any fixed $A_2<A_2^*(A_1)$
there are positive crossing measures with a nonzero first atom
at $\Delta_1$ and all other support above that proposed second
threshold. The boundary concerns the next distinct primary
dimension. It is sharp at Airy order.

For sharpness, keeping the double zeros of the exclusion
functional at the original Airy nodes is insufficient: the
whole sampling pattern must respond to the prescribed primary.
The proof uses families of two-zero Fourier-odd tests to
recover the Clark weights, ruling out a spectrum missing the
second cluster. The equality of spectral and functional
optima then gives the sharp exclusion; attainment on the
allowed support gives the matching existence result.
If the higher threshold exceeds the one-level optimum,
the isolated dimension must actually carry weight; otherwise
the spectrum would violate the one-level bound (\ref{gt:2.4}).

\begin{figure}[htbp]
 \centering
 \begin{tikzpicture}[x=14cm,y=14cm,>=stealth, font=\small]
  \fill[blue!7] (-0.45,0.25)-- plot coordinates {(-0.450000,0.326124) (-0.425000,0.327037) (-0.400000,0.328002)
     (-0.375000,0.329022) (-0.350000,0.330104) (-0.325000,0.331254)
     (-0.300000,0.332480) (-0.275000,0.333788) (-0.250000,0.335190)
     (-0.225000,0.336695) (-0.200000,0.338319) (-0.175000,0.340076)
     (-0.150000,0.341984) (-0.125000,0.344067) (-0.100000,0.346350)
     (-0.075000,0.348868) (-0.050000,0.351662) (-0.025000,0.354781)
     (0.000000,0.358292) (0.025000,0.362278) (0.050000,0.366848)
     (0.075000,0.372144) (0.100000,0.378363) (0.125000,0.385767)
     (0.150000,0.394722) (0.175000,0.405729) (0.200000,0.419450)
     (0.225000,0.436646) (0.250000,0.457789) (0.260000,0.467240)
     (0.270000,0.477065) (0.275000,0.482053) (0.276660,0.483712)}
    --(0.276660,0.25)--cycle;
  \draw[dashed,gray] (-0.45,0.276660)--(0.276660,0.276660);
  \draw[densely dotted,gray] (0.276660,0.25)--(0.276660,0.515);
  \draw[densely dotted,gray] (0,0.25)--(0,0.358292);
  \draw[->] (-0.45,0.25)--(0.315,0.25) node[right] {$A_1$};
  \draw[->] (-0.45,0.25)--(-0.45,0.52) node[above] {$A_2$};
  \foreach \x/\lab in {-0.4/-0.4,-0.2/-0.2,0/0,0.1/0.1,0.2/0.2}{
    \draw (\x,0.25)--++(0,-0.003) node[below] {$\lab$};}
  \foreach \y/\lab in {0.25/0.25,0.30/0.30,0.35/0.35,0.40/0.40,0.45/0.45,0.50/0.50}{
    \draw (-0.45,\y)--++(-0.003,0) node[left] {$\lab$};}
  \node[left] at (-0.453,0.276660) {$A_{\rm opt}$};
  \node[below] at (0.276660,0.247) {$A_{\rm opt}$};
  \draw[thick,blue!70!black] plot coordinates {(-0.450000,0.326124) (-0.425000,0.327037) (-0.400000,0.328002)
     (-0.375000,0.329022) (-0.350000,0.330104) (-0.325000,0.331254)
     (-0.300000,0.332480) (-0.275000,0.333788) (-0.250000,0.335190)
     (-0.225000,0.336695) (-0.200000,0.338319) (-0.175000,0.340076)
     (-0.150000,0.341984) (-0.125000,0.344067) (-0.100000,0.346350)
     (-0.075000,0.348868) (-0.050000,0.351662) (-0.025000,0.354781)
     (0.000000,0.358292) (0.025000,0.362278) (0.050000,0.366848)
     (0.075000,0.372144) (0.100000,0.378363) (0.125000,0.385767)
     (0.150000,0.394722) (0.175000,0.405729) (0.200000,0.419450)
     (0.225000,0.436646) (0.250000,0.457789) (0.260000,0.467240)
     (0.270000,0.477065) (0.275000,0.482053) (0.276660,0.483712)};
  \fill[blue!70!black] (0,0.358292) circle[radius=1.4pt];
  \node[above left,blue!70!black] at (0,0.358292) {$A_2^*(0)$};
  \draw[fill=white,thick,blue!70!black] (0.276660,0.483712) circle[radius=1.6pt];
  \node[above left] at (0.276660,0.483712) {$\ell_V|a_2|$};
  \node at (-0.22,0.434) {excluded};
  \node[blue!70!black] at (-0.16,0.302) {allowed second thresholds};
 \end{tikzpicture}
 \caption{The sharp Airy-order boundary $A_2^*(A_1)$, obtained from
 the second Clark node, with equal units on both axes (the vertical
 axis starts at $0.25$). For fixed $A_1<A_{\rm opt}$, a proposed lower
 threshold for the next distinct primary is admissible for positive
 crossing measures below the curve and excluded above it, at leading
 Airy order. The shaded region shows admissible lower thresholds. The dashed line is the
 $A_1\to-\infty$ asymptote $A_{\rm opt}$; the open end marks the
 one-sided limit $A_1\uparrow A_{\rm opt}$, with slope tending to $1$.
 A first level with fixed $A_1>A_{\rm opt}$ is itself excluded.}
 
 \label{fig:clark-curve}
\end{figure}

For example, taking $A_1=\ell_V|a'_1|$, where $a'_1$ is the
largest zero of $\Ai'$, sets $\cos\alpha=0$. The second level
is determined by $a'_2$, the second zero of $\Ai'$, and has
coefficient $\ell_V|a'_2|$. At $A_1=0$ the prescribed primary
sits at the leading spinless slope and $z_2$ is the second
zero of the combination in \eqref{eq:main-clark-function}
vanishing at the origin. In that case $A_2^*(0)\simeq0.35829$.

These examples illustrate that keeping a first level in the
Airy window can change the allowed dimension of the second
by order $c'^{1/3}$. Since $A_2^*$ is increasing and bounded above by
$\ell_V|a_2|$, any fixed first-level coefficient $A_1<\Aopt$ in
the Airy scaling leaves the optimal second level at
$c'/\Lambda_V+O(c'^{1/3})$: such a prescribed state cannot lift the rest
of the spectrum off the $c'/\Lambda_V$ line at leading order.
This does not control a first level outside the Airy scaling.

As $A_1$ increases towards $\Aopt$, $A_2^*$ increases to
$\ell_V|a_2|$ (giving the asymptotic second-shell spacing
$\ell_V(|a_2|-|a_1|)\simeq0.2070524$). As $A_1\to-\infty$, $A_2^*(A_1)$
tends down to $\Aopt$. Quantitatively, when the first-level offset is
bounded ($|r_{c'}|\le R_{\mathrm{off}}$), the finite-charge estimates
upgrade the lower bound on the maximal second threshold to
$c'/\Lambda_V+A_2^*(A_1)c'^{1/3}-O(1)$ (\suppref{wone:genlower}).
More generally, write $n$ for the effective charge ($n=c'$ for
Virasoro), and take a moving reduced site
$t_{1,n}=\bar\xi n+A_{1,n}n^{1/3}$ with $A_{1,n}$ in a compact subset
$J\subset(-\infty,\Aopt)$. The maximal reduced second threshold then
obeys the uniform moving-site lower bound
$T_2\ge\bar\xi n+A_2^*(A_{1,n})n^{1/3}-D_J$ (\ref{se:3.2}), which
extends to the fixed-weight algebras and positive mixtures of
Section~\ref{sec:chiral}.

Along any sequence of positive crossing measures with a level at
$\Delta_1$ and next distinct dimension approaching
$c'/\Lambda_V+A_2^*(A_1)c'^{1/3}$ within $o(c'^{1/3})$, the normalised
measure \eqref{eq:main-spectral-normalisation} converges vaguely to the
Clark quadrature measure
\begin{equation}\label{eq:main-clark-measure}
 \mu_\alpha=\sum_{j\ge1}\frac{\delta_{z_j(\alpha)}}{K(z_j,z_j)} ,
\end{equation}
including convergence of the first atom's normalised weight to
$1/K(u_1,u_1)$. The same mechanism applies when several isolated
dimensions below the continuum are prescribed. The sampling nodes are
then the zeros of $P\Ai+Q\Ai'$, where $P,Q$ are real polynomials such
that $Q+iP$ is a nonzero Hermite--Biehler polynomial (all its roots lie
in the open lower half-plane~\cite{deBranges1968}), and the bound on
the next distinct dimension is set by its next zero. In
Appendix~\ref{gt:sec}, the two-level boundary is realised as the worked
$m_0=2$ corollary (\ref{gt:2.1} and \ref{gt:2.4}) of this general
scalar Hermite--Biehler spectral theorem (\ref{gt:hb}); with several
prescribed levels the terminal boundary is locally analytic in the
prescribed coefficients (\ref{se:terminal-stability}). Everything so
far has used only the thermal partition function; we now ask whether
resolving angular momentum can tighten these bounds.

\section{Resolving spin}\label{sec:spin}

The spinless bound uses only the thermal trace. One might hope that
resolving spin, with its two chiral temperatures and, for integer spin, the
additional invariance under $T$, would supply enough extra constraints to
push the bound towards the BTZ threshold. We show that it does not: for
positive real crossing measures, the continuous-spin and integer-spin
optima retain the same first two terms as the thermal gap, even on the
more restrictive Liouville cone.
Finite-order derivative bounds inherit the lower estimate;
the two-term equality holds for the infinite-order limit.
The argument uses the strong duality and attainment of
Section~\ref{sec:spectra}, and the last subsection returns to the rigidity of
the extremal spectrum.

\subsection{Two chiral temperatures}

An angular potential distinguishes spin $j=h-\bar h$ from dimension
$\Delta=h+\bar h$. It is useful to continue the partition function
to two real positive inverse temperatures $\beta_L,\beta_R$,
which agree on the thermal line. Set
\begin{equation}\label{eq:main-spin-coordinates}
 t_L=h-\frac{c'}{24},\qquad
 t_R=\bar h-\frac{c'}{24},\qquad
 t=t_L+t_R,\qquad j=t_L-t_R .
\end{equation}
Modular $S$ invariance, continued to independent chiral
temperatures, gives
\begin{equation}\label{eq:main-spinning-crossing}
 \widehat Z(\beta_L,\beta_R)
    =(\beta_L\beta_R)^{-1/2}
                    \widehat Z(1/\beta_L,1/\beta_R).
\end{equation}
The vacuum contribution is the product of the two chiral vacuum
factors, and a non-vacuum primary contributes
$e^{-2\pi(\beta_Lt_L+\beta_Rt_R)}$ times its weight.
The real temperatures are an analytic continuation of the
angular-potential partition function; they do not introduce a
second physical torus. The restriction $t_L,t_R\ge0$, the
Liouville cone, places every non-vacuum primary above the
reduced BTZ twist threshold $2\min(h,\bar h)\ge c'/12$.
This is a strong support restriction motivated by pure AdS$_3$
gravity~\cite{benjamin-ooguri-shao-wang}, not a condition of
unitarity alone. The full unitarity cone also permits polar states
with $0<\min(h,\bar h)<c'/24$. We first prove the gap results on
the Liouville cone and then use inclusion of allowed supports
to compare with wider cones.

In the Liouville cone one can write $t_L=r_L^2/2$ and $t_R=r_R^2/2$, so
that each Boltzmann factor is a Gaussian, $e^{-2\pi\beta_it_i}=e^{-\pi\beta_ir_i^2}$
($i=L,R$). The modular $S$ transformation becomes the unitary Fourier
transform on $\mathbb R^2$ with kernel $e^{-2\pi i\,r\cdot s}$ (a convention
different from that of \eqref{eq:hankel}), acting on this product of
one-dimensional Gaussians. Tests are continuous
integrable real functions of the two $r_i$, invariant under the
two sign changes and exchange, and odd under Fourier transform.
The Cardy norm is the integral of the absolute value of the
test against the product of chiral $S$ transforms of the vacuum.
This gives the full class $\overline{\mathcal A}_{\rm spin}$,
defined in \suppref{spinnotes:S1}. Its tests also continue
holomorphically to $t_L,t_R\ge-\eta c'/12$ for fixed
$0\le\eta<1/2$, and the lower bounds hold there
(\ref{s4:S4}, \ref{isl:main}). The restricted
positivity domain is important. For a radial test, the
dimension alone controls its sign, while a general test can vary
with spin at fixed dimension.

\subsection{Continuous spin}

At first allow $j$ to vary continuously on the cone. Two chiral
temperatures give more possible exclusion tests than the single
thermal equation. Setting the two chiral temperatures equal maps a
continuous-spin crossing measure to a thermal crossing measure with the
same gap, so by strong duality the optimum with spin is at most the
radial one. For the reverse estimate, the vacuum
sign localises the negative mass of near-optimal tests near
the diagonal tip and its images under the sign symmetries.
The longitudinal direction (changing the dimension) has the
same turning-point scale as in the thermal problem. The new
transverse direction (changing the spin at fixed dimension
to first order) is integrated with a weight chosen to preserve
the vacuum constraint. The resulting scalar profile is nonzero
and again has the Airy sign constraint. Heuristically, spin is a transverse
direction with quadratic dependence. At fixed $t$ and $j$ the Cardy
entropy $2\pi\sqrt{2at_L}+2\pi\sqrt{2at_R}$ ($a=c'/12$) equals its zero-spin value
at the effective energy
\[
 t_{\rm eff}=t-\frac{j^2}{4t}+O(j^4/t^3),
\]
so the vacuum weight confines the relevant spins to the Gaussian scale
$|j|\sim\sqrt{c'}$ (Section~\ref{sec:spin-spectra}). With $t$ of order
$c'$ near the turning point, these spins shift the effective energy by
$O(1)$, well below the longitudinal Airy scale $c'^{1/3}$. Averaging over this transverse direction with a
positive weight therefore does not move the turning point or the Airy
correction at the order of the first two terms. The quantitative Airy
estimate then gives
\begin{equation}\label{eq:main-continuous-spin}
 \frac{c'}{\Lambda_V}+\Aopt c'^{1/3}-C_-\log c'
 \ \le\ \Delta_{\rm best}^{\rm cont}(c)
 \ \le\ \Delta_{\rm best}(c).
\end{equation}
Here $\Delta_{\rm best}^{\rm cont}(c)$ is $a$ plus the strict threshold infimum over
the full class $\overline{\mathcal A}_{\rm spin}$ of continuous-spin tests that are
nonnegative on the Liouville cone beyond the threshold and have positive
vacuum value (Appendix~\ref{app:continuous-spin}). The constant $C_-$ and
the charge threshold are ineffective: the nonvanishing step uses
compactness of analytic functions, without a quantitative lower bound.
The radial and continuous-spin optima agree in the first two coefficients.
The continuous measure problem also has strong duality and attainment.
The logarithmic rather than bounded lower error reflects the weaker
control of the projected test away from real energies; it does not
imply that the actual continuous-spin optimum differs from the
thermal one by a logarithm.

\subsection{Integer spin}\label{sec:spin-integer}

Full modular invariance requires the additional transformation
$T$, under which a primary contributes a phase $e^{2\pi i j}$.
The corresponding measures have integer spin. On the Liouville
cone the domain is
\begin{equation}\label{eq:main-lattice}
 \Omega_0^{\mathbb Z}
    =\{(t_L,t_R)\in[0,\infty)^2:t_L-t_R\in\mathbb Z\}.
\end{equation}
Lattice positivity is a weaker requirement on tests than
positivity on the continuous cone. A continuous-spin lower
bound on the test infimum therefore cannot simply be inherited
by restriction to the lattice; a separate argument must control
the vacuum contribution using positivity only at integer spins.

Under the computer-assisted enclosures specified in
Appendix~\ref{isl:sec}---exact rational arithmetic for some bounds and
rigorous interval arithmetic for the others---the Liouville-cone gap
satisfies, as $c\to\infty$,
\begin{equation}\label{eq:main-integer-spin}
 \Delta_{\rm best}^{\overline{\mathcal A}_{\rm spin}}
             (\Omega_0^{\mathbb Z})
      =\frac{c'}{\Lambda_V}+\Aopt c'^{1/3}+o(c'^{1/3}).
\end{equation}
Here the lower bound holds above an ineffective threshold in $c$, and
both its leading slope and its Airy term use these enclosures.
The same law holds for the certified subclass $\mathcal B$, generated
by symmetric finite Fourier-odd Laguerre sums (which include the
symmetrised finite-order derivative tests) and radial majorants, and on
every wider closed integer-spin twist cone within the domain of the
respective test class (Appendix~\ref{isl:sec}). Strong duality in
$\mathcal B$ gives a
positive full-modular measure attaining the certified gap on each
cone. The equal-temperature equation pushes this measure to spinless
crossing, giving the matching upper bound. Equality of the two lattice
test infima at fixed $c$ remains open.

The same two terms hold on the larger unitarity cone $h,\bar h\ge0$,
which contains the polar states with $0<\min(h,\bar h)<c'/24$ and the
light-cone regime. For a positive measure on that cone satisfying crossing and
having convergent thermal sums, the thermal bound is automatic
if its gap is at most $a=c'/12$. Otherwise the dimension marginal
under $(t_L,t_R)\mapsto t_L+t_R$ is a positive thermal crossing
measure at positive reduced gap, so again
$\Delta_{\rm gap}\le\Delta_{\rm best}(c)$. Conversely the
attaining Liouville-cone measure also belongs to the larger cone. The largest
primary gap of a positive full-modular crossing measure supported on the
unitarity cone is therefore also $c'/\Lambda_V+\Aopt c'^{1/3}+o(c'^{1/3})$.
The same comparison applies to any closed swap-invariant support
domain between the integer-spin Liouville and unitarity cones, or
between their continuous-spin analogues. Inclusion of supports gives
\begin{equation}\label{eq:main-spin-sandwich}
 \Delta_{\rm best}^{\mathbb R}(\Omega_{\rm L})
 \le \Delta_{\rm best}^{\mathbb R}(\Omega)
 \le \Delta_{\rm best}(c),
\end{equation}
where $\Omega_{\rm L}$ denotes the corresponding Liouville cone and
$\Delta_{\rm best}^{\mathbb R}(\Omega)$ the positive-measure optimum on
$\Omega$. In particular the continuous-spin loss is at most
$O(\log c')$ and the integer-spin loss is $o(c'^{1/3})$ throughout
these domains. At sufficiently large charge, attainment and the fixed-charge
derivative limit follow from \ref{sd:SD} and \ref{sd:LP}; the
full Fourier-odd class is not needed at the chiral boundary.
These measure problems use generic characters also at $h=0$
or $\bar h=0$ and do not impose integer multiplicities. The same
lower bound constrains finite-order linear programmes. For any order $P$, a spinning derivative functional that has positive
vacuum value and is nonnegative on the integer-spin Liouville cone above
its proposed gap cannot give a bound lower than
$c'/\Lambda_V+\Aopt c'^{1/3}-o(c'^{1/3})$. Any such functional lies in
the certified class, so a smaller bound would contradict its positive
vacuum value when it is paired with an attaining crossing measure whose
gap is already this large (\ref{sd:P}, \ref{isl:finite}). This includes derivatives of the
unreduced partition function in $\tau,\bar\tau$ at $\tau=i$,
since removing the eta factors is an invertible change of
derivative basis at each order. Thus increasing the order of
the usual spinning linear programme
(e.g.~Ref.~\cite{collier-lin-yin}) cannot close the separation
from the BTZ threshold. At fixed sufficiently large $c$, the
optimal derivative bounds with positivity on exactly the
integer-spin Liouville cone converge as $P\to\infty$ to the
positive-measure optimum on that cone (not necessarily the
full Fourier-odd test infimum; \ref{sd:LP}, \ref{isl:finite}); the analogous statement on wider cones
uses their corresponding support constraints. There is no
rate in $P$. These conclusions inherit the computer-assisted
lattice lower bound and concern dimension, not twist.

Why is integer spin more difficult than continuous spin? The test
is required to be positive only at integer values of $j$, so its
sign between adjacent spins cannot be used. The lattice proof
first uses modular Poincar\'e series (as in the analysis of
three-dimensional gravity partition
functions~\cite{maloney-witten,keller-maloney}) to constrain its negative
mass. It then controls the spin-dependent growth of the test:
the leading potentially dangerous term, linear in $|j|$, is
cancelled by analytic multipliers, leaving Gaussian suppression.
The required uniform bounds on these multipliers are the
computer-assisted part of the proof
(\suppref{spinnotes:K4a}, \suppref{spinnotes:K4}). They are needed
already for the leading slope. After summing the relevant spin
sectors, the limiting profile again obeys the same Airy sum rule
as in the thermal problem. This excludes any fixed reduction
of the Airy coefficient. The details are in
Sections~\ref*{isl:poincare}--\ref*{spinnotes:Lsec}.
A logarithmic or bounded lower error on the integer-spin lattice
remains open.

Finally, integer spin of the support and integer quantisation of
multiplicities are distinct constraints. Complementary constraints have been studied via moment-geometry
analyses of modular crossing by Chiang, Huang, Huang, Li, Rodina and
Weng~\cite{chiang-et-al}, numerical bounds incorporating integrality
by Fitzpatrick and Li~\cite{fitzpatrick-li-integrality} and (just above
$c=1$) by Benjamin, Langhoff, Li and Thaler~\cite{benjamin-langhoff-li-thaler},
and constructions of modular spectra with positive integer degeneracies
by Chang, Liu and Ma~\cite{chang-liu-ma}. In the limit $c\to1^+$,
Huang~\cite{huang-c1} proved that the gap closes for parity-symmetric
integral partition functions with integer spins, a unique vacuum,
nondegenerate Virasoro characters and no nonvacuum state at the
unitarity bound. Here the two-term law
\eqref{eq:main-integer-spin} holds already for positive real-weighted
full-$SL(2,\mathbb Z)$ measures on $\Omega_0^{\mathbb Z}$. For spinless
crossing, integer degeneracies at free real dimensions shift the optimum by an
exponentially small amount, and with integer spin on the full modular lattice by
$o(c'^{1/3})$ under the same interval enclosures, using a self-contained version of the repair strategy of Chang, Liu and Ma~\cite{chang-liu-ma} (Section~\ref{sec:discussion}).

\subsection{Spectra with spin}\label{sec:spin-spectra}

How are spins distributed inside an Airy cluster?
For a sequence of positive spin-resolving crossing measures on
one of the cones above with dimension gap within $o(c'^{1/3})$
of the thermal optimum, setting the temperatures equal fixes
the dimension marginal to the Airy limit
\eqref{eq:main-airy-measure} (\ref{sd:R}). In particular this
hypothesis holds for spectra near the spin-dependent optima
by the two-term gap results. The independent temperature
constraints then determine the joint dimension and spin law:
\begin{equation}\label{eq:main-joint-airy}
 (u(t),j/\sqrt{c'})_*\!\left(\frac{d\nu}{\rho_C(t)J(t)}\right)
 \xrightarrow{\ \rm vague\ }
 \mu_A\otimes\mathcal N\!\left(0,\frac{2\xi_*^3}{3\pi}\right).
\end{equation}
In a fixed isolating Airy window the Cardy-normalised spin
probability distribution converges weakly and in every fixed
absolute moment (\ref{sd:spinmoment}). Typical spins are of
order $\sqrt{c'}$, even without left-right symmetry, and no
single spin carries a non-vanishing fraction of the normalised
cluster weight. This is not a pointwise estimate of the
degeneracy at a particular integer spin. The same Gaussian
holds for the Boltzmann-weighted primary measure
$e^{-2\pi\beta t}d\nu$ at $\beta=1/(2\xi_*)$, conditioned on
that cluster \eqref{sd:spinmoment-boltzmann}.
The variance of $j$ to leading order is the inverse spin curvature
of the Cardy entropy $S_C(t,j)=2\pi\sqrt a\,(\sqrt{t+j}+\sqrt{t-j})$
(compare the Tauberian Cardy formula with spin of Ref.~\cite{pal-sun}),
namely $t^{3/2}/(\pi\sqrt a)$ at $t=t_{\mathrm{tip}}$, which is exactly
$c'$ times the variance in \eqref{eq:main-joint-airy}.
In other words, the dimension distribution has been
reorganised into discrete Airy clusters, but the spin spread
within them retains the leading conditional Cardy law.
This is a statement about state counting, not an identification
of individual levels with black holes.

The same theorem gives the corresponding product law at the Clark
and higher prescribed-level boundaries, conditional on approaching
the scalar threshold with the prescribed dimension support. It does not
assert that such thresholds are attained with spin constraints, nor
equality of the finite-charge gaps. The Gaussian law also extends to
fixed integer total modular weight with equal chiral weights and a
general vacuum source satisfying the positivity and thermal finiteness
hypotheses of \ref{sd:spinmoment-general}, with $c'$ replaced by the
effective charge. The variance in the scaled spin is unchanged. Having shown that spin
does not alter the first two terms of the gap, we now return to the
thermal problem to determine the next three terms in closed form.

\section{The sharp Virasoro gap}\label{sec:sharp-gap}

The Airy scale captures the first correction to the linear gap.
At the next orders, the vacuum null states and the modular weight
become distinguishable. There are two effects: the nonlinear relation
between the oscillation phase and the physical dimension, and a shift
of that phase from matching the functional to its modular transform.
The former is universal across the fixed-weight problems considered
here; the latter depends on the weight and the reduced vacuum
character. This distinction explains the
universality discussed in the next section and makes a more precise
comparison with numerical bootstrap bounds possible.

At sufficiently large $c'$, the spinless linear optimum is
\begin{align}
 \Delta_{\mathrm{best}}(c)
  &=\frac{c'}{\Lambda_V}+\Aopt c'^{1/3}+c_0^*
     +c_1^{\mathrm{Langer}}c'^{-1/3}
     +d_2^*c'^{-2/3}+E_2(c'),\\
 -C_-c'^{-1}&\le E_2(c')\le C_+c'^{-1}\log c'.
 \label{eq:main-errors}
\end{align}
The constants $C_\pm$ and the large-charge threshold are not
evaluated, although the proof is effective in principle. In particular,
the expansion is an asymptotic two-sided statement, not a numerical
error certificate at a specified finite $c$. The slope and $\Aopt$
are given in \eqref{eq:slope} and \eqref{eq:main-airy-coefficient}.
The remaining coefficients are the Virasoro values of the general
fixed-weight product formulas of Section~\ref{sec:chiral}.
Writing $\gamma_0$ for the cubic phase coefficient, one obtains
\begin{equation}\label{eq:main-sharp-constants}
 \begin{aligned}
 c_0^*&=\frac{3}{4\sqrt2}\left(1+\frac2\pi\right)\xi_*-4\xi_*^2,\\
 c_1^{\mathrm{Langer}}&=
     \left(\frac13-\frac{\pi\xi_*}{45\sqrt2}\right)
     \left(\frac{|a_1|}{\kappa}\right)^2,\\
 \gamma_0&=\frac{21\pi-78+8\sqrt2\,\pi\xi_*}{40},\\
 d_2^*&=\frac{2c_0^*}{\Aopt}c_1^{\mathrm{Langer}}-\Aopt\gamma_0.
 \end{aligned}
\end{equation}
Numerically, $\Lambda_V\simeq9.1266340$, $\Aopt\simeq0.2766597$,
$c_0^*\simeq-0.0713301$, $c_1^{\mathrm{Langer}}\simeq0.6990415$,
$\gamma_0\simeq-0.0513738$, and $d_2^*\simeq-0.3462493$;
in particular, both the constant term and $d_2^*$ are negative in the
$c'$ convention. To compare with results expressed in the physical
central charge $c$, the constant and the $c^{-2/3}$ coefficient must
instead be taken as $B_0^*=c_0^*-1/\Lambda_V\simeq-0.1808995$ and
$d_{2,c}^*=d_2^*-\Aopt/3\simeq-0.4384692$. The three other coefficients
are unchanged. The sign or numerical value of the constant term is
therefore meaningful only with a specified central-charge convention.

\subsection{The exact turning-point coordinate}

The Airy coordinate in \eqref{eq:airy-units} uses only the linear
part of the map from the turning point to energy. To retain its
curvature, define the exact phase coordinate
$\tau=(N(x)/k_{\mathrm{tip}})^{2/3}$ for real $x$ on the positive
band (in this section and Appendix~\ref{app:fixed-weight}, $\tau$
denotes this Langer coordinate, not the modular parameter). By construction the counting phase is proportional to
$\tau^{3/2}$, so the unshifted first Airy zero occurs at
$\tau=|a_1|c'^{-2/3}/\kappa$. Converting this back to dimension
requires the quadratic term
\begin{equation}\label{eq:main-chart-expansion}
 \Delta(\tau)=\frac{c'}{\Lambda_V}+\frac{2\xi_*}{3}c'\tau
       +\left(\frac13-\frac{\pi\xi_*}{45\sqrt2}\right)c'\tau^2
       +O(c'\tau^3).
\end{equation}
The quadratic term produces $c_1^{\mathrm{Langer}}c'^{-1/3}$.
This is a correction to the phase-to-energy map, not a shift of the
Airy zero itself. It does not produce a constant term; that term
comes from matching to the modular transform.

\subsection{Matching to the modular transform}

The local Airy solution does not specify how the oscillations of the
test match those of its Fourier transform away from the edge; this is
a global condition. The finite-charge test must stay nonnegative even
in the troughs of its oscillation. Moving the pairs of zeros off the
real axis fills the troughs but costs vacuum weight, and matching the
phase of the test to the reflected wave minimises that cost. The
analytic amplitude that achieves this is fixed by the Cardy prefactor
and the vacuum null factors. With it the two waves are in phase at
every point of the band, not just near the Airy zero, and the relative
amplitude of the reflected wave stays strictly between zero and one.
Concretely, the two waves are the comb on the band and its transform
$-\mathcal H f_0$, which is governed by a saddle point on the strip edge
$\operatorname{Im}b=\frac12$ (the arrows in Figure~\ref{fig:slit-strip}).
The amplitude is an outer function: a zero-free analytic function on the
conformal image of the slit strip whose boundary modulus is fixed by the
Cardy prefactor and the vacuum null factors. Its phase is then
determined by that modulus, and near the tip only its first two odd
phase coefficients enter.
The linear and cubic boundary phase coefficients of this amplitude
give $c_0^*$ and $\gamma_0$ in \eqref{eq:main-sharp-constants}
(Appendix~\ref{app:gp-phase}).

The $c'^{-2/3}$ term then has two contributions. The constant phase
shift feeds into the quadratic phase-to-dimension map
\eqref{eq:main-chart-expansion} and contributes
$2c_0^*c_1^{\rm Langer}/\Aopt\simeq-0.360462$. The cubic boundary
phase contributes $-\Aopt\gamma_0\simeq+0.014213$.
Their sum is $d_2^*\simeq-0.346249$.
The cubic term of the coordinate map itself first enters at
order $c'^{-1}$.

The finite-charge proof (Appendix~\ref{app:spinless-gap} and the
supplement) controls the lower error by signed Airy estimates and
edge positivity, and constructs the upper test with its first site
fixed by the vacuum condition. The former gives $O(c'^{-1})$, the
latter $O(c'^{-1}\log c')$. Both are smaller than the last retained
term $c'^{-2/3}$, so all five coefficients are resolved. The proof
and its dependency map are in the supplement
(\suppref{cts:lower-main}, \suppref{cts:transfer}, \suppsection{rm:sec}).

\subsection{Comparison with finite-order numerics}

The published finite-$c$ values come from finite-derivative-order
programmes, so their truncation error is not controlled by the
large-$c$ expansion. With this caveat, we fix the exact coefficients through $c'^{-1/3}$ and
fit the remaining powers to the data of
Ref.~\cite[Table~2]{hexagon-spinless}, varying the minimum charge among
$24,48,64$. A three-term tail fit,
$d_2c'^{-2/3}+d_3c'^{-1}+d_4c'^{-4/3}$, yields values of $d_2$ from
about $-0.364$ to $-0.355$, whereas a four-term tail fit adding
$d_5c'^{-5/3}$ gives $-0.348$ to $-0.341$. The latter spread contains the
analytic value $-0.3462$, whereas the former does not. These are
ranges of fit estimates, not confidence intervals or rigorous
bounds: they mix the unknown derivative-order error with neglected
higher-order terms. These fits assume pure powers only for the purpose of comparison;
they do not establish a further expansion. The data do not
cleanly resolve the phase contribution $+0.0142$ and play no role in the proof.
Related preprints~\cite{mcmorrow-floors-ceilings,mcmorrow-floors}
report fixed-charge lower bounds in the spinless functional class
via positive measures and band clearing following
Ref.~\cite{chang-liu-ma}, and upper bounds via polynomial
functionals. We have not independently checked the complete
certificate-to-bound arguments. These results bound the functional optimum at fixed charge and do not
determine the asymptotic coefficients.

\section{Changing the chiral algebra}\label{sec:chiral}

Many two-dimensional CFTs and holographic duals possess extended chiral
symmetries, such as supersymmetry, $\mathcal W_N$ algebras or Abelian
currents. Is the Airy scale special to Virasoro symmetry, or does it
survive when primaries are defined relative to a larger chiral algebra?
Testing extended algebras isolates which features of the five-term
expansion are universal to large-$c$ modular crossing and which
directly probe the modular weight and vacuum null states.

\subsection{Fixed weight and positive vacuum factors}

Replacing Virasoro by a larger chiral algebra introduces three changes
to track: the energy shift after removing the common descendants, the
modular weight of the reduced partition function, and the missing
descendants of the vacuum. Let $\tilde c=c-c_{\mathrm{vac}}$ denote the effective
central charge in the reduced character exponents, and let $w\ge1$
be a fixed integer reduced modular weight. We consider the crossing
problem
\begin{equation}\label{eq:main-fixed-weight}
 \begin{split}
 \widehat Z_w(\beta)
   &=e^{2\pi\beta\tilde c/12}\,Q(e^{-2\pi\beta})
      +\int e^{-2\pi\beta t}\,d\nu(t),\\
 \widehat Z_w(\beta)&=\beta^{-w}\widehat Z_w(1/\beta),\qquad
 Q(q)=\prod_{\ell=1}^{m}(1-q^{\mu_\ell}),\quad \mu_\ell>0.
 \end{split}
\end{equation}
Here $t=\Delta-\tilde c/12$, the empty product $Q=1$ is allowed,
and all non-vacuum characters are assumed to have the generic
descendant factor. The gap refers to
primaries of the chosen algebra, not necessarily to all Virasoro
primaries. The weight $w$ and the product $Q$ are held fixed as
$\tilde c\to\infty$. Examples are $U(1)^k\times\mathrm{Vir}$ at
fixed $k$, with a Virasoro factor after subtracting the Sugawara
contribution ($w=k+1$, $c_{\mathrm{vac}}=k+1$, $Q(q)=(1-q)^2$),
and $\mathcal W_N$ at fixed $N$ ($w=N-1$, $c_{\mathrm{vac}}=N-1$,
$Q(q)=\prod_{n=1}^{N-1}(1-q^n)^{2(N-n)}$).
The generic-character assumption excludes representations with
additional null states, for example some $\mathcal W_N$ representations
at the unitarity boundary or $U(1)^k$ primaries whose Virasoro
weight above the Sugawara contribution vanishes on one side
(Appendix~\ref{n1:sec}). We do not take $k$ or $N$ to grow
with $c$. (Modular bounds on charged states in theories with a
$U(1)$ current are derived in Ref.~\cite{benjamin-dyer-fitzpatrick-kachru}.)
At fixed $k$ the Virasoro factor carries almost all of the
central charge, so the slope is the Virasoro value $1/\Lambda_V$, not
the value $1/\pi^2$ of the $U(1)^c$ problem in the introduction, where
the current algebra grows with $c$.

The radial Fourier transform now acts in dimension $2w$ instead
of two, but the Cardy exponent of the vacuum kernel is unchanged
as a function of $\tilde c$ and $b=\sqrt{3t/\tilde c}$. The weight
and the null factors change only its prefactor. Consequently the
same turning point and the same Airy coordinate control the gap:
\[
 \Delta_{\rm best}^{(w,Q)}
   =\frac{\tilde c}{\Lambda_V}+\Aopt\tilde c^{1/3}+O_{w,Q}(1).
\]
The functional and spectral limits have the same Airy profile
and normalised weights. The proof adapts both the Fourier-transform
estimates and the vacuum pairing to the new weight
(\ref{n1:T5}, \ref{rig:R}, \ref{sr:Sigma}).

For positive products we can be more precise: the full five-term
expansion of Section~\ref{sec:sharp-gap} holds with $c'$ replaced
by $\tilde c$ (Theorem~\ref{thm:fixed-weight-expansion}).
Three coefficients are universal across these fixed-weight
problems: $1/\Lambda_V$, $\Aopt$ and $c_1^{\rm Langer}$.
The constant $c_0^*$ and the coefficient $d_2^*$ depend on
the weight and the vacuum null structure through the two odd
phase coefficients of the outer function:
\begin{equation}\label{eq:main-fixed-jets}
 \begin{split}
 c_0^*(w,Q)&=\frac{\xi_*}{4\sqrt2}\,g_1(w,Q),\\
 \gamma_0(w,Q)&=\frac{3\pi}{32}
                    \left(g_3(w,Q)-\frac7{15}g_1(w,Q)\right),\\
 d_2^*(w,Q)&=\frac{2c_0^*(w,Q)}{\Aopt}c_1^{\rm Langer}
                         -\Aopt\gamma_0(w,Q).
 \end{split}
\end{equation}
Each null factor contributes additively to $g_1,g_3$
(the explicit integrals are \eqref{eq:app-fixed-odd-jets}).
After absorbing the prefactor into the outer function, the
boundary minimisation is identical for all $(w,Q)$
(\suppref{ctu:common-functional}). The two-sided error remains
between $-C_-(w,Q)\tilde c^{-1}$ and
$C_+(w,Q)\tilde c^{-1}\log\tilde c$. Re-expanding in the physical
central charge $c$ changes the constant by $-c_{\rm vac}/\Lambda_V$
and the order $c^{-2/3}$ coefficient by $-c_{\rm vac}\Aopt/3$.

To see directly where the character dependence enters, write
$p=w-1$. The vacuum $S$ transform is a sum of shifted Bessel
kernels (see \ref{n1:L4}).
In the turning-point region $t=\tilde c b^2/3$ its asymptotic form is
\begin{equation}\label{eq:fixed-weight-amplitude}
 V_{w,Q}(t)
   =\frac{(2b)^p e^{\tilde c L(b)}}{\sqrt{2\pi\tilde c L(b)}}
       \left[Q(e^{-4\pi b})+O(\tilde c^{-1})\right].
\end{equation}
The exponential is the same as for Virasoro. The new amplitude
$(2b)^pQ(e^{-4\pi b})$ is analytic and nonzero near the
turning point and changes the phase matching at bounded order.
It does not affect the zero-counting geometry that fixes the
Airy and curvature terms. This is why the vacuum dependence
first appears at order one.

For example, the $\mathcal N=1$ NS vacuum (derived in the next
subsection) replaces each Virasoro null factor with $1-q^{1/2}$, while
$U(1)^k\times\mathrm{Vir}$ keeps the same null factors but changes
the weight. The latter shifts $g_1$ by $2k$ and $\gamma_0$
by $7\pi k/20$. For NS the constant is
\begin{equation}\label{eq:main-n1-constant}
 c_{0,\mathcal N=1}^{*}
    =\frac{\xi_*}{4\sqrt2}\left(3-\frac{2}{\pi}\right)
       -2\xi_*^2 \simeq -0.0402054 .
\end{equation}
Table~\ref{tab:main-chiral-coefficients} compares the first
vacuum-sensitive coefficients for several algebras. In the
reduced-charge convention the sign of $c_0^*$ differs between
these algebras; the physical
comparison at the same $c$ must include the different descendant
shifts. The close numerical agreement of the $c$-centred constants
for Virasoro, $\mathcal W_3$ and $\mathcal W_4$ is not an equality
or a claimed universality. Exact expressions for the table are in
\suppref{ctu:table}.

\begin{table}[htbp]
 \centering\small
 \begin{tabular}{@{}lrrr@{}}
 \toprule
 Algebra & $c_0^*$ ($\tilde c$) & $B_0^*$ ($c$) & $d_2^*$ ($\tilde c$)\\
 \midrule
 Virasoro & $-0.071330$ & $-0.180900$ & $-0.346249$\\
 $\mathcal N=1$ NS & $-0.040205$ & $-0.204560$ & $-0.412694$\\
 $U(1)\times\mathrm{Vir}$ & $0.027859$ & $-0.191280$ & $-0.149205$\\
 $\mathcal W_3$ & $0.038125$ & $-0.181013$ & $-0.251257$\\
 $\mathcal W_4$ & $0.147597$ & $-0.181112$ & $-0.156802$\\
 \bottomrule
 \end{tabular}
 \caption{Vacuum-sensitive gap coefficients for generic fixed-weight
 characters. The two leading coefficients and the order
 $\tilde c^{-1/3}$ coefficient are common to all rows. Here
 $B_0^*=c_0^*-c_{\rm vac}/\Lambda_V$ is the constant when the
 expansion is expressed in the physical central charge $c$.}
 \label{tab:main-chiral-coefficients}
\end{table}

As a mathematical extension of the thermal problem, the source
need not be a single vacuum product. For a fixed positive finite
mixture
\[
 v(\beta)=\sum_{i=1}^{s}d_i\,e^{2\pi(\tilde c/12-r_i)\beta}
                      Q_i(e^{-2\pi\beta}),\qquad d_i>0,\quad r_i\ge0 ,
\]
with fixed integer weight and product factors $Q_i$, the gap
is still $\tilde c/\Lambda_V+\Aopt\tilde c^{1/3}+O(1)$.
The coefficients $d_i$ need not be normalised. A lower bound
on the constant remainder in the reduced gap is the smallest
component constant after its shift:
\[
 \liminf_{\tilde c\to\infty}
 [T_{\mathrm{mix}}-\bar\xi\tilde c-\Aopt\tilde c^{1/3}]
 \ \ge\ \min_i[c_0^*(w,Q_i)-12\bar\xi r_i].
\]
More precisely, the reduced optimum satisfies
$T_{\mathrm{mix}}(\tilde c)\ge\min_i T_{V,i}(\tilde c-12r_i)$,
with strict inequality at sufficiently large charge if those
component thresholds differ. This does not imply a uniform
improvement in the constant remainder (\suppref{pmix:o1}).

Attainment, discreteness, the infinite-order derivative limit,
Airy spectral rigidity and the exponentially small cost of integer
degeneracies (\suppref{int:main}, \suppref{int:obstr}) all survive for
mixtures. The strict and weak functional infima also coincide at
sufficiently large charge (\suppref{int:strict-weak}, \suppref{pmix:main}).
So do the Clark two-level boundary and its generalisation to several
prescribed levels: for fixed Hermite--Biehler data of index $m_0\ge2$
and prescribed sites with $o(\tilde c^{1/3})$ offsets, the terminal
reduced threshold is attained and equals
$\bar\xi\tilde c-\ell_Vz_{m_0}\tilde c^{1/3}+o(\tilde c^{1/3})$
(where $z_{m_0}$ is the $m_0$th Hermite--Biehler node), with a lower
remainder $-O(1)$ for bounded offsets and positive mass at each
prescribed site for sufficiently large charge (\ref{gt:hb},
\suppref{pmix:main}).
The same bounded-remainder and rigidity results hold more
generally for signed shift sources with compact support in $[0,\infty)$,
positive unshifted coefficient and positive real thermal vacuum
contribution (\suppref{pmix:dominated}).

Why do we not claim all five coefficients for these mixtures?
The global boundary minimisation and its phase coefficients
can still be computed exactly (\suppref{pmix:jets}). But the
finite-charge estimates behind the five-term result require
complex-plane control of the vacuum amplitude. A positive
sum of products may have complex zeros in the region used
for those estimates, even when it is positive on the real
thermal line. The five-term expansion for mixtures therefore
remains open (\suppref{pmix:nonscope}).

\subsection{Superconformal examples}

For $\mathcal N=1$ superconformal symmetry the NS thermal trace
without $(-1)^F$ is preserved by $S$; $T$ changes it to the
NS spin structure with $(-1)^F$ inserted.
Multiplying by $\eta^3/\vartheta_3$ on the imaginary axis removes
the common left and right descendant factors and gives modular
weight one. For $c>3/2$ and $h,\bar h>0$ the non-vacuum
characters are generic. Each chiral vacuum lacks the
$G_{-1/2}$ and $L_{-1}$ descendants; the ratio to the generic
descendant factor is $(1-q)/(1+q^{1/2})=1-q^{1/2}$.
Thus $\tilde c=c-3/2$, $w=1$ and $Q(q)=(1-q^{1/2})^2$.
The five-term formula with the NS coefficients bounds the lightest
non-vacuum superconformal primary when the vacuum is the only
primary with a vanishing chiral weight. Attainment in the relaxed
thermal problem, Airy rigidity and the sharp two-level curve all
transfer (\ref{n1:P1}, \ref{n1:T3}).
These statements use the NS thermal trace alone: programmes
combining Ramond and NS sectors or other spin structures impose
additional constraints, as in Ref.~\cite{benjamin-lin}.

\begin{remark}[Unflavoured $\mathcal N=(2,2)$ NS]
The positive-product setting does not include all
superconformal characters. (For modular constraints on the non-BPS
spectrum of $\mathcal N=(2,2)$ theories see Ref.~\cite{keller-ooguri}.) For example, multiplying the
unflavoured $\mathcal N=(2,2)$ NS thermal partition function
by $(\eta^3/\vartheta_3)^2$ reduces the long characters to
weight $w=2$ and $\tilde c=c-3$. The vacuum factor
$\tanh^2(\pi\beta/2)$ is not a finite product, and BPS
multiplets introduce additional character-dependent crossing
vectors. With a separate vacuum-weight estimate and an adapted comb test it can
be shown that, if every non-vacuum primary has $h,\bar h>0$ and each
chirality is a long module, a generic chiral or antichiral module, or
an endpoint module with R-charge $|q_R|=c/3$---excluding the higher
Boucher--Friedan--Kent modules~\cite{boucher-friedan-kent}---the
optimal dimension-gap bound of the restricted character linear
programme in the closed weight-two test class is
$\tilde c/\Lambda_V+\Aopt\tilde c^{1/3}+O(1)$.
Its functionals give upper bounds for every such spectrum at
sufficiently large $\tilde c$ (with an ineffective threshold).
We do not give that separate proof here, and nothing in this paper
depends on it. In a theory closed under integral spectral flow, the
excluded modules can appear, so these hypotheses are restrictive.

\end{remark}

\section{Discussion}\label{sec:discussion}

The main physical result is a limitation of genus-one modular
constraints. For $c_L=c_R=c\ge25$, every compact unitary CFT with
a unique vacuum and no chiral currents beyond Virasoro (no non-vacuum
primary with $h=0$ or $\bar h=0$) obeys the upper bound
$\Delta_1\le\Delta_{\mathrm{best}}(c)$ on its first non-vacuum
Virasoro primary (\ref{fw:FWC}). The large-$c$ optimum is separated
from the reduced BTZ threshold $c'/12$ by an extensive amount,
$\simeq0.026\,c'$. In the thermal relaxation the optimum is
attained and is the infinite-order derivative limit, so this
separation is not a truncation artefact. Nor is it removed at
order $c'$ or $c'^{1/3}$ by resolving continuous spin, imposing
integer spin, or imposing positive integer degeneracies together
with integer spin. The last two results use the lattice enclosures
and hold above an ineffective charge threshold
(Section~\ref{sec:spin-integer}, \suppref{int:int-spin}).
Indeed, full genus-one crossing admits discrete integer-degeneracy
spectra with every non-vacuum state on the Liouville cone and a
dimension gap asymptotically $1.31$ times the nonrotating BTZ
threshold. Whether actual large-$c$ CFTs can realise gaps of this size
is not decided by genus-one modular invariance alone: a
modular-invariant torus partition function, even with integer spins and
positive integer degeneracies, constrains only the spectrum and does not
enforce locality, an associative OPE obeying four-point crossing
symmetry, or higher-genus modular invariance. Modular-invariant integer
partition functions can therefore exist without corresponding to a CFT
or a semiclassical gravitational dual, so ruling out or realising such
large-gap spectra requires consistency conditions beyond the torus.

As stressed earlier, this conclusion concerns the dimension gap rather
than the twist gap: bounding the lightest primary's dimension does not
control the twist $2\min(h,\bar h)$ at large spin, and we do not
address the twist-gap problem studied by the lightcone modular
bootstrap~\cite{benjamin-ooguri-shao-wang}.

\subsection{Primary state counts at the edge}

The reference density in the crossing equation has a gravitational
interpretation. The $S$ transform of the vacuum is the density
$\rho_C$ in \eqref{eq:cardy-density}. Its exponential
$e^{4\pi\sqrt{at}}$ gives the leading primary Cardy entropy
\cite{cardy}, which agrees at macroscopic energies, to leading
order at large $c$, with the nonrotating BTZ entropy in the
AdS$_3$ interpretation \cite{btz,brown-henneaux,strominger}.
Its continuum begins at the reduced threshold $t=0$.
Crossing fixes the odd part of the non-vacuum thermal trace
relative to this density; it does not require the actual
spectrum to be a Cardy continuum. Near the maximal dimension
gap the first Airy cluster carries leading entropy
$\frac23\operatorname{arcsinh}(1)c'=4\pi\sqrt{a\,t_{\mathrm{tip}}}$,
with the stretched-exponential Airy correction calculated in
Section~\ref{sec:spectra}. The conditional spin law after Cardy
normalisation agrees with the Gaussian spin distribution
of the reference continuum near the tip
(\ref{sd:spinmoment}). In this state-counting sense the first
clusters have black-hole-scale entropy rather than particle-scale
multiplicities.

This does not identify the extremal levels with actual black
holes. In particular, an attaining real thermal spectrum
concentrates each fixed initial Airy cluster at a single
dimension of exponentially large weight. General near-optimal
spectra can split the clusters into many levels. Moreover,
the entire dimension interval from the reduced nonrotating
BTZ threshold up to the first primary is empty, whereas
classical BTZ solutions exist at all masses above the threshold.
The Airy tower therefore describes the onset of a large primary state
count in the modular relaxation, not a spectrum of bulk
geometries.

The Airy tower also implies a particular failure of smooth
counting at the edge. For an Airy-near-optimal sequence, in a fixed
closed Airy-coordinate interval strictly between two Airy
nodes the Cardy-normalised spectral weight tends to zero.
Such an interval spans order $c'^{1/3}$ in physical dimension.
Divide it into bins of fixed dimension width. Positivity and
Markov's inequality imply that all but a vanishing fraction
of these bins have a primary
count that is negligible relative to their reference Cardy
count (\ref{sr:Sigma}, \ref{sd:R}). The Cardy density varies
by a bounded factor within each bin, and the missing count
in those bins is of order
$\exp[\frac23\operatorname{arcsinh}(1)c'+O(c'^{1/3})]$.
This is incompatible with polynomial absolute counting
fluctuations about the Cardy reference in that window.
For an attaining real thermal spectrum, the jump of the count
at the first atom gives a discrepancy of at least $d_1/2$
from any continuous counting function on a neighbourhood
of that atom.

These statements concern the spin-summed count near the Airy
edge. They are distinct from the conditional, pairwise
logarithmic counting rigidity of
Ref.~\cite[Secs.~2.1, 4--5]{perlmutter}. In particular, the
Gaussian spin law is not a lattice local-limit theorem for
spin zero; the edge need not lie in the bulk, and fluctuations
in a signed difference of spectra can cancel. We do not
exclude rigidity about a non-Cardy background.
Exponentially large near-gap multiplicities, including at
spin zero, also occur in the integral modular spectra of
Ref.~\cite[Sec.~6.3 and App.~E.3]{chang-liu-ma}, as noted in
Ref.~\cite[App.~A, n.~13]{perlmutter}. Agreement with smoothed
BTZ counting need not imply small absolute fluctuations
on fixed energy scales.

\subsection{Quantising degeneracies}

How restrictive is quantisation of the degeneracies? In any unitary CFT
the primary multiplicities are nonnegative integers, so one might ask
whether integrality closes the gap left open by continuous positive
measures. In the thermal problem the cost is exponentially small.
Let $\Delta_{\mathrm{best}}^{\mathbb Z}(c)$ be the optimal gap
over positive integer-degeneracy thermal spectra at freely
adjustable real dimensions. For all sufficiently large $c$,
\begin{equation}\label{eq:main-integrality}
0\le\Delta_{\mathrm{best}}(c)-\Delta_{\mathrm{best}}^{\mathbb Z}(c)\le
C\,\frac{c'^{17/6}}{(\log c')^2}\exp\bigl(-\tfrac23\operatorname{arcsinh}(1)\,c'-\Gamma_*c'^{1/3}\bigr),
\qquad\Gamma_*=\frac{2\pi|a_1|}{3\kappa}\simeq3.098,
\end{equation}
where $C$ is independent of $c$. The same comparison,
with $c'$ replaced by the effective central charge $\tilde c$,
holds at fixed weight for positive products, positive
finite mixtures (with real, not necessarily integer, mixture
coefficients) and the uniformly dominated sources of
\suppref{pmix:dominated} (\suppref{int:main}).
Thus in the product case quantisation leaves all five
coefficients unchanged; for all these sources the real
and integer gaps agree to every power-law order, whether
or not a higher expansion exists.

The reason is the exponentially large number of available
states. Just below the real optimum a small reduction
$\eta$ in the gap makes room for a positive continuum
proportional to the Cardy density. The largest possible
coefficient of this reserve is
$(1+o(1))\,\eta\,c'^{-1/3}/(\ell_VL_*)$ uniformly for
$0<\eta\le1$, where
$L_*=\int_{a_1}^\infty\Ai(u)^2/(u-a_1)\,du$
(\suppref{int:reserve}).
Although the coefficient is small, the density is
exponentially large. This enables one to replace the
continuum by integer-weighted atoms and repair the changes
in the thermal moments exactly. We use a local repair
strategy related to Ref.~\cite{chang-liu-ma}, with a
self-contained band inversion. It also extends to prescribed
Hermite--Biehler levels (\suppref{int:hb-integer}).

For an integer-degeneracy thermal optimiser, the total raw
weight of each fixed Airy cluster is asymptotic to that of
the corresponding real optimum atom. In fact a window of
radius $e^{-\lambda c'}$ about that atom already contains
asymptotically the same mass as the full cluster, for any
fixed $0<\lambda<L(\xi_*)$ (where
$L(\xi_*)=\tfrac23\operatorname{arcsinh}(1)$) at the first node and
$0<\lambda<L(\xi_*)/2$ at the later nodes
(\suppref{int:main}, \suppref{dsl:hb-mass}). In other words,
the dominant multiplicity can be split into a multiplet
invisible at any power-law energy resolution. This does
not exclude additional levels of negligible relative
weight outside that narrow window.

At fixed charge the supremal integer gap is itself attained
whenever an integer-degeneracy crossing spectrum with
positive reduced gap exists. In thermal crossing the real
and integer optima coincide if and only if some real
optimiser has integer weights at every atom
(\suppref{int:obstr}). The corresponding criterion with spin
requires a locally finite integer-weighted real optimiser on
the chosen spin domain. Whether these equality criteria hold is open.

Resolving spin does not change the conclusion at the first
two orders. On the continuous-spin Liouville cone, the
cost of integer degeneracies relative to the real
continuous-spin optimum is at most $O(\log c')$;
on the integer-spin lattice it is $o(c'^{1/3})$ under the
same computer-assisted enclosures as the real lattice
bound. In both cases a reserve below the optimal gap
permits atomisation with exact repair of the chiral
crossing equations (\suppref{int:cont-spin},
\suppref{int:int-spin}). The integer optima are attained
for all sufficiently large $c$, above ineffective charge thresholds
whose ineffectiveness is inherited from the spinning bounds. These comparisons are
weaker than the thermal exponential comparison, so the
exponentially narrow concentration of raw cluster weights
is not asserted for the spinning optima.

\subsection{Open questions}

For thermal crossing, the next steps are to obtain explicit
finite-charge optimisers, understand their uniqueness and
decide when, if ever, the integer and real gaps coincide at
large charge.
The next coefficient at order $c'^{-1}$ is not yet determined:
the cubic coordinate term and further phase-matching effects
enter, and the present upper error also permits a logarithm
at that order. For mixtures it remains to establish an expansion
beyond the first two terms; the exact boundary minimum by
itself does not identify a finite-charge constant term.

On the spinning side, important open problems are to remove
the lattice enclosure inputs, determine sharper remainders
and establish whether the full lattice test infimum equals
the positive-measure optimum at finite $c$. The extension
from the Liouville cone to the closed unitarity cone uses
support comparison and covers generic-character measures and
the certified test class, not the full Fourier-odd class at
the chiral boundary. A bounded remainder for continuous spin and a sharper lattice
remainder would be steps towards deciding whether spin changes
the order-one term of the thermal gap, and whether degeneracy
integrality has a further effect once spin is resolved. Both continuous and integer spin
nevertheless retain the Airy--Gaussian limit at Airy-order
near-optimality (\ref{sd:spinmoment}), including the integral
full-modular spectra constructed under the lattice enclosures.
Whether spinning spectra can attain the scalar Clark or higher
prescribed-level boundaries, and quantitative rates for the
spin law, are also open. Ultimately the physical issue is
which additional CFT constraints can distinguish such
large-gap genus-one spectra from spectra of actual theories.

\section*{Use of AI}
All results, documents and scripts were generated by AI agents (Claude Opus and Sonnet 5.5, OpenAI's GPT 6.1 sol and Gemini 4 Argon/Carbon)
with human supervision and many cross-checks, including exact symbolic and high-precision numerical regression checks of the stated formulas.
I thank DeepMind and Anthropic for access to their scientist programs.

\section*{Acknowledgements}
I acknowledge support by UKRI grants ST/T000473/1 and ST/B001164/1.

\clearpage
\appendix
\small
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}

\noindent Appendix~\ref{fw:s11} proves the crossing sum rules used to
test positive spectra, and Appendix~\ref{app:recalled} recalls the Airy,
Clark and Hermite--Biehler quadratures and the turning-point results of
Paper~I~\cite{sign-uncertainty}. Appendix~\ref{app:fixed-weight} reduces the
five-term gap expansion to the finite-charge estimates in the
supplement~\cite{modular-supplement}. Appendices~\ref{ds:sec}--\ref{sr:sec}
prove attainment and describe the limiting tests and spectra.
Appendices~\ref{gt:sec} and~\ref{se:two-level} treat prescribed levels, and
Appendix~\ref{n1:sec} gives the character reductions for other chiral
algebras. Appendices~\ref{app:continuous-spin}--\ref{isl:sec} give the
spin-resolving results and specify the inputs to the integer-spin proof.
Each appendix names the supplement results it uses. Hypotheses that recur
are named once, where they are defined, and linked from every later use:
the fixed-weight setting \Hw\ in Appendix~\ref{n1:sec}, the attainment
hypothesis \Att\ in Appendix~\ref{rig:sec}, and the near-optimal gap
hypothesis \GapHyp\ in Appendix~\ref{sr:sec}.

\section{The crossing sum rule}\label{fw:s11}

The thermal crossing equation fixes the odd Laguerre moments of the spectrum.
Positive Mehler regularisation extends this identity from polynomial-Gaussian
tests to the Fourier-odd tests used in the paper. \ref{fw:abel} gives the argument for positive measures on a product of radial
blocks. \ref{fw:crossing} specialises it to the reduced crossing
equation at fixed weight $w$ and vacuum factor $Q$ (the setting \Hw\ of
Appendix~\ref{n1:sec}, which contains spinless Virasoro as $w=1$,
$Q=(1-q)^2$) and gives the sum rules \eqref{eq:crossing-inequality} and
\eqref{eq:crossing-equality} of Section~\ref{sec:setup}. It is stated for an
arbitrary positive measure obeying reduced crossing, so the counting measure of
an admissible spectrum and any crossing measure (Appendix~\ref{ds:sec}) are
instances. Its three parts serve different purposes: the one-sided inequality
(1) excludes gaps, the exact identity (2) lets tests of either sign recover
spectral weights, and complementary slackness (3) restricts the support of an
attaining measure to the zeros of the test. \ref{fw:FWC} uses
part (1) to show that a test which is nonnegative above $T$ and has positive
vacuum pairing excludes every spectrum with gap at least $T$.

\begin{result}[Mehler crossing sum rule]{Lemma}\label{fw:abel}
Write $x=(x_1,\ldots,x_m)\in\prod_j\R^{d_j}$ with each $d_j\ge1$, and let
$e_{\boldsymbol\beta}(x)=\exp(-\sum_j\beta_j|x_j|^2/2)$. The unitary Fourier
transform satisfies $\widehat e_{\boldsymbol\beta}=
(\prod_j\beta_j^{-d_j/2})e_{\boldsymbol\beta^{-1}}$.
Let $\nu$ and $\rho$ be positive Borel measures on $\R^D$, $D=\sum_jd_j$, both
integrating $e^{-\epsilon|x|^2}$ for every $\epsilon>0$. (All integrands below
are block-radial, so only the images of $\nu$ and $\rho$ in the block radii
matter; no radiality of the measures is assumed.) The thermal equalities
\begin{equation}\label{fw:thermal}
 \int(e_{\boldsymbol\beta}-\widehat e_{\boldsymbol\beta})\,d(\nu-\rho)=0
 \qquad(\beta_j>0)
\end{equation}
are equivalent to equality of all odd product Laguerre moments (odd total
index). For each bounded continuous block-radial $f\in L^2(dx)$ with
$\widehat f=-f$ (the Plancherel transform, which is the unitary Fourier transform
when also $f\in L^1$), let $A_rf(x)=\int K_r(x,y)f(y)\,dy$ be its Mehler mean,
with the Gaussian kernel \eqref{fw:mehler}. It multiplies the Hermite degree $k$
by $r^{k/2}$; equivalently, it multiplies the block-radial Laguerre function of
total index $n$ (Hermite degree $2n$) by $r^{n}$. Then
\begin{enumerate}
\item $\int A_rf\,d\nu=\int A_rf\,d\rho$ for $0<r<1$, with absolute convergence.
\item If $f$ is real, $f_-:=\max(-f,0)$ is compactly supported, and
$\int A_rf\,d\rho\to\int f\,d\rho$ with $f\in L^1(\rho)$, then
$\int |f|\,d\nu<\infty$ and $\int f\,d\nu\le\int f\,d\rho$.
\item If $|f(x)|\le C W(x)$ for a weight $W(x)=(1+|x|^2)^b e^{d|x|}$
integrable against both measures, then $\int f\,d\nu=\int f\,d\rho$.
\end{enumerate}
The same statements hold with $e_{\boldsymbol\beta}+\widehat e_{\boldsymbol\beta}$
in \eqref{fw:thermal} and even Laguerre moments and Fourier-even tests.
\end{result}

\begin{proof}
Put $w_j=d_j/2$ and $z_j=(\beta_j-1)/(\beta_j+1)$. The generating function
\begin{equation}
 \sum_{k\ge0}z^k L_k^{(w-1)}(u)e^{-u/2}
 =(1-z)^{-w}\exp\!\left(-\frac{1+z}{1-z}\frac u2\right)
\end{equation}
expresses $(e_{\boldsymbol\beta}-\widehat e_{\boldsymbol\beta})/
\prod_j(1-z_j)^{w_j}$ as twice the odd-total-index part of the product
series with $u_j=|x_j|^2$. On $|z|=\theta<1$, the coefficient of $z^k$
is bounded by $\theta^{-k}(1-\theta)^{-w}e^{-\epsilon_\theta u}$, where
$\epsilon_\theta=(1-\theta)/(2(1+\theta))$. Thus both measures integrate
the series termwise for $|z_j|<\theta$. Comparing coefficients gives the
moment equivalence, since $\theta$ can be arbitrarily close to $1$.

The Mehler kernel in dimension $D$ is
\begin{equation}\label{fw:mehler}
 K_r(x,y)=(\pi(1-r))^{-D/2}
 \exp\!\left[-\frac{(1+r)(|x|^2+|y|^2)-4\sqrt r\,x\cdot y}{2(1-r)}\right].
\end{equation}
Completing the square gives
\[
 A_re_{\boldsymbol\beta}=\kappa_{\boldsymbol\beta}e_{\boldsymbol\beta'},\qquad
 \beta'_j=\frac{1-r+\beta_j(1+r)}{1+r+\beta_j(1-r)},\qquad
 \kappa_{\boldsymbol\beta}=\prod_j\Bigl(\frac{2}{1+r+\beta_j(1-r)}\Bigr)^{d_j/2}.
\]
With $z_j=(\beta_j-1)/(\beta_j+1)$ and $z'_j=(\beta'_j-1)/(\beta'_j+1)$,
direct algebra gives $z'_j=rz_j$ and
$\kappa_{\boldsymbol\beta}\prod_j(1-z_j)^{-w_j}=\prod_j(1-rz_j)^{-w_j}$.
For $|z_j|<1$ the product Laguerre generating series converges in $L^2(dx)$;
applying the unitary Fourier transform ($z_j\mapsto-z_j$) and the
$L^2$-bounded operator $A_r$ ($z_j\mapsto rz_j$) termwise shows that each
product radial Laguerre function of index $(k_j)$ has Fourier eigenvalue
$(-1)^{\sum_jk_j}$ and $A_r$-eigenvalue $r^{\sum_jk_j}$.

For (1), the Gaussian integral
$\|K_r(x,\cdot)\|_2=(\pi(1-r^2))^{-D/4}e^{-\epsilon_r|x|^2}$,
where $\epsilon_r=(1-r)/(2(1+r))$, gives
\[
 \left|\int A_r h\,d(\nu-\rho)\right|
 \le C_r\|h\|_2\int e^{-\epsilon_r|x|^2}\,d(\nu+\rho).
\]
Thus the pairing is continuous on $L^2(dx)$, and each integral is absolutely
convergent. The normalized product radial Laguerre functions form an
orthonormal basis of the block-radial $L^2$ space, and those of odd total
index form an orthonormal basis of its Fourier-odd subspace. On each of
these basis functions the pairing vanishes by the odd moment identities
above and the eigenvalue $r^{\sum_jk_j}$. Continuity proves (1).

For (2) and (3), the mass of $K_r(x,\cdot)$ is bounded and tends to one at each $x$. For $r\ge1/2$, the kernel
is bounded by $C(1-r)^{-D/2}\exp(-c|x-y|^2/(1-r))$. It follows that
$A_rf\to f$ pointwise and that $A_rf_-$, with $f_-$ supported in a fixed
ball, is dominated outside a larger ball by a decaying Gaussian,
uniformly for $r\ge1/2$. Thus $\int A_rf_-\,d\nu\to\int f_-\,d\nu$.
Apply Fatou to $A_rf_+=A_rf+A_rf_-$ and use (1) to get (2).
Finally $W(y)/W(x)\le C(1+|y-x|)^{2|b|}e^{|d||y-x|}$, so the same
Gaussian bound gives $A_rW\le C'W$. Dominated convergence proves (3).
With the plus sign in \eqref{fw:thermal}, the generating series selects
the even indices instead; the Mehler and convergence arguments are unchanged.
\end{proof}

\begin{result}[crossing sum rule at fixed weight]{Lemma}\label{fw:crossing}
Fix a weight $w>0$ with $2w\in\mathbb Z$ and $a>0$, and let $\rho(t)=2\pi V(t)$ be a positive continuous reference density on $(0,\infty)$ whose Cartesian lift $\varrho(x)\propto V(|x|^2/(4\pi))/|x|^{2(w-1)}$ on $\R^{2w}$ is continuous at $0$ and satisfies $\varrho(x)\le CW(x)$ on $\R^{2w}$ and $\varrho(x)\ge cW(x)$ for large $|x|$, where $W(x)=(1+|x|^2)^{-(w-1)/2-1/4}e^{2\sqrt{\pi a}|x|}$, and whose Laplace transform obeys $\int_0^\infty e^{-2\pi\beta t}\rho(t)\,dt=\beta^{-w}v(1/\beta)$ ($\beta>0$) for a source $v(\beta)>0$ with $v(1/\beta)\le C_ve^{2\pi a/\beta}$ on $(0,1]$. (This holds in particular for every $(w,Q)$ in setting \Hw\ with $a\ge\sum\mu_l$ and $a>0$ by \ref{n1:L4}, and for every rebased positive finite mixture in setting $(H_{w,\mathrm{mix}})$ with $a'=a-r_{\min}>0$ and $a'\ge S'_{\max}$ by \suppref{pmix:weight}.) Let $\overline{\mathcal A}_w(V)$ be the class of real continuous functions $g$ on $[0,\infty)$ with $\int_0^\infty|g|t^{w-1}dt<\infty$, $\int_0^\infty|g|V\,dt<\infty$, and $\mathcal H_wg=-g$, where $(\mathcal H_wg)(t):=2\pi\int_0^\infty(s/t)^{(w-1)/2}J_{w-1}(4\pi\sqrt{st})\,g(s)\,ds$ is the Hankel transform of order $w-1$ (the Fourier transform of the radial lift to $\R^{2w}$; Appendix~\ref{n1:sec}), and put $g_{\mathrm{vac}}:=-\int_0^\infty g\rho\,dt$. Let $\nu$ be a positive Radon measure on $[0,\infty)$ with finite Laplace transform at every positive argument and obeying $\int_0^\infty\Xi_\beta\,d(\nu-\rho\,dt)=0$ for all $\beta>0$, where
$\Xi_\beta(t)=e^{-2\pi\beta t}-\beta^{-w}e^{-2\pi t/\beta}$ is the weight-$w$ form of
\eqref{eq:thermal-measure}. For any $g\in\overline{\mathcal A}_w(V)$:
\begin{enumerate}
\item If $g\ge0$ on a terminal interval, then $\int|g|\,d\nu<\infty$ and
$\int g\,d\nu\le-g_{\rm vac}$. If also $g\ge0$ on $\operatorname{supp}\nu$,
then $0\le\int g\,d\nu$.
\item If $|g(t)|\le C(1+t)^{-q}e^{-4\pi\sqrt{at}}$ for some $q>(w+1)/2$,
then $\int|g|\,d\nu<\infty$ and $\int g\,d\nu=-g_{\rm vac}$.
\item (Complementary slackness.) If $g\ge0$ on a terminal interval and on $\operatorname{supp}\nu$ (in particular if $\operatorname{supp}\nu\subset[\tau,\infty)$ and $g\ge0$ on $[\tau,\infty)$) and $g_{\rm vac}\ge0$, then
$g_{\rm vac}=0$ and $g=0$ $\nu$-almost everywhere.
\end{enumerate}
\end{result}
\begin{proof}
Lift $g$ to the radial test $f(x)=g(|x|^2/(4\pi))$ on $\R^{2w}$. The test
class ($\int|g|t^{w-1}dt<\infty$, the $L^1$ condition for the radial lift) gives
$f\in L^1(dx)$ and $\hat f=-f$, so $f$ is bounded and in $L^2(dx)$. Put $d\rho=\rho(t)\,dt$; the thermal hypothesis gives \eqref{fw:thermal} and $\int f\,d\rho=-g_{\rm vac}$. By the two-sided comparison of $\varrho$ with $W$ and $\int|f|\varrho\,dx<\infty$ we have $\int|f|W\,dx<\infty$. For any continuous density bounded by $CW$, the Gaussian kernel bound of \ref{fw:abel} forces the tail outside any fixed ball $|y-x|<\delta$ to vanish as $r\uparrow1$, giving pointwise convergence $A_r\varrho\to\varrho$; kernel symmetry and $A_rW\le CW$ therefore give $\int A_rf\,d\rho\to\int f\,d\rho$. This gives (1) by \ref{fw:abel}(2).

For (3), (1) gives $0\le\int g\,d\nu\le-g_{\rm vac}\le0$, so $\int g\,d\nu=0$ with $g\ge0$ on $\operatorname{supp}\nu$, and $g_{\rm vac}=0$.

For (2), writing $N(R)=\nu([0,R])$, crossing and positivity of $v$ give
$\widehat Z(\beta)=\beta^{-w}(v(1/\beta)+\int e^{-2\pi t/\beta}d\nu)\le C\beta^{-w}e^{2\pi a/\beta}$ for $\beta\le1$.
Use $N(R)e^{-2\pi\beta R}\le\widehat Z(\beta)$ with $\beta=\sqrt{a/R}$
for large $R$ to obtain
\begin{equation}\label{fw:counting}
 N(R)\le C(1+\sqrt R)^w e^{4\pi\sqrt{aR}}.
\end{equation}
The weight in (2) is integrable against $\nu$ by summing in unit shells
in $\sqrt t$, since $w-2q<-1$. It is also integrable against $\rho$ by
$\varrho\le CW$. \ref{fw:abel}(3) now gives equality.
\end{proof}

\begin{result}[certification at fixed weight]{Theorem}\label{fw:FWC}
Let $(w,Q)$ satisfy \Hw, with $\tilde c\ge12\sum\mu_l$ and $\tilde c>0$
(so $a>0$). An admissible
spectrum is a locally finite family $(t_n,d_n)$ with $d_n>0$, $t_n>-a$
and finite $\widehat Z(\beta)$ satisfying reduced crossing for every
$\beta>0$. If $g\in\overline{\mathcal A}_w$ is feasible at $T>0$
($g\ge0$ on $[T,\infty)$ and $g_{\rm vac}>0$), every admissible spectrum
has a primary with $t_n<T$. With the tests of {Theorem\nobreakspace  {}S8.1}, this gives
$\Delta<\tilde c/\Lambda_V+\Aopt\tilde c^{1/3}+c_0^*(w,Q)+c_1^{\mathrm{Langer}}\tilde c^{-1/3}+d_2^*(w,Q)\tilde c^{-2/3}+C_+\tilde c^{-1}\log\tilde c$ for at least one
primary when $\tilde c$ is sufficiently large; at lower precision, {Corollary\nobreakspace  {}S8.2} gives $\Delta<\tilde c/\Lambda_V+\Aopt\tilde c^{1/3}+O_{w,Q}(1)$ for some primary.
\end{result}
\begin{proof}
Suppose all $t_n\ge T$. Then $T>0$ puts the support of the counting measure
$\nu=\sum_nd_n\delta_{t_n}$ in $[T,\infty)\subset[0,\infty)$, as
\ref{fw:crossing} requires. Its Laplace transform is finite for every $\beta>0$,
and $\nu$ obeys reduced crossing, so $\nu$ satisfies \ref{fw:crossing}(1), which
contradicts $g_{\rm vac}>0$. Apply this to the tests of
{Theorem\nobreakspace  {}S8.1} for the stated bound (enlarging the
upper error constant if needed to take a feasible threshold strictly
above the infimum).
\end{proof}

\section{Results recalled from Paper~I}\label{app:airy}\label{teb:sec}\label{app:recalled}

The proofs of this paper use the Airy quadrature identities, the Clark and Hermite--Biehler quadratures, the finite-disc bound and the two-edge Mellin
bootstrap of Paper~I~\cite{sign-uncertainty}. Paper~I proves them once, in its Airy--Poisson, Clark and two-edge appendices.
They are recalled here without proof, in the form in which they are used, under the same names and labels as in Paper~I
(each statement carries the Paper~I reference). Every other result cited from Paper~I is cited where it is used.

\providecommand{\vep}{\varepsilon}
\providecommand{\Rp}{\mathrm{Re}\,}
\providecommand{\Ipp}{\mathrm{Im}\,}
\providecommand{\Rm}{\mathrm{Re}}
\providecommand{\gG}{\mathcal{G}}
\providecommand{\tf}{\tfrac}
\providecommand{\tpa}{\tilde\psi_\alpha}
\providecommand{\pa}{\psi_\alpha}
\providecommand{\HHb}{\overline{\mathbb{H}}}
\providecommand{\HH}{\mathbb{H}}
\providecommand{\PW}{\mathrm{PW}}
\providecommand{\al}{\alpha}
\providecommand{\oo}{\infty}
\newcommand{\pone}[2]{\ref*{P1-#1}}
\newcommand{\Pone}[2]{\emph{Paper~I, \ref*{P1-#1}.}}

\subsection*{Airy quadrature}

Let $a_1>a_2>\cdots$ be the zeros of $\Ai$ (real, negative, simple) and $e(u):=\exp(-\tfrac43\operatorname{Re}u^{3/2})$ (principal
power; $e=1$ on the band $u<0$). For $N\in\R$, $\gG_N$ is the set of real entire $f\in L^1(\R)$ with $|f(u)|\le C(1+|u|)^Ne(u)$ on
$\C$, and $\gG:=\bigcup_N\gG_N$. Put $I_r(f):=\int_{-r}^rf$, $P_r(f):=\sum_{|a_n|<r}f(a_n)/\Ai'(a_n)^2$ and $\|f\|_b:=\int_{-\infty}^0|f|$.
A radius $r$ is \emph{good} if $\Ai\ne0$ on $|u|=r$ and $|\Ai(u)|\ge c(1+|u|)^{-1/4}e(u)^{1/2}$ there; there is an absolute $c>0$ such
that every interval $[R,R+1]$, $R\ge R_0$, contains a good radius (\ref*{P1-ap:E2}); more precisely every $r\ge R_0$ with $|\sin(\frac23r^{3/2}+\frac\pi4)|\ge1/\sqrt2$ is good. Two elementary facts are used throughout: (E1) $|\Ai(x)|\le C(1+|x|)^{-1/4}\exp(-\tfrac23\operatorname{Re}x^{3/2})$ for $x\in\C$, and (E3) $e(u+\tau)\le e(u)\exp(-2\tau\operatorname{Re}\sqrt u)$ for $\tau\ge0$ (\ref*{P1-ap:E1}, \ref*{P1-ap:E3}).

\begin{result}[exact defect formula]{Theorem}\label{ap:thmD}\label{thm:airy-defect}
Let $r$ be a radius with no zero of $\Ai$ on $|u|=r$ and $f$ holomorphic on a neighbourhood of $|u|\le r$. Then $P_r(f)=I_r(f)+\frac i2(A_++A_-)$, where $A_\pm=\int fR_\pm\,du$ over the upper ($r\to-r$) and lower ($-r\to r$) semicircles, respectively, and $R_\pm=(\Bi\mp i\Ai)/\Ai$. If $r$ is good, $|R_\pm|\le C_0/e$ on the respective closed upper/lower semicircles ($C_0$ absolute). Hence for a good radius
$|P_r(f)-I_r(f)|\le\tfrac{C_0}{2}\oint_{|u|=r}|f|\,e^{-1}\,|du|$. \emph{Paper~I, \ref*{P1-ap:thmD}.}
\end{result}

\begin{result}[the case $N<-1$]{Corollary}\label{ap:corD1}
For every $N<-1$ and $f\in\gG_N$, $\int_\R f=\sum_nf(a_n)/\Ai'(a_n)^2$, absolutely convergent. \emph{Paper~I, \ref*{P1-ap:corD1}.}
\end{result}

\begin{result}[Hardy space]{Lemma}\label{ap:lemH}
Let $G$ be analytic in $\HH$, continuous on $\HHb$, $|G(z)|\le C(1+|z|)^M$, and $g:=G|_\R\in L^1(\R)$. Then for all $y>0$,
$\int_\R|G(x+iy)|\,dx\le\|g\|_1$, $|G(x+iy)|\le\|g\|_1/(\pi y)$, and $\int_\R g=0$. \emph{Paper~I, \ref*{P1-ap:lemH}.}
\end{result}

\begin{result}[arc bound]{Lemma}\label{ap:lemFR}
Under the hypotheses of \ref{ap:lemH}, the semicircle $S_a=\{|z|=a\}\cap\HHb$ satisfies $\int_{S_a}|G|\,|dz|\le\tfrac12\|g\|_1$ for every
$a>0$, and $\int_{S_a}|G|\,|dz|\to0$ as $a\to\infty$. \emph{Paper~I, \ref*{P1-ap:lemFR}.}
\end{result}

\begin{result}[from Hardy control to the Airy class]{Lemma}\label{ap:lemHp}
Let $s\ge0$, $f$ real entire, $G(z)=zf(-z^2)\exp\bigl(i(\tfrac43z^3+2sz)\bigr)$ and $\sup_{y>0}\int_\R|G(x+iy)|\,dx\le B$. Then
$|f(u+s)|\le C_sB(1+|u|)^{1/2}e(u)$ on $\C$; in particular, if $f\in L^1(\R)$ then $f(\cdot+s)\in\gG_{1/2}$. \emph{Paper~I, \ref*{P1-ap:lemHp}.}
\end{result}

\begin{result}[quadrature on the Airy class]{Theorem}\label{ap:thmQ}\label{thm:airy-quadrature}
Let $N\in\R$ and $f\in\gG_N$. Then:
\begin{enumerate}
\item \emph{(arc)} $\oint_{|u|=\rho}(|f|/e)\,|du|\le\|f\|_b$ for every $\rho>0$, and $\to0$ as $\rho\to\infty$; hence $|P_r(f)-I_r(f)|\le\tfrac{C_0}2\|f\|_b$ at every good radius, and $\to0$ along good radii $r\to\infty$;
\item \emph{(pointwise bound)} $|f|/e\le\|f\|_b/(4\pi|u|^{1/2}\operatorname{Re}\sqrt u)$ on $\C\setminus(-\infty,0]$, and $|f|/e\le C_1\|f\|_b|u|^{1/2}$ for $|u|\ge1$; in particular $\gG=\gG_{1/2}$;
\item \emph{(sampling inequality)} $\sum_n|f(a_n)|/\Ai'(a_n)^2\le C_{PP}\|f\|_b$;
\item \emph{(quadrature)} $\int_\R f=\sum_nf(a_n)/\Ai'(a_n)^2$, absolutely convergent.
\end{enumerate}
\emph{Paper~I, \ref*{P1-ap:thmQ}.}
\end{result}

\begin{result}[sign uncertainty at the first node]{Theorem}\label{lam:thmB}\label{ap:thmB}\label{thm:airy-threshold}
Let $f\in\gG$, $f\not\equiv0$, with $f\ge0$ on $(-\infty,u_1]$ and $\int_\R f\le0$. Then $u_1\le a_1$. At $u_1=a_1$ the feasible functions are exactly
$f=c\,\Ai(u)^2/(u-a_1)$ with $c<0$. The sign hypothesis is used only near the nodes $a_n<u_1$ (and on a left neighbourhood of $a_1$ if $u_1=a_1$). \emph{Paper~I, \ref*{P1-lam:thmB}.}
\end{result}

\begin{result}[orthogonal sampling]{Lemma}\label{lam:Q2}
Let $\mathrm{PW}:=\{\int_0^\infty\varphi(t)\Ai(u+t)\,dt:\ \varphi\in L^2(0,\infty)\}$ with the $L^2(\R)$ norm. It is a reproducing-kernel space of entire functions with kernel $K(x,y)=(\Ai(x)\Ai'(y)-\Ai'(x)\Ai(y))/(x-y)$, so $|f(u)|^2\le\|f\|^2K(u,\bar u)\le C(1+|u|)^{1/2}e(u)$; and $\{K(\cdot,a_n)/|\Ai'(a_n)|\}=\{\pm\Ai/(u-a_n)\}$ is an orthonormal basis of $\mathrm{PW}$. \emph{Paper~I, \ref*{P1-lam:Q2}.}
\end{result}

\begin{result}[the Airy product space]{Theorem}\label{thm:airy-product}
Every real $F\in\gG$ is a finite sum $\sum_jf_jg_j$ of products of real functions $f_j,g_j\in\mathrm{PW}$ (and, conversely, such sums lie in $\gG$). \emph{Paper~I, \ref*{P1-thm:airy-product}.}
\end{result}

\subsection*{Clark and Hermite--Biehler quadrature}

For $\alpha\in(-\pi/2,\pi/2]$ let $\pa:=\cos\alpha\,\Ai-\sin\alpha\,\Ai'$, $\tpa:=\cos\alpha\,\Bi-\sin\alpha\,\Bi'$, with zeros $z_1(\alpha)>z_2(\alpha)>\cdots$
(real, simple; $z_n(0)=a_n$, and for $\alpha\ne0$ one zero in each $(a_n,a_{n-1})$, $n\ge1$, $a_0:=+\infty$, so that $z_1(\alpha)>a_1$), and
$K(u,u):=\Ai'(u)^2-u\Ai(u)^2$.

\begin{result}[good circles for $\psi_\alpha$]{Lemma}\label{gt:1.0}
Let $\mathcal K\subset(-\pi/2,\pi/2]\setminus\{0\}$ be compact. There are $c,C,R_{\mathcal K}$ such that every $[R,R+1]$, $R\ge R_{\mathcal K}$,
contains a radius $r$ (the same for all $\alpha\in\mathcal K$) with $\pa\ne0$ on $|u|=r$, $|\pa|\ge c(1+|u|)^{1/4}e(u)^{1/2}$ there, and
$|(\tpa\mp i\pa)/\pa|\le C/e(u)$ on the closed upper/lower half of that circle. \emph{Paper~I, \ref*{P1-gt:1.0}.}
\end{result}

\begin{result}[good circles, arc ratio and weights for $N=P\Ai+Q\Ai'$]{Lemma}\label{gt:1.0p}\label{lem:hb-good-circles}
Let $P,Q$ be real polynomials, not both zero, $p=\deg P$, $q=\deg Q$ (with $\deg 0=-\infty$), $N:=P\Ai+Q\Ai'$, $M:=P\Bi+Q\Bi'$, $D:=P(P+Q')-Q(P'+uQ)$,
$\kappa:=p-\frac14$ if $p>q$ and $\kappa:=q+\frac14$ if $p\le q$. There are $c,C,R_0>0$ such that: (1) every $[R,R+1]$, $R\ge R_0$, contains
a \emph{good radius of $N$}: $N\ne0$ and $|N|\ge c\,r^\kappa e^{1/2}$ on $|u|=r$; every $r\ge R_0$ with $\operatorname{dist}(\tfrac23r^{3/2}-\tfrac\pi4,\mathcal L)\le\tfrac\pi4$ is good, where $\mathcal L=\pi\mathbb Z$ if $p>q$ and $\mathcal L=\tfrac\pi2+\pi\mathbb Z$ if $p\le q$; (2) on a good circle $|M/N\mp i|\le C/e$ on the closed
upper/lower half; (3) outside a bounded set the zeros of $N$ are real and simple, consecutive zeros $t\to-\infty$ are separated by $\asymp|t|^{-1/2}$,
and $D(t)/N'(t)^2\asymp|t|^{-1/2}$ there. The case $(P,Q)=(1,0)$ is \ref*{P1-ap:E2}. \emph{Paper~I, \ref*{P1-gt:1.0p}.}
\end{result}

\begin{result}[finite-Blaschke Airy quadrature]{Lemma}\label{gt:1.0pp}\label{lem:hb-quadrature}
Let $P,Q$ be real polynomials, not both zero, with $Q+iP$ Hermite--Biehler (a nonzero constant, or all roots in the open lower half-plane),
and $N,M,D$ as in \ref{gt:1.0p}. Then (1) every zero of $N$ is real and simple, and $D(t)>0$, $w_n^*:=N'(t_n)^2/D(t_n)>0$ at the ordered zeros $t_1>t_2>\cdots$;
(2) for $H$ holomorphic near $|u|\le R$ and $R$ a good radius of $N$, with $P_{N,R}(H):=\sum_{|t_n|<R}H(t_n)/w_n^*$,
$|P_{N,R}(H)-I_R(H)|\le C_N\oint_{|u|=R}|H|\,e^{-1}\,|du|$; (3) for every $f\in\gG$, $\int_\R f=\sum_nf(t_n)/w_n^*$, absolutely convergent. \emph{Paper~I, \ref*{P1-gt:1.0pp}.}
\end{result}

\begin{result}[Clark--Airy summation]{Theorem}\label{gt:1.1}\label{cor:clark-quadrature}
For every $\alpha\in(-\pi/2,\pi/2]$ and $f\in\gG$, $\int_\R f=\sum_nf(z_n(\alpha))/K(z_n(\alpha),z_n(\alpha))$, absolutely convergent. \emph{Paper~I, \ref*{P1-gt:1.1}.}
\end{result}

\begin{result}[equality for polynomial Hermite--Biehler data]{Lemma}\label{lem:hb-uniqueness}
With $P,Q$ as in \ref{gt:1.0pp}, put $m=\max(2\deg P+1,2\deg Q+2)$ and $G_N(u):=N(u)^2/\prod_{j=1}^m(t_j-u)\in\gG$; then $\int G_N=0$,
$G_N\ge0$ on $(-\infty,t_m]$, and $t_m\le a_1$. If $H\in\gG$ has $\int H\ge0$, $H(t_j)\le0$ for $j<m$ and $H\le0$ on $(-\infty,t_m]$, then $H=-bG_N$ with $b\ge0$;
for $H\ne0$, $b=\|H\|_1/\|G_N\|_1$ and $H'(t_j)\ne0$ for $j\le m$. For $m=2$, $\|G_N\|_1=2\int_{t_2}^{t_1}(-G_N)$. \emph{Paper~I, \ref*{P1-lem:hb-uniqueness}.}
\end{result}

\begin{result}[two-node sign uncertainty on $\gG$]{Theorem}\label{gt:1.2}\label{thm:clark-threshold}
Let $u_1>a_1$, $\alpha=\alpha(u_1)\ne0$ the angle with $z_1(\alpha)=u_1$ and $z_2:=z_2(\alpha)\in(a_2,a_1)$. If $f\in\gG\setminus0$, $\int f\le0$, $f(u_1)\ge0$ and $f\ge0$ on
$(-\infty,u_2]$, then $u_2\le z_2$. At $u_2=z_2$ the feasible functions are exactly $f=c\,g_\alpha$, $c>0$, $g_\alpha:=\psi_\alpha^2/((u-z_1)(u-z_2))$, $z_1=u_1$; $\int g_\alpha=0$ and $g_\alpha$ is $\ge0$ on $(-\infty,z_2]$, $<0$ on $(z_2,z_1)$, $>0$ on $(z_1,\infty)$. \emph{Paper~I, \ref*{P1-gt:1.2}.}
\end{result}

\begin{result}[finite-disc bound at a fixed Hermite--Biehler level]{Lemma}\label{ft:riesz}
Let $P,Q$, $N$, $m:=\max(2\deg P+1,2\deg Q+2)$ and $t_1>t_2>\cdots$ be as in \ref{lem:hb-uniqueness}, with weights $\omega_n:=1/w_n^*$. Let $p$ be holomorphic on $|u|\le\Wwin^2$, real on the diameter, with
\begin{equation}\label{ft:riesz-env}
 |p(u)|\le Ce(u)e^{\upsilon\operatorname{Re}\sqrt u}(1+|u|)^B(\operatorname{Re}\sqrt u)^{-q}\qquad(u\notin(-\infty,0]),
\end{equation}
where $0\le\upsilon\le1$, $B\in\R$ and $q\ge0$. Suppose $0<x\le\frac12$, $p\ge-r$ on the part $[-\Wwin^2,t_m+x]$ of the diameter, and, at each prescribed site $j<m$, $p(v_j)\ge-r$ with $|v_j-t_j|\le d\le\frac12$ and $|p'|\le M$ on $[t_j-1,t_j+1]$. Let $s>0$ and $\theta\in(0,\frac12]$ satisfy $2M\theta\sum_{j<m}\omega_j\le s\omega_m/4$, and suppose $p(t_m+\theta x)\ge sx-r$. For a good radius $R\in[\Wwin^2/2,\Wwin^2/2+2]$ of $N$ (\ref{gt:1.0p}) assume $\int_{-R+\theta x}^{R+\theta x}p\le\eta$, with $r,\eta\ge0$. Then for large $\Wwin$
\begin{equation}\label{ft:riesz-gap}
 x\le C'\Bigl(d+\upsilon+\frac{\log\Wwin}{\Wwin}+\eta+\Wwin^2r\Bigr),
\end{equation}
with $C'$ depending only on the node data and on $C,B,q,M,s,\theta$. For $m=1$ ($N=\Ai$, $t_1=a_1$) take $d=0$ and $\theta=\frac12$. The proof applies the good-circle quadrature of \ref{gt:1.0pp} to the Riesz-weighted test $(1+u/R)^{k+1}p(u+\theta x)$, $k=\lceil\log\Wwin\rceil$. \emph{Paper~I, \ref*{P1-ft:riesz}.}
\end{result}

\subsection*{Dual measures: window pairing and weight recovery}

The two lemmas below are pure statements on positive measures and the Airy class (any real entire $N$ with simple zeros, any Hermite--Biehler level).
They are the rigidity engine of Appendix~\ref{sr:sec} and of the Clark and Hermite--Biehler transfers; they are used here with equality in the
pairing hypothesis. Their proofs are in Paper~I.

\begin{result}[window pairing]{Lemma}\label{sr:window-pairing}
Let $\mu_j$ be positive Radon measures on $\R$ with supports uniformly bounded above, such that whenever $j_k\to\infty$ and $x_k\in\operatorname{supp}\mu_{j_k}$ with $x_k\to x\in\mathbb R$, one has $x\in S$, for a fixed closed set $S$.
For each of a family of designs let the real continuous functions $U_j\in L^1(\R)$ converge locally uniformly to $W\in L^1(\R)$, with $U_j\ge0$ on $(-\infty,b]$ for a fixed $b$
depending on the design and all large $j$, and
\begin{equation}
 \limsup_j\left(\int U_j\,d\mu_j-\int U_j\,du\right)\le0,\qquad
 \limsup_j\int U_j\,du\le\int W\,du .
\end{equation}
If one such $W$ is strictly positive on $S$, the measures $\mu_j$ are locally bounded, and every vague limit $\mu$ is carried by $S$ and satisfies, for every design,
\begin{equation}\label{sr:eI}
 \int W\,d\mu\le\int W\,du .
\end{equation}
If equality holds in \eqref{sr:eI} for a design, then along the subsequence converging vaguely to $\mu$ both scalar pairings converge to $\int W\,du=\int W\,d\mu$. Along that subsequence the positive pairing mass does not escape: $\lim_{R\to\infty}\limsup_j\int_{u<-R}U_j\,d\mu_j=0$. \emph{Paper~I, \ref*{P1-ft:WP}.}
\end{result}

\begin{result}[weight recovery]{Lemma}\label{sr:WR}
Let $N$ be a real entire function whose real zeros are exactly $z_1>z_2>\cdots$ (finitely or infinitely many, all simple). Let $m\ge1$ with $z_m<0$ and put
\[
 G(u):=\frac{(-1)^mN(u)^2}{\prod_{i=1}^m(u-z_i)},\qquad S:=\{z_1,\dots,z_{m-1}\}\cup(-\infty,z_m].
\]
Then $G$ has simple zeros at $z_i$ $(i\le m)$ and double zeros at $z_k$ $(k>m)$, and $G>0$ on $(-\infty,z_m)$ off the nodes, so $G'(z_m)<0$ and $H_k:=G/(u-z_k)^2$ has $H_k(z_k)>0$ for $k>m$.
Let $\omega_j>0$ and let $\mathcal R$ consist of $R=1$ and of
\begin{itemize}
\item[(i)] $R=(u-p)/(u-z_i)$ for $1\le i\le m$ and $0<|p-z_i|<\delta$ ($\delta>0$ small; $p<0$ if $i=m$);
\item[(ii)] $R=\dfrac{(u-b)^2}{(u-z_k)^2}\,\dfrac{u-q}{u-z_m}$ for $k>m$, $b<0$ with $b\ne z_k$, and $q<0$ with $q\ne z_m$, $q\ne z_k$ and $q<z_{m-1}$ if $m\ge2$ ($q$ may lie on either side of $z_k$).
\end{itemize}
Suppose $RG\in L^1(\R)$ and $\int RG\,du=\sum_j\omega_j(RG)(z_j)$ for $R\in\mathcal R$, and let $\mu$ be a positive Radon measure carried by $S$ with $\int RG\,d\mu\le\int RG\,du$ for $R\in\mathcal R$. Then $\mu=\sum_j\omega_j\delta_{z_j}$.
For $N=P\Ai+Q\Ai'$ as in \ref{gt:1.0pp} with terminal index $m$ and zeros $z_j=t_j$, one has $G=G_N$ of \ref{lem:hb-uniqueness}, $RG\in\gG$ for every $R\in\mathcal R$, and the quadrature hypothesis holds with $\omega_j=1/w_j^*$. \emph{Paper~I, \ref*{P1-ft:WR}.}
\end{result}

\subsection*{The two-edge bootstrap}

The setting is that of a rescaled test density $\widetilde\Psi$ on the Langer disc $|\tilde u|\le \Wwin_c^2:=2b^2c^{2/3}$, holomorphic there and real on $\R$, with
threshold $\tilde u_T=u_*+\tilde x$, $\tilde x>0$ (a \emph{violator}). A \emph{level datum} is either one level ($\alpha=0$: $\psi_0=\Ai$, $z_n=a_n$, $w_n^*=\Ai'(a_n)^2$, $u_*=a_1$,
$\delta_*=a_1-a_2$, $G_0=f_*/(2L_*)$, $f_*=\Ai^2/(a_1-u)$, $L_*=\frac12\|f_*\|_1$) or two levels ($\alpha\ne0$: $z_n=z_n(\alpha)$, $w_n^*=K(z_n,z_n)$, lobe node $u_1=z_1(\alpha)$, $u_*=z_2(\alpha)$,
$\delta_*=z_2-z_3$, $G_\alpha=g_\alpha/\|g_\alpha\|_1$). The remaining hypotheses are as follows, for fixed $b,C_0,\kappa>0$ and $D_1\ge0$.

\begin{enumerate}
\tagitem{teb:Q1}{(Q1)} \emph{(Envelope.)} On $|u|\le \Wwin_c^2$, $u\notin(-\infty,0]$, either (I) $|\widetilde\Psi|\le C_0e(u)(\operatorname{Re}\sqrt u)^{-1/2}$; or (II) $|\widetilde\Psi|\le C_0e(u)e^{\upsilon_c\operatorname{Re}\sqrt u}|u|^{-1/2}(\operatorname{Re}\sqrt u)^{-1}$ with $0\le\upsilon_c\le C_0c^{-1/3}\log c$.
\tagitem{teb:Q2}{(Q2)} \emph{(Transport and mass.)} $\widetilde\Psi\ge-r_\infty$ on $[-\Wwin_c^2,\tilde u_T]$ with $0\le r_\infty\le C_0c^{1/3}e^{-\kappa c}$; $\int_{-\Wwin_c^2}^{\Wwin_c^2}|\widetilde\Psi|\le1+\eta_{\rm tr}$, $\int_{\tilde u_T}^{\Wwin_c^2}\widetilde\Psi_-\ge\frac12-\eta_{\rm tr}$, $\int_{-R'}^{\Wwin_c^2}\widetilde\Psi\le\eta_{\rm tr}$ whenever $0\le R'\le\Wwin_c^2$ and $-R'<\tilde u_T$, with $0\le\eta_{\rm tr}\le C_0ce^{-\kappa c}$; and, if $\alpha\ne0$, a point $\tilde u_{1,c}$ with $|\tilde u_{1,c}-u_1|\le D_1c^{-1/3}$ and $\widetilde\Psi(\tilde u_{1,c})\ge-r_\infty$.
\end{enumerate}

\begin{result}[quantitative Airy/Clark $C^1$ stability]{Proposition}\label{teb:quant_c1}\label{prop:airy-local-stability}
Assume \ref{teb:Q1}--\ref{teb:Q2} and a violator threshold $\tilde u_T>u_*$. Then, with constants effective in $(b,C_0,\kappa,D_1,\alpha)$ and no compactness in $c$: (1) for every $\varepsilon>0$ and $R_1\ge1$ there is $c_1(\varepsilon,R_1)$ with
$\|\widetilde\Psi-G_\alpha\|_{C^1(\bar D(0,R_1))}\le\varepsilon$ for $c\ge c_1$ (with rate $O_{R_1}(c^{-1/18}(\log c)^{1/6})$); (2) there are $\eta_0\in(0,\min(\delta_*,\frac12)]$, $C_{\log}$, $c_1'$ such that every violator with $c\ge c_1'$ has
$\tilde x\le C_{\log}c^{-1/3}\log c\le\eta_0$, $|\widetilde\Psi'|\le C_1$ on $[u_*-1,u_*+1]$, $\widetilde\Psi(u_*+\tilde x/2)\ge\kappa_*\tilde x-r_\infty$ with $\kappa_*:=|G_\alpha'(u_*)|/4$ and $C_1:=1+\sup_{[u_*-1,u_*+1]}|G_\alpha'|$, and, if $\alpha\ne0$,
$\widetilde\Psi'\ge\lambda_\alpha:=G_\alpha'(u_1)/2>0$ on $[u_1-\eta_0,u_1+\eta_0]$. \emph{Paper~I, \ref*{P1-teb:quant_c1}.}
\end{result}

\begin{result}[near-threshold tests at one level]{Remark}\label{teb:quant_c1_near}
Let $\alpha=0$ and let $\widetilde\Psi$ be holomorphic and real as above and satisfy \ref{teb:Q1}--\ref{teb:Q2} except that the threshold is only required to satisfy $\tilde u_T\ge a_1-K_1c^{-1/3}$ (so $\tilde u_T\le a_1$ is allowed; the constants also depend on $K_1$). Then (1) of \ref{teb:quant_c1} holds, and
$|\widetilde\Psi'|\le C_1$ on $[a_1-1,a_1+1]$, $\widetilde\Psi'\le-2\kappa_*$ on $[a_1-\eta_0,a_1+\eta_0]$ for $c\ge c_1'$. \emph{Paper~I, \ref*{P1-teb:quant_c1_near}.}
\end{result}

\begin{result}[quantitative Hermite--Biehler $C^1$ stability]{Proposition}\label{teb:quant_c1_hb}\label{prop:hb-local-stability}
Let $P,Q$, $N$, $m_0:=\max(2\deg P+1,2\deg Q+2)$ and $t_1>t_2>\cdots$ be as in \ref{gt:1.0pp}, $u_*:=t_{m_0}\le a_1$, $\delta_*:=t_{m_0}-t_{m_0+1}$,
$\overline G_N:=h_N/\|h_N\|_1$ with $h_N=N^2/\prod_{j\le m_0}(t_j-u)$. Let $d_c=o(1)$ be nonnegative (in the fixed-offset case $d_c=\max(K_1,D_1)c^{-1/3}$). Let $\widetilde\Psi$ be holomorphic and real as above and satisfy \ref{teb:Q1}, with $\tilde u_T\ge t_{m_0}-d_c$ and $\tilde x=\tilde u_T-t_{m_0}$, and
\begin{enumerate}
\tagitem{teb:Q2N}{(Q2$_N$)} the sign, total-variation, negative-mass and truncated-integral conditions of \ref{teb:Q2}, with $0\le\eta_{\rm tr}=o(1)$ instead of exponential slack and with the Clark-site condition replaced by: for each $1\le j\le m_0-1$ a point $\tilde u_{j,c}$ with $|\tilde u_{j,c}-t_j|\le d_c$ and $\widetilde\Psi(\tilde u_{j,c})\ge-r_\infty$.
\end{enumerate}
Set $\delta_c=\max(4\upsilon_c,40\pi\log \Wwin_c/\Wwin_c)$ (with $\upsilon_c=0$ in type (I)) and $E_c=\delta_c+d_c+\eta_{\rm tr}$. Then, effectively and without compactness (thresholds for $c$ may depend on the convergence moduli of $d_c$ and $\eta_{\rm tr}$): (1) $\|\widetilde\Psi-\overline G_N\|_{C^1(\bar D(0,R_1))}\le C(R_1)E_c^{1/6}$ (and the same rate in $L^1$ after extension by zero); (2) with $\kappa_*:=|\overline G_N'(t_{m_0})|/4$ and $C_1:=1+\max_{j\le m_0}\sup_{[t_j-1,t_j+1]}|\overline G_N'|$ there are $\eta_0$, $C$, $c_1'$ such that every violator with $c\ge c_1'$ has
$\tilde x\le CE_c\le\eta_0$, $|\widetilde\Psi'|\le C_1$ on $\bigcup_{j\le m_0}[t_j-1,t_j+1]$, $\widetilde\Psi'\le-2\kappa_*$ on $[t_{m_0},t_{m_0}+\eta_0]$, and
$\widetilde\Psi(t_{m_0}+\theta\tilde x)\ge2\kappa_*(1-\theta)\tilde x-r_\infty$ for all $\theta\in(0,1)$; (3) for every admissible threshold, not just violators, for all sufficiently large $c$ one has $|\widetilde\Psi'|\le1+\sup_{[t_j-1,t_j+1]}|\overline G_N'|$ on $[t_j-1,t_j+1]$ ($j\le m_0$), $\widetilde\Psi'\le-2\kappa_*$ on $[t_{m_0}-\eta_0,t_{m_0}+\eta_0]$, and $(-1)^{m_0-j+1}\widetilde\Psi'\ge |\overline G_N'(t_j)|/2$ on $[t_j-\eta_0,t_j+\eta_0]$ ($j<m_0$), with $\eta_0\in(0,\min(\delta_*,1/2)]$ depending only on the fixed pair. \emph{Paper~I, \ref*{P1-teb:quant_c1_hb}.}
\end{result}

For the bootstrap let $dm$ be a real Borel measure on $(0,\infty)$ with $\int|dm|=1$, $\tilde u=\tilde u(\xi)$ a real decreasing chart with inverse $\Delta$, $T=\Delta(\tilde u_T)$ the threshold and $K:=c^{1/3}\tilde x$. Let $R\in[\Wwin_c^2/2,\Wwin_c^2/2+1]$ be a good radius
(of $\Ai$ if $\alpha=0$, \ref{gt:1.0p}; of $\psi_\alpha$ if $\alpha\ne0$, \ref{gt:1.0}), so that $\sqrt R\ge bc^{1/3}$, and
$B_1:=R^{-1}\int_T^{\Delta(-R)}(-\tilde u)\,dm$, $B_2:=\int_{\Delta(-R)}^\infty dm$. With a fixed $C_D\ge1$, $\varphi_0:=C_Dc^{-1/12}$ and
$\mathcal D:=\{\tilde u'=|\tilde u'|e^{i(\pi-2\varphi')}:\operatorname{Im}\tilde u'\ge0,\ R-1\le|\tilde u'|\le R+1,\ \sin\varphi'\ge\varphi_0\}$, $(\widetilde\Psi,dm)$ satisfies $(\mathrm{Env}_L)$ ($L\ge1$) if
\begin{equation}\label{teb:env}
|\widetilde\Psi(\tilde u')|\le L\,e(\tilde u')\,(\operatorname{Re}\sqrt{\tilde u'})^{-1/2}\,|\tilde u'|^{-5/4}\,(\sin\varphi')^{-1}\qquad(\tilde u'\in\mathcal D).
\end{equation}

\begin{result}[abstract two-edge Riesz--Airy--Poisson bootstrap]{Theorem}\label{teb:bootstrap}\label{thm:strip-feedback}
Assume, for constants $C_0,C_1,\kappa_*,\kappa,\eta_0>0$, $D_1\ge0$ independent of $c$ and the violator, and $c\ge c_2$:
\begin{enumerate}
\tagitem{teb:B1}{(B1)} \emph{(Envelope and transport.)} $\widetilde\Psi$ obeys \ref{teb:Q1}, of type (I) ($k_0:=9$) or (II) ($k_0:=5$); $dm\ge0$ on $[T,\infty)$, $\int dm\le0$, $|\widetilde\Psi(v)\,dv-\nu|\le r_\infty\,dv$ in total variation on $I=[-\Wwin_c^2,\Wwin_c^2]$, where $\nu=(\Delta^{-1})_*(dm|_{\Delta(I)})$, with $r_\infty\le C_0c^{1/3}e^{-\kappa c}$, and $\int_{-R'}^{\Wwin_c^2}\widetilde\Psi\,dv=\int_0^{\Delta(-R')}dm+O(ce^{-\kappa c})$ for $0\le R'\le \Wwin_c^2$.
\tagitem{teb:B2}{(B2)} \emph{(Local $C^1$ stability.)} $\tilde x\le\min(\delta_*,\eta_0,\frac12)$, $|\widetilde\Psi'|\le C_1$ on $[u_*-1,u_*+1]$, $\widetilde\Psi(u_*+\tilde x/2)\ge\kappa_*\tilde x-r_\infty$; if $\alpha\ne0$ also $\tilde u_{1,c}$ as in \ref{teb:Q2} and $\widetilde\Psi'\ge0$ on $[u_1-\eta_0,u_1+\eta_0]$.
\tagitem{teb:B3}{(B3)} \emph{(Two-edge feedback.)} every violator satisfies $(\mathrm{Env}_{L'})$ with $L':=C_{\rm fb}(c^{1/3}(B_1+B_2)+1)$ for a fixed $C_{\rm fb}\ge1$.
\end{enumerate}
Then, for all sufficiently large $c$, there is a least $L\ge1$ with $(\mathrm{Env}_L)$, and $L\le Cc^\gamma$; \ref{teb:B1}--\ref{teb:B2} give (1); \ref{teb:B1}--\ref{teb:B3} give (2)--(3):
\begin{enumerate}
\item[(1)] $B_1+B_2\le C_X(1+\log L)\,c^{-1/3}$;
\item[(2)] $L\le C_*(1+\log L)$, hence $L\le L_\sharp$;
\item[(3)] $K=c^{1/3}(\tilde u_T-u_*)\le K_{\mathrm{bs}}$;
\item[(4)] \emph{(all-level Hermite--Biehler form)} with $(P,Q)$, $N$, $m_0$, $t_j$, $w_n^*$ as in \ref{teb:quant_c1_hb}, $u_*:=t_{m_0}$, $\delta_*:=t_{m_0}-t_{m_0+1}$ and $R$ a good radius of $N$ in the same interval (using \ref{gt:1.0pp}(2) in place of Airy quadrature), and (B2) replaced by
\textlabel{teb:B2HB}{(B2$_{\rm HB}$)}\ref{teb:B2HB}: $\tilde x:=\tilde u_T-t_{m_0}\in(0,\min(\delta_*,\eta_0,\frac12)]$, $|\widetilde\Psi'|\le C_1$ on $\bigcup_{j\le m_0}[t_j-1,t_j+1]$, $\widetilde\Psi(t_{m_0}+\theta\tilde x)\ge2\kappa_*(1-\theta)\tilde x-r_\infty$ for $\theta\in(0,1)$, and for each $1\le j<m_0$ a point $\tilde u_{j,c}$ with $|\tilde u_{j,c}-t_j|\le D_1c^{-1/3}$ and $\widetilde\Psi(\tilde u_{j,c})\ge-r_\infty$ (not merely $d_c=o(1)$ as in \ref{teb:Q2N}). Then (B1) and (B2$_{\rm HB}$) imply (1), and together with (B3) imply (2)--(3), with constants depending on the fixed pair;
\item[(5)] \emph{(vacuum error, weak feedback)} the same holds with $\int dm\le\eta_{\rm vac}$, $0\le\eta_{\rm vac}\le C_{\rm vac}c^{-1/3}$ in (B1); in the Hermite--Biehler form it suffices to assume the terminal slope at one $\theta\in(0,\frac12]$ with $2\theta C_1\sum_{j<m_0}1/w_j^*\le\kappa_*/(4w_{m_0}^*)$; then (1) holds and $K\le C(1+\log L)$, and if $L'=C_{\rm fb}(c^{1/3}(B_1+B_2)+\Upsilon_c)$ with $\Upsilon_c\ge1$ in (B3), then $L\le C'\Upsilon_c$ and $K\le C''(1+\log\Upsilon_c)$.
\item[(6)] \emph{(near-threshold one-level tests)} for $\alpha=0$, drop the condition $\tilde x>0$ and replace \ref{teb:B2} by $|\tilde u_T-a_1|\le K_1c^{-1/3}$ ($K_1$ fixed) and $|\widetilde\Psi'|\le C_1$ on $[a_1-1,a_1+1]$. Assume \ref{teb:B1} (which includes $\int dm\le0$) and the feedback \ref{teb:B3} for these near-threshold tests, whether or not they are violators. Then (1)--(2) hold, with constants depending also on $K_1$; no terminal slope is required.
\end{enumerate}
The proof of (1) runs the quadrature of \ref{ap:thmD} (resp.\ \ref{gt:1.0pp}) on a good circle for $H(u)=(1+u/R)^{k+1}\widetilde\Psi(u+\ell)$; its Arc, Line and Node estimates and the Stirling bound are the displayed estimates (\ref*{P1-teb:arccov}), (\ref*{P1-teb:line}), (\ref*{P1-teb:nodes}) and (\ref*{P1-teb:stirling}) of Paper~I, cited where they are used. \emph{Paper~I, \ref*{P1-teb:bootstrap}.}
\end{result}

\begin{result}[strip Poisson representation and kernel bounds]{Lemma}\label{teb:kernel}\label{lem:strip-poisson}
For $\zeta_0=\sigma_0+i\eta_0$, $0<\sigma_0<1$, put $p(s):=\frac{\frac12\sin\pi\sigma_0}{\cosh\pi s-\cos\pi\sigma_0}$ and $p_1(s):=\frac{\frac12\sin\pi\sigma_0}{\cosh\pi s+\cos\pi\sigma_0}$.
(a) For $H$ bounded and holomorphic on $0<\operatorname{Re}\zeta<1$, continuous up to the boundary, with $H(1-\zeta)=\varepsilon H(\zeta)$, $\varepsilon=\pm1$: $H(\zeta_0)=\int_\R Q(\tau)H(i\tau)\,d\tau$, $Q(\tau):=p(\tau-\eta_0)+\varepsilon p_1(\tau+\eta_0)$.
(b) For $0<\sigma_0\le0.04$ and $\mathcal Q:=p(\cdot-\eta_0)+p_1(\cdot+\eta_0)\ge|Q|$: \textup{(Q-a)} $\mathcal Q\le1/\sigma_0$ and $\int_J|Q'|\le1/\sigma_0$ for every interval $J$; \textup{(Q-b)} for $|\tau|\ge2\rho$, $\rho:=|\zeta_0|$, $\mathcal Q(\tau)\le4\sigma_0(1+\tau^{-2})e^{-\pi|\tau|/4}$ and $|Q'|\le\pi(1+2/|\tau|)\mathcal Q$; hence on $J=[s,2s]\subset\{|\tau|\ge2\rho\}$, $\sup_{\pm J}\mathcal Q\le4\sigma_0(1+s^{-2})e^{-\pi s/4}$. \emph{Paper~I, \ref*{P1-teb:kernel}.}
\end{result}

\begin{result}[oscillatory edge estimate]{Lemma}\label{teb:edge-osc}
Let $w\in C^1((0,\infty))$ with $w'>0$, a real phase $\phi\in C^2(w((0,\infty)))$ with monotone $\phi'$, $\tau_0\ge0$, $A,b_0>0$, $N\in\R$, with $|\phi'(w(\tau))|\ge b_0\min(\tau^2,1)$ for $\tau>2\tau_0$, $|\phi'(w(\tau))|\ge b_0\min(\tau_0^2,1)$ for $0<\tau<\tau_0/2$, and $|\phi''(w(\tau))|\ge b_0\tau_0/(1+\tau_0^3)$ on $[\tau_0/2,2\tau_0]$ when $\tau_0>0$.
If $h$ is continuous, of locally bounded variation, vanishes for $\tau\le2Ac^{-1/3}$, and $\sup_J|h|+\mathrm{TV}_J(h)\le Ms^{5/2}(1+s)^Ne^{-s^2}$ on every $J\subseteq[s,2s]$, then for $c\ge1$
$\bigl|\int_{\tau>0}h(\tau)e^{ic\phi(w(\tau))}\,dw(\tau)\bigr|\le CM\bigl(c^{-1}+c^{-1/2}\min(\tau_0^2,1)\mathbf 1_{\{\tau_0>Ac^{-1/3}\}}\bigr)$, $C=C(b_0,N)$. The integral exists as an improper Riemann--Stieltjes integral (limits of compact intervals); it is the Lebesgue integral with density $w'(\tau)$ when $hw'\in L^1$. \emph{Paper~I, \ref*{P1-teb:edge-osc}.}
\end{result}

\begin{result}[strip band reduction]{Proposition}\label{teb:mellin}\label{prop:mellin-feedback}
Let $0<\xi_*<\infty$, $M\ge0$, and constants $b,\kappa_\zeta,A_0,C_W,C_a,C_\nu,C_\tau,\kappa_{\rm sub},c_1,c_2>0$ with $2\kappa_\zeta b<0.035$; let $(\widetilde\Psi,dm)$, $c\ge c_2'$, $\varepsilon\in\{\pm1\}$, be strip densities with $\Wwin_c^2=2b^2c^{2/3}$, $R$ a good radius as above, $\rho_R:=\kappa_\zeta c^{-1/3}\sqrt R$, annulus $\mathfrak A:=\{\rho_R/3\le|\zeta|\le2\rho_R\}$, sector $\mathfrak S:=\{\zeta\in\mathfrak A:\operatorname{Re}\zeta\ge c^{-1/12}|\zeta|\}$, and band moments $B_1,B_2$ at the threshold $T$ as in \ref{teb:bootstrap}.
\begin{enumerate}
\tagitem{teb:MS1}{(MS1)} \emph{(Strip symmetry and growth.)} $\widetilde W_c$ is holomorphic on $0<\operatorname{Re}\zeta<1$, continuous on the closed strip, $\widetilde W_c(1-\zeta)=\varepsilon\widetilde W_c(\zeta)$, and $|\widetilde W_c(\zeta)|\le C_W(1+|\zeta|)^M$.
\tagitem{teb:MS2}{(MS2)} \emph{(Edge kernel, damping, dispersion.)} $\widetilde W_c(i\tau)=\int_0^\infty\mathcal K(\tau,\xi)\,dm(\xi)$ in the physical variable $\xi$ of the band moments, $\int|dm|=1$, $dm\ge0$ on $\{\xi\ge T\}$; on a sub-Cardy set $E_{\rm sub}\subseteq(0,T)$, $|\mathcal K|\le C_ae^{-\kappa_{\rm sub}c}$; for $\xi\notin E_{\rm sub}$, $\mathcal K=a_0(\tau)a_2(\xi)e^{c(R_0(\tau;\xi)-i\Phi(\tau;\xi))}$ with $|a_2|\le C_a$, $|a_0|+|a_0'|\le C_a(1+|\tau|)^M$, $R_0\le0$ continuous, even and unimodal in $\tau>0$, $\Phi$ odd in $\tau$, and, in an increasing coordinate $w=\nu(\tau)\in C^2([0,\infty))$ with $\nu(0)=0$, $0<1/\nu'\le C_\nu$, $1/\nu'$ absolutely continuous and $\int_0^\infty|(1/\nu')'|\le C_\nu$, $\partial_w\Phi=\mu(\xi)-m(\tau)$ for $\tau>0$, with $m\in C^1([0,\infty))$ strictly increasing, $m(0)=0$, $m(\tau)-m(\tau/2)\ge c_1\min(\tau^2,1)$ and $m'/\nu'\ge c_2\tau/(1+\tau^3)$; $\tau_0(\xi)\ge0$ is the root of $m(\tau_0)=\mu(\xi)$ when $\mu(\xi)>0$, and $0$ otherwise.
\end{enumerate}
Put $\tilde v=-\tilde u(\xi)$ on the band. Then for $c$ large, \emph{(universal band reduction)} if $\tau_0(\xi)\le A_0c^{-1/3}$ on $\{\xi<T\}\setminus E_{\rm sub}$ and $\tau_0(\xi)^2\le C_\tau c^{-2/3}\tilde v$ on the near band $\{T\le\xi\le\Delta(-R)\}$, then for every $\zeta_0=\rho e^{i\psi}\in\mathfrak S$
\begin{equation}\label{teb:wbound}
|\widetilde W_c(\zeta_0)|\le C_Yc^{-5/6}\,\frac{c^{1/3}(B_1+B_2)+c^{-1/6}}{\cos\psi}\le C_Yc^{-5/6}\Bigl[\frac{c^{1/3}(B_1+B_2)}{\cos\psi}+c^{-1/12}\Bigr].
\end{equation}
(Clauses (2) and (3) of the proposition in Paper~I, which use a third, vertical-contour hypothesis (MS3), are not needed here.) \emph{Paper~I, \ref*{P1-teb:mellin}.}
\end{result}

\section{Five terms at fixed chiral weight}\label{app:fixed-weight}\label{app:spinless-gap}

Write $\tilde c=c-c_{\rm vac}$ for the effective charge (so $c'=c-1=\tilde c$ in the Virasoro case) and use the class and infimum in \eqref{eq:gap-infimum}; the scale $\beta$ in the supplementary estimates is $\kappa$ in
\eqref{eq:airy-units}. This appendix states the five-term expansion once, in the setting \Hw\ of Appendix~\ref{n1:sec}, where the vacuum null
factor $Q$ and the modular weight $w$ change only the outer-function data. Spinless Virasoro is the case $w=1$, $Q=(1-q)^2$
(Corollary~\ref{thm:spinless-expansion}), and $\mathcal N=1$ Neveu--Schwarz is $w=1$, $Q=(1-q^{1/2})^2$. The slope, the Airy coefficient and the
Langer coefficient are the Virasoro ones; $c_0^*$, $\gamma_0$ and $d_2^*$ depend on $(w,Q)$ through two jets $g_1(w,Q)$, $g_3(w,Q)$ of the logarithm of
one outer function, given below in closed form. The boundary problem is the same for all $(w,Q)$ (its defect identity contains no $(w,Q)$,
\suppref{ctu:common-functional}), so the proof reduces to the estimates of the supplement for general weight.

\begin{theorem}[Fixed-weight expansion]\label{thm:fixed-weight-expansion}
Suppose the reduced crossing equation has the form
\eqref{eq:main-fixed-weight}, with $w\ge1$ an integer and all
$\mu_\ell>0$ fixed. Let $\Delta_{\rm best}^{(w,Q)}$ be the
strict test infimum in this problem, in dimension units.
Then for all sufficiently large $\tilde c$,
\begin{equation}
 \begin{split}
 \Delta_{\rm best}^{(w,Q)}
   &=\frac{\tilde c}{\Lambda_V}+\Aopt\tilde c^{1/3}
      +c_0^*(w,Q)+c_1^{\rm Langer}\tilde c^{-1/3}
      +d_2^*(w,Q)\tilde c^{-2/3}+E_{w,Q}(\tilde c),\\
 &-C_-(w,Q)\tilde c^{-1}\le E_{w,Q}(\tilde c)
                         \le C_+(w,Q)\tilde c^{-1}\log\tilde c.
 \end{split}
\end{equation}
The vacuum-dependent constants are given by \eqref{eq:main-fixed-jets}
in terms of the odd outer-function jets \textup{(\suppref{ctu:jets})}
\begin{equation}\label{eq:app-fixed-odd-jets}
 g_1(w,Q)=2w-3-\frac2\pi+\sum_{\ell=1}^m\tau_1(\mu_\ell),\qquad
 g_3(w,Q)=\frac73(2w-3)-\frac{10}{9\pi}+\sum_{\ell=1}^m\tau_3(\mu_\ell),
\end{equation}
where, with $q=\sqrt{1+t^2}$, $E=(\sqrt{1+q}-\sqrt q)^{4\mu}$, and
$\ell_\mu(t)=2\mu E/[(1-E)q^{3/2}\sqrt{1+q}]$,
\begin{equation}\label{eq:app-piece4-integrals}
 \tau_1(\mu)=\frac8\pi\int_0^\infty\ell_\mu(t)\,dt,\qquad
 \tau_3(\mu)=-\frac{24}{\pi}\int_0^\infty\ell_\mu(t)\,dt
             -\frac{128}{3\pi}\int_0^\infty
              \frac{\ell_\mu(t)-\ell_\mu(0)}{t^2}\,dt.
\end{equation}
The Virasoro values of
$\Lambda_V$, $\Aopt$ and $c_1^{\rm Langer}$ apply to all these
problems. In particular the theorem holds for the
$\mathcal N=1$ NS character problem in \ref{n1:P1}
($w=1$, $\mu_1=\mu_2=\frac12$, where $\tau_1(\frac12)=2-4\sqrt2\,\xi_*$
and $\tau_3(\frac12)=\frac{14}{3}-\frac{16}{3\pi}-\frac{4\sqrt2}{3}\xi_*$).
The upper estimate bounds admissible spectra of the reduced crossing
equation.
\end{theorem}

\begin{corollary}[Spinless Virasoro expansion]\label{thm:spinless-expansion}
For all sufficiently large $c'$ there are constants $C_-,C_+>0$,
independent of $c'$, such that
\begin{equation}\label{eq:app-spinless-expansion}
 -C_-c'^{-1}
 \le \Delta_{\rm best}(c)-
 \left(\frac{c'}{\Lambda_V}+\Aopt c'^{1/3}+c_0^*
       +c_1^{\rm Langer}c'^{-1/3}+d_2^*c'^{-2/3}\right)
 \le C_+c'^{-1}\log c'.
\end{equation}
Here the constants are given by \eqref{eq:slope},
\eqref{eq:main-airy-coefficient} and \eqref{eq:main-sharp-constants}.
In the $c$-centred expansion the replacements for the constant
and the $c^{-2/3}$ coefficient are $c_0^*-\Lambda_V^{-1}$ and
$d_2^*-\Aopt/3$, respectively. The upper bound applies to an
admissible spectrum with the Virasoro vacuum and generic
non-vacuum characters.
\end{corollary}

The estimates behind the theorem are in the supplement. This appendix reduces it to two statements about the phase
coordinate, one for each inequality, and points to the supplement results that prove each. The reduction uses only $c_0^*$ and $\gamma_0$ and the
Virasoro Langer chart, so it holds verbatim at every fixed $(w,Q)$ with $c_0^*(w,Q)$, $\gamma_0(w,Q)$ throughout the reduction below. The
supplement proofs of the sharp bounds use analytic estimates only, with no computer-assisted step.

\subsection{The outer function and the phase shift}\label{app:gp-phase}

This subsection gives the details of the global matching of the
test to its Fourier transform described in Section~\ref{sec:sharp-gap}.
In the conformal coordinate
\begin{equation}\label{eq:main-outer-chart}
 z=\sqrt{\frac{\sqrt2-\cosh(\pi b)}{\sqrt2+\cosh(\pi b)}} ,
\end{equation}
the slit strip modulo $b\mapsto-b$ becomes the right half-disc
$\Omega=\{|z|<1,\,\operatorname{Re}z>0\}$, with the tip at $z=0$
and the vacuum point $b=i/2$ at $z=1$.
The real band maps to the imaginary diameter, and the strip edges
to the semicircle. In these variables a point $iy$ on the lower slit
lip and its Fourier saddle on the upper strip edge are related by
the simple involution
\begin{equation}\label{eq:main-involution}
 z_{\rm edge}=\sigma(iy)=e^{-i\psi},\qquad
 \sigma(z)=\frac{1-z}{1+z},\qquad
 \psi=2\arctan y,\qquad 0<y<1.
\end{equation}
The leading comb phase and Fourier phase at the saddle add to
$2\pi c'N(x)$ exactly (\suppref{cts:phaselock}). Here $x$ is the
real band coordinate $b=x$. The remaining amplitude contains the geometrical factors from the
comb and Fourier saddle, the Cardy prefactor (including the
real-band Jacobian), and the Virasoro vacuum factor
$(1-e^{-4\pi x})^2$. These fix the boundary moduli of a normalised
zero-free outer function $G_{\rm outer}$, with $G_{\rm outer}(0)=1$.
The explicit moduli and saddle relation are given in
\suppref{cts:involution}; their role is to absorb the nonuniversal
amplitude into a single analytic function.

The optimisation at this order balances two effects. Lifting
the zeros to retain positivity costs vacuum weight, but matching
the phase of the reflected wave can reduce that cost.
For a holomorphic amplitude multiplier $\mathcal F$, the two
contributions at a band point $iy$ are proportional to
$\mathcal F(iy)$ and $K_{\rm edge}(y)\mathcal F(\sigma(iy))$,
where $K_{\rm edge}$ is the complex saddle multiplier of
\suppref{cts:involution}. The exact
variational calculation separates the excess cost into a
nonnegative phase mismatch and a nonnegative amplitude mismatch
(\suppref{ctu:common-functional}, \suppref{cts:main}).
Both vanish for the following choice of envelope (uniqueness of
the minimiser is not needed):
\begin{equation}\label{eq:main-outer-envelope}
 \mathcal F_*(z)=\frac{1+z^2}{G_{\rm outer}(z)},\qquad
 \frac{K_{\rm edge}(y)\mathcal F_*(\sigma(iy))}
      {\mathcal F_*(iy)}
       =\frac{4y^2}{(1+y^2)^2}.
\end{equation}
The ratio is positive and less than one throughout the band.
Its phase shows that the contributions are in phase at every
band point.
In the variable $H=G_{\rm outer}\mathcal F$ the equality profile
$H=1+z^2$ works for every fixed weight and positive vacuum
product. The dependence on the characters resides in the
coefficients of $\log G_{\rm outer}(z)$ near $z=0$.
In particular the linear and cubic terms, $g_1z$ and $g_3z^3$,
are obtained by a boundary integral:
\begin{equation}\label{eq:main-outer-value}
 c_0^*=\frac{\xi_*}{4\sqrt2}\, g_1,\qquad
 g_1=3+\frac{6}{\pi}-16\sqrt2\,\xi_*,\qquad
 g_3=7-\frac{18}{\pi}-\frac{16\sqrt2}{3}\xi_*,
\end{equation}
and the cubic boundary phase determines
$\gamma_0=(3\pi/32)(g_3-7g_1/15)$, reproducing the expressions in
\eqref{eq:main-sharp-constants}.

The two coefficients shift the phase of the optimal first
threshold to
\begin{equation}\label{eq:main-phase-displacement}
 \tau=\frac{|a_1|}{\kappa}c'^{-2/3}
      +\frac{3c_0^*}{2\xi_*}c'^{-1}
      -\frac{|a_1|}{\kappa}\gamma_0 c'^{-5/3}
      +O(c'^{-2}\log c').
\end{equation}
The reduction below explains how the two phase shifts enter the
expansion in dimension units.

\subsection{Reduction to a threshold in the phase coordinate}

Let $\tau=(N(x)/k_{\rm tip})^{2/3}$ be the phase coordinate of
\eqref{eq:main-chart-expansion}, and let $\Delta(\tau)$ be the
dimension at which the first site sits at phase $\tau$. Put
$p=|a_1|/\kappa$ and
\begin{equation}\label{eq:gp-tau-star}
 q_*=\frac{3c_0^*}{2\xi_*},\qquad
 \tau_* = p \tilde c^{-2/3}+q_* \tilde c^{-1}-p\gamma_0 \tilde c^{-5/3}.
\end{equation}
The coefficients $q_*$ and $\gamma_0$ are the outer-function
data in \eqref{eq:main-phase-displacement}. Put
$K_2=1/3-\pi\xi_*/(45\sqrt2)$. The chart
\eqref{eq:main-chart-expansion}, proved in \suppref{cts:langer},
gives
\begin{equation}\label{eq:gp-chart-quadratic}
 K_2 \tilde c\tau_*^2=K_2p^2 \tilde c^{-1/3}
           +2K_2 p q_*\tilde c^{-2/3}+O(\tilde c^{-1}).
\end{equation}
The two displayed coefficients are $c_1^{\rm Langer}$ and
$2c_0^*c_1^{\rm Langer}/\Aopt$. The linear part of the chart,
$\frac{2\xi_*}{3}\tilde c\tau_*$, contributes $\Aopt \tilde c^{1/3}$,
the constant $c_0^*$, and $-\Aopt\gamma_0\tilde c^{-2/3}$. Hence
\begin{equation}\label{eq:gp-five-terms}
 \Delta(\tau_*)=\frac{\tilde c}{\Lambda_V}+\Aopt \tilde c^{1/3}+c_0^*
   +c_1^{\rm Langer}\tilde c^{-1/3}+d_2^*\tilde c^{-2/3}+O(\tilde c^{-1}).
\end{equation}
Since $d\Delta/d\tau\asymp\tilde c$ near the first node, the two phase errors
$O(\tilde c^{-2})$ and $O(\tilde c^{-2}\log\tilde c)$ give the stated dimension errors.
Write $t_1(g)=\inf\{T>0:g\ge0\text{ on }[T,\infty)\}$ for a finite terminal sign threshold.
For a potential violator of the desired lower bound, the preliminary comparison
\suppref{wone:genlower}(1) gives $t_1(g)\ge\bar\xi\tilde c+\Aopt\tilde c^{1/3}-O_{w,Q}(1)$.
Together with the putative upper bound this places $t_1(g)$ in the exact Langer chart,
with $\tilde u_1(g)=a_1+O_{w,Q}(\tilde c^{-1/3})$.
It suffices to establish:
\begin{itemize}
\cftlabelitem{gp:L}{(L)} every weakly feasible nonzero test, that is, one with
 $g_{\rm vac}\ge0$ and $g\ge0$ on $[t_1(g),\infty)$ with $t_1(g)$ finite,
 satisfies $t_1(g)+\tilde c/12\ge\Delta(\tau_*-C_-\tilde c^{-2})$
 (equivalently the phase bound within the chart; this bounds the weak,
 hence the strict, infimum from below);
\cftlabelitem{gp:U}{(U)} some admissible test with $g_{\rm vac}>0$ is nonnegative
 beyond the phase $\tau_*+C_+\tilde c^{-2}\log \tilde c$.
\end{itemize}
Expanding the powers of $\tilde c=c-c_{\rm vac}$ gives the physical-$c$ version:
replace $c_0^*$ by $c_0^*-c_{\rm vac}/\Lambda_V$ and $d_2^*$ by
$d_2^*-c_{\rm vac}\Aopt/3$, leaving the other three coefficients unchanged
at the stated precision. Finally, \ref{fw:FWC}
applies to the tests constructed for \ref{gp:U} and proves the
assertion for spectra.

\subsection{Proof map}\label{app:gp-map}

The supplement's dependency map (\suppsection{rm:sec}) gives the complete construction and estimate chain behind \ref{gp:U} and \ref{gp:L}, naming for each step the result of \suppsection{ctu:sec} or \suppsection{cts:sec} that proves it. In brief: \ref{gp:U} takes $g=\frac12(h_0-\mathcal H_wh_0)$ with $h_0=\mathcal E_\delta B_D$ built from the regularised outer minimiser $\mathcal F_\delta=m_\delta\mathcal F_*$ ($\delta=K_\delta\tilde c^{-1}\log\tilde c$) of \suppref{ctu:common-functional} and shifted Chester--Friedman--Ursell~\cite{CFU1957} pair sites (\suppref{cts:smooth-env}--\suppref{cts:transfer}); \ref{gp:L} localises weakly feasible violators of the shifted threshold without compactness (\suppref{wone:genlower}, \ref{teb:quant_c1_near}, \ref{teb:bootstrap}(6)), pairs against the outer function by Cauchy's theorem (\suppref{cts:cauchy-dual}), bounds band moments dyadically on good Airy circles (\suppref{cts:rosc-uncond}, \suppref{ctl:dyadic}, \suppref{ctl:pass2}), and applies Boas positivity~\cite{boas} (\suppref{cts:boas}, \suppref{ctl:freeze}) to contradict the nonzero slope of the Airy extremal (\suppref{cts:lower-main}, \suppref{cts:transfer}).

\subsection{Proof of Theorem~\ref{thm:fixed-weight-expansion}}

\begin{proof}
The weight conditions of \ref{n1:L4} allow the bounded-remainder lower comparison \suppref{wone:genlower}. For the sharp comparison the Langer chart is unchanged and the
Cardy amplitude changes the outer function only by the fixed-weight factor and the factors indexed by $\mu_\ell$ (\suppref{ctu:jets}); the conjugated boundary
problem, a common minimiser and its regularisation are the same for every $(w,Q)$ (\suppref{ctu:common-functional}), so the dependence on $(w,Q)$ is carried
by $g_1$ and $g_3$ alone. Explicitly, $(w,Q)$ enters the boundary functional $\mathcal J_{w,Q}$ of \suppref{ctu:common-functional} through its slit weight and edge kernel, and both are absorbed by the outer function $G=G_{\rm outer}^{(w,Q)}$ on the conformal domain $\Omega$ there, normalised by $G(0)=1$, whose modulus on the slit is
\begin{equation}\label{eq:gp-outer-modulus}
 |G(iy)|=\Bigl(\frac{x}{\xi_*}\Bigr)^{w-\frac12}\frac{Q(e^{-4\pi x})}{Q(e^{-4\pi\xi_*})}\,\frac{1}{(1-y^2)\sqrt{1+6y^2+y^4}},\qquad x=x(y)>\xi_*,
\end{equation}
with the corresponding factor $(|b_x|/\xi_*)^{w-1/2}Q(e^{-4\pi x})/Q(e^{-4\pi\xi_*})$ on the paired strip edge \eqref{ctu:moduli}. For a trial function $\mathcal F$ put $H=G\mathcal F$ and $B_H(y)=H(iy)+e^{i\psi}\frac{2y^2}{1+y^2}H(e^{-i\psi})$, $\psi=2\arctan y$. Cauchy's theorem gives the conjugated defect identity of \suppref{ctu:common-functional},
\begin{equation}\label{eq:gp-common-defect}
 \mathcal J_{w,Q}[\mathcal F]-\alpha_{\rm tip}\,g_1(w,Q)
 =\alpha_{\rm C}\int_0^1\bigl[\max\bigl(|H(iy)|,|B_H(y)|\bigr)-\Re B_H(y)\bigr]\frac{dy}{y^2}\ \ge0,
\end{equation}
with $\alpha_{\rm tip}=\xi_*/(4\sqrt2)$ and $\alpha_{\rm C}=2\alpha_{\rm tip}/\pi$. Neither its right side nor the admissible class of $H$ depends on $(w,Q)$. The function $H=1+z^2$ is a common minimiser (no uniqueness is required): $H(iy)=1-y^2$ and $B_H(y)=(1-y^2)(1+4y^2/(1+y^2)^2)$, so the integrand vanishes. The weight dependence of this minimum is therefore only through the jet $g_1(w,Q)$ of $\log G$ at $z=0$ (with $g_3$ entering the separate higher phase correction), giving $c_0^*(w,Q)=\alpha_{\rm tip}g_1(w,Q)$. The Langer coefficient comes from the chart \eqref{eq:gp-chart-quadratic} alone and does not involve $G$, hence is universal. The estimates of the reference proof (\suppref{cts:transfer}) transfer step by step: the new power of the Bessel weight on the strip edge
cancels against the amplitude of the outer function, the general-weight Mellin kernels keep the same dyadic band-tail and Boas freezing exponents, local $C^1$ stability
covers near-threshold tests whatever the sign of $c_0^*(w,Q)$, and on the upper side the Hankel saddle factor cancels the same amplitude and the vacuum ratio enters the
secant coefficient as a smooth even factor. The list of changes, the individual general-weight proof references and the uniformity in $\tilde c$ are in \suppref{ctu:main}. The sum rule \ref{fw:FWC} certifies
the upper bound for the reduced spectrum.
\end{proof}

The analytic proof above, with the supplement estimates it cites, is
self-contained. As an independent check, the two-sided expansion at
fixed weight has also been formalised in Lean~4, as
\texttt{ctu\_main\_gw\_uncond} in the module \texttt{UpperGWUncond} of the
companion repository~\cite{airy-edge-companion}, whose formal variable $c$
is the effective charge $\tilde c$; the supplement gives the dictionary
between the formal and the written statements. The proof does not rely on
the formalisation.

\section{Crossing measures and strong duality}\label{ds:sec}

\emergencystretch=6em

This appendix proves the duality statement quoted in Section~\ref{sec:spectra}: at every fixed central charge $\tilde c>0$ with $\tilde c\ge12S$ (for spinless Virasoro, every $c\ge25$)
the optimal gap $T_V$ of the test problem is strictly positive, finite, and attained both by a positive crossing measure (\ref{ds:E}) and by a nonzero weak extremal test (\ref{ds:primal}), which forces every attaining crossing measure to be locally finite atomic with an atom at $T_V$. It first shows that a crossing measure bounds every feasible test (\ref{ds:D1}), and then
constructs one by extending the positive functional defined by the thermal moments.
A positive majorant (\ref{ds:M}) controls the tails throughout the construction. \ref{ds:E1} records what this gives for the rigidity statements of
Appendices~\ref{rig:sec} and~\ref{sr:sec}. Subsection~\ref{ds:LPsec} proves that the infimum over the order of the finite derivative programmes is $T_V$ at every charge in this scope.

We work in the fixed-weight setting \Hw\ of Appendix~\ref{n1:sec}: an integer weight $w\ge1$, a positive product $Q(q)=\prod_{l=1}^m(1-q^{\mu_l})=\sum_rc_rq^r$ ($m\ge0$, $\mu_l>0$; $m=0$ is $Q\equiv1$, $S=0$, $V=K_a$), $S:=\sum_l\mu_l$, the large parameter $\tilde c$, $a=\tilde c/12$ and $t=\Delta-a$, with Cardy weight $V=\sum_rc_rK_{a-r}$ and Cardy density $\rho_C=2\pi V$ (\ref{n1:L4}). Spinless Virasoro is $w=1$, $Q=(1-q)^2$, $\tilde c=c'=c-1$, $S=2$. Put
\[
 \Xi_\beta(t)=e^{-2\pi\beta t}-\beta^{-w}e^{-2\pi t/\beta},\qquad \psi_k(t)=L_k^{(w-1)}(4\pi t)e^{-2\pi t},
\]
so that $\mathcal H_w\Xi_\beta=-\Xi_\beta$ and $\Xi_\beta,\psi_{2k+1}\in\overline{\mathcal A}_w$. Write $g_{\mathrm{vac}}=-\int g\rho_C\,dt$, $T_V=\inf\{T>0:\text{some }g\in\overline{\mathcal A}_w\text{ is feasible at }T\}$ (feasible: $g\ge0$ on $[T,\infty)$ and strictly $g_{\mathrm{vac}}>0$), and $T_*=\bar\xi\tilde c+\Aopt\tilde c^{1/3}$. For this product setting assume $\tilde c>0$ and $\tilde c\ge12S$ (that is, $a>0$ and $a\ge S$; for Virasoro, $c\ge25$). The fixed-charge results in this appendix also hold for rebased positive finite mixtures of \suppsection{pmix:sec}, and more generally for the following source class.

\paragraph{Dominated sources $(H_{w,\lambda})$.}
Fix an integer $w\ge1$, a finite real signed Borel measure $\lambda$ on $[0,S_\lambda]$, and a fixed positive product $Q_0$ with total shift $S_0$. At a charge $n=12a$ with $a>0$ and $a\ge\max(S_\lambda,S_0)$, suppose
\begin{equation}\label{ds:source-floor}
 V(t):=\int_{[0,S_\lambda]}K^{(w)}_{a-r}(t)\,d\lambda(r)
 \ \ge\ d_\lambda V_{w,Q_0}(t)\qquad(t>0)
\end{equation}
for a constant $d_\lambda>0$. Here the comparison product has the same parameter $a$. Use the same test class, norm $M[g]=\int|g|V$, density $\rho_C=2\pi V$ and strict/weak thresholds, with source
\[
 v(b)=e^{2\pi ab}\int_{[0,S_\lambda]}e^{-2\pi rb}\,d\lambda(r).
\]
The product source is a finite signed combination of point masses; a positive mixture after rebasing has such a representation and satisfies \eqref{ds:source-floor} using one of its unshifted positive components. Throughout the fixed-charge arguments, $a$ denotes the rebased parameter for a mixture. No large-charge asymptotic is assumed here.

The floor \eqref{ds:source-floor} gives $V>0$ on $(0,\infty)$, and monotonicity of the Bessel kernel in its parameter gives
$|V|\le C_\lambda K^{(w)}_a$, where $C_\lambda=\|\lambda\|_{\rm TV}$; hence $0<V\le C_\lambda K^{(w)}_a$. The Bessel Laplace identity passes through the finite signed integral by absolute integrability, so
$\int e^{-2\pi bt}\rho_C(t)\,dt=b^{-w}v(1/b)$ and hence $0<v(b)\le C_\lambda e^{2\pi ab}$ for $b>0$. The source is entire, and $V(t)/t^{w-1}$ extends continuously to zero by the Bessel series, uniformly for $r$ in the compact shift interval. At fixed $a>0$, $K^{(w)}_{a-r}(t)/K^{(w)}_a(t)\to0$ as $t\to\infty$ for each $r>0$, and is identically one for $r=0$ (the endpoint kernel $K^{(w)}_0$ has only polynomial growth). Dominated convergence gives
\[
 \frac{V(t)}{K^{(w)}_a(t)}\longrightarrow D_0:=\lambda(\{0\})\ge d_\lambda>0,
\]
the inequality by comparison with the product, whose ratio tends to one.

At a fixed $a>0$, $a\ge S_\lambda$, one can equivalently assume just $V(t)>0$ for $t>0$ and $D_0>0$, allowing the comparison product to be chosen at that charge. Indeed $V(t)/t^{w-1}$ is analytic at zero by the same Bessel series, so its first nonzero coefficient is positive, say of degree $m\ge0$. Choose $Q_0$ with $m$ positive factors and $S_0\le a$ ($Q_0=1$ if $m=0$). The leading term in \ref{n1:L4}(b) then gives a positive limit of $V/V_{w,Q_0}$ at zero; at infinity the ratio tends to $D_0$, since $V_{w,Q_0}/K_a^{(w)}\to1$. On the remaining compact interval the ratio has a positive minimum. This proves \eqref{ds:source-floor} at that charge. Positivity of $V$ at one charge in fact also gives a floor uniform in large $a$: the Laplace transform $2\pi\int_0^\infty e^{-2\pi\beta t}V(t)\,dt=\beta^{-w}e^{2\pi a/\beta}A(1/(2\beta))$, with $A(x):=\int e^{-4\pi rx}\,d\lambda(r)$ independent of $a$, is then positive for every $\beta>0$, so $A>0$ on $(0,\infty)$, and together with $D_0>0$ this is the criterion of the next paragraph.

For a fixed compactly supported shift measure, there exist a fixed
comparison product and a positive constant in \eqref{ds:source-floor}
uniformly for all sufficiently large charges if and only if the vacuum
contribution is positive at all positive temperatures and its
unshifted coefficient $\lambda(\{0\})$ is positive. The precise criterion
and its coefficientwise proof are in \suppref{pmix:floor-criterion}.

The asymptotic comparison at infinity gives the upper and lower Cartesian weight bounds in \ref{fw:crossing}; all its sum rules apply. Also $e^{-2\pi ab}v(b)\to D_0$ as $b\to+\infty$ by dominated convergence. For ordinary products and positive mixtures one may use the sharper upper constants $1$ and $D_{\rm tot}$, respectively, in place of $C_\lambda$.

\subsection{Crossing measures}

A \emph{crossing measure at gap $\tau>0$} is a positive Radon measure $\nu$ on $[\tau,\infty)$ that satisfies two conditions:
\begin{description}
\item[(Z1)] its Laplace transform $\int e^{-2\pi\beta t}\,d\nu$ is finite for every $\beta>0$;
\item[(Z2)] $\int\Xi_\beta\,d(\nu-\rho_C\,dt)=0$ for all $\beta>0$.
\end{description}
Condition (Z2) is the reduced crossing equation after the vacuum is replaced by its $S$-transform $2\pi V\,dt$. Admissible spectra with positive threshold give atomic crossing measures. We also use the counting estimate \eqref{fw:counting} of \ref{fw:crossing}, which follows from (Z1) and (Z2) and is labelled (Z3) below.

\begin{result}{Proposition}\label{ds:D1}
 If a crossing measure at gap $\tau$ exists, no $g\in\overline{\mathcal A}_w$ is feasible at any $T\le\tau$; hence $T_V\ge\tau$ and $\Delta_{\mathrm{best}}\ge a+\tau$. Moreover $\nu$ obeys the sum rules \ref{fw:crossing}(1)--(3) of every $g\in\overline{\mathcal A}_w$, in place of the counting measure of an admissible spectrum (at $w=1$ these are \ref{sr:P1} and \ref{sr:P2}).
\end{result}
\begin{proof}
Apply \ref{fw:crossing} (in the standing source class) to $\nu$: (Z2) is reduced crossing with the specified vacuum, because $\int\Xi_\beta\,\rho_C\,dt$ is the difference of the two vacuum characters, and (Z1) is the finiteness of the Laplace transform; its conclusions (1)--(3) are the sum rules, in measure form. If $g\ge0$ on $[T,\infty)$ with $T\le\tau$ and $g_{\mathrm{vac}}>0$, then (1) gives $\int g\,d\nu\le-g_{\mathrm{vac}}<0$, against $g\ge0$ on $\operatorname{supp}\nu\subset[\tau,\infty)$; so no $g$ is feasible. \ref{sr:P1} and \ref{sr:P2} use only these conclusions and the change of variables to $u$, so they apply to the image of $\nu$ verbatim.
\end{proof}

So the right dual object is a positive measure, \emph{exactly} crossing-symmetric, with test class all of $\overline{\mathcal A}_w$ (the Abel-mean argument of \ref{fw:abel} extends the sum rule from derivative functionals). The finite-order duals of the numerics of Refs.~\cite{hexagon-spinless,afkhami-hartman-tajdini} are crossing-symmetric only against derivative functionals of order $\le P$; they bound $t_1^{(P)}$ ($\ge T_V$), not $T_V$, and cannot certify a lower bound; the infimum of $t_1^{(P)}$ over $P$ is $T_V$ in the range of \ref{ds:LP}(iii).

\subsection{Strong duality with attainment}

Work with any of the standing sources above, using $a,V,\rho_C,\overline{\mathcal A}_w,M,v$ uniformly (after rebasing for mixtures). By the Laplace identity,
\[
 g_{\rm vac}(\Xi_b)=v(b)-b^{-w}v(1/b)
 \sim-D_0 b^{-w}e^{2\pi a/b}\qquad(b\downarrow0).
\]
In particular the sign is strictly negative for all sufficiently small $b$. For positive products and mixtures it is negative on the entire interval $0<b<1$: each product factor increases upon replacing $b$ by $1/b$, every component has a nonnegative shifted vacuum exponent, and $b^{-w}>1$. The small-temperature sign alone suffices below.

We first note that $0<T_w\le T_V<\infty$ holds throughout this range, where $T_w:=\inf\{T>0:\exists\,g\in\overline{\mathcal A}_w\setminus\{0\},\ g_{\mathrm{vac}}\ge0,\ g\ge0\text{ on }[T,\infty)\}$ is the weak infimum. Finiteness holds by an explicit test: for sufficiently small $0<\beta_1<\beta_2<1$ and small $A>0$, $g=A\,\Xi_{\beta_1}-\Xi_{\beta_2}\in\overline{\mathcal A}_w$ is nonnegative on $[T,\infty)$ for $T$ large (the slowest exponential $Ae^{-2\pi\beta_1t}$ dominates), and $g_{\mathrm{vac}}=|g_{\mathrm{vac}}(\Xi_{\beta_2})|-A\,|g_{\mathrm{vac}}(\Xi_{\beta_1})|>0$. Positivity of $T_w$ is the half-mass argument of \suppref{dsl:strip-fixed}(b), using the fixed-charge supremum bound in part~(a).

Given any $T_0>0$, set
\[
 t_0(\beta):=\frac{\beta\log(2\beta^{-w})}{2\pi(1-\beta^2)}\qquad(\beta\in(0,1)).
\]
Since $t_0(\beta)\to0$ as $\beta\downarrow0$, choose $\beta_0\in(0,\tfrac12]$ so small that $\sup_{0<\beta\le\beta_0}t_0(\beta)\le T_0$ and $g_{\rm vac}(\Xi_\beta)<0$ for $0<\beta\le\beta_0$. Put $\vartheta(d\beta)=e^{-4\pi a(1/\beta-2)}\,d\beta$ on $(0,\beta_0]$, and
\[
w_*(t):=\int_0^{\beta_0}e^{-2\pi\beta t}\,\vartheta(d\beta),\qquad h:=2\int_0^{\beta_0}\Xi_\beta\,\vartheta(d\beta),
\]
\[
C_0:=-h_{\mathrm{vac}}=2\int_0^{\beta_0}\bigl[\beta^{-w}v(1/\beta)-v(\beta)\bigr]\vartheta(d\beta).
\]

\begin{result}{Lemma}\label{ds:M}
 For every source in the standing fixed-charge class: (a) $h\in\overline{\mathcal A}_w$, $h_{\mathrm{vac}}=-C_0$ with $0<C_0<\infty$, and $|h(t)|\le Ce^{-4\pi\sqrt{2at}}$ on $[0,\infty)$ (so $h$ and every $\Xi_\beta$ obey the exact sum rule \ref{fw:crossing}(2)); (b) $w_*\le h\le2w_*$ on $[T_0,\infty)$; (c) for every $\beta>0$ there is $C_\beta$ with $e^{-2\pi\beta t}\le C_\beta w_*(t)$ on $[0,\infty)$, and $\psi_k/w_*$, $\Xi_\beta/w_*\to0$ as $t\to\infty$.
\end{result}
\begin{proof}
(b): $2\Xi_\beta(t)\ge e^{-2\pi\beta t}$ iff $e^{-2\pi t(1/\beta-\beta)}\le\beta^w/2$ iff $t\ge t_0(\beta)$. By choice of $\beta_0$, this holds for all $\beta\in(0,\beta_0]$ and $t\ge T_0$; integrate against $\vartheta$. The upper bound follows from $\Xi_\beta(t)\le e^{-2\pi\beta t}$.

(a): $\int_0^\infty|\Xi_\beta|t^{w-1}\,dt\le\Gamma(w)(2\pi)^{-w}(\beta^{-w}+1)$. The Laplace identity $2\pi\int_0^\infty e^{-2\pi\beta t}V\,dt=\beta^{-w}v(1/\beta)$ with $V>0$ and $0<v(\beta)\le C_\lambda e^{2\pi a\beta}$ gives $\int|\Xi_\beta|V\,dt\le(2\pi)^{-1}C_\lambda(\beta^{-w}e^{2\pi a/\beta}+e^{2\pi a\beta})$ and $g_{\mathrm{vac}}(\Xi_\beta)=v(\beta)-\beta^{-w}v(1/\beta)$. Against $\vartheta\sim e^{-4\pi a/\beta}$ all $\beta$-integrals converge, so $h\in\overline{\mathcal A}_w$ with $h_{\mathrm{vac}}=-C_0$, $C_0<\infty$. By the choice of $\beta_0$ the integrand of $C_0$ is strictly positive, hence $C_0>0$. By AM--GM, $2\pi\beta t+4\pi a/\beta\ge4\pi\sqrt{2at}$ on $(0,\beta_0]$, while $2\pi t/\beta\ge4\pi t$ ($\beta\le\frac12$), yielding $|h(t)|\le Ce^{-4\pi\sqrt{2at}}$.

(c): Restricting to $\beta\in[\beta_1,2\beta_1]$ with $2\beta_1\le\beta_0$ gives $w_*(t)\ge\beta_1e^{-4\pi\beta_1t-4\pi a(1/\beta_1-2)}$. Take $4\pi\beta_1\le2\pi\beta$ for the first claim, and $4\pi\beta_1<2\pi\min(1,\beta,1/\beta)$ for the second, since $\psi_k$ and $\Xi_\beta$ decay like $t^ke^{-2\pi t}$ and $e^{-2\pi\min(\beta,1/\beta)t}$.
\end{proof}

The same measure construction works for scalar and spin-resolving crossing, including arbitrary closed supports and reserve measures.

\begin{result}[positive extension with a moment bound]{Lemma}
\label{ds:farkas}
Let $Y$ be locally compact Hausdorff, $X_1\supset X_2\supset\cdots$ closed subsets of $Y$ and $X=\bigcap_jX_j$. A constant sequence is allowed. Let $w_*>0$ be continuous on $Y$ and let $f_i$ be real functions with $f_i/w_*\in C_0(Y)$, indexed by any set of constraints with prescribed real moments $a_i$. Fix $C_0\ge0$. Suppose that for every $j$, every finite combination and every $b\ge0$,
\begin{equation}\label{ds:positive-moments}
 b+\sum_i\lambda_i f_i/w_*\ge0\quad\text{on }X_j
 \qquad\Longrightarrow\qquad
 bC_0+\sum_i\lambda_i a_i\ge0.
\end{equation}
Then a positive Radon measure $\nu$ on $X$ has $\int w_*\,d\nu\le C_0$ and $\int f_i\,d\nu=a_i$ for every $i$. Moreover, when the one-point compactification of $Y$ is metrizable (so $Y$ is metrizable), any sequence of positive measures $\nu_j$ on $X_j$ satisfying this budget and all these moments has a vaguely convergent subsequence with the same budget and moments on $X$. This compactness assertion needs only the budget and the ratios $f_i/w_*\in C_0(Y)$, not the separation hypothesis. For any finite subfamily of $n$ constraints, there is such a measure for those constraints supported on at most $n+1$ points of $X$.
\end{result}
\begin{proof}
If $C_0=0$, boundedness of each $f_i/w_*$ allows the two tests $b\pm f_i/w_*\ge0$ with $b\ge0$, so \eqref{ds:positive-moments} forces $a_i=0$ for all $i$ and the zero measure suffices. The compactness claim is then immediate. Assume henceforth $C_0>0$.

Adjoin the point $\infty$ to $Y$ (an isolated point if $Y$ is compact). On $K_j=X_j\cup\{\infty\}$ the ratios $F_i=f_i/w_*$ extend continuously with value zero at $\infty$. On the real span of $1,F_i$ there, prescribe
\begin{equation}
 L_j\left(b+\sum_i\lambda_i F_i\right)=bC_0+\sum_i\lambda_i a_i.
\end{equation}
A relation has $b=0$ by evaluation at $\infty$, and applying \eqref{ds:positive-moments} to both signs proves that $L_j$ is well defined. For a nonnegative function evaluation at $\infty$ gives $b\ge0$, so the same hypothesis gives positivity. Since the span contains $1$, positivity implies $\|L_j\|=L_j(1)=C_0$. Extend $L_j$ by Hahn--Banach with this norm. The extension is positive: for $0\le F\le1$, $L_j(F)=C_0-L_j(1-F)\ge0$. Riesz representation now gives a measure $m_j$ of mass $C_0$ on $K_j$ with the prescribed moments of the $F_i$.

Regard the $m_j$ as measures on $Y\cup\{\infty\}$. The positive measures of mass $C_0$ carried by $K_j$ and satisfying the moments form nested nonempty weakly compact sets. Their intersection contains a measure $m$ carried by $X\cup\{\infty\}$. Restrict to $X$ and put $d\nu=dm/w_*$. This is locally finite since $w_*$ is positive and continuous. The point at infinity contributes zero to every moment. For the subsequence assertion, the measures $w_*\nu_j$ have mass at most $C_0$ on the compact metric space $Y\cup\{\infty\}$. Pass to a weakly convergent subsequence there; the decreasing closed supports imply that its limit is carried by $X\cup\{\infty\}$. Restrict to $X$ and divide by $w_*$ as above. The moments pass because the ratios vanish at infinity; testing against $\varphi/w_*$ for $\varphi\in C_c(Y)$ gives vague convergence. If a fixed symmetry of $Y$ preserves all the $\nu_j$, it also preserves their vague limit. Finally, for $n$ selected constraints the vector $(a_i/C_0)_i$ is the barycentre of the probability measure $m/C_0$ under the corresponding map $(F_i)_i$ on $X\cup\{\infty\}$. Its image is compact, so Carathéodory's theorem gives the same barycentre using at most $n+1$ points. Rescale by $C_0$, discard any mass at infinity and divide by $w_*$ as before.
\end{proof}

\begin{result}[thermal separation, strong duality and reserve]{Theorem}\label{ds:E}
 Use any source in the standing fixed-charge class $(H_{w,\lambda})$, including products and rebased positive mixtures. Write $a_\beta:=\int_0^\infty\Xi_\beta\rho_C\,dt$, and for $T_0>0$ let $h,w_*,C_0$ be as in \ref{ds:M}.
\begin{enumerate}
\item[(a)] \emph{(Arbitrary closed support and decreasing supports.)} For any closed $X\subset[T_0,\infty)$, the following are equivalent:
\begin{enumerate}
\item[(i)] there exists a positive crossing measure $\nu$ supported on $X$ (which automatically obeys $\int h\,d\nu=C_0$, hence $\int w_*\,d\nu\le C_0$);
\item[(ii)] no test $g\in\operatorname{span}\{\Xi_\beta,h\}$ that is nonnegative on $X$ has $g_{\mathrm{vac}}>0$.
\end{enumerate}
If $X$ contains a terminal ray $[\tau,\infty)$, (i)--(ii) are also equivalent to absence of a strictly feasible test $g\in\overline{\mathcal A}_w$ nonnegative on $X$. Under (ii), for every finite $B\subset(0,\infty)$ there is a positive measure on $X$ with at most $|B|+1$ atoms, $\int h\,d\nu\le C_0$, and $\int\Xi_\beta\,d\nu=a_\beta$ ($\beta\in B$). If (ii) holds on decreasing closed sets $X_1\supset X_2\supset\cdots\subset[T_0,\infty)$, then a crossing measure exists on $X=\bigcap_j X_j$; moreover any sequence of crossing measures $\nu_j$ on $X_j$ has a vaguely convergent subsequence with a crossing-measure limit on $X$.
\item[(b)] \emph{(Constrained and unconstrained strong duality with attainment.)} For any compact set $F\subset(0,\infty)$ (possibly empty) put $X_\tau:=F\cup[\tau,\infty)$ and $T_F:=T_V(\tilde c;F)=\inf\{\tau>0:\exists\,g\in\overline{\mathcal A}_w,\ g_{\mathrm{vac}}>0,\ g\ge0\text{ on }X_\tau\}$ (with $T_\varnothing=T_V$). Then $0<T_V\le T_F<\infty$ and
\[
 T_F=\max\{\tau>0:\text{a positive crossing measure supported on }X_\tau\text{ exists}\}.
\]
The maximum is attained by a crossing measure $\nu_*$ on $X_{T_F}$. For the majorant at any $T_0<\min(\{T_V\}\cup F)$, $\int h\,d\nu_*=C_0$ and $\int w_*\,d\nu_*\le C_0$. For $F=\varnothing$, $\min\operatorname{supp}\nu_*=T_V$; for any crossing measure $\nu$ on $X_\tau$ with $\tau>T_V$, one has $\nu(F)>0$ (if $F=\{t_1\}$, $\nu(\{t_1\})>0$); for $F=\varnothing$ this statement is vacuous.
\item[(c)] \emph{(Reserve separation.)} Let $X\subset[T_0,\infty)$ be closed and let $\sigma$ be a positive Radon measure on $X$ with $\int_X h\,d\sigma<\infty$. There exists a crossing measure $\nu$ on $X$ with $\nu\ge\sigma$ if and only if every $g\in\operatorname{span}\{\Xi_\beta\}+\mathbb R_{\ge0}h$ nonnegative on $X$ obeys $-g_{\mathrm{vac}}\ge\int_X g\,d\sigma$.

More generally, if $X$ carries a crossing measure and $\sigma$ is a positive Radon measure on $X$ with $0<\int_X h\,d\sigma<\infty$, the largest coefficient of $\sigma$ which a crossing measure on $X$ can dominate is
\begin{equation}\label{ds:reserve-max}
 R_X(\sigma)=\inf_{\substack{g\in\operatorname{span}\{\Xi_\beta\}+\mathbb R_{\ge0}h\\
                    g\ge0\ {\rm on}\ X,\ \int_Xg\,d\sigma>0}}
              \frac{-g_{\mathrm{vac}}}{\int_Xg\,d\sigma}.
\end{equation}
The maximal coefficient is attained by a crossing measure. If $X$ contains
a terminal ray, the same infimum may be taken over all
$g\in\overline{\mathcal A}_w$ nonnegative on $X$ with positive
$\sigma$-integral (an infinite denominator gives ratio zero).
\end{enumerate}
\end{result}

\begin{proof}
(a) For (i)$\Rightarrow$(ii): by \ref{ds:M}(a), $|h(t)|\le Ce^{-4\pi\sqrt{2at}}$ and every $\Xi_\beta$ decays exponentially, so \ref{fw:crossing}(2) gives exact pairing $\int_Xg\,d\nu=-g_{\mathrm{vac}}$ for every $g\in\operatorname{span}\{\Xi_\beta,h\}$ (without assuming a terminal ray); hence $g\ge0$ on $X$ forces $g_{\mathrm{vac}}\le0$. If $X$ contains a terminal ray, \ref{fw:crossing}(1) gives the same implication for all $g\in\overline{\mathcal A}_w$. For (ii)$\Rightarrow$(i), including decreasing supports, apply \ref{ds:farkas} on $Y=[T_0,\infty)$ with weight $h$, functions $\Xi_\beta$ and targets $a_\beta$. Indeed $h>0$ and $\Xi_\beta/h\in C_0(Y)$ by \ref{ds:M}(b)--(c). Multiplication by $h$ identifies the positivity condition \eqref{ds:positive-moments} with nonnegativity of $g=bh+\sum_\beta\lambda_\beta\Xi_\beta$ on $X_j$, and its conclusion is $-g_{\mathrm{vac}}\ge0$. The lemma gives the finite-support approximants and a measure on $X=\bigcap_jX_j$ with the prescribed thermal moments and $\int h\,d\nu\le C_0$. For the full moment family this gives (Z2), and the budget implies (Z1) by \ref{ds:M}(b)--(c). Exact pairing with $h$ then gives equality in the budget. The same argument applies to the limit in the compactness clause of \ref{ds:farkas}.

(b) Positivity $0<T_V\le T_F$ was proved above ($X_\tau\supset[\tau,\infty)$). For finiteness $T_F<\infty$: if $F=\varnothing$ this was proved above; otherwise $\min F>0$. Because the unique positive zero $w\beta\log(1/\beta)/(2\pi(1-\beta^2))$ of $\Xi_\beta$ tends to $0$ as $\beta\downarrow0$, choose $b\in(0,1)$ sufficiently small that $\delta_F:=\min_{t\in F}\Xi_b(t)>0$ and $v_\beta:=g_{\mathrm{vac}}(\Xi_\beta)<0$ for $0<\beta\le b$; since $v_\gamma\sim-D_0\gamma^{-w}e^{2\pi a/\gamma}$ as $\gamma\downarrow0$ while $|\Xi_\gamma|\le1+\gamma^{-w}$ on $[0,\infty)$, choosing $\gamma\in(0,b)$ small enough makes $g_1:=\Xi_b-(2|v_b|/|v_\gamma|)\Xi_\gamma\in\overline{\mathcal A}_w$ satisfy $(g_1)_{\mathrm{vac}}=|v_b|>0$ and $g_1\ge\delta_F/2$ on $F$. Adding $\lambda\Xi_d$ with $0<d<\gamma$ and $\lambda>0$ small preserves $g_{\mathrm{vac}}>0$ and $g>0$ on $F$ while making $g>0$ on $[\tau,\infty)$ for large $\tau$, so $T_F<\infty$. Choose $T_0\in(0,\min(\{T_V\}\cup F))$ (convention $\min\varnothing=\infty$) and apply (a) to $X_{\tau_j}$ for $\tau_j\uparrow T_F$ ($\tau_j\ge T_0$): since $\tau_j<T_F$, no strictly feasible test is nonnegative on $X_{\tau_j}$, so (a) produces a crossing measure $\nu_*$ on $\bigcap_jX_{\tau_j}=X_{T_F}$. Weak duality (\ref{ds:D1}, \ref{fw:crossing}(1)) bounds every crossing-measure threshold on $X_\tau$ by $T_F$; for $F=\varnothing$ this forces $\min\operatorname{supp}\nu_*=T_V$, and if $\nu$ on $X_\tau$ ($\tau>T_V$) had $\nu(F)=0$, then $\operatorname{supp}\nu\subset[\tau,\infty)$ would contradict $\tau\le T_V$.

(c) Necessity follows from the exact pairing in (a). For sufficiency use weight $h$ as in (a); all thermal moments of $\sigma$ are finite by \ref{ds:M}(b)--(c). Put $C'_0=C_0-\int_Xh\,d\sigma$ and $a'_\beta=a_\beta-\int_X\Xi_\beta\,d\sigma$. Testing $h$ gives $C'_0\ge0$. For $b\ge0$ and $g=bh+\sum_\beta\lambda_\beta\Xi_\beta\ge0$ on $X$, the assumed inequality reads
\[
 bC'_0+\sum_\beta\lambda_\beta a'_\beta=-g_{\mathrm{vac}}-\int_Xg\,d\sigma\ge0.
\]
This is \eqref{ds:positive-moments}. \ref{ds:farkas}, including its zero-budget case, supplies a residual $\tilde\nu\ge0$ with these moments and $\int h\,d\tilde\nu\le C'_0$. Then $\nu=\sigma+\tilde\nu$ satisfies (Z2), and (Z1) follows from its $h$-budget.

For \eqref{ds:reserve-max}, exact pairing gives necessity and testing $h$ bounds the infimum above by $C_0/\int h\,d\sigma$. Existence of a crossing measure gives $-g_{\rm vac}\ge0$ for all the indicated nonnegative tests, including those with zero $\sigma$-integral. Thus at the infimum $r=R_X(\sigma)\ge0$, the preceding separation criterion applies to $r\sigma$, including the case of a saturated budget. It yields a crossing measure dominating $r\sigma$ directly. When $X$ contains a ray, \ref{fw:crossing}(1) gives necessity also for every test of the larger class; the smaller class is contained in it, so the infima coincide.
\end{proof}

\textbf{Remarks.} (i) The majorant $h$ gives a single weighted compactness budget for thermal separation. A single finite-order majorant does not control all thermal tails, but the increasing polynomial majorants of \ref{ds:LP} recover the same optimum (Remark~(c) after its proof, in Section~S10.3 of the supplement). (ii) $w_*$ is bounded above by a constant times $e^{-4\pi\sqrt{2at}}$, faster than the Cardy growth $e^{4\pi\sqrt{at}}$ (so $\int w_*\rho_C\,dt<\infty$) but slower than every $e^{-2\pi\beta t}$ (\ref{ds:M}(c)), so the limit measures satisfy (Z1) and (Z3) with $C_Z\le C_0\sup_{t\ge T_0}e^{-2\pi t}/w_*$, independent of $T$. (iii) \ref{ds:primal} below supplies a nonzero weak extremal $g_*\in\overline{\mathcal A}_w$ at every charge in the standing-source scope, so by complementary slackness (apply \ref{fw:crossing}(1) on $X_{T_F}$) every attaining crossing measure $\nu_*$ is locally finite atomic with a positive atom at $T_F$. (iv) $T_V$ is the strict infimum, so $0<T_w\le T_V=\max\tau(\nu)$ with $T_w$ the weak infimum; \suppref{wone:genlower} and, for spinless Virasoro, \suppref{vlo:J} bound $T_w$, hence $T_V$, from below, and $T_w=T_V$ for all sufficiently large $\tilde c$ (\suppref{int:strict-weak}). (v) Part~(c) is the separation mechanism behind the density-reserve theorems (\suppref{int:reserve} and \suppref{int:hb-reserve}).

\begin{result}[fixed-charge primal attainment and discreteness]{Theorem}\label{ds:primal}

Use any source in the standing fixed-charge class $(H_{w,\lambda})$, and let $F\subset(0,\infty)$ be compact (possibly empty). Put $X_\tau:=F\cup[\tau,\infty)$ and let $T_F:=T_V(\tilde c;F)=\inf\{\tau>0:\exists\,g\in\overline{\mathcal A}_w,\ g_{\mathrm{vac}}>0,\ g\ge0\text{ on }X_\tau\}$ (so $T_\varnothing=T_V(\tilde c)$). Then $0<T_V(\tilde c)\le T_F<\infty$, and:
\begin{enumerate}
\item[(a)] There exists a nonzero weak extremal $g_*\in\overline{\mathcal A}_w$ satisfying
\begin{equation}\label{ds:primal-eq}
 M[g_*]=1,\qquad g_{*,\mathrm{vac}}=0,\qquad g_*\ge0\quad\text{on }X_{T_F}.
\end{equation}
In particular $g_*$ is real-analytic on $(-a,\infty)$. Every strictly feasible
minimizing sequence normalized by $M[g_j]=1$ has a subsequence converging
uniformly on the closed strip $\{|\operatorname{Im}b|\le\frac12\}$ in the strip coordinate of \suppref{dsl:strip-fixed}(a)
(in particular locally holomorphically on the open strip) and in $M$ to such an extremal.
\item[(b)] Every positive crossing measure $\nu_*$ supported on $X_{T_F}$ is carried by the zero set $\{t\in X_{T_F}:g_*(t)=0\}$ of this same $g_*$. In particular
$F_{\rm act}:=F\cap\{g_*=0\}\cap(0,T_F)$ is finite and
$T_{F_{\rm act}}=T_F$, with exactly the same attaining measures.
Thus even a compact continuum of allowed low levels reduces at optimality
to finitely many sites (not necessarily all occupied).
\item[(c)] Consequently, $T_F\notin F$, and every attaining crossing measure $\nu_*$ on $X_{T_F}$ is locally finite atomic, with a strictly positive atom at $T_F$ ($\nu_*(\{T_F\})>0$; for $F=\varnothing$, $\min\operatorname{supp}\nu_*=T_V$ is an atom).
\item[(d)] If $E\subset(0,\infty)$ is compact and $g_*>0$ on $E$, then $T_{F\cup E}=T_F$ and every attaining measure on $F\cup E\cup[T_F,\infty)$ gives $E$ zero mass.
\end{enumerate}
For positive mixtures use the rebased parameter in the analyticity assertion and in the strip coordinate.
\end{result}
\begin{proof}[Sketch]
For normalized strictly feasible $g_j$ on $X_{T_j}$, $T_j\downarrow T_F$,
the fixed-charge strip bound \suppref{dsl:strip-fixed}(a) and Montel give
local holomorphic convergence along a subsequence. Since $t^{w-1}/V(t)\to0$
at infinity, the convergence also holds in $L^1(t^{w-1}dt)$, so the limit
$g_*$ remains Hankel-odd. The tight negative-mass bound
(\suppref{dsl:compact-mass}) gives $g_*\ne0$, $M[g_*]\le1$ and
$g_{*,\mathrm{vac}}\ge0$. Pairing via \ref{fw:crossing}(1) with an attaining
measure from \ref{ds:E} forces $g_{*,\mathrm{vac}}=0$, and the equality
clause of \suppref{dsl:compact-mass} then gives $M[g_*]=1$ (no loss of norm);
every attaining measure is carried by the analytic zero set of $g_*$.
The set $F_{\rm act}$ is finite by analyticity on a neighbourhood of the compact
set $F$. The old attaining measures are allowed on the reduced support,
and every measure on the latter is allowed on the original support, giving
the claimed equality of thresholds and optimisers.
Its isolated zeros give discreteness; maximality then excludes $T_F\in F$
and puts a support point at $T_F$. The same pairing excludes mass on any additional sites where
$g_*>0$. Full proof: Section~S10.5 of the supplement.
\end{proof}

\begin{result}{Corollary}\label{ds:E1}
 For every fixed $(w,Q)$ (and every fixed positive finite mixture in $(H_{w,\mathrm{mix}})$) and all sufficiently large $\tilde c$ there is a locally finite atomic crossing measure $\nu_*(\tilde c)$ with gap exactly $T_V(\tilde c)=T_*(\tilde c)+O(1)$, i.e.\ $\Delta_1=\Delta_{\mathrm{best}}$ exactly. In particular \GapHyp\ of \ref{sr:Sigma0}, \ref{sr:Sigma} holds for $\nu_*(\tilde c_j)$, so the spectral rigidity statements are non-vacuous and the Cardy-normalised window measures of $\nu_*(\tilde c_j)$ converge vaguely to $\mu_A$. ($\nu_*$ need not be a CFT spectrum: integrality, spin and higher-genus constraints are not imposed.)
\end{result}
\begin{proof}
\ref{ds:E}(b) and \ref{ds:primal} give a locally finite atomic crossing measure $\nu_*$ with $\min\operatorname{supp}\nu_*=T_V$, and $T_V=T_*+O(1)$ by \suppref{pmix:o1} (or {Corollary\nobreakspace  {}S8.2}; the five-term expansion is not required). The proofs of \ref{sr:Sigma0}(b) and \ref{sr:Sigma} (extended to mixtures in \suppref{pmix:rigidity}(a)) use the spectrum only through positivity, the gap \GapHyp, and the exact sum rule \ref{fw:crossing}(2) on the comb windows $\mathcal F_1$ (\suppref{ut:ideal}, \suppref{pmix:vac}, \ref{ds:D1}), whose vacuum normalisation cancels from both sides of \eqref{sr:eI}.
\end{proof}

\subsection{The infinite-order derivative limit}\label{ds:LPsec}

The derivative programmes of Refs.~\cite{hexagon-spinless,afkhami-hartman-tajdini} use the tests $e^{-2\pi t}p(t)$ with $p$ a polynomial in the odd Laguerre span. The infimum over the order of these programmes is $T_V$ throughout the fixed-charge scope above. Individual truncations give upper bounds. Put $\mu_C:=e^{-2\pi t}\rho_C\,dt$, $\mathscr L(p):=\int p\,d\mu_C$ and
\[
 P_k(t):=\frac{(-1)^kk!}{(4\pi)^k}L_k^{(w-1)}(4\pi t),\qquad \mathcal O_N:=\operatorname{span}\{P_k:\ k\text{ odd},\ k\le N\},
\]
so that $P_k$ is monic of degree $k$, $P_1=t-w/(4\pi)$, and $e^{-2\pi t}\mathcal O_N=\operatorname{span}\{\psi_k:k\text{ odd}\le N\}\subset\overline{\mathcal A}_w$. By definition $(e^{-2\pi t}p)_{\mathrm{vac}}=-\mathscr L(p)$. For a closed set $F\subset(0,\infty)$ (possibly empty) let
\[
 T_F^{[N]}:=\inf\{\tau>0:\exists\,p\in\mathcal O_N,\ p\ge0\text{ on }F\cup[\tau,\infty),\ \mathscr L(p)<0\},\qquad T^{[\infty]}_F:=\inf_NT^{[N]}_F .
\]
For $F=\varnothing$, $T^{[2P-1]}_\varnothing=T_P$ is the threshold of the programme with the first $P$ odd Laguerre modes of Section~\ref{sec:setup}, and $T^{[\infty]}_\varnothing=\inf_PT_P$. With the standing source $v$, the Laplace identity gives $\int e^{-2\pi\beta t}\rho_C\,dt=\beta^{-w}v(1/\beta)$ for $\beta>0$, so
\begin{equation}\label{ds:vac-form}
 \int\Xi_\beta\rho_C\,dt=\beta^{-w}v(1/\beta)-v(\beta),
\end{equation}
and $\mu_C$ has finite mass and $\int e^{\pi t}d\mu_C=2^wv(2)<\infty$.

Five short lemmas in Section~S10 of the supplement carry both the scalar and spinning derivative limits: the Cayley identity (\suppref{ds:cay}), positive-Laplace analytic continuation (\suppref{ds:cont}, requiring only holomorphy of $v$ on $\{\operatorname{Re}\beta>0\}$), the Laguerre moment growth bound (\suppref{ds:mom}), a positive odd-polynomial majorant on every positive ray (\suppref{dsl:positive-ray}), and a single polynomial moment-compactness lemma (\suppref{dsl:poly-compact}) shared by \ref{ds:LP}, \ref{sd:LP}, and positive mixtures.

\begin{result}[the infinite-order derivative limit]{Theorem}\label{ds:LP}
 Use any source in the standing fixed-charge class $(H_{w,\lambda})$, and let $X\subset[T_0,\infty)$ be closed with $T_0>0$. By \suppref{dsl:positive-ray}, a polynomial $p_0\in\bigcup_N\mathcal O_N$ with $\inf_Xp_0>0$ always exists (one may take $p_0=P_1$ when $T_0>w/(4\pi)$).

(i) The following are equivalent: (a) no finite odd-Laguerre test $g=e^{-2\pi t}p$, $p\in\bigcup_N\mathcal O_N$, is nonnegative on $X$ with $g_{\mathrm{vac}}>0$; (b) there is a crossing measure supported on $X$. The implication (b)$\Rightarrow$(a) holds for every set $X\subset\mathbb R$.

(ii) For closed $F\subset[T_0,\infty)$ put $X_\tau=F\cup[\tau,\infty)$ with $T_0>0$. If $T^{[\infty]}_F<\infty$, then
\[
 T_F^{[\infty]}=\max\{\tau>0:\text{a crossing measure supported on }X_\tau\text{ exists}\}.
\]

(iii) At every charge in the stated scope,
\[
 T_V=\inf_{P\ge1}T_P=\lim_{N\to\infty}T_\varnothing^{[N]}=\max\{\tau:\text{a crossing measure at gap }\tau\text{ exists}\}.
\]
\end{result}
\begin{proof}[Sketch]
(b)$\Rightarrow$(a) is {Lemma\nobreakspace  {}S10.1} with $\int g\,d\nu=-g_{\mathrm{vac}}$. For (a)$\Rightarrow$(b), the shared polynomial moment-compactness \suppref{dsl:poly-compact} (positive extension using the coercive polynomial majorants and the moment bounds of \suppref{ds:mom}) gives a positive measure $\mu$ on $X$ matching all odd moments with an exponential moment $\int e^{\epsilon t}d\mu<\infty$; {Lemma\nobreakspace  {}S10.1} and {Lemma\nobreakspace  {}S10.2} then turn $\nu=e^{2\pi t}\mu$ into a crossing measure. Part~(ii) follows by decreasing-support compactness along $\tau_n\uparrow T_F^{[\infty]}$ (Section~S10.2, or \ref{ds:E}(a)). For (iii), any $\tau$ strictly between $T_V$ and a putative larger derivative limit is strictly positive. By (i) the resulting measure on $[\tau,\infty)$ contradicts \ref{ds:D1}. Full proof: Section~S10.3 of the supplement.
\end{proof}

The common moment argument (\suppref{dsl:reserve}) also gives exact derivative separation with a prescribed positive reserve for arbitrary holomorphic sources, without assuming a reference density.

\textbf{Scope.} The statement is at fixed source and fixed charge, without rate in $N$ or uniformity in $\tilde c$; each $T_P$ is only an upper bound for $T_V$. Finiteness of $T_F^{[\infty]}$, and $T_F^{[\infty]}=T_F$, hold for every compact $F\subset(0,\infty)$ (with $X_\tau=F\cup[\tau,\infty)$ adding the terminal ray). Indeed, fix $T_0\in(0,\min(\{T_V\}\cup F))$ and $\tau>T_F$ (finite by \ref{ds:E}(b)). By \ref{ds:E}(b) no crossing measure is supported on $X_\tau\subset[T_0,\infty)$, so (i) gives $p\in\bigcup_N\mathcal O_N$ with $p\ge0$ on $X_\tau$ and $\mathscr L(p)<0$; thus $T_F^{[\infty]}\le\tau$. Since every finite test lies in $\overline{\mathcal A}_w$, also $T_F\le T_F^{[\infty]}$, so $T_F^{[\infty]}=T_F$. In particular, for every such $F$ the constrained threshold $T_V(\tilde c;F)$ equals the derivative limit. See Section~S10.3 of the supplement.

\subsection{What is not established}

\ref{ds:E} and \ref{ds:primal} establish attainment of the optimal gap by locally finite atomic positive crossing measures supported on the zero set of a common real-analytic weak extremal $g_*$ (with a positive atom at $T_V$, and at large charge with exact one-level Airy clusters and an unconditional first-atom asymptotic, \ref{sr:single-level}), whose gap for positive-product vacua is known through the five-term expansion ({Theorem\nobreakspace  {}S8.1}). Hence optimal real thermal crossing measures are locally finite atomic. The following remain open and are not claimed:
\begin{itemize}
\item An \emph{explicit} positive crossing measure or weak extremal $g_*$ attaining the optimal gap, uniqueness of either, or whether every zero of $g_*$ is occupied. Complementary slackness puts $\operatorname{supp}\nu_*\subset\{g_*=0\}$, but does not force two attaining measures to share the same atomic weights.
\item Integer multiplicities or physical CFT realization of an attaining real optimal measure: these atomic measures have free real dimensions and real, not necessarily integer, weights, and impose neither spin quantisation nor higher-genus or four-point OPE constraints. Integer-degeneracy crossing spectra attain their own optimum $\Delta_{\mathrm{best}}^{\mathbb Z}$ wherever an integer-degeneracy spectrum with positive gap exists (all large charge for products and mixtures; $c\ge c_4$ for continuous spin on the Liouville cone; under the interval enclosures of Appendix~\ref{isl:sec} for lattice spin), which equals $\Delta_{\mathrm{best}}^{\mathbb R}$ if and only if some attaining real crossing measure is integer-weighted (\suppref{int:obstr}), and lies within an exponentially small amount of $\Delta_{\mathrm{best}}^{\mathbb R}$ in the thermal problem (\suppref{int:main}). Whether strict inequality $\Delta_{\mathrm{best}}^{\mathbb Z}<\Delta_{\mathrm{best}}^{\mathbb R}$ actually occurs at a given charge remains open.
\item Equality of the strict and weak infima at small $\tilde c$ (at large $\tilde c$ they coincide for every fixed $(w,Q)$ and positive mixture, \suppref{int:strict-weak}).
\end{itemize}

\section{Rigidity at the Airy scale: what attaining \texorpdfstring{$\Aopt$}{A-opt} forces}\label{rig:sec}
\emergencystretch=3em

This appendix proves the first half of the rigidity statement of Section~\ref{sec:spectra}: a family of tests whose
threshold reaches the optimal Airy coefficient $\Aopt$ must, after rescaling to the Airy window, converge to the
equality profile of the Airy sign bound. The first zero converges
to the simple Airy threshold and each later Airy node attracts two
zeros, counted with multiplicity (\ref{rig:R}). The input is the blow-up limit of the supplement (\suppref{bl:T}) and the
equality case of the local Airy sign bound (\ref{ap:thmB}). The corresponding statement for crossing measures, which
needs a family of non-extremal tests, is proved in Appendix~\ref{sr:sec}.

We work in the fixed-weight setting \Hw\ of Appendix~\ref{n1:sec} (see \ref{n1:L4} for its Cardy weight and \suppref{ctu:O1} for the size of the gap): fix an integer $w\ge 1$ and a positive product $Q(q)=\prod_{\ell=1}^m(1-q^{\mu_\ell})=\sum_r c_r q^r$ with $m\ge 0$ and $\mu_\ell>0$ (including $m=0$, $Q\equiv 1$, with $S:=\sum_{\ell=1}^m\mu_\ell=0$), effective central charge $\tilde c\to\infty$, $a=\tilde c/12$, $t=\Delta-a$, $\varepsilon=\tilde c^{-2/3}$, Cardy weight $V=V_{w,Q}=\sum_r c_r K_{a-r}^{(w)}$, test class $\overline{\mathcal A}_w$, $M[g]=\int_0^\infty|g|V\,dt$, $g_{\mathrm{vac}}=-2\pi\int_0^\infty gV\,dt$, and tip blow-up $\Phi_{\tilde c}$ as in \suppref{bl:T}. Here $s$ is the blow-up variable, $b=\sqrt{3t/\tilde c}=\xi_*+\varepsilon s$, and $\beta=\kappa=(3K_{\mathrm{tip}}/4)^{2/3}\simeq1.58066$ is the Airy scale of \eqref{eq:airy-units}, so that $u=-\beta s$ is the Airy coordinate. Spinless Virasoro is the special case $w=1$, $Q(q)=(1-q)^2$, $\tilde c=c'=c-1$, $\overline{\mathcal A}_1=\overline{\mathcal A}$.

\textbf{Hypothesis Att (attainment of the Airy threshold).}\phantomsection\label{rig:Att} A \emph{weakly feasible} test is a nonzero $g\in\overline{\mathcal A}_w$ with $g_{\mathrm{vac}}\ge0$ that is nonnegative above some point, and $t_1(g)$ denotes its largest sign change, that is, the smallest $T$ with $g\ge0$ on $[T,\infty)$. Att says that the weakly feasible tests $g_{\tilde c}\in\overline{\mathcal A}_w$ under consideration reach the optimal Airy coefficient: $t_1(g_{\tilde c})=\bar\xi\tilde c+\Aopt\tilde c^{1/3}+o(\tilde c^{1/3})$. Att holds as soon as $g_{\tilde c}\ge0$ on $[T_{\tilde c},\infty)$ for \emph{some} thresholds $T_{\tilde c}\le\bar\xi\tilde c+\Aopt\tilde c^{1/3}+o(\tilde c^{1/3})$: then $t_1(g_{\tilde c})\le T_{\tilde c}$, and the matching lower half of Att is the Airy sign bound \ref{ap:thmB} applied to the blow-up limit (Step~1 below), with no two-edge lower bound.

\subsection{Statement}

\begin{result}[rigidity under Att at fixed $(w,Q)$]{Theorem}\label{rig:R}
Fix $(w,Q)$ in setting \Hw{} (integer $w\ge 1$, $Q(q)=\prod_{\ell=1}^m(1-q^{\mu_\ell})$ with $m\ge 0$ and $\mu_\ell>0$, including $m=0$, $Q\equiv 1$). Let $g_{\tilde c}\in\overline{\mathcal A}_w$, $g_{\tilde c}\not\equiv0$, for sufficiently large $\tilde c$ (in particular $\tilde c\ge\tilde c_0$ of \ref{n1:L4}), be weakly feasible with $x_1(g):=\sqrt{3t_1(g)/\tilde c}$ and $s_1(\tilde c):=\varepsilon^{-1}(x_1(g_{\tilde c})-\xi_*)$ satisfying \Att, i.e.\ $t_1=\bar\xi\tilde c+\Aopt\tilde c^{1/3}+o(\tilde c^{1/3})$; equivalently (Step~1), $g_{\tilde c}\ge0$ on $[T_{\tilde c},\infty)$ for some $T_{\tilde c}\le\bar\xi\tilde c+\Aopt\tilde c^{1/3}+o(\tilde c^{1/3})$. Here $t_1=t_1(g_{\tilde c})=\inf\{T\ge0:g_{\tilde c}\ge0\text{ on }[T,\infty)\}$ is the largest sign change of $g_{\tilde c}$, and the conclusions concern it, not the given threshold $T_{\tilde c}\ge t_1$; for every $\tilde c$ one has $t_1>0$ (if $g_{\tilde c}\ge0$ on $[0,\infty)$ then $\int g_{\tilde c}V\le0$ with $V>0$ forces $g_{\tilde c}\equiv0$), so $g_{\tilde c}$ takes negative values arbitrarily close to the left of $t_1$ and $t_1$ is a zero of $g_{\tilde c}$ of odd order. Then, as $\tilde c\to\infty$ along the whole family:
\begin{enumerate}
\item[(R1)] Write $E_{\tilde c}=\tilde c^{-1/3}\log\tilde c+|s_1(\tilde c)-s_1^*|$, with $s_1^*=|a_1|/\beta$. Then $s_1(\tilde c)\to s_1^*$ and $\Phi_{\tilde c}\to\Phi_*(s)=(2L_*)^{-1}\Ai(-\beta s)^2/(s-s_1^*)$ locally uniformly on $\C$, with $L_*:=\int_{a_1}^\infty\Ai(u)^2/(u-a_1)\,du$, $(2L_*)^{-1}\simeq1.2180230048$; on each fixed complex disc the convergence of the profiles and each fixed derivative has error $O(E_{\tilde c}^{1/6})$;
\item[(R2)] $\int_\R|\Phi_{\tilde c}-\Phi_*|\,ds=O(E_{\tilde c}^{1/6})$ (extend $\Phi_{\tilde c}$ by zero outside its real domain $\{b>0\}$); in particular $\lim_{R\to\infty}\limsup_{\tilde c}\int_{|s|>R}|\Phi_{\tilde c}|=0$ (all of $M[g_{\tilde c}]$ sits at the Airy scale, $t-\bar\xi\tilde c=O(\tilde c^{1/3})$), and $\gamma_{\tilde c}:=g_{\mathrm{vac}}(g_{\tilde c})/(2\pi M[g_{\tilde c}])=O(E_{\tilde c}^{1/6})$;
\item[(R3)] write $s_n:=|a_n|/\beta$ for $n\ge2$, the remaining zeros of $\Phi_*$. In the blow-up variable $s$ (zeros of $s\mapsto g_{\tilde c}(t(\xi_*+\varepsilon s))$), for every $n\ge 2$ there are exactly two zeros $s_{n,\pm}$ (a real double zero or a conjugate pair) in each sufficiently small fixed disc around $s_n$, and one simple real zero, $s_1(\tilde c)$ (the image of $t_1$), in the disc around $s_1^*$. There are no zeros on compact sets of the $s$-plane disjoint from these limiting zeros. For each fixed $n\ge2$, the distance of $s_{n,\pm}$ from $s_n$ is $O_n(E_{\tilde c}^{1/12})$, improved to $O_n(E_{\tilde c}^{1/6})$ if the zero is double (it is then automatically real, since a non-real double zero would force its conjugate and hence four zeros in the disc). The corresponding zeros $\zeta_{n,\pm}:=t(\xi_*+\varepsilon s_{n,\pm})$ of $g_{\tilde c}$ satisfy $(\zeta_{n,\pm}-\bar\xi\tilde c)\tilde c^{-1/3}\to(|a_n|/|a_1|)\Aopt$, so
\[
(\zeta_{2,\pm}-t_1)\,\tilde c^{-1/3}\to(|a_2|/|a_1|-1)\Aopt\simeq0.2070524
\]
(equally $(\zeta_{2,\pm}-t_1)\,c^{-1/3}$ when $\tilde c=c-c_{\mathrm{vac}}$ with fixed $c_{\mathrm{vac}}$; for spinless Virasoro, the second display of Conjecture~1(a) of Ref.~\cite{hexagon-spinless}).
\end{enumerate}
\end{result}

\subsection{Proof}

\textbf{Step 0 (an upper threshold bounds $s_1$ above).} For a threshold $T$ put $s(T):=\varepsilon^{-1}((3T/\tilde c)^{1/2}-\xi_*)$, so that $T=\bar\xi\tilde c+\tfrac23\xi_*\tilde c^{1/3}s(T)+\tfrac13\tilde c^{-1/3}s(T)^2\ge\bar\xi\tilde c+\tfrac23\xi_*\tilde c^{1/3}s(T)$. With $T=T_{\tilde c}\le\bar\xi\tilde c+\Aopt\tilde c^{1/3}+o(\tilde c^{1/3})$ this gives $\limsup s(T_{\tilde c})\le 3\Aopt/(2\xi_*)=|a_1|/\beta$, hence $s_1(\tilde c)\le s(T_{\tilde c})$ is bounded above with $\limsup s_1\le|a_1|/\beta$.

\textbf{Steps 1--4 (convergence to $\Phi_*$ locally uniformly and in $L^1$).} Apply the shared normalisation \suppref{bl:norm} at $m_0=1$ ($N=\Ai$, $z_1=a_1$, $\|G_{\Ai}\|_1=2L_*$, zero slack $\delta_j^+=0$; \ref{n1:L4} verifies (W1)--(W4)). Part~(a) gives $\liminf(t_1-\bar\xi\tilde c)\tilde c^{-1/3}\ge\Aopt$, which combined with Step~0 forces $s_1(\tilde c)\to s_1^*=|a_1|/\beta$ (so \Att{} holds). Part~(b) then yields $\Phi_{\tilde c}\to\Phi_*(s)=(\beta/(2L_*))G_{\Ai}(-\beta s)=(2L_*)^{-1}\Ai(-\beta s)^2/(s-s_1^*)$ locally uniformly on $\C$ and in $L^1(\R)$, with $\gamma_{\tilde c}\to0$ and no escaping mass, proving (R1) and (R2). The quantitative compact and global estimates of \suppref{bl:norm}(b), with the linear-chart error $\beta|s_1-s_1^*|$, give the rates in (R1) (compact) and (R2) (global $L^1$ and vacuum).

\textbf{Step 5 (zeros; Hurwitz).} $\Phi_*$ is real entire, $\not\equiv0$, with zeros exactly $s_1^*$ (simple: the double zero of $\Ai(-\beta s)^2$ divided by $s-s_1^*$) and $s_n$, $n\ge 2$ (double); $\Phi_*\ge 0$ on $[s_1^*,\infty)$. Fix $R>|s_1^*|$ with $R\ne|s_n|$ for all $n$, and $r>0$ so small that the discs $D(s_1^*,r)$ and $D(s_n,r)$, $|s_n|<R$, are disjoint and in $\{|s|<R\}$. On $\{|s|\le R\}\setminus\bigcup D(s_n,r)$, $|\Phi_*|\ge\delta>0$ and $\Phi_{\tilde c}\to\Phi_*$ uniformly, so for $\tilde c\ge\tilde c_0(R,r)$ $\Phi_{\tilde c}$ has no zero there; by Hurwitz's theorem (Rouch\'e on $\partial D(s_n,r)$) $\Phi_{\tilde c}$ has exactly two zeros (with multiplicity) in $D(s_n,r)$ for $n\ge 2$ and exactly one in $D(s_1^*,r)$.

Zeros of $\Phi_{\tilde c}$ are zeros of $g_{\tilde c}$: in $\Phi_{\tilde c}=\varepsilon(2\tilde c b/3)V(\tilde c b^2/3)g(t(b))/M$ the Jacobian does not vanish on a sufficiently small fixed disc about $\xi_*$, and the zero-free amplitude and uniform holomorphic Cardy asymptote of (W3) make $V(\tilde c b^2/3)$ zero-free there for all sufficiently large $\tilde c$ (for products, \ref{n1:L4}(f) gives radius $0.1$ and the explicit lower bound $|Q(e^{-4\pi b})|\ge Q(e^{-4\pi(\xi_*-0.1)})>0$); $b\mapsto t(b)$ is conformal on that disc. So $g_{\tilde c}$ has exactly these zeros $t(\xi_*+\varepsilon s)$ in the window.

\emph{Real versus complex.} $g_{\tilde c}$ is real, so non-real zeros come in conjugate pairs and the discs are symmetric about $\R$. The unique zero in $D(s_1^*,r)$ is therefore real; as $s_1(\tilde c)\to s_1^*$ and $x_1$ is a zero of odd multiplicity (the largest sign change of $g_{\tilde c}$), it is $t_1=t(x_1)$, simple. For $n\ge 2$, $D(s_n,r)\cap\R\subset(s_1(\tilde c),\infty)$ for large $\tilde c$, where $g_{\tilde c}\ge 0$, so every real zero there has even multiplicity: two distinct real simple zeros are impossible, and the two zeros are a real double zero or a pair $s_{n,+}$, $s_{n,-}=\overline{s_{n,+}}$.

\emph{Quantitative location.} In a sufficiently small disc around a zero $s_n$ of multiplicity $m_n$ ($m_1=1$, $m_n=2$ for $n\ge2$), $|\Phi_*(s)|\ge c_n|s-s_n|^{m_n}$. At a zero of the finite-charge profile, (R1) therefore bounds $|s-s_n|^{m_n}$ by $O_n(E_{\tilde c}^{1/6})$. If the zero is double, apply the same argument to $\Phi_*'$ (which has a simple zero there) and $\Phi_{\tilde c}'$. These estimates give the asserted rates without assuming any rate of spectral mass convergence.

\emph{Location.} With $\zeta=t(\xi_*+\varepsilon s)$: $\zeta-\bar\xi\tilde c=\tfrac23\xi_*\tilde c^{1/3}s+\tfrac13\tilde c^{-1/3}s^2$, so for $s\in D(s_n,r)$, $(\zeta-\bar\xi\tilde c)\tilde c^{-1/3}=\tfrac23\xi_*s+O(\tilde c^{-2/3})$. Letting $r\to 0$, $R\to\infty$ diagonally gives $(\zeta_{n,\pm}-\bar\xi\tilde c)\tilde c^{-1/3}\to\tfrac23\xi_*s_n=(|a_n|/|a_1|)\Aopt$ and, subtracting $t_1$, $(\zeta_{2,\pm}-t_1)\tilde c^{-1/3}\to(|a_2|/|a_1|-1)\Aopt$ (and when $\tilde c=c-c_{\mathrm{vac}}$ with fixed $c_{\mathrm{vac}}$, $\tilde c^{1/3}/c^{1/3}\to 1$). $\qed$

\subsection{Remarks}

\begin{itemize}
\item \textbf{The number.} $(|a_2|/|a_1|-1)\Aopt\simeq(4.0879494/2.3381074-1)\cdot 0.2766597\simeq0.2070524$ (with $a_3$ instead of $a_2$ one would get $0.3766$: the level carrying $0.20705$ is the second zero of $\Ai$). So under \Att{} the second display of Conjecture 1(a) is a consequence of the first, for the zeros of $g_{\tilde c}$, at every fixed $(w,Q)$; for the second level $t_2$ of an extremal spectrum one adds that the levels are the zeros of the optimal functional. Corrections of relative order $\tilde c^{-1/3}$ are not controlled: the quadratic term of $s\mapsto t$ contributes a term of order $\tilde c^{-2/3}$ to $(t_2-t_1)\tilde c^{-1/3}$; the compact profile estimates above control the zero locations at a weaker, fractional-power rate, but do not determine their subleading coefficients.
\item \textbf{What is used.} \suppref{bl:T} (i)--(vi), \ref{lam:thmB} (inequality and equality case, so \ref{ap:thmQ}), \ref{n1:L4}(f) for $V\ne0$ on $|b-\xi_*|\le 0.1$, and weak feasibility ($g\ge0$ on $[t_1,\infty)$, $g_{\mathrm{vac}}\ge 0$). Not used: the two-edge lower bound \suppref{wone:genlower}, the $\mathcal H_w g=-g$ structure directly (beyond the inputs to \suppref{bl:T}), any upper bound other than \Att. Because \suppref{bl:T} and the nonvanishing of $V(\tilde c b^2/3)$ on $|b-\xi_*|\le r_1$ use only the structural axioms \textup{(W1)--(W4)} on the Cardy weight (\suppsection{vlo:secJ1} of the supplement, summarised in the proof of \ref{n1:T5}), the same proof gives \ref{rig:R}, under \Att{} for the instance in question (\Att{} is supplied for fixed products and positive mixtures by \suppref{pmix:o1}), for any fixed real weight $w\ge 1$ and positive weight $V$ satisfying \textup{(W1)--(W4)} (with $g_{\mathrm{vac}}:=-2\pi\int_0^\infty gV\,dt$).
\item \textbf{Consequences and converse.} \Att{} forces $m_{\mathrm{esc}}=0$ and $\gamma=0$ (no positive far-band mass at the Airy scale, $g_{\mathrm{vac}}=o(M)$) . Local convergence $\Phi_{\tilde c}\to\Phi_*$ alone does not imply \Att: it controls the simple zero near $s_1^*$ but does not exclude later negative intervals outside every fixed window. A converse needs uniform eventual positivity beyond that zero. The local model already shows the obstruction even with $L^1$ convergence: choose $n_j\to\infty$, $\varepsilon_j\downarrow 0$ and $f_j(u):=f_*(u)-\varepsilon_j\Ai(u)^2/(u-a_{n_j})^2$; \ref{ap:thmQ} gives $\int f_j=-\varepsilon_j$ and $\|f_j-f_*\|_1=\varepsilon_j$, but $f_j(a_{n_j})=-\varepsilon_j\Ai'(a_{n_j})^2<0$ arbitrarily far into the band. This is a local-model counterexample to an inference from convergence alone, not a construction of finite-$\tilde c$ functionals.
\end{itemize}

\providecommand{\UT}[1]{\noteref{}{#1}}\providecommand{\hx}[1]{\texttt{#1}}\emergencystretch=6em
\section{Spectral rigidity at the Airy scale: what a near-extremal spectrum must look like}\label{sr:sec}

In this appendix $c'=c-1$, $a=c'/12$ and $\varepsilon=c'^{-2/3}$.
The Airy scale is $\beta=\kappa\simeq1.5806563$ from \eqref{eq:airy-units}, so that
$\Aopt=(2/3)\,\xi_*|a_1|/\beta$, with $a_n$ the zeros of $\Ai$. We use
$V$ for the Cardy weight, $\rho_C=2\pi V$ for its density and
$T_*=\bar\xi c'+\Aopt c'^{1/3}$ for the reduced Airy threshold.

This appendix proves the spectral half of the rigidity statement of Section~\ref{sec:spectra}: a positive crossing measure
(or an admissible spectrum) whose lowest level comes within $o(c'^{1/3})$ of the optimal gap is, in the Airy window and
after Cardy normalisation, the Airy quadrature measure (\ref{sr:Sigma}). It is a \emph{rigidity/uniqueness} statement: \textbf{if} an
admissible spectrum reaches $\Delta_{\mathrm{best}}-o(c^{1/3})$, it is the Airy quadrature measure in the window. It does not
say that one exists; existence at the measure level is \ref{ds:E1}. A single extremal test fixes only where the limiting
measure can sit, not its weights (see the discussion in Subsection~5), so the proof uses a family of non-extremal comb tests with
prescribed Airy-scale behaviour, introduced in Subsection~2 as \emph{designs}; Property~(P) (\ref{sr:P}) is what is needed of
them. Subsection~1 gives the dictionary between the spectrum in the variable $t$ and the window variable $u$, and the exact
sum rules that the tests are paired against; Subsection~3 states the results, Subsection~4 proves them.

\subsection*{1. Dictionary and exact identities}

For $t>0$ put $b=\sqrt{3t/c'}$, $u(t):=-\beta(b-\xi_*)/\varepsilon$ (so $u(\bar\xi c')=0$ and larger $t$ is more negative $u$; the lowest level of a near-extremal spectrum has $u\to a_1$, \ref{sr:Sigma0}), $J(t):=|dt/du|=2bc'^{1/3}/(3\beta)$. For $g\in\overline{\mathcal A}$ put $\Psi_g(u):=g(t)V(t)J(t)$ for $u<\beta\xi_*/\varepsilon$ (the range of the chart, $t=t(u)>0$) and $\Psi_g:=0$ beyond; then $\int\Psi_g\,du=\int_0^\infty gV\,dt=-g_{\mathrm{vac}}/(2\pi)$.

For an admissible spectrum $S$ without light primaries ($t_n>0$ for all $n$) put
\[
\mu_S:=\sum_n\frac{d_n}{2\pi V(t_n)J(t_n)}\,\delta_{u(t_n)},\qquad \mu_A:=\sum_n\frac{\delta_{a_n}}{\Ai'(a_n)^2}.
\]
\ref{ap:thmQ} says $\int f\,du=\int f\,d\mu_A$ on $\mathcal G$. Recall the window limit (\UT{{Lemma\nobreakspace  {}S2.11}, {Lemma\nobreakspace  {}S2.12}}; $\hat h_0$ is negligible by {Lemma\nobreakspace  {}S6.3}, $|\hat h_0|e^{c'L}\le C\sqrt{c'/x}$): for a comb design $\mathfrak D$ (\suppsection{ut:design}) with first kept site $f$, $(2/FK_c)\Psi_g\to C_*W_{\mathfrak D}(u)$ locally uniformly, $C_*$ design independent.

In the window variable $u$, \ref{fw:crossing}(1)--(3) (with $g_{\mathrm{vac}}=-2\pi\int\Psi_g\,du$ and $d\nu(t)=2\pi V(t)J(t)\,d\mu_\nu(u)$) take two forms for any crossing measure $\nu$ (in particular an admissible spectrum $S$ without light primaries, $\tau=\min\operatorname{supp}\nu$):
\begin{itemize}
\cftlabelitem{sr:P1}{Sum rule (1)} \emph{(Exact spectral Poisson summation.)} If $g\in\overline{\mathcal A}_w$ obeys $|g(t)|\le C(1+t)^{-q}e^{-4\pi\sqrt{at}}$ with $q>(w+1)/2$ (at $w=1$, $q>1$), then $\int|\Psi_g|\,d\mu_\nu<\infty$ and $\int\Psi_g\,d\mu_\nu=\int\Psi_g\,du$.
\cftlabelitem{sr:P2}{Sum rule (2)} \emph{(One-sided sum rule and complementary slackness.)} If $g\in\overline{\mathcal A}_w$ obeys $g\ge0$ on $[\tau,\infty)$, then $0\le\int g\,d\nu\le-g_{\mathrm{vac}}$; if also $g_{\mathrm{vac}}\ge0$, then $g_{\mathrm{vac}}=0$ and $g=0$ $\nu$-almost everywhere.
\end{itemize}
Combs satisfy the decay hypothesis ($|g|\le C(c)e^{-c'L}e^{-\pi x}$; {Lemma\nobreakspace  {}S5.8}; item (P1) of \ref{sr:P}), so every comb functional, feasible or not, is an exact quadrature test via \ref{sr:P1}. For attaining \emph{real} crossing measures at $T_V$, \ref{ds:primal} supplies a nonzero analytic weak extremal $g_*$ with $g_*\ge0$ on $[T_V,\infty)$ and $g_{*,\mathrm{vac}}=0$, making complementary slackness \ref{sr:P2} exact and yielding discreteness and exact one-level clusters (\ref{sr:single-level}). For arbitrary Airy-near-optimal measures (where $\tau$ may sit below $t_1(g_c)$ by $o(c'^{1/3})$), no single extremal test is nonnegative on $\operatorname{supp}\nu$, so \ref{sr:Sigma} uses the comb family of \ref{sr:P}.

\subsection*{2. The test family}

A \emph{design} $\mathfrak D=(f;d;N,\eta_*;\text{finitely many displacements})$: sites $k<f$ omitted, first kept site (simple zero) at $u_f=a_f-d$, sites $f<k\le N$ at $a_k$ (+ displacement) with detuning $\varepsilon_k=\eta_*\cdot\mathrm{gap}$, $\eta_*\in(0,\tfrac14]$ (so that $\varepsilon'_k\le\varepsilon^0_k$ in {Lemma\nobreakspace  {}S2.2} below), sites $k>N$ at the reference quantiles $c'N(\chi_k)=k-\tfrac14$ of the comb with $\eta=1/4$ (\suppsection{ut:design}). Window function (\suppsection{uc:sec}):
\[
\begin{aligned}W_{\mathfrak D}(u)&=-\Ai(u)^2(u-u_f)\frac{\prod_{k>f}\bigl((u-u_k)^2+\varepsilon_k^2\bigr)}{\prod_{k\ge 1}(u-a_k)^2},\\ \Pi_n&:=\frac{W_{\mathfrak D}(a_n)}{\Ai'(a_n)^2},\qquad V_{\mathfrak D}:=\int W_{\mathfrak D}=\sum_n\Pi_n\end{aligned}
\]
(the last equality is {Lemma\nobreakspace  {}S2.14}). $W_{\mathfrak D}>0$ on $u<u_f$ and $<0$ on $u>u_f$. For $f=1$ put $E_0:=\sum_{n\ge2}\Pi_n(0)$ and $R_1:=\prod_{k\ge2}\bigl((a_1-u_k)^2+\varepsilon_k^2\bigr)\big/(a_1-a_k)^2$; then $E_0\le C(\eta_*^2+N^{-1/3})$ ({Lemma\nobreakspace  {}S2.15}), $R_1\to1$ for ideal designs, and for $0\le d<|a_1-a_2|$ one has $V_{\mathfrak D}\le-dR_1+E_0$ ({Lemma\nobreakspace  {}S2.14}).

\begin{result}[Property (P)]{Property}\label{sr:P}
\emph{For every design $\mathfrak D$ of this form, $f\ge 1$, $d\in(-d_0,d_0)$ with $d_0:=\min(|a_1|,|a_1-a_2|)/2$, any $N\ge 1$, finitely many displaced sites $u_k=a_k+e_k$ kept on the band ($u_k<0$, i.e.\ $e_k<|a_k|$), and $c\ge c(\mathfrak D)$, there are design-normalisation constants $FK_c^{(f)}\propto c'^{4n_1/3-1/6}$ ($n_1=f-\tfrac14$) and $C_*^{(f)}=C_*\kappa_{\mathrm{comb}}^{2(f-1)}>0$ such that:} (P1) $g_{\mathfrak D}\in\overline{\mathcal A}$ with $|g|\le Ce^{-c'L}e^{-\pi x}$; (P2) $g_{\mathfrak D}>0$ on $[t_f+1,\infty)$, where $u(t_f)=u_f+O(c'^{-1/3})$; (P3) $(2/FK_c^{(f)})\Psi_{g_{\mathfrak D}}\to C_*^{(f)}W_{\mathfrak D}$ locally uniformly on $\R$; (P4) $\limsup_c(2/FK_c^{(f)})\int\Psi_{g_{\mathfrak D}}\,du\le C_*^{(f)}V_{\mathfrak D}$.
\end{result}

\emph{The same holds at every fixed $(w,Q)$ in the setting \Hw\ (Appendix~\ref{n1:sec}; \suppsection{fw:s0}): for $g_{\mathfrak D}=\frac12(h_0^{(p)}-\mathcal H_wh_0^{(p)})$ with the macroscopic bump $h_0^{(p)}$ of \suppsection{fw:s1} (absent at $w=1$), and the normalisation $FK_c^{(f)}$ carrying the factor $\mathfrak q_{w,Q}(\xi_*)$, where $\mathfrak q_{w,Q}(x):=(2x)^{w-1}Q(e^{-4\pi x})/(1-e^{-4\pi x})^2$ ($=1$ for Virasoro).}

\begin{proof}[Proof of (P)]
The designs are the finite modifications $B_D^{(f)}$ of $B_{\mathrm{ref}}^{(f)}=B^{(f)}$ of {Lemma\nobreakspace  {}S2.2}(b) ($n_1=f-\tfrac14$, $\eta_0=\tfrac14$), with the threshold $R(\mathfrak D):=4\max\{\Phi_{\max(N,f)+2},\sigma_f,\max_{f<k\le N}\sigma_k\}$, $\sigma_k:=|u_k|/\kappa_{\mathrm{comb}}$ the position of the $k$-th site ($u_k=a_k+e_k$, $e_k=0$ for an ordinary site); by {Lemma\nobreakspace  {}S5.1}(c) the reference sites $\chi_k$, $k\le\max(N,f)$, satisfy $\chi_k-\xi_*\le\lambda\Phi_k$, so every modified and reference site up to $\max(N,f)$ lies in $[\xi_*,\xi_*+R(\mathfrak D)\lambda/4]$, and no uniform-in-$f$ Airy-zero comparison is needed, nor $N\ge 2f$. The first site stays on the band because $d_0\le |a_1|/2$ and $|a_f|\ge |a_1|$. The reference-comb inputs are the general-$f$ estimates of Section~S5 of the supplement, and the steps are the general-$f$ clauses of \UT{{Lemma\nobreakspace  {}S2.2}, {Lemma\nobreakspace  {}S2.3}, {Proposition\nobreakspace  {}S2.6}, {Lemma\nobreakspace  {}S2.8}, {Proposition\nobreakspace  {}S2.9}, {Lemma\nobreakspace  {}S2.11}, {Lemma\nobreakspace  {}S2.12}, {Lemma\nobreakspace  {}S2.16}}, {Proposition\nobreakspace  {}S2.10} and~{Proposition\nobreakspace  {}S2.17} of the supplement:
\suppref{ut:Vac} with no additional real factors supplies (P1)--(P4), including the window normalization and the vacuum limit.

What is specific to the family is the Airy product. $W=-\Ai^2(u-u_f)\prod_{k\le f}(u-a_k)^{-2}\cdot\prod_{k>f}(1+z_k)$ is real entire and lies in $\mathcal G_{-(2f-1/2)}$ ($2f-\tfrac12\ge\tfrac32>1$): the first $f$ double poles cancel the double zeros of $\Ai^2$, and outside $\bigcup D_k$ the summation lemma of {Lemma\nobreakspace  {}S2.13} bounds $\prod_{k>f}(1+z_k)$ (a displaced site adds one bounded term $|z_k|\le C(\mathfrak D)$), followed by the maximum principle on $D_n$ ({Lemma\nobreakspace  {}S2.13}). By \ref{ap:corD1}, $\int W=\sum W(a_n)/\Ai'(a_n)^2$ for every real $d$ and finite displacement. Every application of (P) below uses one design at a time, where $FK_c^{(f)}$ and $C_*^{(f)}$ cancel from both sides of \eqref{sr:eI}.
\end{proof}

\subsection*{3. Statements}

\textbf{Setting.} $c_j\to\infty$; $S_j$ admissible at $c_j$ without light primaries; $\tau_j=\min_n t_n$; $\mu_j:=\mu_{S_j}$. The \emph{near-optimal gap hypothesis} \textsf{(Gap)}\phantomsection\label{sr:Gap} is
\[
 \liminf_j(\tau_j-T_*)/c_j'^{1/3}\ge 0 .
\] Since $\Delta_1(S_j)=c_j'/12+\tau_j$ and $\Delta_{\mathrm{best}}(c)=c'/12+T_V$, where $T_V=T_*+o(c'^{1/3})$ (the lower bound is {Theorem\nobreakspace  {}S4.28}, the upper bound is given by the designs in the proof of \ref{sr:Sigma0}(a)), \textsf{(Gap)} is equivalent to $\Delta_1(S_j)\ge\Delta_{\mathrm{best}}(c_j)-o(c_j^{1/3})$.

\begin{result}{Theorem}\label{sr:Sigma0}
Under \GapHyp: (a) $\tau_j=T_*+o(c_j'^{1/3})$; i.e.\ $u(\tau_j)\to a_1$. (b) For every $\rho>0$, $\liminf_j\mu_j([a_1-\rho,a_1+\rho])\ge 1/\Ai'(a_1)^2$.
\end{result}

\begin{result}{Theorem}\label{sr:Sigma}
Under \GapHyp:
\begin{enumerate}
\item (compactness) $\mu_j(K)\le C_K$ for every compact $K\subset\R$; hence every subsequence has a further subsequence with a vague limit $\mu$, supported in $(-\infty,a_1]$.
\item (concentration) every vague limit $\mu$ is supported on $\{a_n:n\ge 1\}$: $\mu=\sum_n x_n\,\delta_{a_n}/\Ai'(a_n)^2$.
\item (weights) $x_n=1$ for every $n$ (\ref{sr:WR}); hence $\mu_j\to\mu_A$ vaguely along the whole sequence, and for every design, $\limsup_j\int_{u<-R}(2/FK_c)\Psi\,d\mu_j\to 0$ as $R\to\infty$ (no positive pairing mass escapes).
\end{enumerate}
\end{result}

\begin{result}[spectrum in $t$]{Corollary}\label{sr:cor}
For fixed $n$ and a fixed $r>0$ small enough that the closed window isolates $a_n$ from all other Airy nodes, let $\mathcal C_n$ be the primaries with $|u(t_j)-a_n|<r$. Then $\sum_{\mathcal C_n}d_j/(2\pi V(t_j))=(2\xi_*/(3\beta))c'^{1/3}(1+o(1))/\Ai'(a_n)^2$, $2\xi_*/(3\beta)\simeq0.118326$; their positions satisfy $(t-\bar\xi c')c'^{-1/3}=(|a_n|/|a_1|)A_{\mathrm{opt}}+O(r)+o(1)$; for every $\delta>0$ and compact $K\subset\R$, for $j$ large every primary with $u(t_i)\in K$ and window weight $d_i/(2\pi V(t_i)J(t_i))\ge\delta$ (the atom of $\mu_j$; equivalently, with $\rho_C:=2\pi V$, $d_i/\rho_C(t_i)\ge\delta J(t_i)\asymp\delta c'^{1/3}$) lies in some $\mathcal C_n$; the barycentres of $\mathcal C_1$, $\mathcal C_2$ for the Cardy-normalised weights $d_j/(2\pi V(t_j))$ satisfy $(\bar t_2-\bar t_1)c'^{-1/3}\to(|a_2|/|a_1|-1)A_{\mathrm{opt}}\simeq0.20705$, the second display of Conjecture~1(a) of Ref.~\cite{hexagon-spinless}, for the \emph{levels of the spectrum}. If every cluster is a single level, $d_n/(\rho_C(t_n)(t_{n+1}-t_{n-1})/2)\to R_n:=1/(\Ai'(a_n)^2\cdot(|a_{n+1}|-|a_{n-1}|)/2)$, which is $0.9744$, $0.9900$, $0.9947$, $0.9967$ for $n=2,\dots,5$ and $\to 1$ .

The raw degeneracy of the first cluster is $D_1(r):=\sum_{\mathcal C_1}d_j$ (for a crossing measure, $\nu_j$ of the window). It is not $e^{\frac23\operatorname{arcsinh}(1)c'}$ up to powers of $c'$: for fixed small $r$ and $j$ large,
\begin{equation}\label{sr:eD1}
 \log D_1(r)=\tfrac23\operatorname{arcsinh}(1)\,c'+\frac{2\pi|a_1|}{3\beta}\,c'^{1/3}+O\bigl(rc'^{1/3}+\log c'\bigr),
\end{equation}
with the implied constant independent of $r$, so a slowly shrinking window $r=r_j\downarrow0$ gives the same two exponential orders with remainder $o(c'^{1/3})$. The $c'^{1/3}$ term is the Airy shift of the cluster above the tip (at $u=a_1<0$) and is a stretched exponential factor, present even if the cluster is a single level. The barycentre statement above concerns Cardy-normalised weights, because a satellite level of vanishing normalised weight in the window can dominate the raw weight.
\end{result}

\subsection*{4. Proofs}

The window argument (\ref{sr:window-pairing}) also applies when the limiting support consists of one prescribed site and a half-line, as in \ref{gt:2.6}. The window-pairing and weight-recovery lemmas \ref{sr:window-pairing} and \ref{sr:WR} are \ref*{P1-ft:WP} and \ref*{P1-ft:WR} of Paper~I, recalled in Appendix~\ref{app:recalled} without proof; here the pairing hypothesis holds with equality, by \ref{sr:P1}.

\begin{proof}[Proofs of \ref{sr:Sigma0} and \ref{sr:Sigma}]
\emph{Upper gap bound.} Use $f=1$, $d\in(0,d_0)$ and undisplaced pairs. At fixed $d$, the vacuum integral tends to $-d$ as $N\to\infty$, $\eta_*\to0$, since $R_1\to 1$ and $E_0\to0$. Choose a fixed design with negative integral. By (P2) and (P4) it excludes every gap above $t_f+1$, with $u(t_f)=a_1-d+O(c'^{-1/3})$. Thus both $T_V$ and $\tau_j$ have upper bounds $T_*+c_*d\,c'^{1/3}+O(1)$, where $c_*=2\xi_*/(3\beta)$. Send $d$ to zero after taking the large-$c'$ limit. With \GapHyp\ this proves \ref{sr:Sigma0}(a); the bound for $T_V$ also gives the equivalence used in \GapHyp, using the lower bound of {Theorem\nobreakspace  {}S4.28}.

\emph{Compactness.} Use the normalized densities $U_j=(2/FK_c)\Psi_g/C_*$. Properties (P1)--(P4) and \ref{sr:P1} give the hypotheses of \ref{sr:window-pairing} with $S=(-\infty,a_1]$. The design with $f=1$ and $d<0$ is strictly positive on $S$. Thus the sequence is locally bounded, and every vague limit $\mu$ is supported on $S$.

\emph{Identification of the limit.} \suppref{ut:Vac} with $(f,r)=(1,0)$ gives (P1)--(P4) for every window of $\mathcal F_1$ (\suppref{ut:ideal}), that is for an arbitrary terminal site $q<0$ and finitely many displaced pairs, not only $q=a_1-d$ with $|d|<d_0$. So $\mu$ satisfies \eqref{sr:eI} for every $W\in\mathcal F_1$, and by \suppref{ut:ideal}(b) for every ideal window. Take $N=\Ai$ and $m=1$ in \ref{sr:WR}, so that $G=\Ai^2/(a_1-u)$ is the ideal window with $q=a_1$, $b_k=a_k$, and take $R\in\mathcal R$. Then $RG$ is an ideal window with $m=1$ whose terminal zero is $p$ near $a_1$ (type (i)), or $q$ with one pair centre $b$ in place of $a_k$ (type (ii)). By Airy quadrature (\ref{ap:thmQ}), $\int RG\,du=\sum_nRG(a_n)/\Ai'(a_n)^2$. So \ref{sr:WR} gives $\mu=\mu_A$, and $\mu_j\to\mu_A$ along the whole sequence. Vague convergence tested against a continuous bump taking value $1$ at $a_1$ and supported in $(a_1-\rho,a_1+\rho)$ gives \ref{sr:Sigma0}(b). Airy quadrature gives equality in \eqref{sr:eI} for every design, so the last assertion follows from \ref{sr:window-pairing}.
\end{proof}

\begin{proof}[Proof of the Corollary]
Vague convergence to $\mu_A$: $\mu_j((a_n-r,a_n+r))\to 1/\Ai'(a_n)^2$ since neither endpoint carries limiting mass, $\mu_j(K\setminus\bigcup D(a_n,r))\to 0$, and $t=\bar\xi c'+(2\xi_*/3)c'^{1/3}(-u/\beta)+O(c'^{-1/3}u^2)$, $J=(2\xi_*/(3\beta))c'^{1/3}(1+O(c'^{-2/3}u))$; a primary with window weight $d_i/(2\pi V(t_i)J(t_i))\ge\delta$ and $u(t_i)\in K$ outside the discs would give $\mu_j(K\setminus\bigcup D)\ge\delta$, impossible for $j$ large. On the fixed window $J/c'^{1/3}\to2\xi_*/(3\beta)$ uniformly, so the Cardy-normalised total weight divided by $c'^{1/3}$ has the stated limit without an $O(r)$ loss. The first moment in $u$ on this window likewise tends to $a_n/\Ai'(a_n)^2$ by boundedness and the same endpoint condition. Multiplying by the uniformly convergent rescaled Jacobian and using the energy chart shows that the Cardy-normalised barycentre in scaled energy tends to $-2\xi_*a_n/(3\beta)$.

For \eqref{sr:eD1}: $D_1(r)=\int_{|u-a_1|<r}\rho_CJ\,d\mu_j$ with $\mu_j(D(a_1,r))\to1/\Ai'(a_1)^2\in(0,\infty)$. With $x=b$ one has $c'L(x)=\tfrac23\operatorname{arcsinh}(1)c'-\tfrac{2\pi}3u\,c'^{1/3}/\beta$ exactly, and \ref{n1:L4}(f) with $J=2xc'^{1/3}/(3\beta)$ gives, uniformly for $|u|\le R$,
\begin{equation}\label{sr:eRJ}
 \rho_CJ=\frac{2\sqrt x}{\sqrt3\,\beta}(2x)^{w-1}Q(e^{-4\pi x})\,c'^{-1/6}e^{c'L(x)}\bigl(1+O(c'^{-1})\bigr),
\end{equation}
whose prefactor is bounded above and below. On $|u-a_1|<r$ this is \eqref{sr:eD1}, and a diagonal choice $r_j\downarrow0$ gives the $o(c'^{1/3})$ form.
\end{proof}

\begin{result}[exact one-level Airy clusters and first mass]{Corollary}\label{sr:single-level}

Fix $(w,Q)$ in setting \Hw\ (with $A(x):=Q(e^{-4\pi x})$ and $\tilde c$ in place of $c'$) or a positive finite mixture in setting $(H_{w,\mathrm{mix}})$ (with the un-rebased amplitude $A(x):=A_{\mathrm{orig}}(x)$ and $n=\tilde c$).
\begin{enumerate}
\item[(a)] \emph{(Real optimisers have exact one-level Airy clusters.)} For every fixed integer $K\ge1$ and every $R_K\in(|a_K|,|a_{K+1}|)$, there is $\tilde c_K<\infty$ such that for every $\tilde c\ge\tilde c_K$, there exist $K$ points $T_V(\tilde c)=t_1^*(\tilde c)<t_2^*(\tilde c)<\dots<t_K^*(\tilde c)$ (independent of the choice of attaining crossing measure; $T_{\mathrm{mix}}$ for mixtures) such that every attaining crossing measure $\nu_*$ at $\tilde c$ has support inside $\{t\ge T_V:|u(t)|\le R_K\}$ equal to $\{t_1^*,\dots,t_K^*\}$. In particular, each of the first $K$ Airy clusters of every attaining real crossing measure is a single atom, $t_1^*=T_V$ is a simple zero and $t_2^*,\dots,t_K^*$ are double zeros of every weak extremal $g_*$ from \ref{ds:primal}. At the first atom $u(t_1^*)=a_1+O(\tilde c^{-1/3})$, and for each fixed $2\le k\le K$, $u(t_k^*)=a_k+O_k(\tilde c^{-1/18}(\log\tilde c)^{1/6})$ (the quantitative position estimates stated in the proof of \suppref{dsl:hb-clusters}). For $K\ge2$, $(t_2^*-t_1^*)\tilde c^{-1/3}\to(|a_2|/|a_1|-1)A_{\mathrm{opt}}\simeq0.2070524$. The local density ratios obey $d_k/(\rho(t_k^*)\frac12(t_{k+1}^*-t_{k-1}^*))\to R_k$ ($2\le k<K$) uniformly over all attaining measures, and the first atomic weight $d_1:=\nu_*(\{T_V\})$ obeys, uniformly over all attaining measures,
\begin{equation}\label{sr:ed1-exact}
 \frac{d_1}{\rho(T_V)J(T_V)}\longrightarrow\frac1{\Ai'(a_1)^2},
\end{equation}
and hence, with $b_{\tilde c}:=c_0^*(w,Q)$ for fixed $(w,Q)$ (and $b_{\tilde c}:=T_{\mathrm{mix}}(\tilde c)-T_*(\tilde c)=O(1)$ for positive mixtures),
\begin{equation}\label{sr:ed1-asym}
 d_1\sim\frac{2\sqrt{\xi_*}(2\xi_*)^{w-1}A(\xi_*)}{\sqrt3\,\beta\,\Ai'(a_1)^2}\,\tilde c^{-1/6}
 \exp\!\left[\frac23\operatorname{arcsinh}(1)\,\tilde c+\frac{2\pi|a_1|}{3\beta}\,\tilde c^{1/3}+\frac{\pi}{\xi_*}\,b_{\tilde c}\right].
\end{equation}
\item[(b)] \emph{(Total first-cluster mass for exponentially near-optimal spectra.)} Fix $r\in(0,|a_1-a_2|)$ and $\gamma>2\pi r/(3\beta)$. For any sequence of crossing measures $\nu_j$ at $\tilde c_j\to\infty$ whose gaps satisfy $\tau_j\ge T_V(\tilde c_j)-\eta_j$ with $0\le\eta_j\le e^{-\gamma\tilde c_j^{1/3}}$ (in particular, the integer-degeneracy spectra of \suppref{int:main}), the raw first-cluster mass $D_1(r;\nu_j):=\nu_j(\{t:|u(t)-a_1|<r\})$ satisfies \eqref{sr:ed1-exact} and \eqref{sr:ed1-asym} in place of $d_1$.
\end{enumerate}
\end{result}
\begin{proof}[Sketch]
For (a), \ref{ds:primal} gives a weak extremal $g_{*,\tilde c}$ whose zero set carries every attaining measure $\nu_*$; \ref{rig:R}(R3) gives one simple real zero in $D(a_1,r)$ (which must be $T_V$, since $g_{*,\tilde c}(T_V)=0$) and at most two zeros counting multiplicity in each $D(a_k,r)$, $2\le k\le K$, with none elsewhere in $|u|\le R_K$. Spectral rigidity (\ref{sr:Sigma}, \suppref{pmix:rigidity}(a)) forces positive mass in every $D(a_k,r)$ uniformly over attaining measures, ruling out non-real conjugate pairs and leaving a single real double zero $t_k^*$. Evaluating \eqref{sr:eRJ} at $T_V=T_*+b_{\tilde c}+o(1)$ yields \eqref{sr:ed1-asym}. For (b), pairing $g_{*,\tilde c_j}$ with $\nu_j$ via \ref{fw:crossing}(1) and using the positive slope close to the first zero and a positive lower bound for the limiting profile on the rest of the band side of the window gives $\int_{W_1(r)}(t-T_V)_+\,d\mu_j\le C'\eta_j$; The convex chord bound for $e^{qy}-1$ on a window of width $\ell_Vr\tilde c_j^{1/3}+o(\tilde c_j^{1/3})$, with $q=\pi/\xi_*+o(1)$, converts this moment bound into the stated raw-mass limit. The general HB version also controls higher clusters by a second moment (\suppref{dsl:hb-mass}). Full proofs: \suppref{dsl:one-level-clusters} and \suppref{dsl:near-opt-mass} in Section~S10.5 of the supplement.
\end{proof}

\subsection*{5. Why this needs a family, and how it sits with the rigidity, threshold and quadrature theorems}

\begin{itemize}
\item \textbf{Support and weights.} A single extremal functional vanishes at every support node, so its crossing pairing leaves the node weights free; moving a zero to either side of a node, and detaching the pair there, fixes the weight (\ref{sr:WR}). Local mass bounds do not give convergence of the full pairing; the band sign gives the one-sided limit \eqref{sr:eI}, which suffices for \ref{sr:WR}, and equality for the Airy measure then gives convergence of the full pairing.
\item \textbf{Consistency with \ref{rig:R}.} The zeros of a near-optimal functional (\noteref{}{item (R3) of \ref{rig:R}}) and the support of $\mu$ coincide (both $\{a_n\}$); \ref{sr:P2} explains why for $\tau\ge t_1(g_c)$. \ref{sr:Sigma} is the statement for $\tau$ below $t_1(g_c)$ by $o(c'^{1/3})$.
\end{itemize}

\subsection*{6. Numerical comparison}

Ref.~\cite[\S5.3(d)]{hexagon-spinless} reports that $d_n/(\rho_C(t_n)\cdot\tfrac12(t_{n+1}-t_{n-1}))$ is $1-10^{-6}$ deep in the band and $0.98$ at $n=2$. The Airy limit $R_2\simeq0.9744$ agrees with $0.98$ to $0.6\%$ at finite $c$, and the deep-band value $1$ is the Airy $R_n\to 1$ (Corollary). The quoted finite-$c$ comparison is numerical. The Airy limits follow from \ref{sr:cor}. The first spacing is that of \ref{rig:R}(R3).

\subsection*{7. Not claimed, open}

\begin{itemize}
\item For arbitrary $o(c'^{1/3})$-near-optimal crossing measures (or integer-degeneracy spectra), that clusters are single levels (for attaining \emph{real} crossing measures, each fixed Airy cluster is a single level by \ref{sr:single-level}(a), and exponentially near-optimal spectra satisfy the sharp total first-cluster mass asymptotic \ref{sr:single-level}(b)). Also open: rates for the spectral masses and for arbitrary near-optimal measures, uniformity in $n\sim c'^{1/3}$, and finite-$c$ corrections ($O(c'^{-1/3})$ corrections to $R_n$ and to $t_n$; the exponential sensitivity of $V(t_n)$ to $t_n$ at fixed $u$ means they cannot be read off from the limit).
\item Uniqueness of the attaining real crossing measure, and whether any attaining real crossing measure has integer multiplicities. Integer-degeneracy spectra attain their own optimum $\Delta_{\mathrm{best}}^{\mathbb Z}$ wherever an integer-degeneracy spectrum with positive gap exists (all large charge for products and mixtures; $c\ge c_4$ for continuous spin; under the ISL enclosure inputs for lattice spin). In each setting, whenever the integer optimum is attained as above, it equals the corresponding real optimum if and only if some attaining real optimiser is locally finite atomic with integer weights (\suppref{int:obstr}). For the fixed thermal products and positive mixtures of \ref{sr:single-level}, the integer optimum lies within an exponentially small amount of the real optimum by \suppref{int:main}, so at large charge both \GapHyp\ and the exponentially small gap premise of \ref{sr:single-level}(b) hold for thermal integer optimisers. The continuous-spin bound \suppref{int:cont-spin} and the integer-spin lattice bound \suppref{int:int-spin} give proximity at Airy order but do not establish this exponential accuracy.
\end{itemize}

\emergencystretch=4em
\section{Hermite--Biehler spectral thresholds and the Clark two-level curve}\label{gt:sec}
\providecommand{\gG}{\mathcal{G}}
\providecommand{\vep}{\varepsilon}
\providecommand{\tf}{\tfrac}
\providecommand{\fD}{\mathfrak{D}}
\providecommand{\xb}{\bar\xi}
\providecommand{\pa}{\psi_\alpha}
\providecommand{\hh}{\hat h}
\providecommand{\al}{\alpha}
\providecommand{\oo}{\infty}

This appendix states the general scalar Hermite--Biehler spectral theorem (\ref{gt:hb})—covering both fixed positive-product vacua $(H_w)$ and positive finite mixtures $(H_{w,\mathrm{mix}})$, at the canonical Airy level ($m_0=1$) and at every prescribed intrinsic Hermite--Biehler level ($m_0\ge2$)—and records the Clark two-level boundary of Section~\ref{sec:spectra} as its worked $m_0=2$ corollary (\ref{gt:2.1} and \ref{gt:2.4}). The Hermite--Biehler and Clark quadratures (\ref{gt:1.0}, \ref{gt:1.0pp}, \ref{gt:1.1}--\ref{gt:1.2}, \ref{lem:hb-uniqueness}) are recalled from Paper~I in Appendix~\ref{app:recalled}, together with the class $\gG$ and \ref{lam:thmB}, \ref{ap:thmD}, \ref{ap:thmQ}. The same Clark mechanism, applied to the Airy class, underlies the prescribed-shell Cohn--Elkies analysis (\ref*{P1-thm:ce-shell-gap} and its consequences) of the companion paper~\cite{sign-uncertainty}.

Write $n$ for the effective charge $\tilde c$ ($c'$ for Virasoro),
$\xi_*=\operatorname{arcsinh}(1)/\pi$, $\xb=\xi_*^2/3$ and
$\beta=\kappa\simeq1.5806563099$ from \eqref{eq:airy-units}.
The Airy coordinate is $u_n(t)=-\beta n^{2/3}(\sqrt{3t/n}-\xi_*)$.
Its conversion to dimension uses $c_*=\ell_V=2\xi_*/(3\beta)\simeq0.11832635$, so
$\Aopt=c_*|a_1|\simeq0.2766597045$.

\subsection*{The scalar Hermite--Biehler spectral theorem}

\begin{result}[scalar Hermite--Biehler thresholds and spectral rigidity]{Theorem}\label{gt:hb}
Fix either $(w,Q)$ in setting \Hw\ of Appendix~\ref{n1:sec} or a positive finite mixture in setting $(H_{w,\mathrm{mix}})$ of \suppsection{pmix:sec}, with Cardy density $\rho$ and normalised window measure $\mu_\nu=(u_n)_*(d\nu/(\rho J_n))$. Fix real polynomials $P,Q_{\mathrm{HB}}$, not both zero, with $Q_{\mathrm{HB}}+iP$ Hermite--Biehler, and put $N=P\Ai+Q_{\mathrm{HB}}\Ai'$, $D=P(P+Q_{\mathrm{HB}}')-Q_{\mathrm{HB}}(P'+uQ_{\mathrm{HB}})$, intrinsic index $m_0=\max(2\deg P+1,2\deg Q_{\mathrm{HB}}+2)\ge1$, ordered simple zeros $z_1>z_2>\cdots$ ($z_{m_0}\le a_1<0$), quadrature weights $\omega_k=D(z_k)/N'(z_k)^2>0$, and extremal $G_N(u)=N(u)^2/\prod_{i=1}^{m_0}(z_i-u)\in\gG$.
\begin{enumerate}
\item[(1)] \emph{(Canonical Airy level, $m_0=1$, $N$ proportional to $\Ai$.)} The optimal gap obeys $T_{\mathrm{opt}}(n)=\xb n+\Aopt n^{1/3}+O(1)$, is attained by locally finite atomic crossing measures supported on the zero set of a common analytic weak extremal (\ref{ds:E}, \ref{ds:primal}), equals the infinite-order derivative LP limit (\ref{ds:LP}) and (for large $n$) the weak infimum (\suppref{int:strict-weak}). Near-optimal functionals (those satisfying \Att) obey $L^1$ and Hurwitz rigidity (\ref{rig:R}(R1)--(R3); its rates are not used here), near-optimal crossing measures (those satisfying (Gap) of \ref{sr:Sigma}) satisfy $\mu_{\nu_j}\to\mu_A=\sum_{k\ge1}\delta_{a_k}/\Ai'(a_k)^2$ vaguely (\ref{sr:Sigma}), and real optimisers have exact one-level Airy clusters with unconditional first-atom asymptotic (\ref{sr:single-level}).
\item[(2)] \emph{(Prescribed Hermite--Biehler levels, $m_0\ge2$.)} Prescribe $m_0-1$ sites $s_{j,n}=\xb n-c_*z_jn^{1/3}+r_{j,n}$ with $r_{j,n}=o(n^{1/3})$ ($1\le j<m_0$), and let $B_n$ be the maximal terminal threshold of a positive crossing measure supported on $X_\tau:=\{s_{1,n},\dots,s_{m_0-1,n}\}\cup[\tau,\oo)$. For all sufficiently large $n$, $B_n$ is attained by a locally finite atomic crossing measure (\ref{ds:E}, \ref{ds:primal}), equals the infinite-order constrained derivative LP limit (\ref{ds:LP}) and the constrained weak infimum (\suppref{int:hb-reserve}), carries a linear ray reserve below $B_n$ (\suppref{int:hb-reserve}), and satisfies
\begin{equation}\label{gt:hb-thresh}
 B_n=\xb n-c_*z_{m_0}n^{1/3}+o(n^{1/3});
\end{equation}
when the prescribed offsets are bounded ($|r_{j,n}|\le R_{\mathrm{off}}$), the lower side sharpens to $B_n\ge\xb n-c_*z_{m_0}n^{1/3}-D_-(P,Q_{\mathrm{HB}},R_{\mathrm{off}})$ (\suppref{wone:ftlfw}; no $O(1)$ upper remainder is claimed for $m_0\ge2$). Along any sequence of crossing measures $\nu_j$ on $X_{\tau_j}$ with $\tau_j\ge\xb n_j-c_*z_{m_0}n_j^{1/3}-o(n_j^{1/3})$, $\mu_{\nu_j}\to\sum_{k\ge1}\omega_k\delta_{z_k}$ vaguely; in particular every prescribed site $s_{1,n},\dots,s_{m_0-1,n}$ carries strictly positive mass (normalised weight $\to\omega_i>0$) for large $n$. At optimality every fixed HB cluster is a single atom, with common locations for all attaining measures and simple or double extremal zeros according to the intrinsic index (\suppref{dsl:hb-clusters}); that result also shows exact inactivity of additional sites in positive lobes. Integer degeneracies with the prescribed locations unchanged attain the terminal threshold up to $\exp[-L(\xi_*)n+O(n^{2/3})]$ (\suppref{int:hb-integer}). Moreover, any sequence of normalised weakly feasible tests nonnegative on $X_{\tau_j}$ with $\tau_j\le\xb n_j-c_*z_{m_0}n_j^{1/3}+o(n_j^{1/3})$ converges locally uniformly and in $L^1$ to the extremal profile $\Phi_N(s)=(\beta/\|G_N\|_1)G_N(-\beta s)$ (\suppref{bl:norm}).
\end{enumerate}
\end{result}
\begin{proof}
Viewing a fixed product $(w,Q)$ as the single-component mixture $s=1,d_1=1,r_1=0,Q_1=Q$, parts~(1) and~(2) assemble \suppref{pmix:o1}, \suppref{pmix:duality}, \suppref{pmix:rigidity} (which proves the Hermite--Biehler upper exclusion and rigidity from two-simple-zero windows, the Airy product-space theorem and \ref{sr:WR}), \suppref{wone:ftlfw} (bounded-offset lower bound), \suppref{bl:norm} (functional necessity and $L^1$ convergence, matching Paper~I \ref*{P1-ft:C5d}), \ref{ds:primal}, \ref{sr:single-level}, \suppref{dsl:hb-clusters}, \suppref{int:hb-reserve} and \suppref{int:hb-integer}.
\end{proof}

\subsection*{Worked corollary: the Clark two-level curve}

The case $m_0=2$ with $(P,Q_{\mathrm{HB}})=(\cos\al,-\sin\al)$ ($\al\in(-\pi/2,\pi/2]\setminus\{0\}$), $N=\pa=\Ai\cos\al-\Ai'\sin\al$, yields a one-parameter curve relating a single prescribed first level to the optimal second level.

\begin{result}[the Clark two-level curve]{Theorem}\label{gt:2.1}
In the setting of \ref{gt:hb} (any fixed $(w,Q)$ or positive finite mixture), let $n_j\to\oo$ and let $g_j\in\overline{\mathcal A}_w\setminus\{0\}$ be weakly feasible ($g_{j,\mathrm{vac}}\ge0$, $g_j\ge0$ on $[\tau_j,\oo)$) with $g_j(t_{1,j})\ge0$ at $t_{1,j}=\xb n_j+A_1n_j^{1/3}+o(n_j^{1/3})$, $A_1<\Aopt$. Put $u_1:=-A_1/c_*$, $\al=\al(u_1)$, and $z_n=z_n(\al)$. Then
\begin{equation}\label{gt:clark-curve}
 \liminf_{j\to\oo}\frac{\tau_j-\xb n_j}{n_j^{1/3}}\ \ge\ A_2^*(A_1):=c_*\,|z_2(\al(-A_1/c_*))|\ \in\ (\Aopt,\,c_*|a_2|).
\end{equation}
The curve $A_2^*$ is real-analytic on $(-\oo,\Aopt)$ with $0<(A_2^*)'<1$ (hence globally $1$-Lipschitz, with strictly decreasing spacing $A_2^*(A_1)-A_1$). It satisfies $\lim_{A_1\to-\oo}(A_2^*(A_1)-\Aopt)\sqrt{|A_1|}=c_*^{3/2}$, and has right endpoint $A_2^*(\Aopt^-)=c_*|a_2|\simeq0.4837121169$ (so $A_2^*(\Aopt^-)-\Aopt=c_*(|a_2|-|a_1|)\simeq0.2070524125$, the two-node spacing of \ref{rig:R}(R3)). At equality $(\tau_j-\xb n_j)n_j^{-1/3}\to A_2^*(A_1)$, the normalised blow-up profiles converge locally uniformly and in $L^1$ to $\Phi_{\pa}(s)=(\beta/\|g_\al\|_1)g_\al(-\beta s)$, where $g_\al(u)=\pa(u)^2/((u-u_1)(u-z_2))$.
\end{result}
\begin{proof}
The lower bound \eqref{gt:clark-curve} and the equality-profile $L^1$ convergence are \suppref{bl:norm} (equivalently \ref*{P1-ft:C5d}) at $m_0=2$, $N=\pa$. For the shape of $A_2^*$, apply the Clark-node motion result of
Paper~I (\ref*{P1-lem:clark-node-motion})
with $j=1,k=2$ and $A_i=-c_*z_i$.
The slope lies in $(0,1)$ and $z_2\to a_2$ as $u_1\downarrow a_1$;
as $u_1\to\infty$, $a_1-z_2\sim u_1^{-1/2}$, giving the stated
coefficient after rescaling.
\end{proof}

\begin{result}[sharp two-level boundary, existence, exclusion, and Clark rigidity]{Corollary}\label{gt:2.4}\label{gt:2.5}\label{gt:2.6}
In the setting of \ref{gt:hb} (any fixed $(w,Q)$ or positive finite mixture), fix $A_1<\Aopt$ and set $u_1=-A_1/c_*$, $\al=\al(u_1)$, $z_k=z_k(\al)$, $K_k=K(z_k,z_k)$. Let $t_{1,n}=\xb n+A_1n^{1/3}+r_n$ with $r_n=o(n^{1/3})$.
\begin{enumerate}
\item[(a)] \emph{(Sharp leading-order boundary, existence and exclusion.)} The maximal terminal threshold $T_2(n;t_{1,n})$ of a positive crossing measure on $\{t_{1,n}\}\cup[T_2,\oo)$ satisfies $T_2(n;t_{1,n})=\xb n+A_2^*(A_1)n^{1/3}+o(n^{1/3})$, sharpened for $A_{1,n}:=(t_{1,n}-\xb n)/n^{1/3}$ in any fixed compact $J\subset(-\oo,\Aopt)$ to the moving-site lower bound $T_2(n;t_{1,n})\ge\xb n+A_2^*(A_{1,n})n^{1/3}-D_J$ (\ref{se:3.2}). In particular, for every fixed $A_2<A_2^*(A_1)$ and large $n$ there exists a positive crossing measure supported in $\{t_{1,n}\}\cup[\xb n+A_2n^{1/3},\oo)$ with strictly positive mass at $t_{1,n}$ (whenever $A_2>\Aopt$, and hence for any lower $A_2$ by passing to an intermediate $\widetilde A_2$), while for every fixed $A_2>A_2^*(A_1)$ and large $n$ there is a strictly feasible exclusion test $g\in\overline{\mathcal A}_w$ with $g(t_{1,n})>0$ and $g>0$ on $[\xb n+A_2n^{1/3},\oo)$ (excluding every admissible spectrum with lowest level at $t_{1,n}$ and all others above $\xb n+A_2n^{1/3}$).
\item[(b)] \emph{(Clark-measure spectral rigidity.)} Along any sequence $n_j\to\oo$ of crossing measures $\nu_j$ on $\{t_{1,n_j}\}\cup[\tau_j,\oo)$ with $r_{n_j}=o(n_j^{1/3})$ and $\tau_j\ge\xb n_j+(A_2^*(A_1)-o(1))n_j^{1/3}$, the Cardy-normalised window measures $\mu_{\nu_j}$ converge vaguely to the Clark measure $\mu_\al=\sum_{k\ge1}\delta_{z_k}/K_k$. In particular, the normalised weight of the atom at $t_{1,n_j}$ tends to $1/K(u_1,u_1)$, $\tau_j=\xb n_j+(A_2^*(A_1)+o(1))n_j^{1/3}$, and higher levels cluster at $-c_*z_k$ in units of $n_j^{1/3}$ with weights $1/K_k$. Indeed, if $\tau_j\ge\xb n_j+(A_2^*(A_1)+\varepsilon)n_j^{1/3}$ along a subsequence, the limit $\mu_\al$ would have no mass near $z_2$, so $\tau_j\le\xb n_j+(A_2^*(A_1)+o(1))n_j^{1/3}$; together with the hypothesis this gives $\tau_j=\xb n_j+(A_2^*(A_1)+o(1))n_j^{1/3}$. The hypothesis on $\tau_j$ holds in particular for near-optimal sequences, $\tau_j\ge T_2(n_j;t_{1,n_j})-o(n_j^{1/3})$, by (a).
\end{enumerate}
\end{result}
\begin{proof}
This is \ref{gt:hb}(2) specialised to $m_0=2$, $(P,Q_{\mathrm{HB}})=(\cos\al,-\sin\al)$, where $\omega_k=1/K_k$, combined with the moving-site lower bound \ref{se:3.2}. For the existence claim with positive prescribed mass at a fixed subcritical $A_2$, use the attaining measure at the terminal optimum. Its first site has positive mass for large $n$ by (2), and its terminal threshold exceeds the one at $A_2$. For the exclusion claim at a fixed $A_2>A_2^*(A_1)$, put $\tau:=\xb n+A_2n^{1/3}$. For large $n$, $\tau>T_2(n;t_{1,n})$, and $T_2(n;t_{1,n})$ is the constrained strict threshold $T_F$ with $F=\{t_{1,n}\}$ (\ref{ds:E}(b)), so some $g_0\in\overline{\mathcal A}_w$ has $g_{0,\mathrm{vac}}>0$ and $g_0\ge0$ on $\{t_{1,n}\}\cup[\tau,\oo)$. Let $h$ be the majorant of \ref{ds:M} for some $T_0\in(0,t_{1,n})$. Then $h\in\overline{\mathcal A}_w$, $h\ge w_*>0$ on $[T_0,\oo)$ and $h_{\mathrm{vac}}=-C_0$ is finite, so $g:=g_0+\epsilon h$ with $0<\epsilon<g_{0,\mathrm{vac}}/C_0$ has $g_{\mathrm{vac}}>0$, $g(t_{1,n})>0$ and $g>0$ on $[\tau,\oo)$.
\end{proof}

\emph{Motivation remark (why Clark nodes, not Airy nodes).} A single two-simple-zero Airy-window exclusion test, keeping double zeros at the Airy sites $\{a_k\}$, gives a strictly weaker second-level curve $A_2^D(A_1)>A_2^*(A_1)$. For the window $W_D=\Ai^2(u-u_1)(u-u_2)/((u-a_1)^2(u-a_2)^2)$, Airy quadrature (\ref{ap:thmQ}) gives $\int W_D=[(a_1-u_1)(a_1-u_2)+(a_2-u_1)(a_2-u_2)]/(a_1-a_2)^2$, which vanishes at $u_2=[a_1(a_1-u_1)+a_2(a_2-u_1)]/(a_1+a_2-2u_1)$; at $A_1=0$ this gives $A_2^D(0)=c_*(a_1^2+a_2^2)/|a_1+a_2|\simeq0.40838$, versus $A_2^*(0)\simeq0.35829$. The sharp boundary $A_2^*$ comes instead from taking all such windows together: they force every limiting window measure to be exact on $\gG$ and hence equal to the Clark measure (\suppref{pmix:rigidity}), and the exclusion above $A_2^*$ then follows by strong duality (\ref{ds:E}). Below $A_2^*(A_1)$ the limiting measure is not expected to be unique; quantitative stability of the terminal node is Appendix~\ref{se:two-level} (\ref{se:terminal-stability}, \ref{se:3.1}).

\section{Soft-edge stability and quantitative two-level consequences}
\label{se:two-level}
\providecommand{\gG}{\mathcal{G}}
\providecommand{\pa}{\psi_\alpha}
\providecommand{\Aopt}{A_{\mathrm{opt}}}
\providecommand{\oo}{\infty}

This appendix quantifies the Hermite--Biehler boundary of Appendix~\ref{gt:sec}. The local variation of all prescribed nodes is given in \ref{se:terminal-stability}; \ref{se:3.1} specialises it to the local stability of the
two-node Airy problem: if the second threshold is lowered by $\delta$ below the Clark value, the best attainable integral of a test with
$f(u_1)\ge0$ is of order $\delta$ with an explicit slope $\kappa_2(u_1)$. \ref{se:3.2} transfers this to finite
central charge, with an $O(1)$ loss $D_J$ when the first level is pinned and the additional loss $L_J(e_n)_-$ when it sits an offset $e_n$ below $\bar\xi n+A_1n^{1/3}$ (so $O(\log n)$ for offsets $O(\log n)$),
and \ref{se:3.3} turns it into the existence of positive crossing measures with a prescribed first level.
\ref{se:cdual} is the constrained strong duality behind the corollary, and the remarks record how several prescribed levels reduce to the highest one.

\begin{result}[Local Hermite--Biehler boundary and stability]{Theorem}
\label{se:terminal-stability}
Use the fixed strict Hermite--Biehler data $P,Q_{\mathrm{HB}},N,D,G_N,t_1>\cdots>t_m$
of \ref{lem:hb-uniqueness} (its polynomial $Q$ is written $Q_{\mathrm{HB}}$ here, to distinguish it from the vacuum product), and the quadrature weights
$\omega_j=D(t_j)/N'(t_j)^2$ of \ref{gt:1.0pp}.
For a real displacement vector $\mathbf h=(h_1,\ldots,h_m)$ let
\begin{equation}
 I(\mathbf h)=\inf_{\substack{0\ne f\in\mathcal G,\ f(t_j+h_j)\ge0\ (j<m)\\
                  f\ge0\ {\rm on}\ (-\infty,t_m+h_m]}}
       \frac{\int f}{\|f\|_1}.
\end{equation}
Then, with $L=\|G_N\|_1$,
\begin{equation}\label{se:multilevel-slope}
 I(\mathbf h)=\sum_{i=1}^m b_i h_i+o(|\mathbf h|),\qquad
 b_i=-\frac{\omega_iG_N'(t_i)}{L}
     =\frac{D(t_i)}{L\prod_{j\ne i}(t_j-t_i)}.
\end{equation}
In particular, $b_m>0$; the original terminal problem
$I_N(\delta):=I(0,\ldots,0,\delta)$ is positive for all $\delta>0$, with
\begin{equation}\label{se:terminal-slope}
 \lim_{\delta\downarrow0}\frac{I_N(\delta)}{\delta}
 =\frac{\omega_m|G_N'(t_m)|}{\|G_N\|_1}
 =\frac{D(t_m)}{\|G_N\|_1\prod_{j<m}(t_j-t_m)}.
\end{equation}
Near the reference $(m-1)$-tuple, the first $m-1$ nodes
$y_1,\ldots,y_{m-1}$ determine a unique strict Hermite--Biehler pair of
intrinsic index $m$ up to common scaling, depending real-analytically on
the sites in a fixed normalisation. Its $m$th node
$Z_m(\boldsymbol y)$ is the local critical boundary: the infimum of the
normalised integral for these prescribed sites is zero at terminal node
$Z_m(\boldsymbol y)$, strictly positive above it and strictly negative
below it. Its derivatives at the reference tuple are
\begin{equation}\label{se:hb-boundary-diff}
 \frac{\partial Z_m}{\partial y_i}=-\frac{b_i}{b_m}\qquad(i<m).
\end{equation}
\end{result}
\begin{proof}
For the upper bound in \eqref{se:multilevel-slope}, use the trial family
\begin{equation}
 G_{\mathbf h}(u)=G_N(u)\prod_{i=1}^m\frac{u-t_i-h_i}{u-t_i}.
\end{equation}
The apparent poles cancel at the simple zeros of $G_N$. Equivalently,
$G_{\mathbf h}=N^2\prod_i(t_i+h_i-u)/\prod_i(t_i-u)^2$, so it is
nonnegative up to the displaced terminal node for small displacements
(the displaced nodes stay ordered), and vanishes at the earlier displaced
sites. It lies in $\mathcal G$: the rational multiplier is bounded at
infinity and every pole is removable in the product. Each term in the
finite expansion of $G_{\mathbf h}-G_N$ is an integrable entire function
times at least one $h_i$, so $\|G_{\mathbf h}\|_1=L+O(|\mathbf h|)$.
All old quadrature samples vanish except possibly the first $m$, where
$G_{\mathbf h}(t_i)=-h_iG_N'(t_i)+O(|\mathbf h|^2)$.
Quadrature and normalisation give the upper bound with $O(|\mathbf h|^2)$
error.

For the lower bound take norm-one near-minimisers $f_j$ for
$\mathbf h_j\to0$, within $o(|\mathbf h_j|)$ of the infimum.
The Airy envelope of \ref{ap:thmQ}(2) gives a normal family,
uniform bounds on the derivatives near the first $m$ nodes, and an
integrable common bound on the positive real axis. All samples beyond
the first $m$ are nonnegative for small displacements, and at the first
$m$ nodes Taylor's formula gives
\begin{equation}
 f_j(t_i)\ge -h_{j,i} f_j'(t_i)-C|\mathbf h_j|^2 .
\end{equation}
Hence $\int f_j\ge-O(|\mathbf h_j|)$ by positive quadrature, while the trial
bound gives $\int f_j\le O(|\mathbf h_j|)$. All negative mass is to the
right of a fixed bound near $t_m$ and is tight by the positive-axis
envelope. Pass to a locally uniform subsequence.
The tight negative-mass bound (\suppref{dsl:compact-mass}), with
$d\lambda=du$, requires only locally uniform convergence, unit norm,
$\limsup_j\int f_j\le0$ and tightness of the negative parts (not compact
support), all of which hold here. Hence the limit is nonzero, integrable
with norm at most one, and has nonpositive integral. The envelope and the limiting
signs pass to the limit, so it belongs to $\mathcal G$ and quadrature
gives zero integral. The equality clause of the mass lemma gives norm
one and $L^1$ convergence, and \ref{lem:hb-uniqueness} identifies the limit
as $G_N/L$. Cauchy's estimate gives convergence of derivatives locally.
Inserting this into the displayed Taylor bound and summing the first
$m$ quadrature samples proves the lower bound in
\eqref{se:multilevel-slope}, along every subsequence realising a lower
limit. The explicit coefficients follow by differentiating the simple
zeros of $G_N$. The positive terminal slope and monotonicity in $h_m$
give positivity for every $\delta>0$ in \eqref{se:terminal-slope}.

For the local coordinates, when $m=2p+1$ the allowed coefficient space
has $\deg P\le p$, $\deg Q_{\mathrm{HB}}\le p-1$; when $m=2p+2$ both degrees are at
most $p$. Its real dimension is $m$ in either case (the $m=1$ case is
constant $P$ and $Q_{\mathrm{HB}}=0$).
At the reference sites the $m-1$ linear equations
$P(t_i)\Ai(t_i)+Q_{\mathrm{HB}}(t_i)\Ai'(t_i)=0$ have a one-dimensional kernel:
if $(\widetilde P,\widetilde Q_{\mathrm{HB}})$ is another solution, then
$P\widetilde Q_{\mathrm{HB}}-Q_{\mathrm{HB}}\widetilde P$ vanishes at all those sites since
$(\Ai,\Ai')$ never vanishes simultaneously. Its degree is at most $m-2$,
so it is identically zero. Strict Hermite--Biehler implies that $P,Q_{\mathrm{HB}}$
are coprime (a common root, or its conjugate, would give a root of
$Q_{\mathrm{HB}}+iP$ in the closed upper half-plane). Thus the other solution is a
polynomial multiple of the reference pair, and the saturated degree
condition makes that multiple constant.

Normalise one nonzero coefficient and impose the same equations at the
nearby sites $y_i$. A nonsingular linear minor gives a unique analytic
solution, with strict Hermite--Biehler and the intrinsic index preserved
by openness. All nodes are simple by \ref{gt:1.0pp}; the implicit function
theorem therefore follows the first $m$ nodes analytically.
Their ordering is preserved: on a fixed compact interval this follows
from simplicity and uniform convergence, and no extra zero can enter
from $+\infty$, since $\Ai'/\Ai\sim-\sqrt u$ there and the dominant term
in $P+Q_{\mathrm{HB}}\Ai'/\Ai$ is the saturated $P$ (odd $m$) or
$Q_{\mathrm{HB}}\Ai'/\Ai$ (even $m$), uniformly in a small coefficient neighbourhood.
At the resulting terminal node quadrature gives a nonnegative integral
with equality attained by the new $G_N$. The terminal slope just proved,
applied to that pair, gives the strict signs on both sides locally,
and monotonicity extends them away from the boundary.
Along the analytic boundary $I=0$, so \eqref{se:multilevel-slope}
gives \eqref{se:hb-boundary-diff}.
\end{proof}

The coordinate description is local; it does not assert a strict
Hermite--Biehler interpolant for an arbitrary tuple. The determinant
argument gives uniqueness wherever a strict interpolant of the given
intrinsic index exists. Since $D(t_i)>0$ and the $t_i$ are ordered,
$\operatorname{sgn} b_i=(-1)^{m-i}$, so for $m\ge2$ the boundary derivatives
alternate in sign with $\partial Z_m/\partial y_{m-1}>0$.
There is also a strict common-shift inequality. Since
$\deg D=m-1$ and $(-1)^{m-1}[u^{m-1}]D>0$ (from the leading
term of $P^2$ for odd $m$ or $-uQ_{\mathrm{HB}}^2$ for even $m$), polynomial
interpolation at the first $m$ nodes gives
\begin{equation}\label{se:common-shift}
 \sum_{i=1}^{m-1}\frac{\partial Z_m}{\partial y_i}
 =1-\frac{\sum_{i=1}^m b_i}{b_m}<1,\qquad
 \sum_{i=1}^m b_i=\frac{(-1)^{m-1}[u^{m-1}]D}{\|G_N\|_1}>0 .
\end{equation}
These derivatives are unchanged when all coordinates are converted to
dimension coefficients by multiplication by $-c_*$. Raising the
prescribed dimension coefficients by a common increment therefore
locally decreases the spacing from the last prescribed level to the
terminal boundary.
In the two-level case
\eqref{se:hb-boundary-diff} reduces to $D(t_1)/D(t_2)$, the Clark node-motion
formula. At finite charge the boundary has the following locally uniform
leading-order interpretation. With prescribed sites
$s_{i,n}=\bar\xi n-c_*y_i n^{1/3}$ ($i<m$) and terminal optimum
$B_n(\boldsymbol y)$, one has
\begin{equation}
 B_n(\boldsymbol y)=\bar\xi n-c_*Z_m(\boldsymbol y)n^{1/3}
                         +o(n^{1/3})
\end{equation}
uniformly on compact subsets of the coordinate neighbourhood, for the
fixed sources of \suppref{pmix:dominated} (and positive mixtures, using
rebasing). Otherwise a violating sequence of tuples would have a
convergent subsequence; relative to its limiting strict HB pair the
sites have $o(n^{1/3})$ offsets, to which \suppref{pmix:rigidity}(c)
applies. Continuity of $Z_m$ gives a contradiction. This does not give
an $O(1)$ upper error or differentiability of the finite-charge optimum.

Let $u_1>a_1$, let $\alpha=\alpha(u_1)\in(-\pi/2,\pi/2]\setminus\{0\}$ be the unique Clark angle with $z_1(\alpha)=u_1$, and set $z_2=z_2(\alpha)\in(a_2,a_1)$ and
\begin{equation}\label{se:galpha_def}
 g_\alpha(u)=\frac{\psi_\alpha(u)^2}{(u-u_1)(u-z_2)},\qquad
 L_*(\alpha)=\int_{z_2}^{u_1}|g_\alpha(u)|\,du
            =\tfrac12\|g_\alpha\|_1 .
\end{equation}
For $\delta>0$, define
\begin{equation}\label{se:I2_def}
 I_2(\delta;u_1)=
 \inf_{\substack{0\ne f\in\gG,\ f(u_1)\ge0\\
                  f\ge0\ \mathrm{on}\ (-\oo,z_2+\delta]}}
     \frac{\int_\R f}{\|f\|_1}.
\end{equation}

\begin{result}[Sharp two-level stability]{Theorem}
\label{se:3.1}
For every $u_1>a_1$ and $\delta>0$, $I_2(\delta;u_1)>0$, and
\begin{equation}\label{se:kappa2}
 \lim_{\delta\downarrow0}\frac{I_2(\delta;u_1)}{\delta}
 =\kappa_2(u_1)
 =\frac{\cos^2\alpha-z_2\sin^2\alpha}
        {2L_*(\alpha)(u_1-z_2)}.
\end{equation}
Moreover $\kappa_2(u_1)\to(2L_*^{(0)})^{-1}=1.2180230048\ldots$ as $u_1\to+\oo$, where $L_*^{(0)}=\int_{a_1}^\oo\Ai(u)^2/(u-a_1)\,du$ is the one-level constant of the Airy equality-case stability theorem (\suppref{rem:thmBstab} of the supplement).
\end{result}
\begin{proof}
Take $N=\psi_\alpha$ in \ref{se:terminal-stability}. For $(P,Q_{\mathrm{HB}})=(\cos\alpha,-\sin\alpha)$, $D(z_2)=\cos^2\alpha-z_2\sin^2\alpha$ and $\|G_N\|_1=2L_*(\alpha)$. These give \eqref{se:kappa2}. As $u_1\to+\infty$ ($\alpha\to0^-$), $z_2\to a_1$ and $D(z_2)\to1$. The negative lobe is $(z_2,u_1)$. On compact subsets of $(a_1,\infty)$, $-u_1g_\alpha\to \Ai^2/(u-a_1)$. On a fixed neighbourhood of $a_1$, Taylor expansion at $z_2$ bounds $\psi_\alpha(u)^2/(u-z_2)$ uniformly. On $[1,u_1/2]$, $u_1/(u_1-u)\le 2$ and Airy decay gives an integrable majorant. On $[u_1/2,u_1]$, the zero at $u_1$ and the exponentially decaying bound for $\psi_\alpha'$ absorb $1/(u_1-u)$, so the integral there tends to zero. Hence $u_1L_*(\alpha)\to L_*^{(0)}$, giving the claimed limit.
\end{proof}

For the quantitative finite-charge bound, work in setting \Hw\ (any fixed $(w,Q)$ with $n=\tilde c$; Virasoro is $n=c'=c-1$) or any fixed positive finite mixture in setting $(H_{w,\mathrm{mix}})$, with $\bar\xi=\xi_*^2/3$, $c_*=2\xi_*/(3\beta)$, $A_{\mathrm{opt}}=c_*|a_1|$, and $A_2^*(A_1)=c_*|z_2(\alpha(-A_1/c_*))|$ (\ref{gt:2.1}).

\begin{result}[Moving-site two-level lower bound]{Theorem}
\label{se:3.2}
Fix a compact interval $J\subset(-\oo,A_{\mathrm{opt}})$. There exist $n_J,D_J<\oo$ (depending only on the fixed vacuum data and $J$) such that for every $n\ge n_J$, every nonzero weakly feasible $g\in\overline{\mathcal A}_w$ ($g_{\mathrm{vac}}\ge0$, $g\ge0$ on $[\tau,\oo)$) obeying $g(t_{1,n})\ge0$ at a site $t_{1,n}=\bar\xi n+A_{1,n}n^{1/3}$ with $A_{1,n}\in J$ satisfies
\begin{equation}\label{se:tau_lb}
 \tau\ge\bar\xi n+A_2^*(A_{1,n})n^{1/3}-D_J .
\end{equation}
In particular, writing $t_{1,n}=\bar\xi n+A_1n^{1/3}+e_n$ with $A_1,A_{1,n}\in J$ (including offsets larger than $O(1)$), the derivative bound of \ref{gt:2.1} yields, with $L_J:=\max_J(A_2^*)'<1$ and $(e_n)_-:=\max(0,-e_n)$,
\begin{equation}\label{se:lip}
 \tau\ge\bar\xi n+A_2^*(A_1)n^{1/3}-D_J-L_J(e_n)_-,
\end{equation}
which specialises to $-D_J-L_JC_1\log n$ when $e_n\ge-C_1\log n$ and to $-D_J$ when $e_n\ge0$.
\end{result}
\begin{proof}
In setting $(H_{w,\mathrm{mix}})$ rebase to $n'=n-12r_{\min}$ (\suppref{pmix:rebase}; put $n'=n$, $r_{\min}=0$ in \Hw). Then $(w,V)$ satisfies (W1)--(W4) (\ref{n1:L4}, \suppref{pmix:weight}(c)). Write $t_{1,n}=\bar\xi n'+A'_{1,n}(n')^{1/3}$, so $A'_{1,n}=A_{1,n}+12\bar\xi r_{\min}(n')^{-1/3}+O(n^{-1})$ lies in the enlarged compact interval $J':=[\min J-1,\tfrac12(\max J+A_{\mathrm{opt}})]\subset(-\oo,A_{\mathrm{opt}})$ for all large $n$. Applying the uniformity clause of {Theorem\nobreakspace  {}S4.27}(2) at the actual site $A'_{1,n}\in J'$ with zero offset ($r_{n'}=0$) gives
\[
 \tau\ge\bar\xi n'+A_2^*(A'_{1,n})(n')^{1/3}-D_{J'}
\]
with $D_{J'}$ independent of $A'_{1,n}\in J'$. Since $A_2^*$ is real-analytic on $J'$ (\ref{gt:2.1}), $A_2^*(A'_{1,n})(n')^{1/3}=A_2^*(A_{1,n})n^{1/3}+O_{J'}(1)$ uniformly on $J$, yielding \eqref{se:tau_lb}. For \eqref{se:lip}, $A_2^*$ is strictly increasing on $J$, so $A_2^*(A_{1,n})\ge A_2^*(A_1)$ when $e_n\ge0$, and $A_2^*(A_1)-A_2^*(A_{1,n})\le L_J(A_1-A_{1,n})=L_J(e_n)_-n^{-1/3}$ when $e_n<0$.
\end{proof}

\begin{result}[Constrained strong duality, recalled]{Theorem}\label{se:cdual}
Fix a source in the standing fixed-charge class $(H_{w,\lambda})$ of Appendix~\ref{ds:sec} (in particular a product or a rebased positive mixture). Let $F\subset(0,\infty)$ be compact (possibly empty; for $F=\{t_1,\dots,t_m\}$ we write $T_V(\tilde c;t_1,\dots,t_m):=T_V(\tilde c;F)$) and put $X_\tau:=F\cup[\tau,\oo)$. Then $0<T_V(\tilde c)\le T_V(\tilde c;F)<\infty$ and $T_V(\tilde c;F)=\max\{\tau>0:\exists\text{ positive crossing measure supported on }X_\tau\}$, attained; every attaining crossing measure on $X_{T_V(\tilde c;F)}$ is locally finite atomic with a positive atom at $T_V(\tilde c;F)$ (\ref{ds:primal}); and if $\nu$ is a positive crossing measure on $X_\tau$ with $\tau>T_V(\tilde c)$, then $\nu(F)>0$ (for $F=\{t_1\}$, $\nu(\{t_1\})>0$).
\end{result}
This is \ref{ds:E}(b) combined with \ref{ds:primal} in the common source class.

\begin{result}[Crossing-measure corollary]{Corollary}
\label{se:3.3}
In the setting of \ref{se:3.2}, for any compact $J\subset(-\oo,A_{\mathrm{opt}})$, all $n\ge n_J$, any $t_{1,n}=\bar\xi n+A_{1,n}n^{1/3}$ with $A_{1,n}\in J$, and any $T\le\bar\xi n+A_2^*(A_{1,n})n^{1/3}-D_J$ (in particular $T\le\bar\xi n+A_2^*(A_1)n^{1/3}-D_J-L_J(e_n)_-$ when $t_{1,n}=\bar\xi n+A_1n^{1/3}+e_n$), there exists a positive crossing measure supported in $\{t_{1,n}\}\cup[T,\oo)$ with strictly positive mass at $t_{1,n}$. (This is a statement about positive crossing measures, not realization by a unitary CFT.)
\end{result}
\begin{proof}
Set $T_0:=\bar\xi n+A_2^*(A_{1,n})n^{1/3}-D_J$. By \ref{se:3.2}, $T_V(n;t_{1,n})\ge T_0$, so \ref{se:cdual} supplies an attaining crossing measure $\nu_n$ on $\{t_{1,n}\}\cup[T_V(n;t_{1,n}),\oo)\subset\{t_{1,n}\}\cup[T,\oo)$. Since $\min_JA_2^*>A_{\mathrm{opt}}$, we have $T_V(n;t_{1,n})\ge T_0>T_V(n)$ for all large $n$ (\suppref{pmix:o1}), whence \ref{se:cdual} gives $\nu_n(\{t_{1,n}\})>0$.
\end{proof}

\emph{Remark} (several prescribed points below the Airy threshold). Let $t_1<\dots<t_m$ be prescribed with $(t_m-\bar\xi n)n^{-1/3}\in J$. A test that is nonnegative at every $t_j$ is in particular nonnegative at $t_m$, so the bounds \eqref{se:tau_lb} and \eqref{se:lip} of \ref{se:3.2} hold with the site $t_{1,n}$ replaced by the highest prescribed point $t_m$, which determines $A_2^*$. In the Airy model the two-node extremal $g_\alpha$ of \eqref{se:galpha_def} is positive on $(u_1,\infty)$, with $u_1$ the Airy coordinate of $t_m$, so the lower sites impose no further constraint there. If the highest prescribed site has a fixed limiting Airy coordinate $u_1$, lower sites with Airy images in a fixed compact subset of $(u_1,\infty)$ leave the finite-charge optimum unchanged and carry zero mass in every attaining measure, by \suppref{dsl:hb-clusters}(b); no sharpness is claimed for sites outside the Airy window. By \ref{se:cdual} there is a measure on the union of the prescribed points and the terminal ray, and for $T>T_V(c)$ it has positive mass on at least one prescribed point (not necessarily on each one).

\providecommand{\tc}{\tilde c}\providecommand{\hx}[1]{\texttt{#1}}\emergencystretch=6em
\section{N=1 super-Virasoro and other chiral algebras: the Airy-scale bootstrap bounds transfer}\label{n1:sec}

At modular weight one, the reduced $\mathcal N=1$ NS crossing equation has the same Hankel transform and Airy geometry as Virasoro, with $c'$ replaced by $\tc=c-\frac32$ and null factor $Q(q)=(1-q^{1/2})^2$; it is therefore a direct instance of the fixed-weight five-term expansion {Theorem\nobreakspace  {}S8.1} and of {Proposition\nobreakspace  {}S2.21}. More generally, every chiral-algebra problem of the fixed-weight form \Hw, defined in Subsection~4 below (a reduced crossing equation of integer modular weight $w$ with a vacuum null factor $Q$), satisfies the weight-$w$ two-edge lower $-O(1)$ bound ({Theorem\nobreakspace  {}S4.27}), the five-term gap expansion ({Theorem\nobreakspace  {}S8.1}), CFT-level certification (\ref{fw:FWC}), and the full duality, spectral-rigidity and two-level Clark package ({Proposition\nobreakspace  {}S2.21}). This appendix sets up the $\mathcal N=1$ and fixed-weight crossing equations, proves the properties of the Cardy weight that the supplement's general-weight arguments need (\ref{n1:L2} and \ref{n1:L4}), and collects the resulting statements in \ref{n1:T3} and \ref{n1:T5}.

\subsection*{1. The reduced $\mathcal N=1$ NS crossing equation}

\textbf{Hypotheses $(H_1)$.} A unitary 2D CFT with $\mathcal N=1$ superconformal symmetry and central charge $c>3/2$, with discrete spectrum and a unique normalisable vacuum. Its NS--NS partition function $Z_{\mathrm{NS}}(\tau,\bar\tau)=\operatorname{Tr}_{\mathrm{NS}}\,q^{L_0-c/24}\bar q^{\bar L_0-c/24}$ (no $(-1)^F$; all states, half-integer spins included) is $S$-invariant. Every superconformal primary other than the vacuum has $h>0$ and $\bar h>0$, i.e.\ there are no further currents. The gap is the superconformal-primary gap.

\begin{result}[reduction]{Proposition}\label{n1:P1}
Put $\tc:=c-3/2=(3/2)(\hat c-1)$, $a:=\tc/12$, $q=e^{-2\pi\beta}$, $\Delta=h+\bar h$ and $t:=\Delta-a$. On $\tau=i\beta$,
\[
\hat Z(\beta):=\frac{\eta^3}{\vartheta_3}(i\beta)\cdot Z_{\mathrm{NS}}(i\beta)=e^{2\pi a\beta}(1-q^{1/2})^2+\sum_n d_n e^{-2\pi\beta t_n},\qquad d_n\ge 0,\qquad \hat Z(1/\beta)=\beta\hat Z(\beta).
\]
\end{result}
\begin{proof}
For $c>3/2$ the NS Kac determinant has no zeros at $h>0$ (the standard Kac--Friedan--Qiu--Shenker fact), so a primary with $h>0$ has the generic character $\chi_h=q^{h-\tc/24}(\vartheta_3/\eta)^{1/2}/\eta$, while the vacuum lacks $L_{-1}$ and $G_{-1/2}$: $\chi_0=(1-q)(1+q^{1/2})^{-1}\,q^{-\tc/24}(\vartheta_3/\eta)^{1/2}/\eta=(1-q^{1/2})\cdot(\text{generic at }h=0)$. On $\tau=i\beta$ the product of the two chiral factors is $(\vartheta_3/\eta)/\eta^2$, and $\eta^3/\vartheta_3$ has weight one ($\eta(i/\beta)=\beta^{1/2}\eta(i\beta)$, $\vartheta_3(i/\beta)=\beta^{1/2}\vartheta_3(i\beta)$).
\end{proof}

Thus $\mathcal N=1$ NS--NS is the instance $w=1$, $Q(q)=(1-q^{1/2})^2$ and $\tc=c-3/2$ of \Hw\ below, with $V:=K_a-2K_{a-\frac12}+K_{a-1}$, $\rho:=2\pi V$, and $g_{\mathrm{vac}}:=g(-a)-2g(-a+\tfrac12)+g(-a+1)=-\int_0^\infty g\,\rho\,dt$.

\subsection*{2. The half-step Cardy weight}

\begin{result}[corollary of \ref{n1:L4}]{Lemma}\label{n1:L2}
For $Q(q)=(1-q^{1/2})^2$ and all sufficiently large $\tc$, all conclusions of \ref{n1:L4} hold at $w=1$ with $m=2$, lowest coefficient $v_2=2\pi^4$, and limiting Cardy factor $Q(e^{-4\pi b})=(1-e^{-2\pi b})^2$, which is holomorphic and zero-free on $\operatorname{Re}b>0$ (in particular $|1-e^{-2\pi b}|^2\ge(1-e^{-2\pi(\xi_*-0.1)})^2>0$ on $|b-\xi_*|\le 0.1$). Moreover, for all $\tc>12$ ($a>1$), $(\pi^2t/(a-1))I_2(4\pi\sqrt{(a-1)t})\le V(t)\le(\pi^2t/a)I_2(4\pi\sqrt{at})\le(\pi^2t/a)K_a(t)$.
\end{result}
\begin{proof}
The first part is \ref{n1:L4} at $Q(q)=(1-q^{1/2})^2$. Its Peano representation and the monotonicity of $\partial_\alpha^2K_\alpha$ give
\[
 \tfrac14\left.\partial_\alpha^2K_\alpha(t)\right|_{\alpha=a-1}
 \le V(t)\le\tfrac14\left.\partial_\alpha^2K_\alpha(t)\right|_{\alpha=a}.
\] The Bessel series in \ref{n1:L4}(b) gives
$\partial_\alpha^m K_\alpha=(2\pi)^m(t/\alpha)^{(w-1+m)/2}I_{w-1+m}(4\pi\sqrt{\alpha t})$ for $\alpha>0$. At $w=1,m=2$ this gives the stated sandwich, and $I_2\le I_0$ gives the last inequality.
\end{proof}

\subsection*{3. The $\mathcal N=1$ NS theorem}

\begin{result}{Theorem}\label{n1:T3}
Under $(H_1)$, all conclusions of \ref{n1:T5}, with the ranges of $\tilde c$ stated there, hold for $\mathcal N=1$ NS--NS, with $(w,Q)=(1,(1-q^{1/2})^2)$, $\tc=c-3/2$, the $\mathcal N=1$ constant \eqref{eq:main-n1-constant}, and the unchanged order-zero combs of \suppref{ut:T2} and \ref{sr:P}.
\end{result}
\begin{proof}
By \ref{n1:P1}, $\mathcal N=1$ NS--NS is the instance $w=1$, $Q(q)=(1-q^{1/2})^2$ and $\tc=c-3/2$ of \Hw\ below, so \ref{n1:T5} applies.
\end{proof}

\subsection*{4. General fixed-weight chiral algebras: data table, Cardy weight and summary}

\textbf{Setting $(H_w)$.}\phantomsection\label{n1:Hw} A reduced spinless crossing equation of fixed integer weight $w\ge 1$ and null factor $Q(q)=\prod_{l\le m}(1-q^{\mu_l})=\sum_r c_r q^r$ ($m\ge 0$, $\mu_l>0$, including $m=0$, $Q\equiv 1$):
\[
\begin{aligned}
 \hat Z(\beta)&=e^{2\pi a\beta}Q(e^{-2\pi\beta})
                          +\sum_n d_n e^{-2\pi\beta t_n},\qquad d_n\ge0,\\
 \hat Z(\beta)&=\beta^{-w}\hat Z(1/\beta),\qquad a=\tc/12,\quad \tc\to\infty .
\end{aligned}
\]
The principal instances are collected below (every non-vacuum primary is assumed to carry a generic character; for $\mathcal N=1$ NS this follows from $(H_1)$ by \ref{n1:P1}, for $\mathcal W_N$, $N\ge3$, this excludes representations at the unitarity boundary, and for $U(1)^k\times\mathrm{Vir}$ it excludes primaries with $h'=0$ or $\bar h'=0$):
\begin{center}\small
\begin{tabular}{@{}llllcc@{}}
\hline
Family & Strip factor & $w$ & $\tilde c$ & $Q(q)$ & $S=\sum\mu_l$ \\\hline
Virasoro & $\eta^2$ & $1$ & $c-1$ & $(1-q)^2$ & $2$ \\
$\mathcal N=1$ NS & $\eta^3/\vartheta_3$ & $1$ & $c-\frac32$ & $(1-q^{1/2})^2$ & $1$ \\
$U(1)^k\times\mathrm{Vir}$ & $\eta^{2(k+1)}$ & $k+1$ & $c-k-1$ & $(1-q)^2$ & $2$ \\
$\mathcal W_N$ ($N\ge2$) & $\eta^{2(N-1)}$ & $N-1$ & $c-N+1$ & $\prod_{n<N}(1-q^n)^{2(N-n)}$ & $\frac{N(N^2-1)}{3}$ \\
Pure spin-$w$ ($m=0$) & --- & $w$ & $\tilde c$ & $1$ & $0$ \\\hline
\end{tabular}
\end{center}
$\Delta_{\mathrm{best}}^{(w,Q)}(\tc)$ is the optimal LP bound of this problem.

Radial functions live on $\mathbb R^{2w}$: the crossing involution is the Hankel transform $\mathcal H_w$ of order $w-1$, and
\[
\begin{aligned}
 K_\alpha(t)&:=(t/\alpha)^{(w-1)/2}I_{w-1}(4\pi\sqrt{\alpha t})
  =(2\pi t)^{w-1}\sum_k\frac{(4\pi^2\alpha t)^k}{k!\,\Gamma(k+w)},\\
 2\pi\int_0^\infty K_\alpha(t)e^{-2\pi\beta t}\,dt
      &=\beta^{-w}e^{2\pi\alpha/\beta},
\end{aligned}
\]
so the eigen-identity is $g(-\alpha)=-2\pi\int gK_\alpha$ and $g_{\mathrm{vac}}:=\sum_r c_r\,g(-a+r)=-2\pi\int gV$ with $V:=\sum_r c_r K_{a-r}$.

\begin{result}[the weight for $(w,Q)$]{Lemma}\label{n1:L4}\label{wone:weightlem}
Let $S:=\sum\mu_l$ and $\tc>0$. Constants below depend only on $(w,Q)$ unless explicitly indicated. Parts (b), (d), (e) and the fixed-charge clause of (a) hold for every $\tc>0$ with $\tc\ge12S$ (that is, $a>0$ and $a\ge S$; for $Q=1$, $m=S=0$, $V=K_a$, this is every $\tc>0$). Parts (c) and (f), and the uniform $\tc$-dependence in (a), hold for $\tc\ge\tc_0$, where $\tc_0\ge\max(24S,1)$ is a constant fixed in (f); in particular for $Q=1$ a positive threshold $\tc_0$ is still needed for (f), because the two-sided comparison in (f) fails as $\tc\to0^+$ (there $x^{w-1}t^{-1/2}e^{\tc L(x)}/V\asymp\tc^{1/2-w}\to\infty$).
\begin{itemize}
\item (a) \emph{Strip.} $|K_\alpha(t)|\le K_{(\operatorname{Re}\sqrt\alpha)^2}(t)\le K_a(t)$ for $|\operatorname{Re}\sqrt\alpha|\le\sqrt a$. For every fixed $\tc>0$ with $\tc\ge12S$ ($a>0$, $a\ge S$), there is $C_{a,w,Q}<\infty$ such that $\int_0^\infty|g|K_a\,dt\le C_{a,w,Q}M[g]$ for all $g\in\overline{\mathcal A}_w$, and every $g\in\overline{\mathcal A}_w$ extends to an even function $G(b)=g(\tc b^2/3)$ holomorphic on $|\operatorname{Im}b|<\tfrac12$ and continuous on $|\operatorname{Im}b|\le\tfrac12$ (in particular $g$ is real-analytic on $(-a,\infty)$), with $\sup_{|\operatorname{Im}b|\le1/2}|g(\tc b^2/3)|\le 2\pi C_{a,w,Q}M[g]$. For $\tc\ge\tc_0$, this holds uniformly with $\sup_{|\operatorname{Im}b|\le1/2}|g(\tc b^2/3)|\le C(1+\tc^m)M[g]$.
\item (b) \emph{Positivity.} $V=\mu_1\cdots\mu_m\int\partial_\alpha^mK_\alpha(t)\,dP(\alpha)$ for a probability measure $P$ on $[a-S,a]$ (the law of $a-\sum_l U_l$ for independent $U_l$ uniform on $[0,\mu_l]$; for $m=0$ take the point mass at $a$), and $\partial_\alpha^mK_\alpha=(4\pi^2t)^m(2\pi t)^{w-1}\sum_k(4\pi^2\alpha t)^k/(k!\,\Gamma(k+m+w))\ge 0$, increasing in $\alpha\ge 0$. Hence for $\tc\ge 12S$, $0<V\le K_a$ on $(0,\infty)$ (with $V(0)=0$ unless $m=0$ and $w=1$), $V/t^{w-1}$ is increasing with non-negative Taylor coefficients, its lowest term is $\mu_1\cdots\mu_m(4\pi^2)^m(2\pi)^{w-1}t^m/\Gamma(m+w)$, $s\mapsto\log V(e^s)$ is convex, and $V\asymp_{w,Q}t^{m+w-1}$ as $t\to 0$ (in particular $V(t)\ge c_{w,Q}t^{m+w-1}$ on $(0,\infty)$).
\item (c) \emph{Comparison.} $K_a\le C\tc^mV$ for $t\ge 4/\tc$, and $V\ge c_QK_a$ for $t\ge\bar\xi\tc$, with $c_Q\to Q(e^{-4\pi\xi_*})>0$.
\item (d) \emph{Upper.} $V\le C t^mK_a\le C t^m(t/a)^{(w-1)/2}e^{\tc L(x)}$.
\item (e) \emph{Threshold window.} For continuous $g$ with $\mathcal H_wg=-g$ and $\int|g|t^{w-1}dt<\infty$ (the $L^1$ condition for the radial lift of $g$ to $\mathbb R^{2w}$; at $w=1$ it is $\int|g|\,dt<\infty$; it is implied by $M[g]<\infty$ and continuity of $g$ at $0$, because $V\ge c_{w,Q}t^{m+w-1}$ by (b) gives $\int_1^\infty|g|t^{w-1}dt\le c_{w,Q}^{-1}M[g]$ while $g$ is bounded on $[0,1]$), $\sup|g|\le 2\pi\int|g|(2\pi t)^{w-1}dt/\Gamma(w)$, and splitting at a small $t_*$ gives $\int|g|t^{w-1}dt\le CM[g]$ and $\sup|g|\le CM[g]$.
\item (f) \emph{Lobe asymptote.} With $L(x)=2\pi x/3$, $a_s(z)=e^z/\sqrt{2\pi z}$ and $t=\tc x^2/3$: for every fixed $x_0>0$, uniformly in $x\ge x_0$ (also as $x\to\infty$), $V=(t/a)^{(w-1)/2}a_s(\tc L(x))[Q(e^{-4\pi x})+\varepsilon]$ with $|\varepsilon|\le C_{x_0}/\tc$ for $\tc\ge\max(24S,1)$, and $(t/a)^{(w-1)/2}=(2x)^{w-1}$. For every compact $I\subset(0,\infty)$ the same expansion, with $x$ replaced by $b$, holds holomorphically and uniformly on a fixed complex neighbourhood of $I$ (principal roots), with $|\varepsilon|\le C_I/\tc$ there and each fixed $b$-derivative of $\varepsilon$ bounded by $C_I/\tc$ on $I$; in particular on $|b-\xi_*|\le 0.1$. The factor $Q(e^{-4\pi b})$ is holomorphic and zero-free on $\operatorname{Re}b>0$. For $\tc\ge\tc_0:=\max\bigl(24S,\,1,\,2C_{\xi_*/2}/Q(e^{-2\pi\xi_*})\bigr)$, with $C_{\xi_*/2}$ the constant of the real expansion at $x_0=\xi_*/2$, one has on $x\ge\xi_*/2$ that $V\asymp_{w,Q}K_a$ and $x^{w-1}t^{-1/2}e^{\tilde c L(x)}/V(t)\asymp_{w,Q}x^{-1/2}$.
\end{itemize}
\end{result}
\begin{proof}
\begin{itemize}
\item (a) $F(z):=I_{w-1}(z)(z/2)^{1-w}=\Gamma(w-\tfrac12)^{-1}\pi^{-1/2}\int_{-1}^1e^{zs}(1-s^2)^{w-3/2}\,ds$ is entire and even, with a positive measure ($w\ge 1$), so $|F(z)|\le F(\operatorname{Re}z)$, $F(x)$ is increasing in $|x|$, and $K_\alpha(t)=(2\pi t)^{w-1}F(4\pi\sqrt{\alpha t})$ is entire in $\alpha$ with $|K_\alpha(t)|\le K_{(\operatorname{Re}\sqrt\alpha)^2}(t)$. For $\alpha=-\tc b^2/3$ one has $|\operatorname{Re}\sqrt\alpha|=|\operatorname{Im}b|\sqrt{\tc/3}\le\sqrt a$ iff $|\operatorname{Im}b|\le\frac12$, which is the stated comparison. At any fixed $a>0$ with $a\ge S$, every shift $r>0$ in $V=\sum_rc_rK_{a-r}$ satisfies $K_{a-r}(t)/K_a(t)\to0$ as $t\to\infty$ (when $a-r>0$ by the fixed-order Bessel asymptotic, and when $a-r=0$ because $K_0(t)=(2\pi t)^{w-1}/\Gamma(w)$ grows polynomially while $K_a$ grows like $e^{4\pi\sqrt{at}}$), so $V(t)/K_a(t)\to1$ as $t\to\infty$. Since $V/K_a$ is positive and continuous on $[1,\infty)$ by (b), $K_a\le c_{a,w,Q}^{-1}V$ on $[1,\infty)$, while on $[0,1]$ part (e) gives $\int_0^1|g|K_a\,dt\le\|g\|_\infty\int_0^1K_a\,dt\le C'_{a,w,Q}M[g]$. Hence $\int_0^\infty|g|K_a\,dt\le C_{a,w,Q}M[g]$. For $\tc\ge\tc_0$, splitting instead at $t=4/\tc$ and using (e) on $[0,4/\tc]$ (where $K_a\le Ct^{w-1}$, as $4\pi\sqrt{at}\le4\pi/\sqrt3$) and (c) on $[4/\tc,\infty)$ gives $\int|g|K_a\le C(1+\tc^m)M[g]$. Now $\mathcal H_wg=-g$ at real $t'=\tc b^2/3\ge0$ reads $g(t')=-2\pi\int gK_{-t'}\,dt$, since $K_{-t'}(s)=(s/t')^{(w-1)/2}J_{w-1}(4\pi\sqrt{st'})$. The right-hand side, $G(b):=-2\pi\int g\,K_{-\tc b^2/3}\,dt$, is even in $b$, dominated on $|\operatorname{Im}b|\le\frac12$ by $2\pi|g|K_a\in L^1$, and its integrand is entire in $b$. Hence $G$ is even, holomorphic for $|\operatorname{Im}b|<\frac12$ (Fubini and Morera) and continuous on $|\operatorname{Im}b|\le\frac12$ (dominated convergence), with $\sup|G|\le2\pi\int|g|K_a$. In particular $g(t)=G(\sqrt{3t/\tc})$ is holomorphic on the open parabola $\{\operatorname{Re}t>(3/\tc)(\operatorname{Im}t)^2-a\}\supset(-a,\infty)$, hence real-analytic on $(-a,\infty)$.
\item (b) The Peano representation of an $m$-fold difference with positive steps; the $k=0$ term gives the lowest coefficient and $V(t)\ge c_{w,Q}t^{m+w-1}$. For $V\le K_a$, write $V=F_m(a)$ with $F_0=K_\alpha$ and $F_r(\alpha)=F_{r-1}(\alpha)-F_{r-1}(\alpha-\mu_r)$. By the same Peano representation, $F_{r-1}$ has a nonnegative power series in $t$ for $\alpha\ge\mu_1+\dots+\mu_{r-1}$; since $a-\mu_r\ge\mu_1+\dots+\mu_{r-1}$, $F_r(a)\le F_{r-1}(a)$, and induction gives $V\le K_a$. The logarithm of a positive-coefficient series in $e^s$ has second derivative equal to the variance of its exponent, so it is convex.
\item (c) Put $p=w-1$ and use (b) at $\alpha=a-S$. For $a\ge2S$ and $4/\tilde c\le t\le a$ the two Bessel arguments $z_a=4\pi\sqrt{at}$ and $z_{a-S}$ are bounded away from zero and differ by $O_Q(1)$. The identity $\partial_\alpha^mK_\alpha=(2\pi)^m(t/\alpha)^{(p+m)/2}I_{p+m}(z_\alpha)$ follows from the series. The ratio $I_{p+m}(z_{a-S})/I_p(z_a)$ is bounded below by a positive constant, by the fixed-order asymptotic at infinity and continuity and positivity on compact intervals. Thus $V/K_a\gtrsim_{w,Q}(t/a)^{m/2}$ on this range, and $a/t\le\tc^2/48$ there, so $K_a\le C\tc^mV$ on $[4/\tc,a]$. For $t\ge a$ and for the stated lobe comparison, use (f) ($V\ge c_QK_a$ there, and $\tc\ge1$).
\item (d) By (b), $V\le\mu_1\cdots\mu_m\partial_\alpha^mK_a$, and termwise $\Gamma(k+m+w)\ge\Gamma(k+w)$ ($k+w\ge 1$) gives $\partial_\alpha^mK_\alpha\le(4\pi^2t)^mK_a$. Finally $I_{w-1}(z)\le I_0(z)\le e^z$ for $z\ge 0$ ($I_\nu$ decreases in $\nu\ge 0$) and $4\pi\sqrt{at}=\tc L(x)$.
\item (e) The normalized spherical Fourier kernel is bounded by $1$, giving the displayed $L^1$ bound for $\|g\|_\infty$. Choose $t_*$ so small that the integral of that bound against $t^{w-1}dt$ on $[0,t_*]$ costs at most half of $\int|g|t^{w-1}dt$. Above $t_*$, the nonnegative Peano series gives $V(t)\gtrsim_{w,Q}t^{m+w-1}$.
\item (f) The integral representation in (a) and Laplace's method give $I_{w-1}(z)=a_s(z)(1+O_w(|z|^{-1}))$ uniformly in every fixed sector $|\arg z|\le\pi/2-\epsilon$ as $|z|\to\infty$ (\cite[10.40.1]{DLMF}). For a shift $r\in[0,S]$ write $z_r=\tilde cL(x)\sqrt{1-12r/\tilde c}$. For $\tilde c\ge24S$ one has $u:=12r/\tilde c\le\frac12$, and $\rho(u):=1-\frac u2-\sqrt{1-u}$ satisfies $\rho(0)=\rho'(0)=0$, $0\le\rho''\le1$ on $[0,\frac12]$; hence $z_r=\tilde cL(x)-4\pi rx-\delta_r$ with $\delta_r=\tilde cL(x)\rho(u)\in[0,48\pi r^2x/\tilde c]$. The prefactors $(t/(a-r))^{(w-1)/2}=(2x)^{w-1}(1-u)^{-(w-1)/2}$ and $(z_r/z_0)^{-1/2}=(1-u)^{-1/4}$ are $1+O(\tilde c^{-1})$, the Bessel asymptotic is uniform since $z_r\gtrsim_{x_0}\tilde c\ge1$ (for $z$ in a compact subset of $(0,\infty)$ the bound $|I_{w-1}(z)/a_s(z)-1|\le C/z$ is a continuity statement), and $|e^{-\delta_r}-1|\le\delta_r$. Thus $K_{a-r}(t)/((2x)^{w-1}a_s(z_0))=e^{-4\pi rx}[1+O_{x_0}((1+r^2x)/\tilde c)]$, and for $r>0$ the factor $e^{-4\pi rx}$ makes the error $O_{x_0}(\tilde c^{-1})$ uniformly as $x\to\infty$. Summing the finitely many shifts with weights $c_r$ gives the real statement. On $N=\{b:\operatorname{dist}(b,I)\le r_0\}$, $r_0=\frac12\min I$, one has $\operatorname{Re}b\ge r_0\ge|\operatorname{Im}b|$, hence $|\arg b|\le\pi/4$, and $|b|\le C_I$ (for $I=[0.2,0.4]\ni\xi_*$ one has $r_0=0.1$ and $N\supset\{|b-\xi_*|\le0.1\}$, which is the disc quoted above). For $\tilde c\ge24S$ the same computation applies with $z_r=\tilde cL(b)\sqrt{1-u}$ (again in the sector $|\arg z_r|\le\pi/4$, with $|z_r|\gtrsim_I\tilde c$) and $\delta_r(b)=\tilde cL(b)\rho(u)$. Here $\rho(u)\in[0,u^2/2]$ is real and $\operatorname{Re}L(b)>0$, so $\operatorname{Re}\delta_r\ge0$ and $|\delta_r|\le48\pi r^2C_I/\tilde c$; consequently $|e^{-\delta_r}-1|=|\int_0^1\delta_re^{-s\delta_r}ds|\le|\delta_r|$. Together with $|e^{-4\pi rb}|\le e^{-4\pi rr_0}$ for $r>0$ this gives $K_{a-r}(\tilde cb^2/3)=(2b)^{w-1}a_s(\tilde cL(b))\,e^{-4\pi rb}[1+O_I(\tilde c^{-1})]$ uniformly on $N$, and the bracket $\varepsilon(b):=V(\tilde cb^2/3)/((2b)^{w-1}a_s(\tilde cL(b)))-Q(e^{-4\pi b})$ obeys $|\varepsilon|\le C_I/\tilde c$ on $N$. It is holomorphic on $N$: $V(\tilde cb^2/3)$ is entire in $b$ (part (a)) and $a_s(\tilde cL(b))=e^{z}/\sqrt{2\pi z}$, $z=\tilde cL(b)$, is holomorphic and zero-free on $\operatorname{Re}b>0$. Cauchy's estimate on the discs of radius $r_0$ about the points of $I$ (contained in $N$) gives $|\varepsilon^{(j)}|\le j!\,r_0^{-j}C_I/\tilde c$ on $I$. Zero-freeness follows from $|e^{-4\pi\mu_lb}|<1$. Finally $x^{w-1}t^{-1/2}e^{\tilde cL(x)}/V(t)=2^{2-w}\pi x^{-1/2}/[Q(e^{-4\pi x})+\varepsilon]$ exactly, $Q(e^{-4\pi x})\in[Q(e^{-2\pi\xi_*}),1]$ on $x\ge\xi_*/2$ and $|\varepsilon|\le\frac12Q(e^{-2\pi\xi_*})$ for $\tc\ge\tc_0$, so the bracket lies in $[\frac12Q(e^{-2\pi\xi_*}),2]$; $K_a$ is the $r=0$ term.
\end{itemize}
\end{proof}

\begin{result}[summary for every fixed weight $(w,Q)$]{Theorem}\label{n1:T5}
Under \Hw, for every fixed integer $w\ge1$ and fixed positive product $Q(q)=\prod_{l=1}^m(1-q^{\mu_l})$ ($m\ge0$, $\mu_l>0$, including $Q\equiv1$), the axioms (W1)--(W4) hold by \ref{n1:L4}. Consequently:
\begin{enumerate}
\item[(1)] \emph{(Five-term gap and certification.)} $\Delta_{\mathrm{best}}^{(w,Q)}(\tc)$ obeys Theorem~\ref{thm:fixed-weight-expansion} (with the universal Virasoro $\Lambda_V,\Aopt,c_1^{\mathrm{Langer}}$), its upper side bounds every admissible spectrum (\ref{fw:FWC}), and integer-degeneracy spectra attain the same five-term expansion up to an exponentially small gap (\suppref{int:main}, \suppref{int:obstr}(a)).
\item[(2)] \emph{(Duality, Hermite--Biehler thresholds, and Clark boundary.)} Strong duality, primal discreteness, the infinite-order derivative limit (\ref{ds:E}, \ref{ds:primal}, \ref{ds:LP}), the general Hermite--Biehler spectral theorem (\ref{gt:hb}), the sharp Clark two-level boundary and rigidity (\ref{gt:2.1}, \ref{gt:2.4}), and the moving-site lower bound (\ref{se:3.2}) all hold in $(H_w)$: the fixed-charge statements (\ref{ds:E}, \ref{ds:primal}, \ref{ds:LP}) for every $\tilde c>0$ with $\tilde c\ge12S$, $S=\sum_l\mu_l$ (for $\mathcal N=1$ NS, $c\ge27/2$), and the asymptotic ones for all sufficiently large $\tilde c$.
\end{enumerate}
\end{result}
\begin{proof}
\ref{n1:L4} verifies (W1)--(W4) (with $p_0=m+w-1$, $p_K=p_e=m$, $p_u=0$); every item then follows directly from the cited general theorems.
\end{proof}

\providecommand{\SP}[1]{\noteref{}{#1}}
\providecommand{\CAL}[1]{\noteref{}{#1}}
\providecommand{\BL}[1]{\noteref{}{#1}}
\providecommand{\RM}[1]{\noteref{}{#1}}
\providecommand{\AP}[1]{#1}
\providecommand{\Gn}{\mathcal G_n}
\providecommand{\Wc}{W_c}
\providecommand{\Gcal}{G_{\mathrm{cal},n}}
\providecommand{\Lv}{\Lambda_V}
\providecommand{\Dbest}[1]{\Delta_{\mathrm{best}}^{\mathrm{#1}}(c)}
\providecommand{\Lg}{(\log n)^{2/3}}\providecommand{\Pvn}{\Phi_{\mathrm{vac},n}}\providecommand{\Da}{\Delta_a\Gn}\providecommand{\wcc}{w_c\otimes w_c}\providecommand{\Hn}{\mathfrak H_{n,\chi}}\providecommand{\Pt}{\widetilde\Psi_n}
\providecommand{\Chain}[1]{\begin{gathered}#1\le\Dbest{Liouv}\le\Dbest{spin}\le\Dbest{spinless}\\\le\frac{c-1}{\Lv}+\Aopt(c-1)^{1/3}+C_+\end{gathered}}
\providecommand{\Th}[1]{\ref{s4:#1}}\providecommand{\Lm}[1]{\ref{s4:#1}}\providecommand{\Co}[1]{\ref{s4:#1}}\providecommand{\Pn}[1]{\ref{s4:#1}}\providecommand{\xs}{\xi_*}
\emergencystretch=6em

\section{The continuous-spin sharp Airy coefficient}\label{s4:sec}\label{app:continuous-spin}

(Notation: $n=c-1$ in the proofs below is the $c'$ of the article.) This appendix states and proves the continuous-spin result of Section~\ref{sec:spin}, \ref{s4:S4}: on the Liouville cone, with spin allowed to vary continuously, the gap has the same two leading terms as in the spinless case, so that the spinless value $\Aopt$ is the sharp Airy coefficient, with a lower remainder of order $\log c'$. The upper bound is inherited from the spinless problem. For the lower bound the negative mass of a slack-feasible functional (one whose vacuum pairing may have the wrong sign by $n^{-1}M_2$, \eqref{s4:eH}) is localised at the tip, projected to a calibrated scalar function of one variable (Section~S14), and shown not to vanish there, and the complex Langer envelope of that scalar is fed into the Riesz-weighted finite-disc bound of Paper~I (\ref{ft:riesz}, recalled in Appendix~\ref{app:recalled}). Section~\ref{s4:sec0} states the theorem, lists the inputs and gives the proof map.

\subsection{Statement, inputs and proof map}\label{s4:sec0}

\subsubsection{Statement}\label{s4:sec0.1}

\begin{result}[continuous spin; relative to Section~\ref{s4:sec0.2}]{Theorem}\label{s4:S4}
There are constants $C_\pm>0$ and $c_1\ge40$ such that for $c\ge c_1$
\[
\Chain{\frac{c-1}{\Lv}+\Aopt(c-1)^{1/3}-C_-\log(c-1)}
\]
with $1/\Lv=1/12+\xs^2/3$ and the gap functions of {Theorem\nobreakspace  {}S13.1}; here $\Dbest{Liouv}$ is $a$ plus the strict threshold infimum over the full continuous-spin class of {Theorem\nobreakspace  {}S13.1} on $t_L,t_R\ge0$, and $\Dbest{spin}$ the corresponding gap over the subclass with the stronger $J$ norm finite. The spinless term of the chain satisfies the sharper bound $\Dbest{spinless}\le\frac{c-1}{\Lv}+\Aopt(c-1)^{1/3}+c_0^*+C_+(c-1)^{-1/3}$, where $c_0^*\simeq-0.0713301<0$ is the constant of \eqref{eq:main-sharp-constants}; in particular $\Dbest{Liouv}<\frac{c-1}{\Lv}+\Aopt(c-1)^{1/3}$ for large $c$. The constants $C_-$ and $c_1$ of the lower bound are ineffective: the proof obtains them from compactness arguments by contradiction (the normal-family argument of \Th{4.3} and the uniform slope on the equality face in \Th{6.1}), unlike the compactness-free spinless lower bound. The lower bound is proved for a wider class of tests than the strict infimum needs. Call a nonzero $\Phi\in\overline{\mathcal A}_{\rm spin}$ \emph{slack-feasible at $T$} (at charge $n=c-1$) if $\Phi\ge0$ on $\Omega_{\rm L}(T)$ and $\Phi_{\rm vac}\ge-n^{-1}M_2[\Phi]$; every weakly feasible test ($\Phi_{\rm vac}\ge0$) is slack-feasible. For $c\ge c_1$ no test is slack-feasible at any $T<T_-(c):=\bar\xi n+\Aopt n^{1/3}-C_-\log n$, where $\bar\xi=\xs^2/3$ (so that $a+\bar\xi n=\frac{c-1}{\Lv}$ and $a+T_-(c)$ is the left-hand side of the chain): every nonzero $\Phi\in\overline{\mathcal A}_{\rm spin}$ that is nonnegative on $\Omega_{\rm L}(T)$ for some $T<T_-(c)$ satisfies
\begin{equation}
-\Phi_{\rm vac}>n^{-1}M_2[\Phi].
\label{s4:eSlack}
\end{equation}
For $c\ge c_1$ (so that $c\ge40$, and $T_{[0,\infty)^2}>0$ by the lower bound above, with $c_1$ taken large enough that $T_-(c)>0$) the continuous-spin positive measure optimum is attained and equals both test infima (\ref{sd:SD}, quadrant case). Thus the sharp Airy coefficient of the continuous-spin Liouville cone equals the spinless one. The lower bound also holds for the primal infimum over the wider cone $\{t_L,t_R\ge-\eta a\}$, for fixed $\eta\in[0,\frac12)$ and the classes $\overline{\mathcal A}_{\rm spin}$ and $\overline{\mathcal A}_{\rm spin}^{J}$: a test nonnegative on the wider cone beyond $T$ is nonnegative on the Liouville cone beyond $T$, so the wider-cone infimum is at least $\Dbest{Liouv}$ (respectively $\Dbest{spin}$). The diagonal comparison in \ref{sd:SD} gives the matching spinless upper bound there, since the wider-cone infima are at most the certified-class infimum and its gap parameter is positive for large $c$.
\end{result}

\subsubsection{Inherited inputs}\label{s4:sec0.2}

\begin{itemize}
\item \emph{Definitions and hierarchy.} The gap functions $\Dbest{Liouv},\Dbest{spin},\Dbest{spinless}$ (strict primal infima, {Theorem\nobreakspace  {}S13.1}) and the hierarchy {Theorem\nobreakspace  {}S13.1}(c). The lower bound concerns the test infimum. \ref{sd:SD} identifies it with the attained measure optimum on the quadrant and gives the diagonal comparison on wider cones.
\item \emph{Strip and fold.} \SP{{Lemma\nobreakspace  {}S13.2}--{Lemma\nobreakspace  {}S13.5}}, including the slit-strip fold estimate \SP{{Lemma\nobreakspace  {}S13.4}}.
\item \emph{Calibration.} \CAL{{Proposition\nobreakspace  {}S14.1}, \eqref{scal:eC1} and {Lemma\nobreakspace  {}S14.2}} ({Proposition\nobreakspace  {}S14.1}: the calibrated adjoint ratio $R_c$; \eqref{scal:eC1}: the exact scalar projection $G_{\mathrm{cal}}$; {Lemma\nobreakspace  {}S14.2}: the bounded inverse on $K_r$).
\item \emph{Blow-up.} \BL{{Lemma\nobreakspace  {}S1.2}, {Lemma\nobreakspace  {}S1.3}, {Lemma\nobreakspace  {}S1.4}, {Lemma\nobreakspace  {}S1.5}} (square-root tip map, cubic fold potential, entropy and edge mass at a complex point, complex majorant) and the disc averaging at the band of \suppsection{bl:s-i}.
\item \emph{Airy transfer.} The exact Langer map and envelope of \RM{{Lemma\nobreakspace  {}S3.7}} (from Step~2 of the proof of \suppref{ft:PP}), the Riesz-weighted finite-disc bound \ref{ft:riesz} of Paper~I, good circles (\ref{gt:1.0p}; for $N=\Ai$ this is \ref*{P1-ap:E2}), with \AP{\ref{ap:thmD}, \ref{ap:thmQ} and \ref{lam:thmB}} (its equality case). L$^*$ uses the slit-strip estimates in {Lemma\nobreakspace  {}S4.1}, {Lemma\nobreakspace  {}S4.3} and {Lemma\nobreakspace  {}S4.4}.
\item \emph{Sign-free form.} None of these inputs uses a sign of $\Phi_{\rm vac}$: the strip, fold, calibration and blow-up statements (including the pointwise estimates of \BL{{Lemma\nobreakspace  {}S1.2}, {Lemma\nobreakspace  {}S1.3}, {Lemma\nobreakspace  {}S1.4}, {Lemma\nobreakspace  {}S1.5}}) are about $\Phi$ and its calibrated scalar for every $\Phi\in\overline{\mathcal A}_{\rm spin}$, and the Airy transfer is applied to the scalar $\Gcal$ through its one-sided vacuum inequality, as in \Th{6.1} below. The vacuum sign enters only through the standing hypothesis \eqref{s4:eH}, and is used in \Co{2.3}, Section~\ref{s4:sec2.4}, \Th{3.4}, \Th{4.3}, \Pn{5.2} and \Th{6.1}.
\item \emph{Upper half.} The hierarchy {Theorem\nobreakspace  {}S13.1}(c) and the spinless upper bound: {Corollary\nobreakspace  {}S8.2} for the Airy-order headline, and {Corollary\nobreakspace  {}S8.2} for the $c_0^*$ clause of \ref{s4:S4}. The continuous-spin proof itself uses only the $+O(1)$ part of that bound.
\end{itemize}

\subsubsection{Proof map}\label{s4:sec0.3}

The upper half of \ref{s4:S4} follows from the class inclusions and the diagonal crossing comparison of {Theorem\nobreakspace  {}S13.1}(c) and the upper half of \eqref{eq:app-spinless-expansion} (Corollary~\ref{thm:spinless-expansion}), whose terms after $c_0^*$ are $O(c'^{-1/3})$. Strong duality, \ref{sd:SD}, gives the equality of the two infima with the positive measure optimum and its attainment by a positive continuous-spin crossing measure. For the lower half let $\Phi_n$ be a normalised slack-feasible functional (hypothesis \eqref{s4:eH} below). Section~\ref{s4:sec2} localises its negative mass at the four tips (\Th{2.1}) and gives a one-sided calibrated vacuum bound (\Co{2.3}) and a comparison with the longitudinal marginals (\Lm{2.4}). Section~\ref{s4:sec3} removes the logarithm from the longitudinal window (\Th{3.3}) and shows that local vanishing of the calibrated scalar implies global vanishing (\Th{3.4}). Section~\ref{s4:sec4} bounds the calibrated mass below on any fixed exterior Airy interval (\Th{4.3}), through a uniform analytic normal family of transverse slices (\Lm{4.2}) and the identity theorem. Section~\ref{s4:sec5} gives the complex Langer envelope (\Th{5.1}) and the truncated real integral (\Pn{5.2}); Section~\ref{s4:sec6} inserts the positive vacuum defect of \Co{2.3} into the Riesz-weighted finite-disc bound \ref{ft:riesz}, with the first-node slope from \Th{4.3} and the equality case of \AP{\ref{lam:thmB}} (\Th{6.1}), giving \Co{4.4}.

\subsubsection{Notation and standing hypothesis}\label{s4:sec0.4}

Put $n=c'=c-1\ge39$, $a=n/12$, $k=2\pi/3$ (so $L(b)=k|b|$), $\epsilon=n^{-2/3}$, $\delta_n=n^{-2/3}\Lg$, $\xs=\operatorname{arcsinh}(1)/\pi$, $\gamma=\sqrt{1-24/n}$, $\lambda=\gamma^{-1}$, $b_*=\gamma\xs$, $\Wc=w_c(x_L)w_c(x_R)$, $\xi=(x_L+x_R)/2$, $d=(x_L-x_R)/2$. In the positive quadrant $w_c(x_L)w_c(x_R)\le ae^{nL(\xi)}$; $D_4$ transfers every estimate to the other quadrants. $M_2$, $w_c$, $\Delta_a$, $\mathcal G$ are as in {Lemma\nobreakspace  {}S13.2}.

\textbf{Hypothesis \eqref{s4:eH}.} $\Gn(x_L,x_R)=\Phi_n(2\sqrt a\,x_L,2\sqrt a\,x_R)$ is real, $D_4$-invariant and Fourier-odd,
\[
M_2[\Phi_n]=\iint|\Gn|\,\Wc=1,\qquad
\Pvn\ge-n^{-1},\qquad
\Gn\ge0\ \text{on }\xi^2+d^2\ge\widetilde x_{1,n}^2,
\label{s4:eH}
\]
that is, $\Phi_n$ is slack-feasible at $T=\frac n3\widetilde x_{1,n}^2$ and normalised (the slack bound $\Phi_{\rm vac}\ge-n^{-1}M_2[\Phi]$ replaces the vacuum sign $\Phi_{\rm vac}\ge0$ of a weakly feasible test, which it contains), and the gap-disc radius is $\widetilde x_{1,n}=\xs+O(\epsilon)$ (one half of this $O(\epsilon)$ is the threshold bound $T_n\le\bar\xi n+\Aopt n^{1/3}+O(1)$; the other half, a bounded violation, is arranged by the re-thresholding step in the proof of \Th{6.1}; constants may depend on the implied $O(1)$). The Jordan negative part of $\Gn$ is supported in the gap disc $B_n=\{\xi^2+d^2<\widetilde x_{1,n}^2\}$.

\textbf{Calibrated scalar.} $\Gcal(b)=4F(\xs)^2\int_{\R}h^{\mathrm{cal}}_b(d)\,\Gn(b+d,b-d)\,dd$ is the exact projection \eqref{scal:eC1}. By \eqref{scal:eC1} and the formula for $h_b$ in \SP{{Lemma\nobreakspace  {}S13.5}}, for real $b$ its kernel $h^{\mathrm{cal}}_b(d)$ is a positive factor times $\tanh^2\frac{b+d}2\,\tanh^2\frac{b-d}2\,e^{-d^2/\sigma_0^2}$. Hence $h^{\mathrm{cal}}_b(d)\ge0$ for all real $b,d$ (also for $|d|>b$), $h^{\mathrm{cal}}_b(d)>0$ for $|d|\ne|b|$, and $h^{\mathrm{cal}}_{\xs}(0)=1$, so that $4F(\xs)^2h^{\mathrm{cal}}_b(d)\ge h_0:=2F(\xs)^2>0$ for $|b-\xs|+|d|\le\kappa_0$, with $\kappa_0>0$ independent of $n$. It is even, real, holomorphic on the strip $|\Im b|<1/2$, and positive for $|b|\ge\widetilde x_{1,n}$ (the positivity clause of \SP{{Lemma\nobreakspace  {}S13.5}}, the calibration factor of $h^{\mathrm{cal}}_b$ being positive for real $b$).

\subsection{Tip localisation and the calibrated vacuum remainder}\label{s4:sec2}

\subsubsection{Fold-localised negative mass}\label{s4:sec2.1}

\begin{result}[fold-localised negative mass at the $\Lg$ scale]{Theorem}\label{s4:2.1}
Let $\Phi_n\in\overline{\mathcal A}_{\rm spin}$ with $M_2[\Phi_n]=1$, and let $B_n=\{\xi^2+d^2<\widetilde x_{1,n}^2\}$ with $\widetilde x_{1,n}\le\xs+O(\epsilon)$; no positivity is used (under \eqref{s4:eH}, $B_n$ is the gap disc). For every prescribed $p>0$ there are constants $K_p,C_p>0$ such that
\[
\iint_{\substack{(x_L,x_R)\in B_n,\ x_L,x_R>0\\ \xi<\xs-K_p n^{-2/3}\Lg}}
|\Gn|w_c(x_L)w_c(x_R)\,dx_Ldx_R\le C_p n^{-p}
\label{s4:eL1.1}
\]
for all sufficiently large $n$ (the constants depend only on $p$ and the $O(1)$ in $\widetilde x_{1,n}$), and likewise in the $D_4$ copies. Under \eqref{s4:eH}, all but $O(n^{-p})$ of the negative weighted mass therefore lies in their caps
\[
|\xi-\xs|\le K'_p n^{-2/3}\Lg,\qquad
|d|\le K''_p n^{-1/3}(\log n)^{1/3}.
\label{s4:eL1.2}
\]
\end{result}

\begin{proof}
Let $\delta\in[K_0\epsilon\Lg,\delta_0]$ and $E_\delta:=B_n\cap\{\xi\le b_*-\delta\}\cap\{0\le x_R\le x_L\}$ (the other half of the quadrant by $D_4$). We show that there are constants $P,\kappa,\kappa'>0$, independent of $\delta,n$, with
\[
\int_{B_n\cap\{\xi\le b_*-\delta\}\cap\{x_L,x_R>0\}}|\Gn|\,\wcc
\le C_K n^{P}\exp[-\kappa 2^{-3/2}n\delta^{3/2}]+C_K e^{-\kappa' n\delta}\qquad(\delta=K\epsilon\Lg,\ K\ge K_0).
\label{s4:eL1.4}
\]
The disc $B_n$ enters only through the distance below the fold and the bound $|x_{L,R}|\le\sqrt2\,\widetilde x_{1,n}$ on it.
\begin{itemize}
\item \emph{Fold estimate.} By \SP{{Lemma\nobreakspace  {}S13.4}(a),(b)} (here $M_2[\Gn]=1$ and $f_d(\zeta)=\Da(\zeta+d,\zeta-d)$), for all real $|d|\le\tfrac34b_*$ and $0\le\xi<b_*$ (not only points of $B_n$), $ae^{nL(\xi)}|f_d(\xi)|\le Cn^{k}(b_*-\xi)^{-1}e^{-\kappa n(b_*-\xi)^{3/2}}(1+S_d)$ with $\int_{|d|\le\frac34b_*}S_d\,dd\le C$.
\item \emph{Outward telescope.} Since $\Phi_n\in L^1(\R^2)$ (\SP{{Lemma\nobreakspace  {}S13.2}}), Riemann--Lebesgue gives $\Gn(y)\to0$ as $|y|\to\infty$, so for $x_Lx_R\ne0$
\[
\Gn(x_L,x_R)=\lim_{M,N\to\infty}\sum_{m<M,\,\ell<N}\Da(\lambda^mx_L,\lambda^\ell x_R),
\]
the finite sums telescoping through $\Delta_a=(I-S_L)(I-S_R)$; Fatou's lemma then bounds the $|\Gn|$-integral over $E_\delta$ by the sum over $m,\ell\ge0$ of the integrals of $|\Da|$ over the images $y=(\lambda^mx_L,\lambda^\ell x_R)$ (no pointwise absolute convergence is used). The Jacobians $\gamma^{m+\ell}$ sum to $(1-\gamma)^{-2}=O(n^2)$, and monotonicity of $w_c(u)e^{-\pi nu/3}$ (as in \CAL{{Lemma\nobreakspace  {}S14.2}}) gives
\[
\frac{w_c(x_L)w_c(x_R)}{w_c(y_L)w_c(y_R)}\le\exp\Bigl[-\frac{\pi n}{3}\bigl((y_L-x_L)+(y_R-x_R)\bigr)\Bigr]\le1.
\]
Split the images into three classes.
  \begin{enumerate}
  \item $\xi_y\le b_*-\delta/2$ and $|d_y|\le\tfrac34b_*$: integrating the fold estimate over $d$ and over $\xi\le b_*-\delta/2$ (using $\wcc\le ae^{nL(\xi)}$ and $(b_*-\xi)^{-1}\le2\delta^{-1}\le n$) bounds this class by $Cn^{k+3}e^{-\kappa2^{-3/2}n\delta^{3/2}}$.
  \item $\xi_y-\xi_x\ge\delta/2$: then $(y_L-x_L)+(y_R-x_R)\ge\delta$, the weight ratio is at most $e^{-\pi n\delta/3}$, and with $\|\Da\|_{L^1(\wcc)}\le4$ (\SP{{Lemma\nobreakspace  {}S13.3}}) and the $O(n^2)$ Jacobian sum this class is $\le Cn^2e^{-\pi n\delta/3}$.
  \item $|d_y|>\tfrac34b_*$: then one coordinate of $y$ exceeds $\tfrac32b_*$ (both are $\ge 0$), while both coordinates of $x\in B_n$ are $\le\sqrt2\,\widetilde x_{1,n}=\sqrt2\,b_*+O(\epsilon)$, so that coordinate increased by at least $(\tfrac32-\sqrt2)b_*-O(\epsilon)\ge\delta$ for $\delta\le\delta_0$ small and $n$ large; as in class 2 this class is $\le Cn^2e^{-\pi n\delta/3}$.
  \end{enumerate}
\end{itemize}
Every image lies in one of the classes: if $\xi_y>b_*-\delta/2$ and $|d_y|\le\tfrac34b_*$, then $\xi_y-\xi_x>\delta/2$ because $\xi_x\le b_*-\delta$. This gives \eqref{s4:eL1.4} with $P=k+3$ and, for example, $\kappa'=\pi/6$ (the $n^2$ is absorbed into the reduced exponential rate since $n\delta\gg\log n$).

For our $\delta$,
\[
n\delta^{3/2}=K^{3/2}\log n,\qquad n\delta=Kn^{1/3}\Lg.
\label{s4:eL1.5}
\]
Choose $K=K_p$ with $\kappa 2^{-3/2}K^{3/2}>P+p+1$; then \eqref{s4:eL1.4} is $O(n^{-p})$. The displacement
\[
|b_*-\xs|=O(n^{-1})=o(\delta)
\label{s4:eL1.6}
\]
allows replacing $b_*-\delta$ by $\xs-K'_p\delta/K_p$ after enlarging the constant, which proves \eqref{s4:eL1.1}.

For points of the gap disc under \eqref{s4:eH}, $\widetilde x_1=\xs+O(\epsilon)$, so
\[
d^2\le\widetilde x_1^2-\xi^2\le C_p\epsilon\Lg
\label{s4:eL1.7}
\]
where the lower $\xi$ bound holds, and $\xi\le\xs+O(\epsilon)$ gives the upper bound. Taking square roots gives \eqref{s4:eL1.2}; the negative part of $\Gn$ vanishes outside $B_n$, so the cap description holds for all but $O(n^{-p})$ of its negative mass.
\end{proof}

\subsubsection{The positive-mass angular-variance penalty}\label{s4:sec2.2}

Write $R_c(\xi,d)$ for the exact ratio of {Proposition\nobreakspace  {}S14.1}: with $I_{\mathrm{cal},n}:=\int ae^{nL(\xi)}\Gcal(\xi)\,d\xi$, the adjoint symmetrized under $\xi\leftrightarrow d$ satisfies
\[
I_{\mathrm{cal},n}=\iint R_c\,\Gn\,\wcc .
\label{s4:eP.0}
\]
In the canonical chamber $x_L,x_R\ge0$ put $d_{\mathrm{tr}}(x_L,x_R)=\tfrac12\bigl||x_L|-|x_R|\bigr|$, extend it $D_4$-invariantly to $\R^2$, put $v:=\min(d_{\mathrm{tr}}^2,1)$, and define the positive-mass angular variance
\[
V_{+,n}:=\iint_{\R^2}v\,(\Gn)_+\,w_c(x_L)w_c(x_R)\,dx_Ldx_R .
\label{s4:eP.1}
\]

\begin{result}[from {Proposition\nobreakspace  {}S14.1}]{Lemma}\label{s4:2.2}
There is an absolute $c_\sigma>0$ such that, with $M_2=1$,
\[
\iint(1-R_c)(\Gn)_+\,\wcc\ \ge\ c_\sigma V_{+,n}-C/n .
\label{s4:eP.2}
\]
\end{result}

\begin{proof}
{Proposition\nobreakspace  {}S14.1} \eqref{scal:eC2} gives on each canonical $D_4$ chamber $0\le R_c\le e^{-d^2/\sigma^2}+C/n$, $\sigma=1/20$, and $1-e^{-d^2/\sigma^2}\ge c_\sigma\min(d^2,1)$, so $1-R_c\ge c_\sigma v-C/n$. Multiply by $(\Gn)_+$ and integrate, using $\iint(\Gn)_+\wcc\le M_2=1$.
\end{proof}

\subsubsection{Calibrated vacuum remainder}\label{s4:sec2.3}

\begin{result}[calibrated vacuum remainder]{Corollary}\label{s4:2.3}
With $I_{\mathrm{cal},n}$, the exact calibrated weight $R_c$ and $V_{+,n}$ of \eqref{s4:eP.1}, there are absolute $c_\sigma>0$, $C>0$ such that
\[
I_{\mathrm{cal},n}\le-\Pvn-c_\sigma V_{+,n}+C\,n^{-2/3}\Lg.
\label{s4:eL2.1}
\]
In particular, without the nonnegative penalty,
\[
I_{\mathrm{cal},n}\le-\Pvn+C\,n^{-2/3}\Lg.
\label{s4:eL2.2}
\]
Both bounds are one-sided: they do not imply that the signed scalar projection is nonzero. Under \eqref{s4:eH}, $-\Pvn\le n^{-1}\le n^{-2/3}\Lg$, so
\[
I_{\mathrm{cal},n}\le(C+1)\,n^{-2/3}\Lg.
\label{s4:eL2.5}
\]
\end{result}

\begin{proof}
Take $p>2$ in \Th{2.1}. On the negative-mass cap \eqref{s4:eL1.2}, the edge contact \eqref{scal:eC3} gives
\[
|1-R_c(\xi,d)|\le C\bigl((\xi-\xs)^2+d^2+n^{-1}\bigr)\le Cn^{-2/3}\Lg.
\label{s4:eL2.3}
\]
The negative mass outside the cap is $O(n^{-p})$ since $0\le R_c\le1+C/n$, so
\[
\int|1-R_c|(\Gn)_-\,\wcc\le Cn^{-2/3}\Lg.
\label{s4:eL2.4}
\]
By \Lm{2.2}, \eqref{s4:eP.2} bounds $\iint(1-R_c)(\Gn)_+\Wc$ from below. With $M_2=1$ the signed decomposition
\[
I_{\mathrm{cal}}=-\Phi_{\mathrm{vac}}-\int(1-R_c)(\Gn)_+\,\wcc+\int(1-R_c)(\Gn)_-\,\wcc
\]
and \eqref{s4:eL2.4}, with $n^{-1}=o(\delta_n)$, give \eqref{s4:eL2.1}. Since $V_{+,n}\ge0$, \eqref{s4:eL2.2} follows. The decomposition uses no sign of $\Pvn$, and \eqref{s4:eL2.5} follows from the slack bound in \eqref{s4:eH}.
\end{proof}

\subsubsection{Comparison of the calibrated projection with the longitudinal marginals}\label{s4:sec2.4}

Let $G^{\pm}_{\mathrm{cal},n}$ be the result of applying the same positive calibrated transverse kernel to $(\Gn)_\pm$ separately, so $\Gcal=G^+_{\mathrm{cal},n}-G^-_{\mathrm{cal},n}$. With $b_\triangle=\tfrac12(|x_L|+|x_R|)$, define positive Borel measures on $[0,\infty)$ by
\[
\rho_n^\pm(E)=\int_{\{|b|\in E\}}ae^{nL(b)}G^\pm_{\mathrm{cal},n}(b)\,db,\qquad
\eta_n^\pm(E)=\iint_{\{b_\triangle\in E\}}(\Gn)_\pm \Wc\,dx_Ldx_R ,
\label{s4:eR.1}
\]
and put $M_{\pm,n}=\eta_n^\pm([0,\infty))=\iint(\Gn)_\pm \Wc$, $P_n=\rho_n^+([0,\infty))$, $N_n=\rho_n^-([0,\infty))$. Normalisation and the vacuum bound of \eqref{s4:eH} give $M_{+,n}+M_{-,n}=1$ and $M_{-,n}-M_{+,n}=\Pvn\ge-n^{-1}$, hence
\[
M_{+,n}\le\tfrac12+\tfrac1{2n},\qquad M_{-,n}\ge\tfrac12-\tfrac1{2n}.
\label{s4:eM.1}
\]

\begin{result}[from {Proposition\nobreakspace  {}S14.1} and \ref{s4:2.1}]{Lemma}\label{s4:2.4}
Under \eqref{s4:eH}, with $\delta_n=n^{-2/3}\Lg$ and every $p>2$:
\begin{itemize}
\item[(a)] $\|\rho_n^--\eta_n^-\|_{\mathrm{TV}}\le C\delta_n$;
\item[(b)] $P_n\le M_{+,n}+C/n$ and $N_n\ge M_{-,n}-C\delta_n$;
\item[(c)] for fixed $r_0\in(0,\xs)$, $\rho_n^-([0,\xs-r_0])\le C\delta_n+C_pn^{-p}$.
\end{itemize}
\end{result}

\begin{proof}
{Proposition\nobreakspace  {}S14.1}'s exactly symmetrized adjoint is $R_c=R_{1,n}+R_{2,n}$ with two nonnegative terms (the first term of the finite-$c$ ratio samples the scalar longitudinal coordinate $b=\xi$, the second samples $b=d$). For every bounded Borel test $\varphi:[0,\infty)\to\R$ and either sign,
\[
\int\varphi\,d\rho_n^\pm=\iint(\Gn)_\pm \Wc\bigl[R_{1,n}(\xi,d)\varphi(\xi)+R_{2,n}(\xi,d)\varphi(d)\bigr]\,dx_Ldx_R ,
\label{s4:eR.6}
\]
where $(\xi,d)=(b_\triangle,d_\triangle)$, $d_\triangle=\tfrac12\bigl||x_L|-|x_R|\bigr|$. This follows by inserting $\varphi(|b|)$ in {Proposition\nobreakspace  {}S14.1}'s adjoint integral before $D_4$-symmetrization; each symmetry image produces $|b|=\xi$ or $|b|=d$. The global estimates of {Proposition\nobreakspace  {}S14.1} give
\[
R_{1,n},R_{2,n}\ge0,\quad R_{1,n}+R_{2,n}\le1+C/n,\quad R_{2,n}\le C/n .
\label{s4:eR.7}
\]
Put $v(\xi,d)=\min((\xi-\xs)^2,1)+\min(d^2,1)$. On a fixed neighbourhood $|\xi-\xs|+d\le\kappa<\xs/4$, \eqref{scal:eC3} gives $|1-R_c|\le C((\xi-\xs)^2+d^2+n^{-1})$, while $R_{2,n}=O(e^{-c_\kappa n})$. On the complement $v\ge c_\kappa>0$, so the trivial estimates \eqref{s4:eR.7} give the same inequality with a larger constant. Thus globally
\[
|1-R_{1,n}(\xi,d)|+R_{2,n}(\xi,d)\le C(v(\xi,d)+n^{-1}).
\label{s4:eR.8}
\]
Subtracting the defining identity for $\eta_n^\pm$ from \eqref{s4:eR.6}, taking the supremum over $\|\varphi\|_\infty\le1$, and using \eqref{s4:eR.8},
\[
\|\rho_n^\pm-\eta_n^\pm\|_{\mathrm{TV}}\le C\iint v(\Gn)_\pm \Wc+C/n .
\label{s4:eR.9}
\]
For the negative sign, \Th{2.1} places all but $O(n^{-p})$ of the weighted negative mass in $|\xi-\xs|\le K\delta_n$, $|d|\le K\sqrt{\delta_n}$, where $v=O(\delta_n)$; with $p>2$, $\iint v(\Gn)_-\Wc\le C\delta_n$. This proves (a). For (b), $\varphi=1$ in \eqref{s4:eR.6} and $R_c\le1+C/n$ give $P_n\le M_{+,n}+C/n$; (a) on $E=[0,\infty)$ gives $|N_n-M_{-,n}|\le C\delta_n$. For (c), $\eta_n^-([0,\xs-r_0])=O(n^{-p})$ by \Th{2.1}, and (a) adds $C\delta_n$.
\end{proof}

The push-forward by $b\mapsto|b|$ of the even signed scalar measure $ae^{nL}\Gcal\,db$ is $\rho_n^+-\rho_n^-$ and has total variation $L_n=\int ae^{nL(b)}|\Gcal(b)|\,db$ exactly.

\subsection{Fixed Airy windows: tightness and local-to-global}\label{s4:sec3}
\subsubsection{Fixed Airy-window tightness of the negative weighted mass}\label{s4:sec3.1}

\begin{result}[fixed Airy-window tightness]{Theorem}\label{s4:3.3}
There are $C,c,R_0>0$, depending only on the implied constant in \eqref{s4:eH}, such that for $R\ge R_0$,
\[
\limsup_{n\to\infty}\iint_{\substack{\xi^2+d^2<\widetilde x_{1,n}^2\\ b_\triangle\le\xs-\epsilon R}}
(\Gn)_-\,w_c(x_L)w_c(x_R)\,dx_Ldx_R\le Ce^{-cR^{3/2}},
\label{s4:eW7}
\]
where $b_\triangle=(|x_L|+|x_R|)/2$. On the negative support $b_\triangle\le\xs+O(\epsilon)$, so \eqref{s4:eW7} gives tightness in the fixed Airy coordinate $u=(b_\triangle-\xs)/\epsilon$.
\end{result}

\begin{proof}
By \Th{2.1}, all but $o(1)$ of the negative weighted mass lies in the positive-quadrant cap and its $D_4$ copies,
\[
|\xi-\xs|\le K\epsilon\Lg,\quad |d|\le K\epsilon^{1/2}(\log n)^{1/3},
\label{s4:eW8}
\]
and these caps lie in $K_r=\{x_L,x_R\ge r\}$ for $r=\xs/4$ and large $n$. In the positive quadrant $w_c(x_L)w_c(x_R)\le ae^{nL(\xi)}$. Integrating \SP{{Lemma\nobreakspace  {}S13.4}(c)} over $|d|\le D$ and $\epsilon R/2\le b_*-\xi\le2K\epsilon\Lg$, using \SP{{Lemma\nobreakspace  {}S13.4}(a)} and $n\epsilon^{3/2}=1$, gives
\[
\int_{\substack{|d|\le D\\ b_*-2K\epsilon\Lg\le\xi\le b_*-\epsilon R/2}}
|\Da|\,\wcc
\le C\int_{R/2}^{\infty}u^{-1}e^{-\kappa u^{3/2}}\,du=:\eta(R)\le Ce^{-cR^{3/2}}.
\label{s4:eW9}
\]
For each fixed integer $N$, telescope outward on the cap portion with $\xi\le\xs-\epsilon R$. The {Lemma\nobreakspace  {}S14.2} finite-tail identity and $\|\Da\|_{L^1(\wcc)}\le4$ bound its $|\Gn|$ integral by the sum of the $N^2$ first dilated $\Da$ integrals plus $C_r(N+1)e^{-4\pi rN}$. For fixed $N,R$, $\lambda^j=1+O(N/n)$ for $j<N$, so every dilation image satisfies $\xi_y\le b_*-\epsilon R/2$, $|d_y|\le D$ and the lower $\xi_y$ bound of \eqref{s4:eW9} for large $n$. The Jacobians and monotonicity of $w_c$ make each image integral at most \eqref{s4:eW9}. Therefore, with $\eta_n^-$ the negative measure of \eqref{s4:eR.1},
\[
\limsup_{n\to\infty}\eta_n^-\{b_\triangle\le\xs-\epsilon R\}\le CN^2\eta(R)+C_r(N+1)e^{-4\pi rN}.
\label{s4:eW10}
\]
The negative mass outside the caps is $o(1)$. Now choose $N=\lceil R^{3/2}\rceil$ after the $\limsup$ in $n$; for each fixed $R$, $N$ is finite. Both terms in \eqref{s4:eW10} are bounded by $Ce^{-cR^{3/2}}$ after absorbing polynomial factors, and $D_4$ contributes a fixed factor.
\end{proof}

\subsubsection{Local scalar vanishing implies global scalar vanishing}\label{s4:sec3.2}

\begin{result}[local to global]{Theorem}\label{s4:3.4}
Let $\Gcal$ be the exact positive-kernel projection of {Proposition\nobreakspace  {}S14.1}. Define
\[
\mathfrak F_n(u)=a\epsilon\,e^{nL(\xs+\epsilon u)}\Gcal(\xs+\epsilon u),\qquad
L_n=\int_{\R}ae^{nL(b)}|\Gcal(b)|\,db .
\]
If $\mathfrak F_n\to0$ in $L^1_{\mathrm{loc}}(\R_u)$ (in particular if it tends locally uniformly to zero), then
\[
L_n\to0.
\label{s4:eW11}
\]
\end{result}

\begin{proof}
Let $\rho_n^\pm$ be the positive projected measures of $(\Gn)_\pm$ on $[0,\infty)$, as in Section~\ref{s4:sec2.4}, with $P_n=\rho_n^+([0,\infty))$, $N_n=\rho_n^-([0,\infty))$. \Lm{2.4}(b) and \eqref{s4:eM.1} give
\[
P_n\le M_{+,n}+C/n\le\tfrac12+o(1),\qquad
N_n\ge M_{-,n}-C\epsilon\Lg\ge\tfrac12-o(1).
\label{s4:eW12}
\]
\Lm{2.4}(a) gives $\|\rho_n^--\eta_n^-\|_{\mathrm{TV}}\le C\epsilon\Lg$. \Th{3.3} therefore implies that for $K_{n,R}=[\xs-\epsilon R,\xs+\epsilon R]$, with $R$ beyond the fixed upper-tip offset,
\[
\limsup_n\rho_n^-(K_{n,R}^c)\le\eta(R):=Ce^{-cR^{3/2}}.
\label{s4:eW13}
\]
By Section~\ref{s4:sec2.4} the total variation of $\rho_n^+-\rho_n^-$ is $L_n$, with density $2|\mathfrak F_n|$ in $u$, so 
\[
D_n(R):=\|\rho_n^+-\rho_n^-\|_{\mathrm{TV}}(K_{n,R})=2\int_{-R}^{R}|\mathfrak F_n(u)|\,du\to0.
\label{s4:eW14}
\]
For any window $K$, subtracting the two masses on $K$ gives $\rho_n^+(K^c)\le P_n-N_n+\rho_n^-(K^c)+\|\rho_n^+-\rho_n^-\|_{\rm TV}(K)$. The total variation on $K^c$ is at most the sum of the two exterior masses. Thus \eqref{s4:eW12}--\eqref{s4:eW14} give $\limsup_n L_n\le2\eta(R)$; let $R\to\infty$.
\end{proof}

\begin{remarkx}[observability, equivalent form]{Remark}\label{s4:3.5}
In each fixed gap band, \Th{3.4} makes the cone-frame inequality \eqref{s4:eO3.1} equivalent to the absence of a normalised sequence with $n\to\infty$ and $\mathfrak F_n\to0$ in $L^1_{\mathrm{loc}}$.
\end{remarkx}

\subsection{Transverse observability: non-vanishing of the calibrated scalar}\label{s4:sec4}

Standing notation of Section~\ref{s4:sec0}. The normalised calibrated profile is
\[
\mathfrak F_n(u)=\epsilon a\,e^{nk(\xs+\epsilon u)}\Gcal(\xs+\epsilon u),
\label{s4:eO0.3}
\]
whose limit must be shown nonzero. The device is a logarithmically truncated outward inverse of the Fourier-odd double difference, kept before applying an arbitrary nonnegative, $n$-dependent transverse selector of Airy width.

\subsubsection{Charge-uniform weighted inverse and a logarithmic analytic surrogate}\label{s4:sec4.1}

\begin{result}{Lemma}\label{s4:4.1}
Choose
\[
N_n=\lceil\log n\rceil,\qquad
\Gn^{[N]}(x_L,x_R)=\sum_{0\le j,\ell<N}\Da(\lambda^j x_L,\lambda^\ell x_R).
\label{s4:eO1.1}
\]
For every fixed $r_0>0$, the {Lemma\nobreakspace  {}S14.2} outward inverse and the {Lemma\nobreakspace  {}S13.3} weighted difference give
\[
\int_{\{x_L,x_R\ge r_0\}}|\Gn-\Gn^{[N_n]}|\,\Wc\le C_{r_0}(N_n+1)e^{-4\pi r_0N_n}=o(1),
\label{s4:eO1.2}
\]
\[
\int_{\{x_L,x_R\ge r_0\}}|\Gn^{[N_n]}|\,\Wc\le C_{r_0},
\label{s4:eO1.3}
\]
and by $D_4$ the same holds in the negative-coordinate counterpart. Write $\gamma_N=\gamma\lambda^{-(N_n-1)}$. For fixed $V>0$, $|d|\le V\sqrt\epsilon$, and complex $b$ with $|\Im b|\le\gamma_N/2$,
\[
\left|\Gn^{[N_n]}(b+d,b-d)\right|\le C N_n^2(1+|\Re b|^2)^2,
\label{s4:eO1.4}
\]
where $C$ depends on $V$ but not on $n$. Furthermore
\[
\gamma_N=1+O((\log n)/n),\qquad
\frac{\gamma_N\xs-\xs}{\epsilon}=O((\log n)/n^{1/3})\longrightarrow0.
\label{s4:eO1.5}
\]
\end{result}

\begin{proof}
\eqref{s4:eO1.2}--\eqref{s4:eO1.3} are the {Lemma\nobreakspace  {}S14.2} geometric-tail estimate for the full inverse, with its termwise charge-uniform weighted bound and $\|\Da\|_{L^1(\Wc)}\le4$. For \eqref{s4:eO1.4}, each term of \eqref{s4:eO1.1} is holomorphic because $\lambda^j|\Im b|\le\gamma/2$, and \SP{{Lemma\nobreakspace  {}S13.3}} ($\Da(x_L,x_R)=\mathcal D_a\Gn(\lambda x_L,\lambda x_R)$) bounds it by $(1+4\lambda^{2(j+1)}(\Re b+d)^2)(1+4\lambda^{2(\ell+1)}(\Re b-d)^2)$. For $j,\ell<N_n=O(\log n)$ the $\lambda^j$ are uniformly bounded and $d=o(1)$; summing $N_n^2$ terms gives \eqref{s4:eO1.4}. Finally $\log\lambda=O(n^{-1})$ and $\gamma=1+O(n^{-1})$ give \eqref{s4:eO1.5}.
\end{proof}

\subsubsection{Uniform adaptive transverse-slice normal family}\label{s4:sec4.2}

\begin{result}{Lemma}\label{s4:4.2}
Fix $V>0$. For any sequence of Borel selectors
\[
0\le\chi_n(v)\le1,\qquad \chi_n(v)=0\ (|v|>V),
\label{s4:eO2.1}
\]
define
\begin{align}
Q_{n,\chi}(b)&=\int_{\R}\chi_n(d/\sqrt\epsilon)\,\Gn^{[N_n]}(b+d,b-d)\,dd,
\label{s4:eO2.2}\\
\Hn(\zeta)&=\epsilon a\,e^{nk(\xs+\epsilon\zeta)}Q_{n,\chi}(\xs+\epsilon\zeta).
\label{s4:eO2.3}
\end{align}
Then the functions $\Hn$ are holomorphic on expanding strips and form a normal family on $\C$, uniformly over all selectors $\chi_n$. In particular
\[
\sup_{|\zeta|\le R}|\Hn(\zeta)|\le C_{R,V}\quad\text{for each fixed }R>0,
\label{s4:eO2.4}
\]
independently of $n,\Phi_n,\chi_n$. Every sequence therefore has a locally uniformly convergent subsequence with a real entire limit.
\end{result}

\begin{proof}
By \eqref{s4:eO1.4} and the support of $\chi_n$,
\[
|Q_{n,\chi}(b)|\le C_VN_n^2\sqrt\epsilon(1+|\Re b|^2)^2
\label{s4:eO2.5}
\]
for $|\Im b|\le\gamma_N/2$. $Q_{n,\chi}$ is real on the real axis and holomorphic by dominated convergence in $d$ ($\chi_n$ need not be continuous). $Q_{n,\chi}$ is even in $b$ even if $\chi_n$ is not even in $d$: the truncated double sum is $D_4$-invariant (in particular, swapping the two coordinates exchanges the summation indices), giving $\Gn^{[N]}(-b+d,-b-d)=\Gn^{[N]}(b-d,b+d)=\Gn^{[N]}(b+d,b-d)$.

\emph{Slit-strip bound.} Put $b_{*,N}=\gamma_N\xs$ and $D_{\gamma_N}=\{|\Im b|<\gamma_N/2\}\setminus((-\infty,-b_{*,N}]\cup[b_{*,N},\infty))$. On either real slit $|b|\ge b_{*,N}$, for large $n$, $|d|\le V\sqrt\epsilon$ implies $|b\pm d|\ge\xs/4$, and the exact weight formula gives $W_c(b+d,b-d)\ge c_0ae^{nk|b|}$. Integrating over the slits and using \eqref{s4:eO1.3}, with $D_4$ symmetry for the negative slit, yields the charge- and selector-independent bound
\[
S_{n,\chi}:=\int_{|b|\ge b_{*,N}}ae^{nk|b|}|Q_{n,\chi}(b)|\,db\le C_V.
\label{s4:eO2.6}
\]

\emph{Subharmonic argument.} Apply the slit-strip subharmonic/Jensen argument of {Lemma\nobreakspace  {}S1.4}--{Lemma\nobreakspace  {}S1.5} (or \SP{{Lemma\nobreakspace  {}S13.4}}) to the scalar analytic function $Q_{n,\chi}$. The conformal slit map for the moving strip rescales exactly by $\gamma_N$ (see the moving-strip normalization below); its fold lies at $b_{*,N}$, and by \eqref{s4:eO1.5} the rescaled tip displacement is $o(1)$ in Airy coordinates. Let $z_b$ be the upper-half-plane preimage of $b/\gamma_N$ under the standard conformal map of {Lemma\nobreakspace  {}S1.4} and $\sigma_*=1-\sqrt2$ its critical point. The precise bounds (not a coarse distance-to-tip estimate near the Airy cut) are
\[
1-m_b\le C\Im z_b,\qquad
\int_{\mathrm{slit}}\omega_b'\log^+\omega_b'\le\log\frac{C}{\Im z_b}+\log\frac{C}{|z_b-\sigma_*|}.
\label{s4:eO2.7}
\]
Writing $\log|Q|=\log(ae^{nk|b|}|Q|)-\log a-nk|b|$ before Jensen, \eqref{s4:eO2.6} leaves only $(1-m_b)\log a$, not $\log a$. The prefactor $\log\epsilon$ cancels the scale part of the entropy singularity (details below), and off the shifted cut $[-\tau_n,\infty)$ (the image of the slit $b\ge b_{*,N}$; $\tau_n\ge 0$ is defined below)
\[
\log|\Hn(\zeta)|\le H(\zeta)-\log d(\zeta+\tau_n)+C_V+o_R(1),
\label{s4:eO2.8}
\]
with $H$ and $d(\zeta)=\Re\sqrt{-\zeta}\sqrt{|\zeta|}$ the Airy fold/entropy functions of {Lemma\nobreakspace  {}S1.5} and an error uniform in $\chi_n$. Averaging the subharmonic logarithm on a disc $D(\zeta,r)$, $r=\tfrac12(1+|\zeta|)^{-1/2}$ (\suppsection{bl:s-i}; $-\log d$ is locally integrable), the average of $-\log d(\cdot+\tau_n)$ over $D(\zeta,r)$ is that of $-\log d$ over $D(\zeta+\tau_n,r)$, which \suppsection{bl:s-i} bounds in terms of $r$ and $|\zeta+\tau_n|\le|\zeta|+\sup_n\tau_n$ only; hence
\[
|\Hn(\zeta)|\le C_V(1+|\zeta|)^{1/2}e^{H(\zeta)+o_R(1)}.
\]
This implies \eqref{s4:eO2.4} uniformly in $\chi_n$, and Montel's theorem yields the limit.
\end{proof}

\emph{Moving-strip normalization (used in the proof of \Lm{4.2}).} The rescaling is exact. Write $D$ for the standard slit strip of half-height $1/2$ with tips $\pm\xs$, and let $D_{\gamma_N}=\gamma_N D$. For $b\in D_{\gamma_N}$ put $b'=b/\gamma_N$. Harmonic measure is pushed forward by $s=\gamma_N t$, and
\[
\omega'_{\gamma_N,b}(\gamma_N t)=\gamma_N^{-1}\omega'_{b'}(t),\qquad
U_{\gamma_N}(b)=\gamma_N U(b').
\label{s4:eO2.9}
\]
Because $\gamma_N\to1$, the entropy differs from the standard entropy of {Lemma\nobreakspace  {}S1.4} by at most $O(|\log\gamma_N|)$, and the horizontal harmonic-mass estimate is unchanged up to an absolute factor. Put
\[
\tau_n=\frac{\xs(1-\gamma_N)}{\epsilon},\qquad
z=\frac{b-\gamma_N\xs}{\epsilon}=\zeta+\tau_n,\qquad
b'=\xs+\frac{\epsilon}{\gamma_N}z.
\]
By {Lemma\nobreakspace  {}S1.3}'s cubic fold expansion with scale $\epsilon/\gamma_N$, on each fixed complex Airy compact away from the cut,
\begin{align}
n(U_{\gamma_N}+k\Re b)(b)&=n\gamma_N(U+k\Re b')(b')=\gamma_N^{-1/2}H(z)+O_R(\epsilon |z|^{5/2})=H(\zeta)+o_R(1).
\label{s4:eO2.10}
\end{align}
{Lemma\nobreakspace  {}S1.2}'s square-root preimage gives (the factor $d(z)$ must be kept near the positive-real Airy cut; replacing it by $|b-b_{*,N}|$ would be invalid there)
\[
(\Im z_{b'})\,|z_{b'}-\sigma_*|=\frac{\epsilon}{\gamma_N q}\,d(z)(1+o_R(1)),
\label{s4:eO2.11}
\]
with the critical conformal constant $q>0$ of {Lemma\nobreakspace  {}S1.2}. Thus {Lemma\nobreakspace  {}S1.4}'s two-term entropy bound contributes $-\log\epsilon-\log d(z)+O(1)$, which the prefactor $\log\epsilon$ in \eqref{s4:eO2.3} cancels. The horizontal term is bounded by
\[
(1-m_b)\bigl(\log a+\log^+(C_V N_n^2\sqrt\epsilon)\bigr)=O_R(\sqrt\epsilon\log n)=o_R(1),
\label{s4:eO2.12}
\]
where the $\log^+$ term is $0$ for large $n$. The horizontal data also carry the polynomial factor $2\log(1+|\Re s|^2)$ of \eqref{s4:eO2.5}; its harmonic-measure integral $v(b):=\int_{E_\pm}2\log(1+|\Re s|^2)\,d\omega_b(s)$ is a nonnegative harmonic function vanishing on the slits. In the upper-half-plane coordinate $z_b$ it is the Poisson integral of nonnegative data supported on the image of the edges, at a fixed positive distance from the image of the tip, and integrable against $dt/(1+t^2)$ (logarithmic growth against the exponential map of the strip ends); so $v(b)\le C\Im z_b$ near the tip, exactly like $1-m_b$. By \eqref{s4:eO2.11} and {Lemma\nobreakspace  {}S1.2} ($|z_{b'}-\sigma_*|\asymp(\epsilon|z|)^{1/2}$), $\Im z_b=O_R(\sqrt\epsilon)$, so this term is also $O_R(\sqrt\epsilon)=o_R(1)$. Equations \eqref{s4:eO2.9}--\eqref{s4:eO2.12}, followed by {Lemma\nobreakspace  {}S1.5}'s subharmonic disc averaging across the cut, establish \eqref{s4:eO2.4}. No real-axis spatial derivative of $\chi_n$ is used.

\subsubsection{Non-vanishing}\label{s4:sec4.3}

\begin{result}[global non-vanishing]{Theorem}\label{s4:4.3}
Fix a gap band $|\widetilde x_{1,n}-\xs|\le C_0\epsilon$ and a compact interval $J\subset(C_0,\infty)$ of positive length. There exists $\kappa(C_0,J)>0$ such that every normalised slack-feasible functional satisfying \eqref{s4:eH} in this band obeys
\[
 \int_J\mathfrak F_n(u)\,du\ge\kappa(C_0,J)
\]
for all sufficiently large $n$. In particular the profiles cannot tend to zero in $L^1_{\mathrm{loc}}(\R_u)$, and there is $\kappa(C_0)>0$ such that
\[
\int_{\R}ae^{nL(b)}|\Gcal(b)|\,db\ge\kappa M_2[\Phi_n]
\label{s4:eO3.1}
\]
uniformly over the near-critical continuous-spin positive cone. \eqref{s4:eO3.1} is the restricted observability (cone-frame) inequality.
\end{result}

\begin{proof}
Suppose there is a sequence $n\to\infty$ of normalised slack-feasible $\Phi_n$ in the fixed gap band with $\int_J\mathfrak F_n\to0$. Write $r_n=\widetilde x_{1,n}$. On $J$ the exterior sign gives $\mathfrak F_n\ge0$. The vacuum bound of \eqref{s4:eH}, in the form \eqref{s4:eM.1}, gives
\[
\iint(\Gn)_-\Wc\ge\tfrac12-\tfrac1{2n}\ge\tfrac13 .
\label{s4:eO3.2}
\]
The tightness of \Th{3.3}, with $D_4$ symmetry, gives fixed constants $R,V>0$ and $m_0>0$ such that for all large $n$ the positive-quadrant box
\[
\mathcal B_n=\{x_L,x_R>0:\ -R\le(\xi-\xs)/\epsilon\le R,\ |d|\le V\sqrt\epsilon\}
\label{s4:eO3.3}
\]
carries at least $m_0$ of negative weighted mass. Indeed the lower tail is small for $R$ large, $\xi\le r_n=\xs+O(\epsilon)$, and within the gap disc $d^2\le r_n^2-\xi^2\le C_R\epsilon$. On this box $\Wc\le ae^{nk\xi}$, so
\[
m_n(u):=\epsilon a\,e^{nk(\xs+\epsilon u)}\int_{|d|\le V\sqrt\epsilon}(\Gn)_-(\xs+\epsilon u+d,\xs+\epsilon u-d)\,dd
\label{s4:eO3.4}
\]
has $\int_{-R}^R m_n(u)du\ge m_0/2$ (the factor $2$ from $dx_Ldx_R=2\,d\xi\,dd$ is absorbed here). On the same box $\Wc\ge c_Rae^{nk\xi}$, since $x_L,x_R\to\xs>0$, so \eqref{s4:eO1.2} gives
\[
\int_{-R}^R\epsilon a e^{nk\xi}\int_{|d|\le V\sqrt\epsilon}|\Gn^{[N_n]}-\Gn|\,dd\,du=o(1).
\label{s4:eO3.5}
\]
Since the integral of $m_n(u)-\mathrm{error}_n(u)$ over $[-R,R]$ is bounded below by a fixed positive constant for large $n$, choose $u_n\in[-R,R]$ with $m_n(u_n)-\mathrm{error}_n(u_n)\ge c_0>0$. Define the adaptive nonnegative selector
\[
\chi_n(v)={\bf1}_{\{|v|\le V\}}{\bf1}_{\{\Gn(\xi_n+\sqrt\epsilon\,v,\xi_n-\sqrt\epsilon\,v)<0\}},\qquad \xi_n=\xs+\epsilon u_n .
\label{s4:eO3.6}
\]
It is Borel, $0\le\chi_n\le1$, and fixed as a function of $v$ for the subsequent variable $\zeta$. By construction
\[
\Hn(u_n)\le-m_n(u_n)+\mathrm{error}_n(u_n)\le-c_0 .
\label{s4:eO3.7}
\]
\Lm{4.2}, uniformly for these $n$-dependent selectors, gives a subsequence with $u_n\to u_0\in[-R,R]$ and $\Hn\to\mathfrak H$ locally uniformly on $\C$. By \eqref{s4:eO3.7}, $\mathfrak H(u_0)\le-c_0$, so $\mathfrak H\not\equiv0$.

For $u\in J$ and large $n$, $\xi=\xs+\epsilon u>r_n$, hence $\Gn(\xi+d,\xi-d)\ge0$ for every real $d$, independently of transverse spin. For $|d|\le V\sqrt\epsilon$ the exact calibrated kernel $4F(\xs)^2h_\xi^{\mathrm{cal}}(d)$ has a fixed positive lower bound $h_0>0$, by {Proposition\nobreakspace  {}S14.1}'s explicit formula and continuity at $(\xs,0)$. Therefore
\[
0\le\epsilon a e^{nk\xi}\int\chi_n(d/\sqrt\epsilon)\,\Gn(\xi+d,\xi-d)\,dd\le h_0^{-1}\mathfrak F_n(u)\quad(u\in J).
\label{s4:eO3.8}
\]
The assumed vanishing of the mass on $J$ makes the middle expression tend to zero in $L^1(J)$. Replacing $\Gn$ by its truncated inverse changes this $L^1(J)$ norm by $o(1)$, by \eqref{s4:eO1.2} and the weighted comparison of \eqref{s4:eO3.5}. Thus $\Hn\to0$ in $L^1(J)$. The locally uniform analytic limit $\mathfrak H$ vanishes on the real interval $J$, hence is identically zero by the identity theorem, contradicting $\mathfrak H(u_0)\le-c_0$.

This proves the uniform lower bound on $J$ by contradiction. Taking $J=[C_0+1,C_0+2]$ and changing variables $b=\xs+\epsilon u$ gives \eqref{s4:eO3.1} by homogeneity.
\end{proof}

\subsection{The complex Langer envelope of the calibrated scalar}\label{s4:sec5}

Standing notation of Section~\ref{s4:sec0}. \emph{Sign convention.} In Sections~\ref{s4:sec3}--\ref{s4:sec4} the Airy variable is $u=(b-\xs)/\epsilon$, which increases into the band. From here on $u$ denotes the exact Langer coordinate $\widetilde u$ of \eqref{s4:eE2}, which decreases in $b$, $\widetilde u=-\beta u\,(1+O(\epsilon u))$: the band is $\widetilde u<0$ and the deep lobe $\widetilde u>0$, as in Appendix~\ref{app:recalled} and the main text. Let $Q_n(b)=\Gcal(b)$ be the exact calibrated scalar of {Proposition\nobreakspace  {}S14.1} and set $B_n=\int_{\R}ae^{nk|b|}|Q_n(b)|\,db$, $M_n=M_2[\Phi_n]$. Assume $Q_n\not\equiv0$ and the restricted observability bound $B_n\ge\kappa M_n$ (\Th{4.3}, in each fixed near-critical cone). Independently, {Lemma\nobreakspace  {}S13.5} and {Proposition\nobreakspace  {}S14.1} give
\[
B_n\le C M_n,\qquad Q_n(-b)=Q_n(b),\qquad \sup_{|\Im b|<1/2}|Q_n(b)|\le C M_n .
\label{s4:eE1}
\]
The real-line bound, evenness and holomorphy follow from {Lemma\nobreakspace  {}S13.5} and {Proposition\nobreakspace  {}S14.1}. Their $O(n^2M_n)$ strip bound would suffice for the logarithmic remainder, since its logarithm is multiplied by $1-m_b$ in \eqref{s4:eE9}. For the sharper $O(M_n)$ bound, the calibration multiplier is bounded, so use the kernel $K_b$ in the proof of {Lemma\nobreakspace  {}S13.5}. With $S=|r_L|+|r_R|$ and $D=\big||r_L|-|r_R|\big|$, one has $|K_b|\le C$ on $S\le a^{-1/2}$ or $D>S/2$, costing $O(M_n)$ by the unweighted $L^1$ bound of {Lemma\nobreakspace  {}S13.2}. In the remaining cone $|K_b|\le Ca^2V_1(r_L)V_1(r_R)$. Its portion $S\le\sqrt a\,\xs$ lies in the deep interior of the gap disc ($|x_L|+|x_R|\le\xs/2$), of weighted mass $O(n^{-4}M_n)$ by \Th{2.1}; the weighted mass is identical in $r$ and $x$ coordinates by the definition of $w_c$. On $S>\sqrt a\,\xs$, $D\le S/2$ implies $|r_L|,|r_R|\ge S/4$, so the product formula gives $V_1(r_L)V_1(r_R)\ge c_0e^{2\pi\sqrt a S}$, while $|K_b|\le Ce^{2\pi\sqrt a S}$. Both portions cost $O(M_n)$. This argument uses no vacuum sign.

\subsubsection{A source-independent scalar complex majorant}\label{s4:sec5.1}

\begin{result}[scalar complex majorant]{Theorem}\label{s4:5.1}
Let $\widetilde u$ be the exact analytic Langer coordinate of {Lemma\nobreakspace  {}S3.7}, normalized by
\[
\widetilde u=\beta n^{2/3}(\xs-b)A(b-\xs)^{2/3},\quad A(0)=1,\qquad
n(U+k\Re b)(b)=-\tfrac43\Re\widetilde u^{3/2}.
\label{s4:eE2}
\]
Choose the same fixed small Langer neighbourhood as in {Lemma\nobreakspace  {}S3.7}, and put
\[
\Pt(u)=\frac{ae^{nk b(u)}[-b'(u)]\,Q_n(b(u))}{B_n}.
\label{s4:eE3}
\]
Then $\Pt$ is holomorphic in the corresponding Langer disc, real on the real axis, and for $0<|u|\le \Wwin_n^2$, $\Wwin_n\asymp n^{1/3}$, off the Langer slit,
\[
|\Pt(u)|\le C_\kappa
\frac{\exp[-\frac43\Re u^{3/2}]\exp[\alpha_n\Re\sqrt u]}{|u|^{1/2}\Re\sqrt u},\qquad
\alpha_n=C_\kappa n^{-1/3}\log n.
\label{s4:eE4}
\]
The first exponential is the Airy envelope $e(u)$; the second is the acceptable strip-edge term of {Lemma\nobreakspace  {}S3.7}. On compact discs, disc averaging of the locally integrable $-\log d(u)$ factor also gives
\[
|\Pt(u)|\le C_{\kappa,R}\quad(|u|\le R).
\label{s4:eE5}
\]
In particular the envelope part of hypothesis (D) of \Th{6.1} holds for the actual calibrated scalar; its local signed-mass part is \ref{s4:5.2}.
\end{result}

\begin{proof}
Work in the slit strip $D=\{|\Im b|<1/2\}\setminus((-\infty,-\xs]\cup[\xs,\infty))$. For $b\in D$ close to $\xs$ let $\omega'_b(s)\,ds$ be harmonic measure on the two real slits, $m_b=\int_{\mathrm{slit}}\omega'_b$, and $U(b)=\int_{\mathrm{slit}}-k|s|\,\omega'_b(s)\,ds$. Let $z_b$ be the standard upper-half-plane conformal preimage, $\sigma_*=1-\sqrt2$, $y=\Im z_b$, $\rho=|z_b-\sigma_*|$. The {Lemma\nobreakspace  {}S1.4} bounds state
\[
1-m_b\le Cy,\qquad
\int_{\mathrm{slit}}\omega'_b(s)\log^+\omega'_b(s)\,ds\le\log\frac{C}{y\rho}.
\label{s4:eE6}
\]
Since $\int_{\mathrm{slit}}ae^{nk|s|}|Q_n(s)|ds\le B_n$, the slit relative-entropy/Jensen inequality, applied after dividing by $B_n$, gives
\[
\int_{\mathrm{slit}}\omega'_b(s)\log\frac{ae^{nk|s|}|Q_n(s)|}{B_n}\,ds
\le\int_{\mathrm{slit}}\omega'_b(s)\log^+\omega'_b(s)\,ds+C.
\label{s4:eE7}
\]
Indeed, insert $\omega'_b(s)$ into the logarithm, apply Jensen to the probability density $\omega'_b/m_b$, and use $0<m_b\le1$ and the boundedness of $-m_b\log m_b$.

By \eqref{s4:eE1} and $B_n\ge\kappa M_n$, the logarithm of $|Q_n|/B_n$ on both horizontal edges is at most $C_\kappa$. The subharmonic harmonic-measure majorant for $\log|Q_n/B_n|$ therefore yields (no sign condition on $Q_n$ is used)
\[
\log\frac{|Q_n(b)|}{B_n}\le nU(b)-m_b\log a+\log\frac{C}{y\rho}+(1-m_b)C_\kappa+C .
\label{s4:eE8}
\]
Multiply by the analytic factor $ae^{nk b}[-b'(u)]$, whose logarithm contributes $\log a+nk\Re b+\log|b'(u)|$. The exact Langer coordinate has $|b'(u)|\asymp\epsilon$ throughout the fixed small Langer disc (bounded, nonvanishing derivative). Thus, the large $\log a$ cancelling except for the factor $1-m_b$,
\[
\log|\Pt(u)|\le-\tfrac43\Re u^{3/2}+\log\epsilon-\log(y\rho)+(1-m_b)(\log a+C_\kappa)+C .
\label{s4:eE9}
\]
{Lemma\nobreakspace  {}S1.2} and the exact analytic Langer map (the tip estimate in Step~2 of the proof of {Proposition\nobreakspace  {}S4.5}: $\Im z_b\asymp\epsilon^{1/2}\Re\sqrt u$ uniformly up to the slit) give, on the same Langer disc,
\[
y\rho\asymp\epsilon|u|^{1/2}\Re\sqrt u,\qquad
1-m_b\le C\epsilon^{1/2}\Re\sqrt u=Cn^{-1/3}\Re\sqrt u .
\label{s4:eE10}
\]
Substituting \eqref{s4:eE10} in \eqref{s4:eE9}, $\log\epsilon$ cancels the $-\log\epsilon$ in $-\log(y\rho)$, and $(1-m_b)(\log a+C_\kappa)\le Cn^{-1/3}(\log n)\Re\sqrt u$, giving \eqref{s4:eE4}. The factor $\log n$ in $\alpha_n$ thus comes from the term $(1-m_b)\log a$ (the slit mass deficit times $\log a$); the strip bound \eqref{s4:eE1} removes only the further $2\log n$ in the edge term, which would otherwise contribute the same order.

Finally, on a fixed complex Airy compact the right-hand side of \eqref{s4:eE9} has the logarithmically integrable singularity $-\log(|u|^{1/2}\Re\sqrt u)$ along the cut. As in \suppsection{bl:s-i}, apply the subharmonic mean-value inequality to discs of radius $\tfrac12(1+|u|)^{-1/2}$, using the locally bounded cubic potential; this gives \eqref{s4:eE5}.
\end{proof}

\subsubsection{Exact Langer Jacobian and the truncated real-integral sign}\label{s4:sec5.2}

\begin{result}[exact Jacobian and truncated integral]{Proposition}\label{s4:5.2}
Take a real interval $I_n=[\xs-r_{-,n},\xs+r_{+,n}]$ in the
closed monotone Langer chart with both endpoint distances bounded below by
a fixed positive constant. The original symmetric choice $r_{-,n}=r_{+,n}=r_0$ is
allowed, as are the inverse image of the real Langer window $|u|\le\Wwin_n^2$
of \Th{5.1} and that of the whole real chart. Put $U_n=\widetilde u(I_n)$ and write $I=I_n$ below. Then, exactly, by \eqref{s4:eE3},
\[
\int_{U_n}\Pt(u)\,du=\frac1{B_n}\int_I ae^{nk b}Q_n(b)\,db.
\label{s4:eE11}
\]
Furthermore, uniformly over the near-critical slack-feasible cone,
\[
\int_{U_n}\Pt(u)\,du\le C_\kappa n^{-2/3}\Lg.
\label{s4:eE12}
\]
The same upper bound holds if $U_n$ is restricted to the real interval between the good-circle endpoints in the proof of \ref{ft:riesz}, up to the standard nonnegative exterior-band truncation and exponentially small deep-lobe tails.
\end{result}

\begin{proof}
\eqref{s4:eE11} is one-variable substitution: the factor $-b'(u)$ in \eqref{s4:eE3} is the exact Jacobian, not its $\epsilon$-asymptotic approximation. For \eqref{s4:eE12}, the {Proposition\nobreakspace  {}S14.1} one-sided vacuum calibration and the slack bound \eqref{s4:eL2.5} (\Co{2.3}) give $\int_{\R}ae^{nk|b|}Q_n(b)\,db\le C\delta_nM_n$; as $Q_n$ is even, its positive-half-axis integral is at most $C\delta_nM_n/2$.

For $b\ge\xs+r_{+,n}$, $Q_n(b)\ge0$ for all large $n$: the exterior sign condition holds for every real transverse offset once $b$ exceeds the gap radius $r_n=\xs+O(\epsilon)$. Discarding this exterior part therefore cannot increase the upper bound on the integral over $I$. For $0<b\le\xs-r_{-,n}$ only the negative part of $Q_n$ is potentially problematic; by the nonnegative kernel of {Proposition\nobreakspace  {}S14.1} its weighted negative mass is bounded by the projected mass $\rho_n^-$ of the original negative Jordan part. Since $(Q_n)_-\le G^-_{\mathrm{cal},n}$, \Lm{2.4}(c) gives
\[
\int_0^{\xs-r_{-,n}}ae^{nk b}(Q_n(b))_-\,db\le C\delta_nM_n+O(n^{-p})M_n .
\label{s4:eE13}
\]
(Factors of two from the push-forward into $[0,\infty)$ are absorbed in $C$.) Dropping any positive mass to the left and using \eqref{s4:eE13} gives $\int_I ae^{nk b}Q_n(b)\,db\le C\delta_nM_n$; divide by $B_n\ge\kappa M_n$ to obtain \eqref{s4:eE12}.

For $U_n\subset[-\Wwin_n^2,\Wwin_n^2]$, where \eqref{s4:eE4} is available, and the real window integral of \ref{ft:riesz} over a window
$[-R',R'']\subset U_n$ with $R'$ beyond a bounded threshold in
absolute Airy coordinate (depending only on the near-critical constant and the chart, so that $b(-R')\ge x_{1,n}$) and $R''\ge1$ (in particular the shifted
good-circle windows used in \Th{6.1} with $U_n$ the real Langer window of \Th{5.1}): the part of $U_n$ with $u<-R'$ is the left (band) interval, $b>x_{1,n}$, where $Q_n\ge0$; it is discarded. The part with $u>R''$ is deep lobe inside the Langer disc, and \eqref{s4:eE4} bounds its $L^1$ norm by $C_\kappa\int_{R''}^\infty u^{-1}e^{-\frac43u^{3/2}+\alpha_n\sqrt u}du=O(e^{-R''^{3/2}})$. (The deep lobe outside $U_n$, $0<b<\xs-r_{-,n}$, enters these upper bounds only through the negative part of $Q_n$, whose weighted mass is \eqref{s4:eE13}, already used for \eqref{s4:eE12}; its positive part is discarded. This is a one-sided bound, not a bound on the absolute deep-lobe mass.) The increasing Riesz multiplier is handled in \Th{6.1}.
\end{proof}

\subsection{Quantitative transfer to the sharp coefficient}\label{s4:sec6}

Standing notation of Section~\ref{s4:sec0}. For a normalised ($M_2=1$) slack-feasible continuous-spin functional satisfying \eqref{s4:eH} (so $\Phi_{\mathrm{vac}}\ge-n^{-1}$), let $\Gcal$ be the calibrated scalar of {Proposition\nobreakspace  {}S14.1} and
\[
J_n:=\int_{\R}ae^{nL(b)}\Gcal(b)\,db,\qquad
B_n:=\int_{\R}ae^{nL(b)}|\Gcal(b)|\,db,\qquad L(b)=\tfrac{2\pi}{3}|b| .
\]
The calibrated scalar need not have nonpositive vacuum integral: $J_n$ may be positive, but $(J_n)_+\le(C+1)\delta_n$ by \eqref{s4:eL2.5}. Only this signed-integral defect is controlled, not the positive part of $\Gcal$. This section shows that the defect is harmless at the $-O(\log n)$ scale of the lower remainder.

\subsubsection{Robust scalar transfer of the Langer-disc argument under a small positive integral defect}\label{s4:sec6.1}

\begin{result}[robust scalar transfer of the Langer-disc argument]{Theorem}\label{s4:6.1}

Fix $C_0>0$. Suppose the following hold uniformly over a family of real even scalar functions $G_n$, indexed by sufficiently large $n$, in the near-critical band $|x_{1,n}-\xs|\le C_0\epsilon$.
\begin{itemize}
\item[(A)] \emph{Absolute integrability and observable mass.} For constants $\kappa,C>0$,
\[
\kappa\le B_n\le C .
\label{s4:eQ1}
\]
The upper bound is {Lemma\nobreakspace  {}S13.5}/{Proposition\nobreakspace  {}S14.1}, the lower bound is \eqref{s4:eO3.1}.
\item[(B)] \emph{Positivity beyond the tip.} $G_n(b)\ge0$ for real $b\ge x_{1,n}$, with the appropriate even extension; this is exact (the positivity clause of \SP{{Lemma\nobreakspace  {}S13.5}}), not approximate positivity.
\item[(C)] \emph{Quantitative vacuum defect.} For $\eta_n=Cn^{-2/3}\Lg$ we have $J_n\le\eta_n$; no vacuum sign is assumed for $G_n$. This is the one-sided calibrated inequality \eqref{s4:eL2.2} of \Co{2.3}, together with the slack bound \eqref{s4:eL2.5}.
\item[(D)] \emph{Scalar complex Langer envelope and local signed mass.}
With the exact Langer coordinate and the normalized Jacobian density
defined as in \eqref{s4:eE2}--\eqref{s4:eE3}, with $G_n$ in place of $Q_n$,
assume the density is holomorphic on the Langer disc, real on its
diameter, and satisfies off the cut
\[
|\Pt(u)|\le C_1\frac{e(u)\exp(\alpha_n\Re\sqrt u)}{|u|^{1/2}\Re\sqrt u},\qquad
\alpha_n=C_2n^{-1/3}\log n
\label{s4:eQ2}
\]
on the unfolded disc $|u|\le \Wwin_n^2$, $\Wwin_n\asymp n^{1/3}$.
Assume also $\int_{U_n}\Pt\le C n^{-2/3}\Lg$ for a real chart
interval $[-3\Wwin_n^2/4,3\Wwin_n^2/4]\subset U_n\subset[-\Wwin_n^2,\Wwin_n^2]$.
This local signed bound follows in the calibrated case from \Pn{5.2},
taking the inverse image of the full real diameter; (C) alone does not
control omitted negative mass. The good-circle Airy quadrature
(\ref{ap:thmD}, \ref{gt:1.0p}) and \ref{ft:riesz} are inherited.
\item[(E)] \emph{Nonzero limit at the equality face.} Every locally uniform subsequential limit of the calibrated profiles along sequences in the family whose scaled node displacement tends to zero is nonzero. (The Airy quadrature equality theorem then identifies it as a positive multiple of $f_*$.)
\end{itemize}
For the calibrated scalars of the spinning application, (A) and (E) are discharged by \Th{4.3}: apply it to each convergent subsequence, using the local equivalence of the longitudinal and Langer profiles from \Pn{5.2} and the bounds in (A). \Th{4.3} is stated in the increasing variable $u=(b-\xs)/\epsilon$ of Section~\ref{s4:sec4}, so its band interval $J\subset(C_0,\infty)$ corresponds to an interval of the decreasing Langer coordinate on the band side $\widetilde u<0$ (see the sign convention at the start of Section~\ref{s4:sec5}).
Under (A)--(E), the scaled node displacement $x_n:=\widetilde u_{1,n}-a_1$ in the exact Langer coordinate of {Lemma\nobreakspace  {}S3.7}, for members with $0<x_n\le n^{-1/6}$, obeys
\[
x_n\le C_{\rm loc}n^{-1/3}\log n
\label{s4:eQ3}
\]
for all sufficiently large $n$. Fix $C_3>C_{\rm loc}$. To extend this estimate to $x_n\le C_3 n^{-1/3}\log n$ away from the shrinking window, it suffices that every violation admits re-thresholding to $x_n=C_3 n^{-1/3}\log n$ within the family. This property holds in the slack-feasible spinning application, taking the fixed band large enough to contain the equality face. Consequently, in that application, for $c\ge c_1$ no test is slack-feasible at any threshold $T<T_-(c)$ (this is \eqref{s4:eSlack}), and the continuous-spin gap obeys the logarithmic lower bound
\[
\Dbest{Liouv}\ge\frac{c-1}{\Lv}+\Aopt(c-1)^{1/3}-C_-\log(c-1).
\label{s4:eQ4}
\]
In particular, the calibrated error $O(n^{-2/3}\Lg)$ does not change the coefficient $\Aopt$ or degrade the logarithmic remainder.
\end{result}

\begin{proof}
\emph{Blow-up limits at the equality face.} First restrict to sequences with $0<x_n\le n^{-1/6}$. Let $f$ be a locally uniform limit of the $B_n$-normalised profiles $\Pt$ (a normal family by (D)).
\begin{enumerate}
\item \emph{Airy class:} the envelope \eqref{s4:eQ2} passes to the limit with $\alpha_n\to0$ off the cut, $|f(u)|\le C_1e(u)/(|u|^{1/2}\Re\sqrt u)$; on and near the cut, the sub-mean-value inequality for $\log|f|$ on discs of radius $\tfrac12(1+|u|)^{-1/2}$ (as for \eqref{s4:eE5}; $-\log(|u|^{1/2}\Re\sqrt u)$ is locally integrable and $\log e$ varies by $O(1)$ on these discs) gives $|f(u)|\le C(1+|u|)^{1/2}e(u)$ on all of $\C$. Indeed, on a circle of radius $r\asymp(1+|u|)^{-1/2}$ about a point near the cut, the averaged singular factor $-\log(|u|^{1/2}\Re\sqrt{u})$ is at most $-\log r+O(1)$ (or use area averages as in \suppsection{bl:s-i}).
\item \emph{Integrability:} the real change of variables in
\eqref{s4:eE3} and the definition of $B_n$ give
$\int_{-\Wwin_n^2}^{\Wwin_n^2}|\Pt(u)|\,du\le1/2$ (the chart is on
the positive half-axis and $G_n$ is even).
Fatou's lemma on the expanding real intervals gives $f\in L^1(\R)$.
\item \emph{Sign:} $f\ge0$ beyond the limiting node by (B).
\item \emph{Nonpositive integral:} start from the local signed bound in (D) on $U_n$ (in the calibrated application, \eqref{s4:eE12}). Split $U_n$ into the window $[-R,R]$ ($R\ge|a_1|+1$, so that the band side lies beyond $u_{1,n}$), the band side $u<-R$ (where $b>x_{1,n}$ for large $n$, so $\Pt\ge0$ by (B)) and the deep-lobe side $u>R$. Dropping the band side gives $\int_{-R}^R\Pt\le C_\kappa n^{-2/3}\Lg+\int_{U_n\cap(R,\infty)}|\Pt|$, and for real $u\ge R$ \eqref{s4:eQ2} reads $|\Pt(u)|\le C_1u^{-1}e^{-\frac43u^{3/2}+\alpha_n\sqrt u}\le C_1u^{-1}e^{-u^{3/2}}$ once $\alpha_n\le\tfrac13$ (on the positive part of $U_n$), so the deep-lobe side is $o_R(1)$ uniformly in $n$. Letting $n\to\infty$ (locally uniform convergence on $[-R,R]$) and then $R\to\infty$ ($f\in L^1$) gives $\int f\le0$.
\end{enumerate}
Hence \ref{lam:thmB} applies to every such limit, and its equality case is the identification in (E).

The profile $\Pt$ already includes the $B_n$ normalization from \eqref{s4:eE3}. Conditions (B) and (D) give the sign pattern and Langer envelope used below.

\emph{Uniform slope on the equality face.}
For sequences with $0<x_n\le n^{-1/6}$, every subsequential limit is
$\lambda f_*$ with $\lambda>0$ by (E). The infimum of the limiting
multipliers is positive, since a diagonal subsequence with multipliers
tending to zero would have the zero limit. Local uniform convergence on
complex discs then gives $-\Pt'\ge s_1>0$ on $[a_1,a_1+x_n]$
uniformly in this range for all large $n$. Since $\Pt(a_1+x_n)\ge 0$, this gives
$\Pt(a_1+x_n/2)\ge s_1x_n/2$.

\emph{The finite-disc bound.} Apply the finite-disc bound \ref{ft:riesz} of Paper~I (recalled in Appendix~\ref{app:recalled}) to $p=\Pt$ at the Airy level $m=1$ ($N=\Ai$, $t_1=a_1$, $d=0$, $\theta=\tfrac12$), with $\Wwin=\Wwin_n$ and $x=x_n\in(0,n^{-1/6}]\subset(0,\tfrac12]$. Its hypotheses hold as follows.
\begin{itemize}
\item \emph{Holomorphy and envelope.} $\Pt$ is holomorphic on $|u|\le\Wwin_n^2$ and real on the diameter (\Th{5.1}). Since $|u|^{-1/2}\le(\Re\sqrt u)^{-1}$, (D) is the envelope of \ref{ft:riesz} with $B=0$, $q=2$ and $\upsilon=\alpha_n\le1$.
\item \emph{Band sign.} The Langer coordinate decreases in $b$, so the part $u\le a_1+x_n$ of the diameter is $b\ge x_{1,n}$, where $\Pt\ge0$ by (B); thus $r=0$.
\item \emph{Terminal slope.} The uniform slope just proved gives $\Pt(a_1+x_n/2)\ge sx_n$ with $s=s_1/2$; there are no earlier prescribed sites.
\item \emph{Window integral.} For a good radius $R\in[\Wwin_n^2/2,\Wwin_n^2/2+1]$ of $\Ai$, the window $[-R+x_n/2,R+x_n/2]$ lies inside $U_n$ by (D). Discarding the nonnegative band part by (B) and bounding the deep-lobe part by the exponentially decaying envelope in (D) gives $\int_{-R+x_n/2}^{R+x_n/2}\Pt\le\eta$ with $\eta=C_\kappa n^{-2/3}\Lg$. The lemma allows any $\eta\ge0$, so the positive calibrated vacuum defect enters its conclusion only additively.
\end{itemize}
The conclusion \eqref{ft:riesz-gap} reads $x_n\le C'(\alpha_n+\log\Wwin_n/\Wwin_n+\eta)$, which is $O(n^{-1/3}\log n)$ since $\Wwin_n\asymp n^{1/3}$. This proves \eqref{s4:eQ3} in the stated shrinking range.

\emph{Re-thresholding in the spinning application.}
A functional slack-feasible at $T$ is slack-feasible at every $T'\ge T$,
because the positivity set $\{|\mathbf r|^2\ge2T'\}$ is smaller and the
slack condition does not involve $T$. The displacement decreases
continuously as the threshold increases. Fix $C_3>C_{\rm loc}$. Thus a functional with displacement
greater than $C_3 n^{-1/3}\log n$ can be re-thresholded to displacement
exactly $x_n=C_3 n^{-1/3}\log n$. For large $n$ this is in $(0,n^{-1/6}]$.
Because the Langer chart has slope of order $n^{2/3}$ in $b$ near $\xs$,
this displacement gives $|x_{1,n}-\xs|\le C_0\epsilon$ for a fixed
sufficiently large $C_0$, so (A)--(E) apply uniformly to the
re-thresholded slack-feasible functionals. The shrinking-range bound
contradicts their existence. For an abstract scalar family this last
step requires the re-thresholding property explicitly stated above.
The exact chart converts a displacement $x_n=C_3n^{-1/3}\log n$ into a threshold shift $\frac{2\xs}{3\beta}C_3\log n+O(1)$ (as $T=\frac n3\widetilde x_1^2$ and $\widetilde u=\beta n^{2/3}(\xs-b)(1+O(b-\xs))$). Taking $C_->\frac{2\xs}{3\beta}C_3$ absorbs the $O(1)$ terms in a strict inequality and gives \eqref{s4:eQ4} in the slack form \eqref{s4:eSlack} for $c\ge c_1$. The vacuum hypothesis entered only through \eqref{s4:eM.1} (in \Th{3.4} and \Th{4.3}) and \eqref{s4:eL2.5} (in (C) and \Pn{5.2}).
\end{proof}

\subsubsection{The sharp coefficient}\label{s4:sec6.2}

\begin{result}[relative to the inherited inputs of Section~\ref{s4:sec0}]{Corollary}\label{s4:4.4}
\Th{4.3} supplies (A) (lower bound) and (E) of \Th{6.1} for the calibrated scalar, Section~\ref{s4:sec5} supplies (D), and so
\[
\Chain{\frac{c-1}{\Lv}+\Aopt(c-1)^{1/3}-C_-\log(c-1)}
\label{s4:eO4.1}
\]
\end{result}

This proves \ref{s4:S4}. 

\subsection{The bounded continuous-spin remainder}\label{s4:secrem}

A sufficient next step is two-edge feedback for the calibrated scalar
on the macroscopic Langer annulus, in the form of
\ref{teb:bootstrap}\ref{teb:B3}. The window defect in
\eqref{s4:eE12} is $o(n^{-1/3})$, so it can enter the upper bound on the
real contour integral at the smaller, additive scale. The logarithmic
factor in \eqref{s4:eE4} comes from the term $(1-m_b)\log a$ in
\eqref{s4:eE9}, where $1-m_b$ is the harmonic measure of the two horizontal
edges and $\log a$ is the cancelled prefactor; the edge bound of
\eqref{s4:eE1} contributes only $O(n^{-1/3})$ beyond it. The scalar is formed by integrating the
two-variable odd test with a transverse kernel. The Hankel-odd Mellin
reflection used for the spinless two-edge feedback has not been
established for that projection. An estimate returning the annulus
envelope from its real-band masses would address this step directly.
The translated Airy profiles of {Theorem\nobreakspace  {}S3.9}
test any proposed replacement based only on the disc envelope.

\providecommand{\SP}[1]{\noteref{}{#1}}
\providecommand{\DS}[1]{\noteref{}{#1}}
\emergencystretch=3em

\section{Duality for spin-resolving crossing}\label{sd:sec}

 The odd tensor moment \ref{sd:LP}(i) supplies existence; the radial majorant of \DS{\ref{ds:M}} supplies compactness. The Cayley expansion {Theorem\nobreakspace  {}S13.1}(a) also gives exact pairing in the certified class $\mathcal B$ (\ref{sd:P}); the tensor Mehler certification {Theorem\nobreakspace  {}S13.1}(d) is established in Subsection~1.1 of this appendix (\ref{sd:W}). The results concern positive crossing measures, not CFT spectra with integer degeneracies.

\subsection*{1. Strong duality on closed Liouville cones}

Put $q(\beta)=e^{\pi a\beta}(1-e^{-2\pi\beta})$, $v(\beta_L,\beta_R)=q(\beta_L)q(\beta_R)$, and
\[
 X_{\boldsymbol\beta}(t_L,t_R)=e^{-2\pi(\beta_Lt_L+\beta_Rt_R)}-(\beta_L\beta_R)^{-1/2}e^{-2\pi(t_L/\beta_L+t_R/\beta_R)}.
\]
Its vacuum value is $X_{\boldsymbol\beta,\mathrm{vac}}=v(\boldsymbol\beta)-(\beta_L\beta_R)^{-1/2}v(\boldsymbol\beta^{-1})$. A crossing measure satisfies
\[
 \int X_{\boldsymbol\beta}\,d\nu=-X_{\boldsymbol\beta,\mathrm{vac}}\quad(\beta_L,\beta_R>0),\qquad
 \int e^{-2\pi\beta(t_L+t_R)}d\nu<\infty\quad(\beta>0).\label{sd:eSD1}
\]
It is enough to take measures symmetric under $t_L\leftrightarrow t_R$.

Let $B\ge0$ and let $\Omega$ be a closed swap-invariant subset of $E_B:=[-B,\infty)^2$: the closed quadrant ($B=0$), its integer-spin subset $\{t_L-t_R\in\mathbb Z\}$, or a twisted lattice cone $\Omega^{\mathbb Z}_{-\eta}=\{t_L,t_R\ge-\eta a,\ t_L-t_R\in\mathbb Z\}$ ($B=\eta a$). Write $t=t_L+t_R$ and $\Omega(T)=\Omega\cap\{t\ge T\}$. Let $\overline{\mathcal A}^J_{\rm spin}:=\{\Phi\in\overline{\mathcal A}_{\rm spin}:J[\Phi]<\infty\}$ be the subclass of the functionals of {Theorem\nobreakspace  {}S13.1}(b) with $J[\Phi]=\iint|\Phi|\cosh(2\pi\sqrt a\,r_L)\cosh(2\pi\sqrt a\,r_R)<\infty$ (a proper subspace, \ref{sd:J}). The \emph{certified class} $\mathcal B$ is the span of the swap-symmetric finite odd two-variable Laguerre sums (combinations of $L^{(-1/2)}_m(4\pi t_L)L^{(-1/2)}_n(4\pi t_R)e^{-2\pi t}$ with $m+n$ odd, {Theorem\nobreakspace  {}S13.1}(a)) and the radial lifts $h(t_L+t_R)$ of all majorants $h$ of \DS{\ref{ds:M}} (all cutoffs $0<\beta_0\le1/2$). Finite Laguerre sums decay like Gaussians and the lifts lie in $\overline{\mathcal A}^J_{\rm spin}$ (\ref{sd:M}), so $\mathcal B\subset\overline{\mathcal A}^J_{\rm spin}\subset\overline{\mathcal A}_{\rm spin}$.

Write $T_\Omega^{\mathcal C}$ for the strict primal infimum over a class $\mathcal C$,
\[
 T_\Omega^{\mathcal C}:=\inf\{T>0:\exists\,\Phi\in\mathcal C,\ \Phi\ge0\text{ on }\Omega(T),\ \Phi_{\rm vac}>0\},
\]
and $T_\Omega:=T_\Omega^{\overline{\mathcal A}_{\rm spin}}$, $T_\Omega^J:=T_\Omega^{\overline{\mathcal A}^J_{\rm spin}}$. On supports where the full tests are defined, the inclusions give
$T_\Omega\le T_\Omega^J\le T_\Omega^{\mathcal B}$. On arbitrary $E_B$
the certified tests are defined throughout $\Omega(T)$ for $T>0$ by
their explicit formulas. Also $T_\Omega^{\mathcal B}<\infty$: the radial lift of Hellerman's $P=2$ functional is a finite odd Laguerre sum (Chu--Vandermonde, {Theorem\nobreakspace  {}S13.1}) in $\mathcal B$ and is positive on $\{t\ge T_H\}\supset\Omega(T_H)$ for a $T_H<\infty$ depending only on $c$ (Appendix~\ref{ds:sec}). The class $\mathcal B$ is separate because Mehler regularisation need not preserve positivity on lattice curves; on the continuous quadrant \ref{sd:V} and \ref{sd:W} (Subsection~1.1) give weak duality for the \textbf{entire} $M_2$-class $\overline{\mathcal A}_{\rm spin}$ without $J[\Phi]<\infty$.

\paragraph{Tests and majorant.} Put $\mathfrak X_{\boldsymbol\beta}:=\tfrac12\bigl(X_{(\beta_L,\beta_R)}+X_{(\beta_R,\beta_L)}\bigr)$ (swap-symmetrised thermal test) and $a_{\boldsymbol\beta}:=-X_{\boldsymbol\beta,\mathrm{vac}}$; the vacuum value is swap-symmetric, so $\mathfrak X_{\boldsymbol\beta,\mathrm{vac}}=X_{\boldsymbol\beta,\mathrm{vac}}$. For a swap-symmetric $\nu$, $\int X_{\boldsymbol\beta}\,d\nu=\int\mathfrak X_{\boldsymbol\beta}\,d\nu$.
Fix $0<T_0<\infty$ and a cutoff $\beta_0\in(0,\frac12]$ with $t_0(\beta_0)\le T_0$, and let $w_*$, $h$ and $C_0=-h_{\rm vac}>0$ be the weight, majorant and constant of \DS{\ref{ds:M}} for spinless Virasoro ($w=1$, $S=2$, so $a\ge S$ means $c\ge25$). Since $X_{(\beta,\beta)}(t_L,t_R)=\Xi_\beta(t_L+t_R)$, $h$ lifts to $\Phi_h(t_L,t_R)=h(t_L+t_R)=2\int_0^{\beta_0}X_{(\beta,\beta)}\vartheta(d\beta)$.

\begin{result}[majorant and thermal tests in the spin-resolving class]{Lemma}\label{sd:M}
Let $c\ge25$.

(a) $\Phi_h\in\overline{\mathcal A}^J_{\rm spin}\cap\mathcal B$, $(\Phi_h)_{\rm vac}=-C_0$, and $\Phi_h\ge w_*(t_L+t_R)>0$ on $\{t\ge T_0\}$.

(b) $\mathfrak X_{\boldsymbol\beta}\in\overline{\mathcal A}^J_{\rm spin}$ and $(\mathfrak X_{\boldsymbol\beta})_{\rm vac}=X_{\boldsymbol\beta,\mathrm{vac}}$ for all $\boldsymbol\beta\in(0,\infty)^2$.

(c) Let $m>0$. Then $e^{-2\pi mt}/w_*(t)$ is bounded on $[-2B,\infty)$ and tends to $0$ as $t\to\infty$, and $|X_{\boldsymbol\beta}|\le C_{\boldsymbol\beta,B}\,e^{-2\pi m_{\boldsymbol\beta}t}$ on $E_B$ with $m_{\boldsymbol\beta}=\min(\beta_L,\beta_R,\beta_L^{-1},\beta_R^{-1})$. Hence $F_{\boldsymbol\beta}:=\mathfrak X_{\boldsymbol\beta}/w_*(t_L+t_R)$ is continuous on $E_B$ and vanishes at infinity.
\end{result}
\begin{proof}
(a) In the Cartesian coordinates of Subsection~1.1, the bound $|h(t)|\le Ce^{-4\pi\sqrt{2at}}$ follows by AM--GM in the defining integral of \DS{\ref{ds:M}}, with Gaussian decay for its second term. The weight in $J$ grows at most as $\exp(2\sqrt{\pi a}\,|x|)$, so the lift is integrable with that weight; it is $D_4$-invariant, continuous, and Fourier-odd because $\Xi_\beta$ is. It has the same vacuum value as $h$ (by the radial identity in {Theorem\nobreakspace  {}S13.1}(b)), and $h\ge w_*$ on $[T_0,\infty)$ is \DS{\ref{ds:M}(b)}. The lift is in $\mathcal B$ by definition.

(b) In the coordinates $x_{L,R}$ of Subsection~1.1, $X_{\boldsymbol\beta}=G_{\boldsymbol\beta}-(\beta_L\beta_R)^{-1/2}G_{\boldsymbol\beta^{-1}}$ with the Gaussians $G_{\boldsymbol\beta}=e^{-(\beta_Lx_L^2+\beta_Rx_R^2)/2}$, and $\mathfrak F\otimes\mathfrak F$ maps $G_{\boldsymbol\beta}\mapsto(\beta_L\beta_R)^{-1/2}G_{\boldsymbol\beta^{-1}}$. So $\widehat{X}_{\boldsymbol\beta}=-X_{\boldsymbol\beta}$, and the same holds for the swap. Both Gaussians are integrable against $\mathcal V\otimes\mathcal V$ and $\cosh(\kappa_ax_L)\cosh(\kappa_ax_R)$, which grow like $e^{\kappa_a(|x_L|+|x_R|)}$, so $M_2$ and $J$ are finite. The Gaussian identity of the proof of \ref{sd:W} gives $\langle G_{\boldsymbol\beta}\rangle_\rho=(\beta_L\beta_R)^{-1/2}v(\boldsymbol\beta^{-1})$, hence $\langle X_{\boldsymbol\beta}\rangle_\rho=-X_{\boldsymbol\beta,\mathrm{vac}}$.

(c) Restricting $\vartheta$ to $[\beta_1,2\beta_1]$ with $2\beta_1\le\beta_0$ gives $w_*(t)\ge\beta_1e^{-4\pi\beta_1t-4\pi a(1/\beta_1-2)}$ for $t\ge0$; take $4\pi\beta_1<2\pi m$. On $[-2B,0]$, $w_*$ is continuous and positive. On $E_B$ we have $\beta_Lt_L+\beta_Rt_R\ge\beta_-t-(\beta_+-\beta_-)B$ with $\beta_\pm$ the larger and smaller of $\beta_L,\beta_R$ (the coordinate with the larger coefficient is $\ge-B$), so $e^{-2\pi(\beta_Lt_L+\beta_Rt_R)}\le e^{2\pi(\beta_+-\beta_-)B}e^{-2\pi\beta_-t}$; the same applies to $\boldsymbol\beta^{-1}$. As $t\ge-2B$ on $E_B$, this gives the stated bound. Finally $t\to\infty$ as $(t_L,t_R)\to\infty$ in $E_B$, since $t\ge|t_L|+|t_R|-4B$.
\end{proof}

The following Cayley expansion gives exact finite-order pairing in the certified class (\ref{sd:P}). With $\varpi_i=(\beta_i-1)/(\beta_i+1)\in(-1,1)$ and $\psi_m(x)=L_m^{(-1/2)}(x)e^{-x/2}$, the generating function $\sum_m\psi_m(x)z^m=(1-z)^{-1/2}e^{-\frac x2\frac{1+z}{1-z}}$ gives $e^{-\beta x/2}=(1-\varpi)^{1/2}\sum_m\varpi^m\psi_m(x)$ and, with $\varpi\mapsto-\varpi$, $\beta^{-1/2}e^{-x/(2\beta)}=(1-\varpi)^{1/2}\sum_m(-\varpi)^m\psi_m(x)$. Therefore
\begin{equation}
 X_{\boldsymbol\beta}=2\prod_{i=L,R}(1-\varpi_i)^{1/2}\sum_{m+n\ \mathrm{odd}}\varpi_L^m\varpi_R^n\,\psi_m(4\pi t_L)\psi_n(4\pi t_R),\label{sd:eLag}
\end{equation}
and for $\max|\varpi_i|<\theta<1$ and $s_\theta:=\frac{1-\theta}{1+\theta}$, Cauchy's estimate on $|z|=\theta$ (where $\mathrm{Re}\frac{1+z}{1-z}\in[s_\theta,s_\theta^{-1}]$) gives
\begin{equation}
 |\psi_m(x)|\le A_\theta\,\theta^{-m}e^{-s_\theta x/2}\qquad(x\ge-4\pi B),\qquad A_\theta=(1-\theta)^{-1/2}e^{2\pi B/s_\theta}.\label{sd:eCauchy}
\end{equation}
Thus $|\psi_m(4\pi t_L)\psi_n(4\pi t_R)|\le A_\theta^2\theta^{-m-n}e^{-2\pi s_\theta t}$ on $E_B$.

\begin{result}[weak duality for the certified class]{Lemma}\label{sd:P}
Let $c\ge25$, $\tau>0$, and let $\nu$ be a positive measure on $\Omega(\tau)$ satisfying \eqref{sd:eSD1}. Then $\int\Phi\,d\nu=-\Phi_{\rm vac}$ for every $\Phi\in\mathcal B$ and every $\mathfrak X_{\boldsymbol\beta}$, and the joint Laplace transform $\int e^{-2\pi(\beta_Lt_L+\beta_Rt_R)}d\nu$ is finite for all $\beta_L,\beta_R>0$. Hence no member of $\mathcal B$ is feasible at any $T''\le\tau$, and $T_\Omega^{\mathcal B}\ge\tau$.
\end{result}
\begin{proof}
Write $Z(\beta)=\int e^{-2\pi\beta t}d\nu$, finite for $\beta>0$ by \eqref{sd:eSD1}, and nonincreasing because $t\ge\tau>0$ on $\operatorname{supp}\nu$. On $E_B$, $e^{-2\pi(\beta_Lt_L+\beta_Rt_R)}\le e^{2\pi(\beta_+-\beta_-)B}e^{-2\pi\beta_-t}$ (proof of \ref{sd:M}(c)), which gives the joint Laplace bound. The tests $\mathfrak X_{\boldsymbol\beta}$ pair correctly by \eqref{sd:eSD1}.

\emph{Laguerre sums.} By \eqref{sd:eCauchy} and dominated convergence ($e^{-2\pi s_\theta t}$ is $\nu$-integrable), \eqref{sd:eLag} may be integrated termwise against $\nu$ for $\max|\varpi_i|<\theta$; the same holds for the vacuum functional $\Phi\mapsto\Phi_{\rm vac}=-\langle\Phi\rangle_\rho$, because $\mathcal V\otimes\mathcal V$ is integrable against $e^{-s_\theta(x_L^2+x_R^2)/2}$. Since $\int X_{\boldsymbol\beta}\,d\nu=-X_{\boldsymbol\beta,\mathrm{vac}}$, the power series $\sum_{m+n\,\mathrm{odd}}\varpi_L^m\varpi_R^n\bigl[\int\psi_m\psi_n\,d\nu+(\psi_m\psi_n)_{\rm vac}\bigr]$ vanishes for all real $\varpi_L,\varpi_R\in(-\theta,\theta)$, so every coefficient vanishes: $\int\psi_m(4\pi t_L)\psi_n(4\pi t_R)\,d\nu=-(\psi_m\psi_n)_{\rm vac}$ for $m+n$ odd. This is the pairing of every finite odd Laguerre sum.

\emph{Majorants.} For $\beta\le\beta_0\le\frac12$, $\int|X_{(\beta,\beta)}|\,d\nu\le Z(\beta)+\beta^{-1}Z(\beta^{-1})$, and \eqref{sd:eSD1} at $\boldsymbol\beta=(\beta,\beta)$ gives $Z(\beta)=\beta^{-1}Z(\beta^{-1})+\beta^{-1}q(\beta^{-1})^2-q(\beta)^2\le\beta^{-1}Z(1)+\beta^{-1}e^{2\pi a/\beta}$ (using $Z(\beta^{-1})\le Z(1)$). So $\int|X_{(\beta,\beta)}|\,d\nu\le2\beta^{-1}Z(1)+\beta^{-1}e^{2\pi a/\beta}$, which is integrable against $\vartheta(d\beta)\le Ce^{-4\pi a/\beta}d\beta$. By Fubini, $\int\Phi_h\,d\nu=2\int\vartheta(d\beta)\int X_{(\beta,\beta)}d\nu=-2\int X_{(\beta,\beta),\mathrm{vac}}\,\vartheta(d\beta)=-(\Phi_h)_{\rm vac}$ (\ref{sd:M}(a)). The last statement follows from $\int\Phi\,d\nu\ge0$ for $\Phi\ge0$ on $\Omega(\tau)\supset\operatorname{supp}\nu$.
\end{proof}

\begin{result}[strong duality and attainment]{Theorem}\label{sd:SD}
Let $c\ge25$ (that is, $a\ge2$), $B\ge0$, and $\Omega\subset[-B,\infty)^2$ closed and swap-invariant, with $T:=T_\Omega^{\mathcal B}>0$. Then
\[
 T=\max\{\tau>0:\text{a positive measure satisfying \eqref{sd:eSD1} lives on }\Omega(\tau)\}=:\tau_{\max}.\label{sd:eSD2}
\]
The maximum is attained by a swap-invariant measure, and $T\le T_V$ for the spinless Virasoro gap parameter $T_V$. The threshold $c\ge25$ and the cone $\Omega$ enter only through $a\ge2$ and $\Omega\subset E_B$; $B$ is arbitrary. Consequently:
\begin{itemize}
\item \emph{Closed integer-spin supports.}
If $\Omega$ lies in the integer-spin lattice, the maximizing measure
gives full modular crossing. On supports where the full tests can
be evaluated, the same measure attains $T_\Omega^{\mathcal B}\ge T_\Omega$.
Exact equality of the two infima on lattices remains open.
\item \emph{Quadrant, full class.} For $\Omega=[0,\infty)^2$, at every $c\ge25$ (with positivity automatic): $T_\Omega=T_\Omega^J=T_\Omega^{\mathcal B}=\tau_{\max}$.
\end{itemize}
The same assertions hold with $\Omega(\tau)$ replaced throughout by
$X_\tau=F\cup\Omega(\tau)$, for any compact swap-invariant
$F\subset\Omega\cap\{t>0\}$ (possibly empty). Here the infima are defined
by nonnegativity on $X_\tau$, and the scalar comparison is
$T\le T_V(c-1;F_{\rm rad})$, where $F_{\rm rad}=\{t_L+t_R:(t_L,t_R)\in F\}$
and $c-1=12a$ is the scalar charge.
In the quadrant case positivity is automatic also with prescribed sites.
\end{result}

Quadrant positivity at fixed charge follows directly from {Lemma\nobreakspace  {}S13.6}(1). Normalize a weakly feasible test by $M_2[\Phi]=1$. Then its negative mass is at least $1/2$, is supported in $r_L^2+r_R^2\le2T$, and is at most $C_a\int_{r_L^2+r_R^2\le2T} V_1(r_L)V_1(r_R)\,dr_Ldr_R$ by the fixed-charge supremum bound in that proof. This tends to zero as $T\downarrow0$. Thus $T_\Omega>0$ for every $c\ge25$, without the large-charge lower bound, and prescribed sites only increase the infimum. Tests with $J[\Phi]=\infty$ (\ref{sd:J}) cannot improve the $J$-finite infimum in the quadrant.

\begin{proof}
We prove the assertions with $X_\tau=F\cup\Omega(\tau)$, taking
$F=\varnothing$ for \eqref{sd:eSD2}. The certified infimum $T$ is finite:
for nonempty $F$, lift a strictly feasible scalar finite Laguerre test
for $F_{\rm rad}\cup[\tau,\infty)$ at some finite $\tau$ (the compact-set
case of \ref{ds:LP}, using \suppref{dsl:lag-add}); for $F=\varnothing$
one may use the Hellerman test above.
Choose $T_j\uparrow T$ with $T_j<T$ and $0<T_0\le T_j$, where $T_0<\min_{F}t$
if $F\ne\varnothing$. No finite odd Laguerre test is strictly feasible
on $X_{T_j}$, since that span lies in $\mathcal B$. The independently
proved infinite-order limit (\ref{sd:LP}(i)) gives swap-invariant crossing measures $\nu_j$
on $X_{T_j}$. By the common moment compactness argument
(Section~S10.2 of the supplement), a subsequence converges
vaguely to a swap-invariant crossing measure on $X_T$. Exact pairing with
the majorant at $T_0$ by \ref{sd:P} gives $\int\Phi_h\,d\nu=C_0$ for the
limit as for every $\nu_j$. Alternatively, this same convergence follows
from the weighted compactness in \ref{ds:farkas}, since the thermal-test
ratios to $\Phi_h$ vanish at infinity by \ref{sd:M}.
Exact pairing \ref{sd:P} rules out a crossing measure on $X_\tau$
for $\tau>T$, since a strictly feasible test on $X_{\tau'}$ for some
$\tau'<\tau$ is nonnegative on $X_\tau$. In the quadrant the same
argument with the one-sided pairing \ref{sd:W} gives the full-class
equality by the inclusions of test classes.

For the spinless comparison, push a crossing measure on $X_\tau$ forward
by $(t_L,t_R)\mapsto t_L+t_R$. The Laplace condition gives local finiteness
and the requisite scalar Laplace bounds. At $\beta_L=\beta_R=\beta$ the
test is $\Xi_\beta(t_L+t_R)$ with $w=1$, and the diagonal vacuum is
$q(\beta)^2=e^{2\pi a\beta}(1-e^{-2\pi\beta})^2$. The marginal is thus a
scalar crossing measure on $F_{\rm rad}\cup[\tau,\infty)$, and \ref{ds:E}(b)
gives $\tau\le T_V(c-1;F_{\rm rad})$ (in particular $\tau\le T_V$ for
$F=\varnothing$). Apply this to the maximizing measure.
On lattice supports the integer spin gives $T$-invariance, and the joint
Laplace estimate in \ref{sd:P} allows the thermal equations to be
continued to the modular $S$-equation as in {Theorem\nobreakspace  {}S13.1}(a).
\end{proof}

For every class $\mathcal C$ with $\mathcal B\subset\mathcal C\subset\overline{\mathcal A}_{\rm spin}$,
inclusion gives $T_\Omega^{\mathcal C}\le T_\Omega^{\mathcal B}=\tau_{\max}$,
with equality whenever weak duality holds for $\mathcal C$.

For an arbitrary integer-feasible test the negative set between lattice
curves may be unbounded, so the compact-negative-part pairing of \ref{sd:W}
does not establish full-class lattice weak duality. The certified result
covers all $E_B$, including the closed unitarity cone $B=a/2$.
For $0<B<a/2$ the full tests can be evaluated on $E_B$, giving
$T_\Omega\le T_\Omega^{\mathcal B}$ by inclusion, not equality.

\subsubsection*{1.1 Weak duality for the continuous class: the tensor Mehler argument}

\emph{Coordinates.} Put $x_{L,R}=\sqrt{2\pi}\,r_{L,R}$. Then $t_{L,R}=x_{L,R}^2/4\pi$, $e^{-2\pi\beta t}=e^{-\beta x^2/2}$, and the
two-dimensional Fourier transform $\hat\Phi$ of {Theorem\nobreakspace  {}S13.1}(b) is $\mathfrak F\otimes\mathfrak F$ with the unitary
$\mathfrak Fh(\xi)=(2\pi)^{-1/2}\int h(x)e^{-ix\xi}dx$. Put $\kappa_b=\sqrt{2\pi b}$ and
$\mathcal V(x)=\cosh\kappa_ax-\cosh\kappa_{a-2}x\ (=V_1(r))$, $\ge0$. A measure $\nu$ on the quadrant is read on
$\sigma=(\sqrt{4\pi t_L},\sqrt{4\pi t_R})=(|x_L|,|x_R|)$, so $|\sigma|^2=4\pi t$; even functions $f(x)$ are paired with $\nu$ by
$f(\sigma)$. Let $\rho$ be the Cardy product measure, $\langle f\rangle_\rho=(2\pi)^{-1}\iint_{\mathbb R^2}f(x)\mathcal V(x_L)\mathcal V(x_R)dx$, so that
$\Phi_{\rm vac}=-\langle\Phi\rangle_\rho$ for $\Phi\in\overline{\mathcal A}_{\rm spin}$. Throughout $\Phi$ is real and $D_4$-invariant, hence
even in each variable.

\begin{result}[weak duality, full continuous class $\overline{\mathcal A}_{\rm spin}$]{Proposition}\label{sd:W}
Let $c\ge25$ and let $\nu$ be a positive measure on the quadrant satisfying
\eqref{sd:eSD1}. For every $\Phi\in\overline{\mathcal A}_{\rm spin}$ nonnegative
on $\{t_L+t_R\ge T\}$ for some finite $T>0$, one has
\[
 \int|\Phi|\,d\nu<\infty,\qquad \int\Phi\,d\nu\le-\Phi_{\rm vac}.
\]
In particular, if $\Phi\ge0$ on $\operatorname{supp}\nu$, then
$\Phi_{\rm vac}\le0$; if also $\Phi_{\rm vac}\ge0$, then $\Phi_{\rm vac}=0$
and $\operatorname{supp}\nu\subset\{\Phi=0\}$.
Thus a test with $\Phi_{\rm vac}>0$ feasible at $T$ excludes every
positive crossing measure with gap at least $T$.
\end{result}

\begin{proof}
The Gaussian identity
\begin{equation}
 (2\pi)^{-1/2}\int_\R e^{-\beta x^2/2}\mathcal V(x)\,dx
 =\beta^{-1/2}q(\beta^{-1})
\end{equation}
identifies \eqref{sd:eSD1} with \eqref{fw:thermal} for two
one-dimensional blocks. The test is bounded and in $L^2(dx)$ since
$\Phi\in L^1(dx)$ and $\hat\Phi=-\Phi$. Its negative part is supported
in the compact gap disc. \ref{sd:V} gives the vacuum-side limit
required by \ref{fw:abel}(2), which gives the integrability
and inequality. Nonnegativity on the support gives the opposite bound
$0\le\int\Phi\,d\nu$; equality forces $\Phi$ to vanish there by continuity.
\end{proof}

\begin{result}[Mehler continuity on $\overline{\mathcal A}_{\rm spin}$]{Lemma}\label{sd:V}
Let $c\ge25$. The fixed-charge bounds $\|\Phi\|_\infty\le C_a M_2[\Phi]$ and exponential $L^1$ decay follow from {Lemma\nobreakspace  {}S13.6}(1), including at $a=2$. There is $C_a<\infty$ such that for every $D_4$-invariant $h\in L^\infty(\mathbb R^2)$, every $\Phi\in\overline{\mathcal A}_{\rm spin}$ and every $r\in[\tfrac12,1)$,
\begin{equation}\label{sd:eV}
 \Bigl|\iint(A_r\Phi)\,h\,\mathcal V\!\otimes\!\mathcal V\Bigr|\le C_a\|h\|_\infty M_2[\Phi],\qquad
 \lim_{r\uparrow1}\iint(A_r\Phi)\,h\,\mathcal V\!\otimes\!\mathcal V=\iint\Phi\,h\,\mathcal V\!\otimes\!\mathcal V .
\end{equation}
For $h=1$ this is $\lim_{r\uparrow1}\langle A_r\Phi\rangle_\rho=\langle\Phi\rangle_\rho$ with $|\langle A_r\Phi\rangle_\rho|\le C_aM_2[\Phi]$, the form used in \ref{sd:W}; for general $h$ it is weak Mehler continuity, the input of the norm-density statement ({Theorem\nobreakspace  {}S20.1}).
\end{result}

\begin{proof}
Assume $\|h\|_\infty\le1$ and put $W(u,v):=h(u,v)\mathcal V(u)\mathcal V(v)$. On functions even in each coordinate, the kernel \eqref{fw:mehler} separates into two one-dimensional Mehler kernels. Put $\tau_r:=\frac{1-r}{2(1+r)}\in(0,\frac16]$, $\sigma_r:=\sqrt{2\tau_r}=\sqrt{\frac{1-r}{1+r}}$ and $\lambda_r:=\frac{2\sqrt r}{1+r}\in(0,1)$, so that $K_r(x,u)=\sqrt{\frac{2}{1+r}}\,e^{-\tau_r x^2}(2\pi\sigma_r^2)^{-1/2}e^{-(u-\lambda_r x)^2/(2\sigma_r^2)}$ (symmetric in $x,u$). \emph{Kernel estimates.} Completing the square gives, for every $\kappa\ge0$, $\int_{\mathbb R}K_r(x,y)\cosh(\kappa y)\,dy=\sqrt{\frac2{1+r}}\,e^{-\tau_rx^2+\tau_r\kappa^2}\cosh(\lambda_r\kappa x)$. Subtracting $\kappa=\kappa_{a-2}$ from $\kappa=\kappa_a$ decomposes $U_r(x):=\int_{\mathbb R}K_r(x,u)\mathcal V(u)\,du=I_r+II_r$, with
\[I_r(x)=\sqrt{\tfrac2{1+r}}\,e^{-\tau_rx^2+\tau_r\kappa_a^2}\mathcal V(\lambda_rx),\quad II_r(x)=c_re^{-\tau_rx^2}\cosh(\lambda_r\kappa_{a-2}x),\quad c_r:=U_r(0)=\sqrt{\tfrac2{1+r}}\bigl(e^{\tau_r\kappa_a^2}-e^{\tau_r\kappa_{a-2}^2}\bigr).\]
Then $0<c_r\le C_a\tau_r$; $\mathcal V(x)\ge2\pi x^2$ for all $x$; $\cosh(\kappa_ax)\le\beta_a\mathcal V(x)$ for $|x|\ge1$ with $\beta_a:=(1-\cosh\kappa_{a-2}/\cosh\kappa_a)^{-1}$; since $\lambda_r<1$ and $\mathcal V$ increases on $[0,\infty)$, $0\le I_r\le C_a\mathcal V$ on $\mathbb R$ and $I_r\to\mathcal V$ pointwise; $0\le II_r\le c_r\beta_a\mathcal V$ on $|x|\ge1$; and $U_r(x)\le C_ae^{-\tau_rx^2}\mathcal V(x)$ on $|x|\ge1$.

\emph{Subtracting a Fourier-even term.} Although $A_r(\mathcal V\otimes\mathcal V)$ is positive along the axes where $\mathcal V\otimes\mathcal V$ vanishes, any Fourier-even $N\in L^2(\mathbb R^2)$ has zero pairing with $\Phi$ ($\Phi\in L^1\cap L^\infty\subset L^2$, $\hat\Phi=-\Phi$, so $\langle\Phi,N\rangle=\langle\hat\Phi,\hat N\rangle=-\langle\Phi,N\rangle$). Fix $M=8$. With $\beta_r(v):=\int K_r(0,u)h(u,v)\mathcal V(u)\,du$ and $\alpha_r(y):=(A_rW)(0,y)=\int K_r(y,v)\beta_r(v)\mathcal V(v)\,dv$ (for $h=1$, $\beta_r\equiv c_r$ and $\alpha_r=c_rU_r$) put $F_{r,L}(x,y):=e^{-x^2/2}\cos(Mxy)\alpha_r(y)$ and $F_r(x,y):=F_{r,L}(x,y)+F_{r,L}(y,x)$. Since $|\beta_r|\le c_r$ and $|\alpha_r(y)|\le c_rU_r(y)\le C_ac_re^{-\tau_ry^2+\kappa_a|y|}$, $F_r\in L^1\cap L^2$ is $D_4$-invariant, so $F_r+\widehat F_r$ is Fourier-even and orthogonal to $\Phi$. With $D_r:=A_rW-F_r$ and Fubini ($\iint(A_r\Phi)W=\iint\Phi A_rW$ for fixed $r<1$),
\[\iint(A_r\Phi)W=\iint\Phi D_r-\iint\Phi\widehat F_r .\]
\emph{Position-space domination and convergence of $D_r$.} Uniformly for $r\in[\frac12,1)$: on $|x|,|y|\ge 1$, $|A_rW|\le U_r(x)U_r(y)\le C_a\mathcal V(x)\mathcal V(y)$ and $|F_{r,L}(x,y)|\le c_r e^{-x^2/2}U_r(y)\le C_a\mathcal V(x)\mathcal V(y)$; on $|x|,|y|\le 1$, $|A_rW|+|F_r|\le C_a$ (hence $\le C_a\Theta$); on $|x|\le 1<|y|$ (and symmetrically $|y|\le 1<|x|$), $|F_{r,L}(y,x)|\le c_r e^{-y^2/2}U_r(x)\le C_a$, while for $|(A_rW)(x,y)-F_{r,L}(x,y)|$, if $\sqrt{\tau_r}\le|x|\le 1$ then $c_r=O_a(\tau_r)=O_a(\mathcal V(x))$ bounds both terms by $C_a\mathcal V(x)\mathcal V(y)$, and if $|x|<\sqrt{\tau_r}$ then $|\partial_x^2 K_r(x,u)|\le\frac{C}{\tau_r}(1+s^2)K_r(x,u)$ ($s=(u-\lambda_r x)/\sigma_r$, $|u|\le\sqrt{\tau_r}(1+\sqrt2|s|)$, $\mathcal V(u)\le C_a u^2 e^{\kappa_a|u|}$) gives $|\partial_x^2(A_rW)(x,y)|\le C_a U_r(y)$; by evenness at $x=0$, $|(A_rW)(x,y)-\alpha_r(y)|\le C_a x^2 U_r(y)$, and $|1-e^{-x^2/2}\cos(Mxy)|\le\frac12 x^2(1+M^2y^2)$ bounds $|\alpha_r(y)-F_{r,L}(x,y)|\le C_a x^2(1+M^2y^2)\tau_r e^{-\tau_r y^2}\mathcal V(y)$, both $O_a(\mathcal V(x)\mathcal V(y))$. Hence $|D_r|\le C_a\Theta$ with $\Theta(x,y):=\mathcal V(x)\mathcal V(y)+e^{-\max(|x|,|y|)^2/2}$ (on the strip $|x|\le1<|y|$ the terms not bounded by $\mathcal V\otimes\mathcal V$ are Gaussian in $y$), and $\iint|\Phi|\Theta\le C_aM_2[\Phi]$ because $\|\Phi\|_\infty\le C_aM_2[\Phi]$. Moreover $F_r\to 0$ pointwise, and at every Lebesgue point $z_0$ of $W$, $(1-\lambda_r)\le\tau_r=\frac12\sigma_r^2$ gives $|w-\lambda_r z_0|^2\ge\frac12|w-z_0|^2-\frac14\sigma_r^4|z_0|^2$ inside $|w-z_0|\le R_0$ ($R_0>2|z_0|+2$; Gaussian kills $e^{\kappa_a(|w_1|+|w_2|)}$ outside), so $(A_rW)(z_0)\to W(z_0)$ a.e., and dominated convergence (majorant $C_a|\Phi|\Theta$) gives $\iint\Phi D_r\to\iint\Phi W$, and $|\iint\Phi D_r|\le C_aM_2[\Phi]$ uniformly in $r\in[\tfrac12,1)$.

\emph{Fourier-space term $\iint\Phi\widehat F_r\to 0$.} Taking the $x$-Fourier transform $\mathfrak F_x[e^{-x^2/2}e^{\pm iMxy}](\xi)=e^{-(\xi\mp My)^2/2}$ first gives $|\widehat F_{r,L}(\xi,\eta)|\le\frac{c_r}{2\sqrt{2\pi}}\sum_\pm\int_{\mathbb R}\mathcal V(v)\sqrt{\frac{2}{1+r}}e^{-\tau_r v^2}(1+M^2\sigma_r^2)^{-1/2}\exp(-\frac{(\xi\mp M\lambda_r v)^2}{2(1+M^2\sigma_r^2)})\,dv$. For $r\in[\frac12,1)$ and $M=8$, $M\lambda_r>6$ and $1+M^2\sigma_r^2<23$; setting $w=M\lambda_r v$ with $\mathcal V(v)\le e^{\kappa_a|v|}\le e^{\frac16\kappa_a(|\xi|+|w\mp\xi|)}$ gives $|\widehat F_{r,L}(\xi,\eta)|\le C_a c_r e^{\frac16\kappa_a|\xi|}$. By {Lemma\nobreakspace  {}S13.6}(1) at $\theta=\frac18$, $\iint|\Phi(\xi,\eta)|e^{\frac14\kappa_a(|\xi|+|\eta|)}\,d\xi\,d\eta\le C_a M_2[\Phi]$, so $\iint|\Phi||\widehat F_r|\le C_a c_r M_2[\Phi]\to 0$, proving \eqref{sd:eV}.
\end{proof}

\begin{result}[attainment of the continuous-spin test infimum; singular optimizers]{Proposition}\label{sd:A}
Let $c\ge25$ and $\Omega=[0,\infty)^2$ (so $T_\Omega>0$ by \ref{sd:SD}).
Let $F\subset\Omega\cap\{t>0\}$ be compact and swap-invariant, possibly empty,
and put $X_\tau=F\cup\Omega(\tau)$. Write $T_F$ for the strict full-class infimum on $X_\tau$.
Then $T_F$ equals the certified-class infimum and the attained maximal
crossing-measure threshold on $X_\tau$ (with $T_\varnothing=T_\Omega$).
There is a real-analytic $\Phi_*\in\overline{\mathcal A}_{\rm spin}$ with
$M_2[\Phi_*]=1$, $\Phi_*\ge0$ on $X_{T_F}$ and $(\Phi_*)_{\rm vac}=0$.
Every $M_2$-normalized strictly feasible minimizing sequence has a subsequence
converging locally holomorphically on the bistrip of {Lemma\nobreakspace  {}S13.6}(1)
and in $M_2$ to such an extremal.
Every positive measure satisfying \eqref{sd:eSD1} on $X_{T_F}$ is carried by the zero set
of this same $\Phi_*$, hence is singular with respect to planar Lebesgue
measure; its support has Hausdorff dimension at most one. Its support meets $t=T_F$, and at support points with $t>T_F$ and
$t_L,t_R>0$, the gradient of $\Phi_*$ vanishes; at support points on the
terminal segment $t=T_F$ away from its endpoints, the tangential derivative
of $\Phi_*$ vanishes. Atomicity remains open
because the zero set can contain curves.
Additional swap-invariant compact sites in $\Omega\cap\{\Phi_*>0,\ t>0\}$
are inactive: they do not change $T_F$, and every optimizer for the
enlarged support gives them zero mass.
\end{result}
\begin{proof}
The infimum satisfies $T_F\ge T_\Omega>0$, so \ref{sd:SD} gives the
equality of the infima and attainment on $X_{T_F}$.

Let $\Phi_j\in\overline{\mathcal A}_{\rm spin}$ be any strictly feasible minimizing
sequence: $\Phi_j\ge0$ on $X_{T_j}$ with $T_j\to T_F$, $(\Phi_j)_{\rm vac}>0$ and
$M_2[\Phi_j]=1$; discarding finitely many terms, $T_j\le T_F+1$.
In the coordinates $x$ of Subsection~1.1 all negative parts lie in the
fixed disc $|x|^2\le4\pi(T_F+1)$.

\emph{Compactness.} By {Lemma\nobreakspace  {}S13.6}(1), $I_\theta[\Phi_j]\le C(a,\theta)$ for every $\theta<\tfrac12$, so $\|\partial^\alpha\Phi_j\|_\infty\le C_k$ and, since $\hat\Phi_j=-\Phi_j$, the $\Phi_j$ extend holomorphically to a fixed bistrip with uniform bounds. By Montel a subsequence converges locally uniformly (also in the complex bistrip) to a real-analytic $D_4$-invariant $\Phi_*$. The uniform exponential weight $I_\theta$ makes the tails uniformly small, so $\Phi_j\to\Phi_*$ in $L^1(\mathbb R^2)$, hence $\hat\Phi_*=-\Phi_*$ and $\Phi_*\in L^1$. The limit is nonnegative on $F$ and on $\Omega(T_F)$ by continuity.

By \suppref{dsl:compact-mass}, applied with $d\lambda=V_1(r_L)V_1(r_R)\,dr_Ldr_R$,
the compact negative supports and the sign of $(\Phi_j)_{\rm vac}$
give $\Phi_*\ne0$, $M_2[\Phi_*]\le1$ and $(\Phi_*)_{\rm vac}\ge0$.

\emph{Complementary slackness.} For any attaining crossing measure $\nu$,
\ref{sd:W} yields
\[
 0\le\int\Phi_*\,d\nu\le-(\Phi_*)_{\rm vac}\le0.
\]
Hence $(\Phi_*)_{\rm vac}=0$ and $\operatorname{supp}\nu\subset\{\Phi_*=0\}$;
by \suppref{dsl:compact-mass}, $M_2[\Phi_*]=1$ and $M_2[\Phi_j-\Phi_*]\to0$.
At any zero of the nonzero real-analytic $\Phi_*$, let $k\ge1$ be the first order of a nonvanishing derivative. A derivative of order $k-1$ then vanishes there and has nonzero gradient, so the point belongs to the regular zero locus of that derivative. The implicit-function theorem and second countability cover these regular loci, over the countably many derivatives, by countably many analytic curve charts. The map $x\mapsto t$ is locally Lipschitz (and the axes themselves are curves). Thus the zero set in the $(t_L,t_R)$ quadrant has Hausdorff dimension at most one; in particular $\nu$ is singular. If the support missed $t=T_F$, properness of $t$ and closedness of the support
would put it in $F\cup\Omega(T_F+\varepsilon)$ for some $\varepsilon>0$,
contrary to maximality. In the interior of the band $\Phi_*$ has a local
minimum of zero at every support point, so its gradient vanishes.
On the relative interior of the terminal segment the same argument applies
to the restriction of $\Phi_*$ to that segment.
For extra sites on which $\Phi_*>0$, the same pairing forbids mass there
at or above $T_F$, exactly as in \ref{ds:primal}(d). The old optimizer is
still allowed, so the threshold is unchanged.
\end{proof}

\ref{sd:A} does not transfer to the lattice class: sign on lattice points alone does not confine the negative part of a test to a compact set, and weak duality on the full lattice class is not available.

\begin{remarkx}[$\overline{\mathcal A}^J_{\rm spin}\subsetneq\overline{\mathcal A}_{\rm spin}$ is a proper subspace]{Remark}\label{sd:J}
For every $a\ge2$ ($c\ge25$; at $a=2$, $\mathcal V(x)=\cosh\kappa_2x-1$), $\sup_{\Phi\in\overline{\mathcal A}_{\rm spin}\setminus\{0\}}J[\Phi]/M_2[\Phi]=\infty$, and there is an explicit $\Phi\in\overline{\mathcal A}_{\rm spin}$ with $J[\Phi]=\infty$. Indeed, put $G_R(x):=e^{-(x-R)^2/2}+e^{-(x+R)^2/2}$ and $g_\varepsilon(x):=e^{-x^2/(2\varepsilon^2)}$, take $R_k:=k$, $\varepsilon_k:=2\sqrt{\kappa_a}\,k^{-1/2}$, $\alpha_k:=k^{-2}\varepsilon_k^{-3}e^{-\kappa_ak}=(8\kappa_a^{3/2})^{-1}k^{-1/2}e^{-\kappa_ak}$ ($k\ge1$), and set
\[\Phi_0(x_L,x_R):=\sum_{k=1}^\infty\alpha_k\bigl[G_{R_k}(x_L)g_{\varepsilon_k}(x_R)+g_{\varepsilon_k}(x_L)G_{R_k}(x_R)\bigr],\qquad\Phi:=\Phi_0-(\mathfrak F\otimes\mathfrak F)\Phi_0.\]
The series for $\Phi_0$ and $\hat\Phi_0:=(\mathfrak F\otimes\mathfrak F)\Phi_0$ converge uniformly and in $L^1(\mathbb R^2)$, so $\Phi\in C(\mathbb R^2)\cap L^1(\mathbb R^2)$ is $D_4$-invariant with $\hat\Phi=-\Phi$. Since $\int g_{\varepsilon_k}\mathcal V\,dx\le C_a\varepsilon_k^3$ (from $\mathcal V(x)\le\frac12\kappa_a^2x^2e^{\kappa_a|x|}$) and $\int G_{R_k}\mathcal V\,dx\le4\sqrt{2\pi}e^{\kappa_a^2/2+\kappa_ak}$, we have $M_2[\Phi_0]\le C_a'\sum_k k^{-2}<\infty$. On the Fourier side, $(\mathfrak FG_R)(\xi)=2\cos(R\xi)e^{-\xi^2/2}$ and $(\mathfrak Fg_\varepsilon)(\xi)=\varepsilon e^{-\varepsilon^2\xi^2/2}$ give $\int|\widehat{G_{R_k}}|\cosh(\kappa_a\xi)\,d\xi\le2\sqrt{2\pi}e^{\kappa_a^2/2}$ and $\int\widehat{g_{\varepsilon_k}}\cosh(\kappa_a\xi)\,d\xi=\sqrt{2\pi}e^{\kappa_ak/8}$, so $M_2[\hat\Phi_0]\le J[\hat\Phi_0]\le C_a''\sum_k k^{-1/2}e^{-7\kappa_ak/8}<\infty$, placing $\Phi\in\overline{\mathcal A}_{\rm spin}$. By contrast $\Phi_0\ge0$ termwise, $\int G_{R_k}\cosh(\kappa_ax)\,dx\ge\frac12\sqrt{2\pi}e^{\kappa_ak}$ and $\int g_{\varepsilon_k}\cosh(\kappa_ax)\,dx\ge\sqrt{2\pi}\varepsilon_k$, so Tonelli gives $2\pi J[\Phi_0]\ge\pi\sum_k\alpha_k\varepsilon_ke^{\kappa_ak}=(\pi/4\kappa_a)\sum_k k^{-1}=\infty$, whence $J[\Phi]=\infty$ (and individual summands obey $J/M_2\gtrsim k\to\infty$).
\end{remarkx}

\subsubsection*{1.2 The infinite-order limit and dimension marginals}

The scalar argument of \DS{\ref{ds:LP}} extends to the spin-resolving problem on the closed cones above. Let $\mathcal Q_N$ be the span of the swap-symmetrisations of $L_m^{(-1/2)}(4\pi t_L)L_n^{(-1/2)}(4\pi t_R)$ with $m+n$ odd and $\le N$, so that $e^{-2\pi t}\mathcal Q_N=\operatorname{span}\{\psi_m(4\pi t_L)\psi_n(4\pi t_R)+(L\leftrightarrow R):m+n\ \mathrm{odd}\le N\}\subset\mathcal B$. Put $\mu_C:=e^{-2\pi t}\rho$ with $\rho$ the Cardy product measure of Subsection~1.1 and $\mathscr L(q):=\int q\,d\mu_C$, so that $(e^{-2\pi t}q)_{\rm vac}=-\mathscr L(q)$, and for a closed swap-invariant $\Omega\subset E_B$
\[
 T_\Omega^{[N]}:=\inf\{T>0:\exists\,q\in\mathcal Q_N,\ q\ge0\text{ on }\Omega(T),\ \mathscr L(q)<0\},\qquad T_\Omega^{[\infty]}:=\inf_NT^{[N]}_\Omega .
\]
By the Cayley-variable argument in the proof of \ref{isl:finite}(b), the derivatives of order at most $P$ at $\beta_L=\beta_R=1$ of the crossing equation, and the swap-symmetrised functionals they produce, span $e^{-2\pi t}\mathcal Q_P$ (the Taylor coefficients of odd total order $\le P$ in $\varpi$ are unitriangular in the $\psi_m\psi_n$, $m+n$ odd $\le P$, by \eqref{sd:eLag}, and those of even order lie in the span of the $\psi_m\psi_n$ with $m+n$ odd and strictly smaller). So $T^{[\infty]}_\Omega$ is the infimum over the order of the finite-order spinning programmes.

\begin{result}[infinite-order limit for spin]{Theorem}\label{sd:LP}
 Let $c\ge25$, $B\ge0$, and let $X\subset E_B$ be closed and swap-invariant with $t=t_L+t_R\ge T_0>0$ on $X$. A positive odd-polynomial majorant in $t=t_L+t_R$ exists by \suppref{dsl:positive-ray} and the Laguerre addition formula; for $T_0>1/(4\pi)$ one may use $4\pi t-1$.

(i) The following are equivalent: (a) no $\Phi\in e^{-2\pi t}\mathcal Q_N$, for any $N$, is nonnegative on $X$ with $\Phi_{\rm vac}>0$; (b) a positive swap-invariant measure on $X$ satisfies \eqref{sd:eSD1}. The implication (b)$\Rightarrow$(a) holds for every closed $X\subset E_B\cap\{t\ge\tau\}$, $\tau>0$.

(ii) Let $\Omega\subset E_B$ be closed and swap-invariant with $T^{\mathcal B}_\Omega>0$ (so that \ref{sd:SD} applies). Then
\[
 T^{[\infty]}_\Omega=T^{\mathcal B}_\Omega=\tau_{\max}.
\]
The same identity holds for the compact prescribed supports $X_\tau$
of \ref{sd:SD}, when the infima are defined on $X_\tau$ and the certified
infimum is positive.
\end{result}
\begin{proof}[Sketch]
The shared polynomial moment-compactness \suppref{dsl:poly-compact} applies directly: the push-forward of $\rho$ under $t=t_L+t_R$ is the scalar Cardy measure ($w=1$), the scalar $P_k(t_L+t_R)$, $k$ odd, lie in $\mathcal Q_k$ by the Laguerre addition formula (\suppref{dsl:lag-add}), and \suppref{ds:cont} on the diagonal continues crossing to all $\boldsymbol\beta>0$. Part (ii) follows from (i), \ref{sd:P} and \ref{sd:SD}. Full proof: Sections~S10.2 and S10.4 of the supplement.
\end{proof}

So at fixed charge the finite-order spinning programmes converge to the positive-measure optimum on every closed cone of \ref{sd:SD} (the integer-spin cones, the quadrant and the twisted cones), also with compact prescribed supports, whenever $T_\Omega^{\mathcal B}>0$, as holds for large $c$ by \ref{s4:S4} and~\ref{isl:main}. No rate is claimed, each $T^{[N]}_\Omega$ is only an upper bound, and for lattice supports the statement is about the certified class $\mathcal B$.

\begin{result}[resolving spin does not change the Airy distribution of dimensions]{Corollary}\label{sd:R}

Let $c_j\to\infty$ and let $\nu_j$ be positive measures on closed subsets of $E_{B_j}$ satisfying \eqref{sd:eSD1}, with total-energy support in $[\tau_j,\infty)$. If $\tau_j\ge T_*(c_j')-o(c_j'^{1/3})$, their dimension marginals $\nu_j^{\rm rad}=(t_L+t_R)_*\nu_j$ are scalar crossing measures ($w=1$, $Q=(1-q)^2$), and, with $u,J$ as in Appendix~\ref{sr:sec},
\[
 u_*\!\left(\frac{d\nu_j^{\rm rad}}{\rho_C(t)J(t)}\right)
 \ \xrightarrow{\ \rm vague\ }\ \sum_{k\ge1}\frac{\delta_{a_k}}{\operatorname{Ai}'(a_k)^2}.
\]
In particular every conclusion of \ref{sr:cor} holds for these marginals. With $\eta_j=T_V(c'_j)-\tau_j\ge0$, the concentration bounds of \suppref{dsl:hb-mass} apply: the normalised first-cluster mean absolute displacement from $T_V$ is $O(\eta_j)$, and each later fixed cluster has mean squared displacement from the corresponding common real thermal node $t_{k,c'_j}^*$ of $O(c_j'^{1/3}\eta_j)$. Thus at the continuous-spin optimum the first displacement is $O(\log c'_j)$ and the later root mean square displacements are $O(c_j'^{1/6}\sqrt{\log c'_j})$. These are statements about dimensions; the full spin law is treated in \ref{sd:spinmoment} below.

The premise holds for any sequence of measures near the certified optimum on closed swap-invariant $\Omega_j\subset E_{B_j}$ containing the Liouville quadrant or the integer-spin Liouville cone $\Omega_0^{\mathbb Z}$: namely if $\liminf_j(\tau_j-T_{\Omega_j}^{\mathcal B})/c_j'^{1/3}\ge0$, as for the optimisers of \ref{sd:SD}. Only this inequality is used, and $\nu_j$ need not be carried by $\Omega_j$: monotonicity in the cone gives $T^{\mathcal B}_{\Omega_j}\ge T^{\mathcal B}_{\Omega}$ for the quadrant or cone $\Omega\subset\Omega_j$, and $T^{\mathcal B}_{\Omega}\ge T_*(c_j')-o(c_j'^{1/3})$ by \ref{s4:S4} or \ref{isl:main}. Neither spin quantisation nor a cone inclusion is needed once the scalar gap premise is known.
\end{result}
\begin{proof}
At $\beta_L=\beta_R$ the test $X_{\boldsymbol\beta}$ is $\Xi_\beta(t_L+t_R)$. The diagonal vacuum is the scalar Virasoro vacuum, and the Laplace condition gives a locally finite marginal with all positive-temperature Laplace transforms. Thus \eqref{sd:eSD1} implies scalar crossing, and the gap hypothesis is precisely that of \ref{sr:Sigma}. For the named cones, inclusion of the smaller cone and $\mathcal B\subset\overline{\mathcal A}_{\rm spin}$ imply $T_{\Omega_j}^{\mathcal B}\ge T_*(c'_j)-o(c_j'^{1/3})$ by \ref{isl:main} or \ref{s4:S4}, respectively. Near-optimality then gives the required scalar premise.

For the concentration clauses, the marginal is a scalar crossing measure supported in $[\tau_j,\infty)=[T_V(c'_j)-\eta_j,\infty)$, so $\eta_j\ge0$ by maximality of $T_V$, and $\eta_j=o(c_j'^{1/3})$ by the gap premise and the $O(1)$ scalar law; thus \suppref{dsl:hb-mass} applies in the canonical case ($m_0=1$, $B_n=T_V$, nodes $a_k$). On the first window $W$ it bounds $\int_W(t-T_V)_+\,d\mu_j\le C_r\eta_j$, while $(t-T_V)_-\le\eta_j$ on the support, so $\int_W|t-T_V|\,d\mu_j\le(C_r+\mu_j(W))\eta_j$. The normalised cluster mass $\mu_j(W)$ tends to $\operatorname{Ai}'(a_1)^{-2}>0$ by the vague limit (the window endpoints avoid the nodes), so dividing by it gives the mean absolute displacement $O(\eta_j)$; the later clusters follow in the same way from the second-moment bound. At the continuous-spin optimum \ref{s4:S4} gives $\tau_j\ge T_*(c'_j)-C_-\log c'_j$, and the scalar upper bound gives $T_V(c'_j)\le T_*(c'_j)+O(1)$, so $\eta_j=O(\log c'_j)$; for a sequence that is only near-optimal at Airy order the rates are those in $\eta_j$.
\end{proof}

The same diagonal argument applies to prescribed HB dimension sites: if a dimension marginal has the scalar constrained support and near-optimal terminal threshold of {Theorem\nobreakspace  {}S11.15}(c), its normalised limit is the corresponding HB quadrature measure. This is an implication about the marginal, not an assertion that the scalar HB boundary is attainable with spin constraints.

The dimension marginal alone does not determine the conditional spin law.
The transverse hierarchy gives its Gaussian limit at every fixed cluster
(\ref{sd:spinmoment}). Attainment of the scalar Clark curve with spin
constraints remains open.

\subsection*{2. Transverse crossing}

In logarithmic temperatures the hierarchy is diagonal in modular
weight. For equal chiral weights $w/2$ (Virasoro: $w=1$), put
$\mathcal Z(b,\theta)=\widehat Z(be^\theta,be^{-\theta})$, including
the signed vacuum, and $q=2\pi b$. Crossing reads
$\mathcal Z(b,\theta)=b^{-w}\mathcal Z(1/b,-\theta)$, so
\begin{equation}\label{sd:log-transverse}
 G_k(b):=(-q)^{-k}\partial_\theta^k\mathcal Z(b,0),\qquad
 G_k(b)=(-1)^k b^{-(w+2k)}G_k(1/b).
\end{equation}
The leading term of $G_k$ is the Laplace transform of the $k$th
spin moment, and its lower terms are Volterra integrals of lower
spin moments. This triangular structure is the basis of
\ref{sd:spinmoment}.

For the explicit second-order Virasoro constraint in Cartesian
temperatures, let $F(b,s)=\widehat Z(b+s,b-s)$ include the signed vacuum descendants,
and write $F_0(b)=F(b,0)$ and $Y(b)=\partial_s^2F(b,0)$.
Since $\mathcal Z(b,\theta)=F(b\cosh\theta,b\sinh\theta)$, one has
$(2\pi)^2G_2=Y+F'_0/b$. Inserting this into
\eqref{sd:log-transverse} and differentiating
$F_0(b)=b^{-1}F_0(1/b)$ gives, without assuming left-right symmetry,
\[
 Y(b)=b^{-5}Y(1/b)+b^{-3}F_0(1/b)+2b^{-4}F_0'(1/b).\label{sd:eSD3}
\]
At $b=1$ this is the scalar first-derivative equation; its derivative is
\[
 2Y'(1)+5Y(1)+2F_0''(1)-\tfrac32 F_0(1)=0.\label{sd:eSD4}
\]
Equivalently the full signed spectral measure, with $j=t_L-t_R$, satisfies
\[
 \int e^{-2\pi t}\bigl[4\pi^2(5-4\pi t)j^2+8\pi^2t^2-\tfrac32\bigr]d\mu(t,j)=0.\label{sd:eSD5}
\]
Equation \eqref{sd:eSD4} follows by differentiating \eqref{sd:eSD3} and
using $F_0'(1)=-F_0(1)/2$. Laplace differentiation gives \eqref{sd:eSD5}.
A spin completion must satisfy this constraint in addition to the radial
crossing and total-mass aliasing equations.

\subsection*{3. The joint Airy--Gaussian law}\label{sd:spinmoment-sec}

The hierarchy \eqref{sd:log-transverse} resolves the spin content of
the scalar Airy spectrum, using the same window tests at increasing weights.

\begin{result}[Joint Airy--Gaussian rigidity]{Theorem}\label{sd:spinmoment}
Let $n=c'\to\infty$ and let $\nu=\nu_n$ be positive spinning crossing
measures satisfying \eqref{sd:eSD1} on $E_{B_n}$. Write $t=t_L+t_R$,
$j=t_L-t_R$, $\pi_t(t_L,t_R)=t$, and use the Airy chart $u$, Jacobian $J=|dt/du|$ and
Cardy density $\rho_C$ of \ref{sr:Sigma}. Assume either
\begin{itemize}
\item the dimension gap is $\tau_n\ge T_*(n)-o(n^{1/3})$, as in
\ref{sd:R}, and put $\mu=\mu_A=\sum_{i\ge1}\delta_{a_i}/\Ai'(a_i)^2$;
\item the dimension marginal satisfies the prescribed-site and
near-optimal terminal-gap hypotheses of \suppref{pmix:rigidity}(b) or (c)
at Virasoro weight; put $\mu$ equal to the corresponding
Clark or Hermite--Biehler quadrature measure.
\end{itemize}
Then, vaguely on $\R^2$,
\begin{equation}\label{sd:spinmoment-limit}
 (u(t),j/\sqrt n)_*\!\left(\frac{d\nu}{\rho_C(t)J(t)}\right)
 \longrightarrow \mu\otimes\mathcal N(0,v_*),
 \qquad v_*=\frac{2\xi_*^3}{3\pi}=0.00468586038\ldots .
\end{equation}
In addition, for every fixed integer $k\ge0$,
\begin{equation}\label{sd:spinmoment-moments}
 u_*\!\left(\frac{dM_k(t)}{n^{k/2}\rho_C(t)J(t)}\right)
 \longrightarrow m_k\mu,\qquad
 M_k=(\pi_t)_*(j^k\nu),\quad
 \sum_{k\ge0}\frac{m_k z^k}{k!}=e^{v_*z^2/2},
\end{equation}
vaguely as signed measures.
In particular, the Cardy-normalised probability law of $j/\sqrt n$
in each fixed isolated dimension cluster converges weakly and in every
fixed absolute moment to the same centred Gaussian. Here a cluster is defined
by a bounded interval in $u$ whose closure meets the limiting nodes
only at one interior node. Neither left-right symmetry, spin
integrality, attainment nor a uniform bound on $B_n$ is required.
In particular, every spin interval of length $o(\sqrt n)$ carries
$o(1)$ of the Cardy-normalised cluster weight, uniformly in its position
(including a single spin).
\end{result}

\begin{result}[General equal-weight sources]{Corollary}\label{sd:spinmoment-general}
The conclusions of \ref{sd:spinmoment} hold at any fixed integer total weight
$w\ge1$, with equal chiral weights $w/2$ and a fixed finite real signed
vacuum shift measure $\Lambda$ of compact support in $(r,j)$,
$r\ge0$, placed at energies $t=-n/12+r$, with $n$ now the
effective central charge.
Here the full partition function, including this vacuum, must obey
the equal-chiral-weight crossing equation
$\widehat Z(b_L,b_R)=(b_Lb_R)^{-w/2}\widehat Z(1/b_L,1/b_R)$
and be finite at all positive chiral temperatures. Under this finiteness
assumption the support need not be contained in any $E_{B_n}$.
Its dimension-shift marginal $\lambda_{\rm vac}$ must satisfy
\suppref{pmix:floor-criterion}, i.e.\
$\lambda_{\rm vac}(\{0\})>0$ and
$\int e^{-4\pi rx}\,d\lambda_{\rm vac}(r)>0$ for $x>0$.
Use the corresponding scalar Cardy density $\rho_C=2\pi V$ and
the canonical or prescribed-level hypotheses of \suppref{pmix:dominated}(c).
The variance $v_*$ is unchanged.
\end{result}

The proof in \suppsection{sd:spinmoment-proof-sec} uses the
weight-$w+2k$ transverse equation for the $k$th spin moment, with a
signed source from lower moments. The even moments are recovered
inductively by positivity; the odd moments are then controlled by their
even neighbours. The resulting variance is twice the contribution of
the leading vacuum source.

\begin{remarkx}[Cardy continuum and scope]{Remark}\label{sd:spinmoment-scope}
For Virasoro, the continuous Cardy reference has chiral density
\begin{equation}
 \rho_\chi(y)=\sqrt{2/y}\left[
 \cosh(2\pi\sqrt{2ay})-\cosh(2\pi\sqrt{2(a-2)y})\right],\quad y>0 .
\end{equation}
The Gaussian integral with $y=r^2/2$ gives
$\mathcal L(\rho_\chi\,dy)(b)=b^{-1/2}q(1/b)$, with $q$ as in
\eqref{sd:eSD1}. The product has dimension marginal $\rho_C(t)\,dt$
and conditional density
\begin{equation}
 p_C(j\mid t)=
 \frac{\rho_\chi((t+j)/2)\rho_\chi((t-j)/2)}{2\rho_C(t)},\quad |j|<t .
\end{equation}
The entropy curvature of Section~\ref{sec:spin-spectra} gives
$S_C(t,\sqrt n\,z)=nL(x)-z^2/(2v(x))+O_x(z^4/n)$ for
$t=nx^2/3$, $z$ bounded, and $v(x)=2x^3/(3\pi)$. On $|j|\le t/2$ the prefactors are
comparable to their central values and the exponent loss is
$\gtrsim j^2/n$; the remaining integral is exponentially small
by strict concavity, with the integrable endpoint majorant
$((t+j)(t-j))^{-1/2}$ for the prefactors. Thus the continuum
conditional law has this Gaussian limit (the exact finite-charge
second moment is \eqref{sd:cardy-M2}). Its joint Cardy-normalised
window measure tends to $du\otimes\mathcal N(0,v_*)$, not
$\mu\otimes\mathcal N(0,v_*)$: near-optimality is essential for
the Airy quadrature conclusion.

The same conditional law, with all fixed moments, holds with
Boltzmann weights $e^{-2\pi b_*t}d\nu$, $b_*=(2\xi_*)^{-1}$,
within any fixed isolated Airy cluster. Indeed, writing
$t_* = n\xi_*^2/3$, on bounded $u$-windows
\begin{equation}\label{sd:spinmoment-boltzmann}
 \frac{\rho_C(t)J(t)e^{-2\pi b_*t}}
 {\rho_C(t_*)J(t_*)e^{-2\pi b_*t_*}}=1+O(n^{-1/3}).
\end{equation}
The prefactor ratio is $1+O(n^{-2/3})$ by the Cardy asymptotic,
and the exponent difference is exactly
$-\pi n(x-\xi_*)^2/(3\xi_*)$, with $t=nx^2/3$.
This is a conditional law for primaries, not the full thermal ensemble.
At a single radial level (in particular at each prescribed site)
the weights also cancel in the raw conditional spin distribution;
for a cluster of several levels they need not cancel. The result is a fixed-window,
fixed-moment limit; it does not assert a rate, convergence of local
spin densities, attainability of the prescribed scalar thresholds
with spin constraints, or equality of the finite-charge spinning
and thermal optima.
\end{remarkx}

\section{Integer-spin modular crossing on closed twist cones}\label{isl:sec}

The integer-spin gap has the same leading term and Airy correction
as the spinless gap. The lower estimate on the Liouville cone uses
the lattice proof in the supplement. The comparison with spinless
crossing also identifies the two terms on wider closed twist cones.

Let $n=c-1$ ($=c'$ of the article; $n$ is the large parameter throughout the spinning appendices and supplement sections), $a=n/12$, and set
\begin{equation}
\Omega_{-\eta}^{\mathbb Z}=\{(t_L,t_R)\in[-\eta a,\infty)^2:t_L-t_R\in\mathbb Z\},
\qquad \eta\ge0.
\end{equation}
The Liouville cone is $\Omega_0^{\mathbb Z}$.
As in Appendix~\ref{sd:sec}, let $\overline{\mathcal A}_{\rm spin}$
be the full $D_4$-invariant real Fourier-odd Cardy-$M_2$ test class and
$\mathcal B\subset\overline{\mathcal A}_{\rm spin}$ the certified subclass
generated by swap-symmetric finite odd two-variable Laguerre sums and the radial
majorants of \ref{ds:M}. For a class $\mathcal C$ and closed support
$\Omega$, write the strict primal gap infimum
\begin{equation}
\Delta_{\rm best}^{\mathcal C}(\Omega)
:=a+\inf\bigl\{T>0:\exists\,\Phi\in\mathcal C,\ \Phi\ge0\text{ on }
\Omega\cap\{t_L+t_R\ge T\},\ \Phi_{\rm vac}>0\bigr\}.
\end{equation}

\begin{result}[integer-spin gap on closed twist cones]{Theorem}\label{isl:main}
For $\mathcal C=\mathcal B$ take $\eta\ge0$. For
$\mathcal C=\overline{\mathcal A}_{\rm spin}$ take $0\le\eta<1/2$,
so the tests have their bistrip continuation throughout the cone.
Using the computer-assisted bounds of \suppref{spinnotes:K4}(1)--(3)
(exact rational arithmetic for the slit excess of the small-$\Delta$ symbol $P_4$
and for the single unregularized intermediate-spin symbol, and rigorous interval
enclosures for the strip edge of $P_4$ and for the remaining multiplier boxes),
one obtains, as $n\to\infty$,
\begin{equation}
\begin{aligned}
\frac n{\Lambda_V}+\Aopt n^{1/3}-o(n^{1/3})
&\le\Delta_{\rm best}^{\overline{\mathcal A}_{\rm spin}}(\Omega_0^{\mathbb Z})
\le\Delta_{\rm best}^{\mathcal C}(\Omega_{-\eta}^{\mathbb Z})\\
&\le\Delta_{\rm best}^{\mathcal B}(\Omega_{-\eta}^{\mathbb Z})
\le\Delta_{\rm best}^{\rm spinless}(c)
\le\frac n{\Lambda_V}+\Aopt n^{1/3}+O(1).
\end{aligned}
\end{equation}
The error bounds here are independent of $\eta$: the $O(1)$ constant, and for each $\epsilon>0$ the threshold beyond which the $o(n^{1/3})$ term is at most $\epsilon n^{1/3}$, are the same for every admissible $\eta$. For sufficiently
large $c$, the certified infimum $\Delta_{\rm best}^{\mathcal B}(\Omega_{-\eta}^{\mathbb Z})$
is the largest primary gap of a positive full-$SL(2,\mathbb Z)$
crossing measure on that cone and is attained. The leading-slope
estimate with lower error $Cn^{1/3}(\log n)^{2/3}$ holds for
$c\ge c_0$ by {Theorem\nobreakspace  {}S20.7}.
\end{result}

\paragraph{Physical reading of the cones.}
With $t_{L,R}=h_{L,R}-\frac{c-1}{24}$, the cone $\Omega_0^{\mathbb Z}$ is $2\min(h,\bar h)\ge\frac{c-1}{12}$,
that is $\Delta-\frac{c-1}{12}\ge|j|$. This is the Virasoro-reduced
counterpart of the classical rotating BTZ condition
$\Delta-c/12\ge|j|$~\cite{btz}. The shift comes from stripping the
descendants in the character bootstrap.
The theorem says that crossing symmetry and positivity, with every non-vacuum primary above this
threshold, allow a lightest primary at $\Delta\approx(1+4\xi_*^2)\,c/12$, which exceeds the black-hole threshold $c/12$ by a fixed factor
($12/\Lambda_V=1+4\xi_*^2\approx1.31$); the sharp Airy correction is the same as in the spinless problem.
The wider cones allow primaries below the threshold:
$t_L,t_R\ge-\eta a$ means $h,\bar h\ge\frac{(1-2\eta)(c-1)}{24}$, so $\eta=\frac12$ is the unitarity bound $h=0$ (or $\bar h=0$),
where the chiral currents and the light-cone regime of the modular bootstrap~\cite{benjamin-ooguri-shao-wang} live.
For the full class, the holomorphic continuation used to evaluate a
test on a wider cone requires strict inequalities $t_L,t_R>-a/2$.
For the certified class the Laguerre sums are entire and the radial
majorants only need to be evaluated at $t_L+t_R\ge T>0$.

\begin{proof}[Proof architecture and scope]
{Theorem\nobreakspace  {}S20.1} proves $M_2$-norm density of
finite odd Laguerre sums. The lattice trace and strip estimates of
{Lemma\nobreakspace  {}S20.2} then extend the Poincaré and
reference pairings to the full class.

The signed reference forces negative test mass below any proposed
gap. The translated-slit and multiplier estimates rule out that mass
below the leading slope up to the error of {Theorem\nobreakspace  {}S20.7}.
The off-tip estimates use the analytic tip bound in
\suppsection{isl:F3} and the certified multiplier margins in
\suppsection{spinnotes:Ksec}. The variable-radius estimate of
{Lemma\nobreakspace  {}S20.6} controls both the energy and spin
localization. At the Airy scale,
{Lemma\nobreakspace  {}S20.8}--{Lemma\nobreakspace  {}S20.10}
localize the remaining mass and give an unfolded Poisson estimate
at the critical slit. {Theorem\nobreakspace  {}S20.11} takes an entire
limit of the summed original rows. The no-cancellation argument for nonnegative sub-sums of the original
rows, using compactness and the identity theorem on an interval strictly
inside the feasible band, ensures nontriviality; the unfolded Hardy bound
then gives the Airy sign bound
(\ref{ap:lemHp} and \ref{ap:thmB}).
This proves the lower estimate on $\Omega_0^{\mathbb Z}$.

A test feasible on $\Omega_{-\eta}^{\mathbb Z}$ is feasible at the same
gap on $\Omega_0^{\mathbb Z}$. This and the class inclusion give the two
inequalities between the spinning infima. The lower bound makes the certified
gap parameter positive for large $c$, so \ref{sd:SD} gives attainment on each
$\Omega_{-\eta}^{\mathbb Z}$ and bounds the certified infimum by
$\Delta_{\rm best}^{\rm spinless}(c)$ through the diagonal crossing equation.
Integer spin supplies $T$-invariance, and analytic continuation of the thermal
equations supplies $S$-invariance. The spinless upper estimate is
{Theorem\nobreakspace  {}S9.23}.

The lower estimate has an ineffective threshold in $c$.
A logarithmic lower remainder and fixed-charge duality for the full
lattice class remain open. The attained measures have real nonnegative
weights.
\end{proof}

At the sharp Airy cutoff, the normalised absolute test mass concentrates
at $|j|=o(a^{2/3})$ in probability. Its signed and absolute energy
marginals converge in total variation in the Airy coordinate to the Airy
extremizer and its modulus, respectively, each with unit absolute mass
(\suppref{spinnotes:L8a}).

\begin{result}[unitarity cone and finite-order spinning functionals]{Corollary}\label{isl:finite}
Let $c\ge c_0$, with $c_0\ge25$ the ineffective threshold of \ref{isl:main}, and let $\Omega_{\rm u}:=\Omega_{-1/2}^{\mathbb Z}$ be the closed integer-spin cone $h,\bar h\ge0$ allowed by unitarity (it contains the light-cone region of large spin and low twist).
\begin{enumerate}
\item[(a)] Every positive measure on $\Omega_{\rm u}$ satisfying the crossing equations and \eqref{sd:eSD1}, with primary gap $\Delta_{\rm gap}$, has $\Delta_{\rm gap}\le\Delta_{\rm best}^{\rm spinless}(c)$, and some such measure (attaining $\Delta_{\rm best}^{\mathcal B}(\Omega_{\rm u})$) gives full $SL(2,\mathbb Z)$ crossing. Hence the largest primary gap of a positive full-modular crossing measure supported on $\Omega_{\rm u}$ is
$\frac n{\Lambda_V}+\Aopt n^{1/3}+o(n^{1/3})$. (These are positive measures with nondegenerate characters, not CFT spectra: integer multiplicities and the degenerate characters at $h=0$ are not imposed.)
\item[(b)] Let $P\ge1$ and let $\Delta_P(c)$ be the bound of any linear program whose functionals are finite linear combinations of derivatives $\partial_{\beta_L}^{k}\partial_{\beta_R}^{l}$, $k+l\le P$, of the real-temperature crossing equation at $\beta_L=\beta_R=1$, have positive vacuum value, and are required to be nonnegative at least on the Liouville cone above the gap, $\Omega_0^{\mathbb Z}\cap\{t_L+t_R\ge T\}$. Then, for every $P$,
\[
 \Delta_P(c)\ge\frac n{\Lambda_V}+\Aopt n^{1/3}-o(n^{1/3}).
\]
The lower error is independent of $P$ (indeed it is the certified-class
lower error), so this holds also for an arbitrary charge-dependent
finite derivative order $P=P(c)$. Any improvement below the spinless
optimum is therefore at most $o(n^{1/3})$; the program itself may give
a weaker, larger bound.
\item[(c)] Let $\Delta_P^{\rm opt}(c)$ be the smallest bound $a+T$ of the programmes of (b) of order $P$. Then, at each fixed sufficiently large $c$ (enlarging $c_0$ if necessary),
\[
 \lim_{P\to\infty}\Delta_P^{\rm opt}(c)=\inf_P\Delta^{\rm opt}_P(c)=\Delta^{\mathcal B}_{\rm best}(\Omega_0^{\mathbb Z}),
\]
the largest primary gap of a positive full-modular crossing measure on the Liouville cone, which is $\frac n{\Lambda_V}+\Aopt n^{1/3}+o(n^{1/3})$. No rate in $P$ is claimed, and the statement is for the certified class.
\end{enumerate}
\end{result}
\begin{proof}
(a) If $\Delta_{\rm gap}\le a$, the upper bound holds because $\Delta_{\rm best}^{\rm spinless}(c)=a+T_V$ and $T_V>0$ (\ref{ds:E}(b)). Otherwise the upper bound is the pushforward step in the proof of \ref{sd:SD}: $(t_L,t_R)\mapsto t_L+t_R$ maps the measure to a thermal crossing measure on $[\Delta_{\rm gap}-a,\infty)$ with the Laplace bound \eqref{sd:eSD1}, and \ref{ds:D1} gives $\Delta_{\rm gap}-a\le T_V$. That step uses only $\Omega\subset E_B$, here with $B=a/2$. The attaining measure is \ref{sd:SD} with $\Omega=\Omega_{\rm u}$ (\ref{sd:SD} allows any $B\ge0$); integer spin gives modular $T$-invariance. The two-term asymptotics are \ref{isl:main} with $\eta=\frac12$ and $\mathcal C=\mathcal B$, since $\Delta^{\mathcal B}_{\rm best}(\Omega_{\rm u})-a$ is the largest gap by \ref{sd:SD}.

(b) Under the Cayley variables $\varpi_i=(\beta_i-1)/(\beta_i+1)$ the derivatives of order at most $P$ at $\beta_L=\beta_R=1$ span the same space as the Taylor coefficients of order at most $P$ at $\varpi_L=\varpi_R=0$ (the change of variables is analytic with $\varpi'(1)\ne0$, so the change of basis is triangular). By \eqref{sd:eLag} these coefficients are finite combinations of $\psi_m(4\pi t_L)\psi_n(4\pi t_R)$ with $m+n$ odd and $m+n\le P$. Their vacuum values are the same combinations of $(\psi_m\psi_n)_{\rm vac}$, by the termwise integrability of the vacuum functional in the proof of \ref{sd:P} and $(\mathfrak X_{\boldsymbol\beta})_{\rm vac}=X_{\boldsymbol\beta,{\rm vac}}$ (\ref{sd:M}(b)). The swap-symmetrisation of a feasible functional is feasible because $\Omega_0^{\mathbb Z}$ is swap-invariant. So every feasible finite-order functional gives an element of $\mathcal B$ that is nonnegative on $\Omega_0^{\mathbb Z}\cap\{t\ge T\}$ with positive vacuum value, and $\Delta_P(c)\ge\Delta^{\mathcal B}_{\rm best}(\Omega_0^{\mathbb Z})$. \ref{isl:main} with $\eta=0$ bounds the right-hand side from below.

(c) By the change of variables in (b), the span of the order-$P$ functionals, after swap-symmetrisation, is $e^{-2\pi t}\mathcal Q_P$, so $\inf_P\Delta^{\rm opt}_P=a+T^{[\infty]}_{\Omega_0^{\mathbb Z}}$ in the notation of \ref{sd:LP}. By \ref{isl:main}, $T^{\mathcal B}_{\Omega_0^{\mathbb Z}}>0$ for $c\ge c_0$, so \ref{sd:LP}(ii) gives $T^{[\infty]}_{\Omega_0^{\mathbb Z}}=T^{\mathcal B}_{\Omega_0^{\mathbb Z}}$, and the two-term asymptotics are \ref{isl:main}.
\end{proof}

Part (b) needs positivity only on the Liouville cone, where every character is nondegenerate, so it applies to a gap on all primaries and to a gap on scalars only: a functional feasible for a scalar gap $T$ is nonnegative at every spin $j\ne0$ and on scalars above $T$, hence on $\Omega_0^{\mathbb Z}\cap\{t\ge T\}$, so the scalar-gap bound is at least the all-primaries bound. For spin-blind derivative functionals ($\beta_L=\beta_R$; Hellerman~\cite{hellerman}, Friedan--Keller~\cite{friedan-keller}) the stronger bound $\Delta_P\ge\Delta_{\rm best}^{\rm spinless}$ already follows from \ref{ds:D1}; the content of (b) is for spinning derivative functionals such as those of Collier--Lin--Yin~\cite{collier-lin-yin}.

\end{document}